\documentclass[11pt,leqno,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=23.5mm,bottom=23.5mm,left=24mm,right=24mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{needspace}
\usepackage[hidelinks,pdfencoding=auto,bookmarksdepth=2,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Higher Gowers Uniformity of the Primes with Power Savings},pdfauthor={Zhaochen Pei}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\UG}[1]{\left\|#1\right\|_{U^s(G)}}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\frC}{\mathfrak C_s}
\newcommand{\smn}{\smallsetminus}
\newcommand{\sumstar}{\sideset{}{^{*}}\sum}
\newcommand{\un}[1]{\left\|#1\right\|_{U^s[X]}}
\newcommand{\FourierWeight}[1]{\Lambda_{\mathrm{Fourier}}^{(#1)}}
\newcommand{\GowersWeight}[3]{\Lambda_{\mathrm{Gowers},#1}^{(#2,#3)}}
\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[2]
\AddToHook{cmd/normalsize/after}{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\title[Higher Gowers Uniformity of the Primes with Power Savings]{Higher Gowers Uniformity of the Primes\\with Power Savings}
\author{Zhaochen Pei}
\date{}
\begin{document}
\begin{abstract}
Let $M_R(n)=\sum_{r\leqslant R}\mu(r)c_r(n)/\varphi(r)$ be the
truncated Ramanujan expansion of the von Mangoldt function $\Lambda$.
For fixed $s\geqslant2$ and $R=X^v$ with $v>0$ sufficiently small
in terms of $s$, the largest $\delta$ for which
$\un{\Lambda-M_R}\ll X^{-\delta}$ is
$\min\{sv/2^s,1-\Theta\}$, where $\Theta$ is the supremum of the real
parts of the nontrivial zeros of the primitive Dirichlet $L$-functions.
Correcting $M_R$ by twisted Ramanujan sums of lengths depending on the
zeros gives an unconditional $U^s[X]$ error asymptotic to a positive
constant times $R^{-s/2^s}$.
We also evaluate the mutual distances of Cram\'er weights and their distances from $\Lambda$.

For $s\geqslant3$ and distinct $c_i$ we estimate bilinear sums of
$\mathbb E_x\prod_{i=1}^s f_i(x+c_i mn)$ in terms of
$\|f_s\|_{U^{s-1}}$. The order $s-1$ is best possible. In particular,
for sums of $X^{o(1)}$ Type II convolutions with $X^{o(1)}$-bounded
coefficients, a power saving in the Fourier coefficients of the sum
implies a power saving in every fixed Gowers norm of order at least two.

For $k\geqslant3$ and $1<t<2^{k-1}$ we characterize a uniform zero-free
interval $(1-c/\log(2q),1)$ for primitive real characters of conductor
$q$ by a power saving in the number of common differences for which
the weighted count of $k$-term prime progressions exceeds $t$ times
the Hardy--Littlewood prediction. At $t=2^{k-1}$ the saving holds unconditionally.
We prove a Linnik-type bound for progressions of primes in prescribed
residue classes and an asymptotic formula for progressions of primes
omitting a given digit in any sufficiently large fixed base.
\end{abstract}
\maketitle
\begingroup
\small
\tableofcontents
\vspace{-9pt}
\endgroup

\section{Introduction}

Let $\Lambda$ be the von Mangoldt function and put $e(t)=\exp(2\pi it)$.
For fixed $(a,r)=1$ the prime number theorem in arithmetic progressions gives
\begin{equation*}
 \frac1X\sum_{n\leqslant X}\Lambda(n)e(-an/r)
 =\frac{1}{\varphi(r)}\sumstar_{b\bmod r}e(-ab/r)+o(1)
 =\frac{\mu(r)}{\varphi(r)}+o(1),
\end{equation*}
where the asterisk denotes summation over reduced residues.
Summing the corresponding Fourier terms over $r\leqslant R$ gives
\begin{equation}\label{eq:pole-only}
 M_R(n)=\sum_{r\leqslant R}\frac{\mu(r)}{\varphi(r)}c_r(n),
 \qquad c_r(n)=\sumstar_{a\bmod r}e(an/r).
\end{equation}
Heath-Brown~\cite{HB} used this approximation in the ternary Goldbach
problem.

Fix $s\geqslant2$ and take $R=X^v$ with $0<v<1/2$. How small is
$\un{\Lambda-M_R}$? Can one approximate $\Lambda$ in $U^s[X]$
with an unconditional power saving?

For fixed $(a,q)=1$ and $R\geqslant q$, the phases of denominator
$r\mid q$ are constant on $n\equiv a\bmod q$. Summing the others
geometrically gives
\begin{equation*}
 \sum_{\substack{n\leqslant X\\ n\equiv a\bmod q}}M_R(n)
 =\frac Xq\sum_{r\mid q}\frac{\mu(r)c_r(a)}{\varphi(r)}+O_q(R^2)
 =\frac X{\varphi(q)}+O_q(R^2).
\end{equation*}
By Fourier inversion and the $U^2$ bound for each Fourier coefficient,
the corresponding error for $\Lambda$ is
$\ll_{s,q} X\un{\Lambda-M_R}+R^2$. Thus a power saving for $M_R$
implies one in every fixed reduced residue class. Write $\Theta$
for the supremum of the real parts of the nontrivial zeros of all
primitive Dirichlet $L$-functions, including $\zeta$. For sufficiently
small $v>0$ the optimal saving exponent is $\min\{sv/2^s,1-\Theta\}$.

\subsection{A Fourier model for the primes}\label{sec:fourier-intro}
Put $D=2^s$, $[X]=\{1,\ldots,\lfloor X\rfloor\}$ and
$\Lambda_0(n)=(\log n)1_{\mathbb P}(n)$. We use $\un{1}=1$ and extend
functions on $[X]$ by zero to $G=\mathbb Z/p\mathbb Z$, where $p$ is
prime and $100(s+1)X<p\ll_s X$. Fix $1/32\leqslant v_2<3/80$ and put
$v_s=1/(4\cdot 2^s)$ for $s\geqslant3$. Throughout we take
\begin{equation}\label{eq:params}
0<v\leqslant v_s,\qquad R=X^v,\qquad T=X^{4v},\qquad I_X=[X^{9/10},X].
\end{equation}
Implied constants may depend on the choice of $v_2$.

Let $\chi$ be primitive of conductor $q$. For $(a,q)=1$ a zero $\rho$ of $L(z,\overline\chi)$ contributes
$-\varphi(q)^{-1}\int_u^y\chi(a)t^{\rho-1}\,dt$
to the explicit formula~\cite{dav} for
$\sum_{u<n\leqslant y,\ n\equiv a\bmod q}\Lambda(n)$.
On this progression $\chi(a)=\chi(n)$. For $q\leqslant R$, expanding
$\ell 1_{\ell\nmid n}/(\ell-1)=1-c_\ell(n)/(\ell-1)$ over primes gives
\begin{equation*}
 \chi(n)\prod_{\ell\leqslant R}\frac{\ell}{\ell-1}1_{\ell\nmid n}
 =\frac q{\varphi(q)}\chi(n)
   \sum_{\substack{r\mid\prod_{\ell\leqslant R}\ell\\ (r,q)=1}}
                \frac{\mu(r)c_r(n)}{\varphi(r)}.
\end{equation*}
By primitivity, $\chi c_r$ has frequencies of reduced denominator $qr$
when $(q,r)=1$. Keeping $qr\leqslant R$ as in Green~\cite[Section~4]{Green}
gives
\begin{equation}\label{eq:local-model}
F_{\chi,R}(n)
=\frac q{\varphi(q)}\chi(n)
\sum_{\substack{r\leqslant R/q\\ (r,q)=1}}
\frac{\mu(r)c_r(n)}{\varphi(r)}.
\end{equation}
Thus $F_{1,R}=M_R$. Let $\mathcal Z_\chi$ consist of the zeros $\rho$
of $L(z,\overline\chi)$ with $\Re\rho\geqslant17/20$ and
$|\Im\rho|\leqslant T$, counted with multiplicity. Our \emph{Fourier approximant} is
\begin{equation}\label{eq:first-model}
\FourierWeight{v}(n)=1_{I_X}(n)\left(
M_R(n)-\sum_{q\leqslant R}\,
\sumstar_{\chi\bmod q}\,
\sum_{\rho\in\mathcal Z_\chi}
n^{\rho-1}F_{\chi,R}(n)
\right).
\end{equation}
Here the asterisk restricts the sum to primitive characters, including
the trivial character for $q=1$. With
$L_\chi(t)=1_{q=1}-\sum_{\rho\in\mathcal Z_\chi}t^{\rho-1}$
and $\sumstar_\chi=\sum_{q\leqslant R}\sumstar_{\chi\bmod q}$, we have
\begin{equation}\label{eq:arch-model}
 \FourierWeight{v}(n)=1_{I_X}(n)\sumstar_\chi L_\chi(n)F_{\chi,R}(n).
\end{equation}

For $Z=\exp(\sqrt{\log X})$ the Landau--Page theorem
\cite[Proposition~7.1]{Green} gives at most one zero of a primitive
Dirichlet $L$-function of conductor at most $Z$ in
\begin{equation}\label{eq:exception-window}
|\Im\rho|\leqslant Z,\qquad 1-\Re\rho<\frac{c_0}{\log Z},
\end{equation}
for some absolute $c_0>0$. Such a zero $\beta_*$ is real and simple.
For the corresponding real primitive character $\chi_*$ of conductor $q_*$ put
\begin{equation}\label{eq:exception-model}
E_*(n)=1_{I_X}(n)n^{\beta_*-1}F_{\chi_*,R}(n),\qquad
\mathcal E_R=M_R-E_*.
\end{equation}
Otherwise take $E_*=0$, $\mathcal E_R=M_R$. We write
$\mathrm{QRH}(\theta)$ for $\Theta\leqslant\theta$,
$1/2\leqslant\theta<1$, so $\mathrm{QRH}(1/2)$ is GRH.

\begin{theorem}[Uniformity and zero-free half-planes]\label{th:uniform}
For each fixed $s\geqslant2$ there is a constant $b_s>0$, with
$b_2=v_2/4$, for which the following assertions hold. Let $D=2^s$
and $0<v\leqslant v_s$. Put $\sigma(s,v)=\min\{b_s,v/D\}$.

\smallskip
\noindent{\rm (i)} Unconditionally,
\begin{equation}\label{eq:main-unif}
\UG{\Lambda_0-\FourierWeight{v}}\ll_{s,v} X^{-\sigma(s,v)+o(1)}.
\end{equation}
The same bound holds if in \eqref{eq:first-model} we retain only the zeros
satisfying both
\begin{equation}\label{eq:thin}
1-\Re\rho<\sigma(s,v),\qquad
q(1+|\Im\rho|)\leqslant X^{D\sigma(s,v)}.
\end{equation}
The pole term and the inner cutoff $r\leqslant R/q$ are unchanged.

Moreover, for some $c=c(s,v)>0$ and any $A>0$, we have
\begin{align}
\UG{\Lambda_0-\mathcal E_R}&\ll_{s,v}\exp(-c\sqrt{\log X}),\label{eq:simple-ex}\\
\UG{\Lambda_0-M_R}&\ll_{s,v,A}(\log X)^{-A}.\label{eq:simple-log}
\end{align}

\smallskip
\noindent{\rm (ii)} For every fixed $0<\delta\leqslant\min\{b_s,sv/D\}$,
the following three statements are equivalent.
\begin{equation}\label{eq:simple-qrh}
\begin{aligned}
 &\mathrm{QRH}(1-\delta)\\
 &\quad\Longleftrightarrow\quad
 \UG{\Lambda_0-M_R}\ll_{s,v,\delta}X^{-\delta+o(1)}\\
 &\quad\Longleftrightarrow\quad
 \max_{H\in\{M_R,\FourierWeight{v}\}}\UG{\Lambda_0-H}
 \ll_{s,v,\delta}X^{-\delta+o(1)}.
\end{aligned}
\end{equation}
For $\delta<b_s$ both occurrences of $o(1)$ may be omitted.
In particular, under $\mathrm{QRH}(\theta)$ we may take
$\delta=\sigma_{\rm p}:=\min\{b_s,sv/D,1-\theta\}$.

In both parts we may replace $U^s(G)$ by $U^s[X]$ and $\Lambda_0$ by $\Lambda$.
\end{theorem}

The converse in \eqref{eq:simple-qrh} requires just one order $s$.
The constant in \eqref{eq:simple-log} may be ineffective. For $s\geqslant3$
we may take $2^{-2^{2^{s+4}}}\leqslant b_s\leqslant\min\{b_2,v_s/D\}$.
Thus $\mathrm{QRH}(1-b_2)$ gives the saving $X^{-b_s+o(1)}$
at $R=X^{Db_s/s}$ for every fixed $s$.
The zero-free half-plane $\Re z>7/8$ stated in
\cite[Theorem~1.1]{OAIQRH} would suffice throughout \eqref{eq:simple-qrh}
as $b_2<3/320$. See also Liu~\cite{Liu} and the statement of GRH
in~\cite{OAIExt}. We do not use these claims.

Green and Tao~\cite{GTlinear,GTmobius} and Green, Tao and
Ziegler~\cite{GTZ} obtained asymptotics for systems of linear forms
of finite complexity in the primes. Tao and Ter\"av\"ainen
\cite[Theorems~1.4 and~1.6]{TaTe} gave doubly logarithmic savings in
the uniformity and counting estimates. Leng~\cite[Theorems~5 and~7]{Leng}
obtained arbitrary logarithmic savings for the count and an error
$\exp(-(\log X)^{c_s})$ in the uniformity estimate with a possible
Siegel zero included in the model. For quantitative inverse theorems
see Manners~\cite{manners} and Leng, Sah and Sawhney~\cite{lss}.
For short intervals see Ter\"av\"ainen~\cite{TeShort} and Matom\"aki,
Pandey, Pliego, Ter\"av\"ainen and Wang~\cite{MPPTW}.

For $s=2$ a power saving follows from the Fourier approximation of
Green~\cite[Proposition~4.6]{Green}, also used by Leng and
Sawhney~\cite[Proposition~4.3]{ls}, and Parseval's identity.

\subsection{A bilinear estimate and higher uniformity of convolutions}\label{sec:bil-intro}

For distinct $c_i\in G$ and $1$-bounded $f_i$ (i.e., $|f_i|\leqslant1$),
Cauchy--Schwarz gives
$\big|\mathbb E_{x,t\in G}\prod_{i=1}^s f_i(x+c_it)\big|
\leqslant\min_i\|f_i\|_{U^{s-1}(G)}$. We restrict $t$ to products
$mn$ with separate weights in $m,n$, writing $m\sim M$ for $M<m\leqslant2M$.

\begin{theorem}[Bilinear estimate]\label{th:bilinear}
Let $s\geqslant3$ be an integer, $0<\gamma\leqslant1/2$ and $c>0$.
There exists $\varepsilon=\varepsilon_{s-2}(c,\gamma)>0$ with
the following property. Suppose $p$ is prime and
\begin{equation}\label{eq:bil-range}
 X^\gamma\leqslant M\leqslant N,\qquad
 X^{1-\varepsilon}\leqslant MN\leqslant X,\qquad
 X^{1-\varepsilon}\leqslant p\leqslant X^{1+\varepsilon}.
\end{equation}
Let $c_1,\ldots,c_s$ be distinct in $G=\mathbb Z/p\mathbb Z$.
If $f_1,\ldots,f_s$ are $1$-bounded functions on $G$ and
$\min_i\|f_i\|_{U^{s-1}(G)}\leqslant X^{-c}$, then for all $1$-bounded
weights $\alpha_m,\beta_n$ we have
\begin{equation}\label{eq:bilinear-ext}
 S=\frac1{MN}\sum_{m\sim M}\sum_{n\sim N}\alpha_m\beta_n
 \mathbb E_{x\in G}\prod_{i=1}^s f_i(x+c_i mn)
 \ll_{s,\gamma,c}X^{-\varepsilon/2^s}.
\end{equation}
For every $0<c<2^{-(s-2)}$, replacing $U^{s-1}$ by $U^{s-2}$
allows $S=1$ for arbitrarily large $X$. Here $\|f\|_{U^1}=|\mathbb E f|$.
\end{theorem}

For $p>s$ the Vandermonde determinant gives a relation
$\sum_i\lambda_i(x+c_i t)^{s-2}=0$ with all $\lambda_i\ne0$,
accounting for the obstruction at order $s-2$
(cf. Gowers and Wolf~\cite[Section~3.1]{GW}).

For odd $p$, $f(x)=e(x^2/p)$ has $\|\widehat f\|_\infty=p^{-1/2}$
and $\|f\|_{U^3}=1$. For Type II convolutions Fourier uniformity
alone suffices. Put $A_X(F)=X^{-1}\sup_{\theta\in\mathbb R/\mathbb Z}
|\sum_{t\leqslant4X}F(t)e(\theta t)|$ for $F$ supported on $[4X]$.

\begin{corollary}[Higher uniformity of Type II convolutions]\label{cor:typeII}
Fix an integer $s\geqslant2$ and $0<\gamma\leqslant1/2$.
For complex sequences $(\alpha_{j,m})$ and $(\beta_{j,n})$ put
\begin{equation}\label{eq:typeII-sum}
 F(t)=\sum_{j=1}^J
       \sum_{\substack{m\sim M_j,\ n\sim N_j\\mn=t}}
             \alpha_{j,m}\beta_{j,n},\qquad
 X^\gamma\leqslant M_j\leqslant N_j,\quad M_jN_j\leqslant X.
\end{equation}
Suppose that $J=X^{o(1)}$ and that the coefficients are bounded in
modulus by $X^{o(1)}$ uniformly in $j,m,n$. There is a constant
$\eta_s>0$, depending only on $s$, such that for every fixed $c>0$,
\begin{equation}\label{eq:typeII-rise}
 A_X(F)\ll X^{-c}
 \quad\Longrightarrow\quad
 \|F\|_{U^s[4X]}\ll_{s,c,\gamma}
       X^{-\eta_s\min\{c,\gamma\}+o(1)}.
\end{equation}
\end{corollary}

The hypothesis concerns the whole sum, so it applies in particular
to a difference $F_1-F_2$ without separate estimates on $F_1,F_2$.
Since $A_X(F)\ll_s\|F\|_{U^2[4X]}\ll_s\|F\|_{U^s[4X]}$, a power
saving in any one of these quantities implies one in all three.

Extend $F$ by zero to $G$, taking $400(s+1)X<p\ll_s X$.
Parseval gives the $U^2$ bound. For $s\geqslant3$ we use
\eqref{eq:typeII-sum} to expand only the factor $F(t)$ at the origin
of the $s$-cube. For $t=mn$ put $x=t+h_1$ and $u_i=h_i-h_1$, so that $u_1=0$.
Then
\begin{equation*}
	t+\sum_{i\in S}h_i=k(x+c_k mn)+\sum_{i\in S}u_i,\qquad
	k=|S|\geqslant1,\quad c_k=\frac{1-k}{k}.
\end{equation*}
For fixed $\mathbf u$ the remaining vertices give $s$ factors
$f_k(x+c_k mn)$ with distinct slopes. Since only $S=[s]$ contributes
to $f_s$, we have $f_s(y)=F(sy+\sum_i u_i)$ up to conjugation.
It follows that $\|f_s\|_{U^{s-1}(G)}=\nobreak\|F\|_{U^{s-1}(G)}$.
Thus after normalization the induction hypothesis for the whole sum
$F$ supplies the $U^{s-1}$ bound needed in Theorem~\ref{th:bilinear}.

For $F=\alpha*\beta$ in \eqref{eq:typeII-sum}
with $1$-bounded factors, $\sup_\theta|\sum_{m\sim M}\alpha_m e(\theta m)|
\ll M^{1-c}$ gives
\begin{equation*}
 A_X(F)\leqslant\frac1X\sup_\theta
 \sum_{n\sim N}\left|\sum_{m\sim M}\alpha_m e(n\theta m)\right|
 \ll \frac{NM^{1-c}}X\leqslant M^{-c}\leqslant X^{-\gamma c}.
\end{equation*}
Hence $\|F\|_{U^s[4X]}\ll_{s,c,\gamma}
X^{-\eta_s\gamma\min(c,1)+o(1)}$ for every such $\beta$.
The same assertion holds with the roles of the two factors interchanged.

Frantzikinakis and Host~\cite[Theorem~2.5 and Corollary~9.2]{FH}
proved that $\|f\|_{U^2[N]}\to0$ implies $\|f\|_{U^s[N]}\to0$
for fixed $1$-bounded multiplicative $f$. Fan and Konieczny
\cite[Theorem~B]{FanK} proved a power bound for $q$-multiplicative
sequences of modulus one. In \eqref{eq:typeII-sum} the factors may
vary with $X$ and need satisfy no multiplicativity condition.

Matom\"aki, Shao, Tao and Ter\"av\"ainen
\cite[Theorem~4.2(ii),(iii)]{MSTT} proved inverse theorems for
correlations of Type II sums with polynomial phases and certain
non-abelian nilsequences. Ter\"av\"ainen and Wang
\cite[Proposition~4.3]{TW} bound correlations with nilsequences
for nonnegative weights admitting a Type I and Type II decomposition
and satisfying upper bounds on long arithmetic progressions.
Menon~\cite[Lemma~3.3]{Menon} obtains a power saving in $U^s$
for a Type II convolution twisted by a sum-of-digits phase.

Replacing $x$ by $x-c_1mn$ in \eqref{eq:bilinear-ext} and differencing
in $n$ gives $\Delta_{(c_i-c_1)mh}f_i(x+(c_i-c_1)mn)$ for $i>1$,
where $\Delta_y f(x)=f(x+y)\overline{f(x)}$. After $s-2$ differences,
Fourier inversion in $x$ and summation in $n$ lead to
\begin{equation*}
 \E_{m\sim M,\mathbf h}\sum_{\|m\xi/p-b_{\mathbf h}\|\leqslant B/N}
 \left|\widehat{\Delta_{a_1mh_1}\cdots\Delta_{a_{s-2}mh_{s-2}}g}(\xi)\right|^2 .
\end{equation*}
Here $g$ is a dilate of $f_s$, the $a_i$ are nonzero and
$b_{\mathbf h}$ is independent of $m$. Both the increments and the
set of frequencies vary with $m$.

Green and Sawhney~\cite[Proposition~4.3]{GS} use a Gowers norm of
large fixed order for products of ideals. For product increments see
Peluse and Prendiville~\cite[Lemma~5.3]{PP} and Altman and Sawhney
\cite[Lemma~2.7]{AS}. In the proof of their (2.6) the latter keep
the frequency fixed as the multiplier varies. Grimmelt and Ter\"av\"ainen
\cite[Corollary~3.6 and (3.35)--(3.36)]{GTRandom} average the coefficients
over a product of intervals. Here one $m$ determines them all.

By quantitative concatenation in the form of Kravitz, Kuca and
Leng~\cite[Proposition~6.2]{KKL}, a large correlation gives a
large box average with two slopes in each direction. For the large
Fourier coefficients the two conditions on the selected frequencies
$\xi_m$ are
\begin{equation*}
 \|m\xi_m/p-b\|\ll X^\varepsilon/N,\qquad
 \sum_{\omega\in\{0,1\}^k}(-1)^{|\omega|}\xi_{m+\omega\cdot h}=0
 \quad\text{on many cubes}.
\end{equation*}
Short integer combinations of the first relations on these cubes give
$\|\xi_m/p-a/q\|\ll X^{O_s(\varepsilon)}/(MN)$ for some $m$ and
$1\leqslant q\leqslant X^{O_s(\varepsilon)}$. This leaves a fixed
set of frequencies over which to sum the individual estimates.

\subsection{The truncation error and the optimal exponent}

For $0<v<v_s$ we have
$\un{M_{X^{v_s}}-M_R}^D\sim\mathfrak T_s R^{-s}$ with $\mathfrak T_s>0$.
For $sv/D<b_s$, \eqref{eq:simple-qrh} gives
$\un{\Lambda_0-M_R}\ll_{s,v}R^{-s/D}$ if and only if $sv/D\leqslant1-\Theta$.

\begin{theorem}[Optimal exponent]\label{th:best-pole}
Fix $s\geqslant2$ and $0<v<Db_s/s$, and take $R=X^v$. Then
\begin{equation}\label{eq:best-pole}
 \max\big\{\delta\geqslant0:\ \un{\Lambda_0-M_R}
            \ll_{s,v,\delta} X^{-\delta}\big\}
 =\min\{sv/D,1-\Theta\}.
\end{equation}
For either $H=M_R$ or $H=\FourierWeight{v}$ we have unconditionally
\begin{equation}\label{eq:tail-sharp}
 \un{\Lambda_0-H}\gg_{s,v}R^{-s/D}.
\end{equation}
If $sv/D=1-\Theta$, both norms are $\asymp_{s,v} R^{-s/D}$.
If $sv/D<1-\Theta$, then
\begin{equation}\label{eq:tail-asymp}
 \un{\Lambda_0-H}^D=(\mathfrak T_s+o(1))R^{-s}.
\end{equation}
The conclusions hold also with $\Lambda$ in place of $\Lambda_0$.
\end{theorem}

Can we recover \eqref{eq:tail-asymp} unconditionally by correcting $M_R$
for the zeros? Fix $0<w\leqslant Db_s$. For $\chi$ primitive modulo $q$
and each zero $\rho$ of $L(z,\overline\chi)$, counted with multiplicity, put
\begin{equation*}
 \sigma_\rho=1-\Re\rho,\qquad K_\rho=q(1+|\Im\rho|),\qquad
 R_\rho=\min\{R,(X^w/K_\rho)^{1/s}\}.
\end{equation*}
Define the \emph{Gowers approximant} by
\begin{equation}\label{eq:joint}
 \GowersWeight{s}{v}{w}(n)=1_{I_X}(n)\bigg(
 M_R(n)-\sum_{q\leqslant X^w}\sumstar_{\chi\bmod q}
 \sum_{\substack{\sigma_\rho<w/D\\ K_\rho\leqslant X^w}}
 n^{\rho-1}F_{\chi,qR_\rho}(n)\bigg).
\end{equation}

\begin{proposition}\label{th:joint}
For fixed $s\geqslant2$, $0<v\leqslant v_s$ and $0<w\leqslant Db_s$,
\begin{equation}\label{eq:joint-bound}
 \un{\Lambda_0-\GowersWeight{s}{v}{w}}
 \ll_{s,v,w} X^{-\min\{w,sv\}/D+o(1)}.
\end{equation}
If $sv<w$, then
\begin{equation}\label{eq:joint-asymp}
 \un{\Lambda_0-\GowersWeight{s}{v}{w}}^D=(\mathfrak T_s+o(1))R^{-s}.
\end{equation}
Both estimates hold with $\Lambda$ in place of $\Lambda_0$.
\end{proposition}

Restricting the prime factors of $r$ in \eqref{eq:pole-only} instead
of its size gives the Cram\'er weight
\begin{equation*}
 \Lambda_z(n)=\sum_{r\mid\prod_{\ell<z}\ell}
     \frac{\mu(r)c_r(n)}{\varphi(r)}
 =\prod_{\ell<z}\left(1-\frac{c_\ell(n)}{\ell-1}\right)
 =\prod_{\ell<z}\frac{\ell}{\ell-1}1_{\ell\nmid n}.
\end{equation*}
In $\Lambda_w-\Lambda_z$ each denominator has a prime factor in
$[z,w)$. A single such prime dividing all $D$ denominators contributes
$\ell^{-s-1}(1+O_s(\ell^{-1}))$ locally. Put
$H_s(z,w)=\sum_{z\leqslant\ell<w}\ell^{-s-1}$ for
$2\leqslant z<w\leqslant\infty$ and
\begin{equation*}
 \frC=\prod_{\ell\ {\rm prime}}
 \mathbb E_{x,h_1,\ldots,h_s\bmod\ell}
 \prod_{\omega\in\{0,1\}^s}
 \frac{\ell}{\ell-1}1_{\ell\nmid x+\omega\cdot h}.
\end{equation*}

\begin{theorem}[Distances between sieve weights]\label{th:dist}
Let $s\geqslant2$ be fixed. The product defining $\frC$
converges absolutely and $\frC>0$. Let
$Y_s=\exp(\kappa_s\sqrt{\log X\log\log X})$, where $\kappa_s>0$ is
sufficiently small. As $z\to\infty$, uniformly for
$z<w\leqslant Y_s$, we have
\begin{equation}\label{eq:cramer}
 \un{\Lambda_w-\Lambda_z}^{D}
  =\big(\frC+O_s(z^{-1})\big)H_s(z,w).
\end{equation}
Moreover, for every fixed $B>0$ we have, uniformly as
$z\to\infty$ with $z\leqslant(\log X)^B$,
\begin{equation}\label{eq:prime}
 \un{\Lambda-\Lambda_z}^{D}
 =\big(\frC+O_{s,B}(z^{-1})\big)H_s(z,\infty)
 \sim\frac{\frC}{s z^s\log z}.
\end{equation}
With $\Lambda+E_*$ in place of $\Lambda$, \eqref{eq:prime}
holds for $z\leqslant\exp(c_s\sqrt{\log X})$, where $c_s>0$ is
sufficiently small and $v=v_s$ in \eqref{eq:exception-model}.
Under $\mathrm{QRH}(\theta)$, \eqref{eq:prime} holds for
$z\leqslant Y_s$ with implied constant depending only on $s$
and $\theta$. In each assertion we may replace $\Lambda$ by $\Lambda_0$.
\end{theorem}

\subsection{Arithmetic progressions of primes}\label{sec:intro-ordinary}\label{sec:intro-ap}

Fix $k\geqslant3$ and put $L_i(x,y)=x+iy$ for $0\leqslant i<k$.
Let $N_k(X)$ count $k$-term prime progressions in $[X]$ with
positive common difference. For fixed $y\bmod\ell$ the condition
$\ell\nmid\prod_i L_i(x,y)$ leaves $\ell-1$ choices of $x\bmod\ell$
if $\ell\mid y$ and $\ell-\min(\ell,k)$ otherwise. Summing over $y$
and normalizing gives
\begin{equation}\label{eq:ordinary-series}
 \mathfrak S_k=\prod_{\ell\ {\rm prime}}b_{k,\ell},\qquad
 b_{k,\ell}=\frac{(\ell-1)(\ell+1-\min(\ell,k))}
                 {\ell^2(1-1/\ell)^k}.
\end{equation}
Write $I_k=\int_K(\prod_{0\leqslant i<k}\log L_i(x,y))^{-1}\,dx\,dy$,
where $K=\{(x,y)\in\mathbb R^2:x\geqslant2,\ y\geqslant1,\ x+(k-1)y\leqslant X\}$.

\begin{corollary}[Counting prime progressions]\label{th:ordinary}
Under $\mathrm{QRH}(\theta)$, for any fixed
$0<\delta<\min\{b_{k-1},1-\theta\}$ we have
\begin{equation}\label{eq:ordinary-intro}
 N_k(X)=\mathfrak S_k I_k+O_{k,\theta,\delta}(X^{2-\delta}).
\end{equation}
Unconditionally the error is $O_k(X^2\exp(-c_k\sqrt{\log X}))$
for some $c_k>0$, provided we make the following correction when
the zero $\beta_*$ in \eqref{eq:exception-window} exists. Multiply
the integrand in $I_k$ by
\begin{equation*}
 \mathbb E_{u,w}^{*}\prod_{0\leqslant i<k}
 \big(1-\chi_*(u+iw)1_{I_X}(x+iy)(x+iy)^{\beta_*-1}\big),
\end{equation*}
where the average is uniform over pairs modulo $q_*$ for which
every $u+iw$ is coprime to $q_*$.
\end{corollary}

Here $I_k-X^2/(2(k-1)(\log X)^k)\asymp_k X^2/(\log X)^{k+1}$,
so the leading term alone does not give the stated precision.

For how many common differences does the count exceed a fixed multiple
of the Hardy--Littlewood prediction? For $1\leqslant h\leqslant X$
this prediction is $T_k(X,h)\sim X\mathfrak S_k(h)$ when $\mathfrak S_k(h)>0$, where
\begin{equation*}
 T_k(X,h)=\sum_{X<n\leqslant2X}\prod_{0\leqslant i<k}\Lambda_0(n+ih),
 \qquad
 \mathfrak S_k(h)=\prod_\ell
      \frac{1-\nu_\ell(h)/\ell}{(1-1/\ell)^k}.
\end{equation*}
Here $\nu_\ell(h)=|\{ih\bmod\ell:0\leqslant i<k\}|$ equals $1$
if $\ell\mid h$ and $\min(k,\ell)$ otherwise. Thus
$\mathfrak S_k(h)>0$ precisely when $W_k=\prod_{\ell\leqslant k}\ell$
divides $h$. In this case put $R_k(X,h)=T_k(X,h)/(X\mathfrak S_k(h))$.

If $L(z,\chi)$ has a real zero $\beta$ for a nonprincipal primitive real character
$\chi\bmod q$ with $(1-\beta)\log q=o(1)$ and $X=q^A$ for fixed $A>0$,
then $(n+ih)^{\beta-1}=1+o(1)$ uniformly in the above ranges.
For $q\mid h$ the corresponding character average is
\begin{equation*}
 \frac1{\varphi(q)}\sumstar_{r\bmod q}
   \prod_{0\leqslant i<k}(1-\chi(r+ih))
 =\frac1{\varphi(q)}\sumstar_{r\bmod q}(1-\chi(r))^k=2^{k-1}.
\end{equation*}
For $1<t<2^{k-1}$ the frequency with which $R_k(X,h)>t$ detects
real zeros close to one. At $2^{k-1}$ we obtain a power saving
unconditionally, even with equality included.

\begin{theorem}[Exceptional common differences]\label{th:hdzero}
Fix $k\geqslant3$ and $1<t<2^{k-1}$. The following are equivalent.
\begin{enumerate}
\item There exists $c_*>0$ such that every real zero
$\beta\in(0,1)$ of a primitive real Dirichlet $L$-function of
conductor $q$ satisfies $1-\beta\geqslant c_*/\log(2q)$.
\item For every fixed $\varepsilon>0$ there is a $\delta>0$ such that
\begin{equation}\label{eq:hdtolerance}
 E_k(X,\varepsilon)=
 \#\{h\leqslant X:W_k\mid h,\ |R_k(X,h)-1|>\varepsilon\}
 \ll_{k,\varepsilon} X^{1-\delta}.
\end{equation}
\item There is a $\delta>0$ such that
\begin{equation*}
 \#\{h\leqslant X: W_k\mid h,\ R_k(X,h)>t\}
 \ll_{k,t} X^{1-\delta}.
\end{equation*}
\end{enumerate}
At the endpoint we have, unconditionally, for some $\delta'_k>0$,
\begin{equation}\label{eq:hd-endpoint}
 \#\{h\leqslant X:W_k\mid h,\ R_k(X,h)\geqslant2^{k-1}\}
       \ll_k X^{1-\delta'_k}.
\end{equation}
\end{theorem}

In deducing~{\rm(2)} from~{\rm(1)}, both $\delta$ and the implied
constant may depend on $c_*$. For zero-free regions for real characters see
Green~\cite{GreenLS}, Banks~\cite{Banks} and Guo~\cite{Guo}.

For $m\geqslant1$ let $P_k(X;m,a,b)$ count pairs $(p,h)$ with
$X<p\leqslant2X$, $1\leqslant h\leqslant X$, $(p,h)\equiv(a,b)\bmod m$
and each $p+ih$ prime for $0\leqslant i<k$.

\begin{theorem}[A Linnik-type theorem for prime progressions]\label{th:linnik}
Fix $k\geqslant3$ and $0<\delta_k<\delta_k^*$, where
\begin{equation*}
 \delta_3^*=\frac1{8800},\qquad
 \delta_k^*=\frac{2^{k-1}b_{k-1}}{k}\quad(k\geqslant4).
\end{equation*}
For every $\varepsilon>0$, uniformly for $m\leqslant X^{\delta_k}$
and all pairs $a,b\bmod m$ satisfying
\begin{equation}\label{eq:admissible-pair}
 \left(m,\prod_{0\leqslant i<k}(a+ib)\right)=1,
\end{equation}
we have
\begin{equation}\label{eq:linnik-count}
 P_k(X;m,a,b)\gg_{k,\delta_k,\varepsilon}\frac{X^{2-\varepsilon}}{m^2}.
\end{equation}
In particular, for every $m\geqslant1$ and every such pair there is
a progression of primes $p,p+h,\ldots,p+(k-1)h$ with $h>0$,
\begin{equation*}
 p\equiv a\pmod m,\qquad h\equiv b\pmod m,\qquad
 p+(k-1)h\ll_{k,\delta_k} m^{C_k},\qquad C_k=1/\delta_k.
\end{equation*}
\end{theorem}

Bienvenu~\cite[Theorem~1.3]{Bienvenu} treats linear forms with
coefficients of polylogarithmic size. Shao and Ter\"av\"ainen
\cite[Theorem~2.7]{ST} treat almost all moduli in a wider range.
The lower bound \eqref{eq:linnik-count} holds unconditionally
for every modulus in the stated range and every admissible pair.
The implied constants may be ineffective.

\subsection{Arithmetic progressions of primes with a missing digit}\label{sec:digital}

Let $\mathcal A_{g,b}$ consist of the positive integers omitting
the digit $b$ in base $g\geqslant2$, disregarding leading zeros.
For $g\geqslant10$, Huang~\cite[Theorem~1.1]{Huang} found infinitely
many progressions of each length in a range depending on $g$ in every
subset of positive relative upper density in $\mathbb P\cap\mathcal A_{g,b}$.
For fixed $k\geqslant3$ we count
\begin{equation}\label{eq:general-T}
\begin{aligned}
T_{g,b}^{(k)}(X)
=\#\{(a,d)\in\mathbb N^2:\;&a+(k-1)d\leqslant X,\\
&a+id\in\mathbb P\cap\mathcal A_{g,b}
\quad(0\leqslant i<k)\},
\end{aligned}
\end{equation}
where $\mathbb N=\{1,2,\ldots\}$.

If a term divides $g$, then $a\leqslant g$, giving $O_g(X)$ pairs.
Otherwise the units digits determine coprimality to $g$. Separating
the primes dividing $g$ in \eqref{eq:ordinary-series}, put
\begin{equation}\label{eq:k-singular}
\mathfrak S_{g,k}
=
\left(\frac g{\varphi(g)}\right)^k
\prod_{\ell\nmid g}b_{k,\ell},
\qquad
J=\lfloor\log_g X\rfloor.
\end{equation}

Writing $a=ga'+u$, $d=gd'+v$, $0\leqslant u,v<g$, we have
$a+id=g(a'+id')+u+iv$. Thus at a column with incoming carries
$\mathbf c=(c_i)_{0\leqslant i<k}$, the outgoing carries $c_i'$
and digits $y_i$ satisfy
\begin{equation}\label{eq:carry-rule}
 u+iv+c_i=gc_i'+y_i,\qquad 0\leqslant y_i<g.
\end{equation}
While all $k$ expansions are being read we require $y_i\ne b$
for every $i$. On the states reachable from $\mathbf0$ by such
admissible pairs $(u,v)$ let $B(\mathbf c,\mathbf c')$ count the
admissible pairs giving the transition $\mathbf c\to\mathbf c'$.
Then $(B^j)(\mathbf c,\mathbf c')$ counts the strings of $j$ pairs.
Write $\lambda_k=\rho(B)$ and $s_k=\log_g\lambda_k$. Let $D_k^*(Y)$
count $k$-term progressions in $\mathcal A_{g,b}\cap[Y]$ with positive
common difference and all terms coprime to $g$. Put
$\Phi_k(t)=\lim_{j\to\infty}\lambda_k^{-j}D_k^*(tg^j)$ for $1\leqslant t\leqslant g$.

\begin{theorem}[Primes with a missing digit]\label{th:progressions}
For each fixed integer $k\geqslant3$ there is a $g_0(k)$ such that, for every
fixed integer $g\geqslant g_0(k)$ and every digit $b$ in base $g$, we have
\begin{equation}\label{eq:progressions-main}
T_{g,b}^{(k)}(X)
=
\mathfrak S_{g,k}
\frac{\lambda_k^J\Phi_k(X/g^J)}{(\log X)^k}
+
O_{g,k}\left(
\frac{X^{s_k}}{(\log X)^{k+1}}
\right).
\end{equation}
Here $3/2<s_k<2$. The limit defining $\Phi_k$ exists and gives a
positive continuous function on $[1,g]$ with
\begin{equation*}
\Phi_k(g)=\lambda_k\Phi_k(1).
\end{equation*}
In particular,
\begin{equation*}
T_{g,b}^{(k)}(X)
\asymp_{g,k}\frac{X^{s_k}}{(\log X)^k}.
\end{equation*}
\end{theorem}

For $u=\log_g X-J$ the factor
$\lambda_k^J\Phi_k(X/g^J)/X^{s_k}=g^{-us_k}\Phi_k(g^u)$
is continuous and one-periodic in $\log_g X$. Since $s_k<2$,
$X^2(\log X)^{-A}$ exceeds the main term for every fixed $A$.
The logarithmic loss in \eqref{eq:progressions-main} comes from
replacing $\log(a+id)$ by $\log X$. For
$A_{g,b}(X)=\#(\mathbb P\cap\mathcal A_{g,b}\cap[X])$
and sufficiently large fixed $g$, comparison with the independent
density prediction gives
\begin{equation*}
 T_{g,b}^{(k)}(X)\asymp_{g,k}
 X^{-\delta_{g,b}^{(k)}}\frac{A_{g,b}(X)^k}{X^{k-2}},
 \qquad \delta_{g,b}^{(k)}=k\log_g(g-1)-(k-2)-s_k
 \asymp_k\frac1{g^2\log g}.
\end{equation*}
The same exponent occurs for integer progressions.

\subsection{Outline of the proof}
Section~\ref{sec:scalar} gives the $U^2$ estimate. We prove the
concentration estimate in Section~\ref{sec:mov} and the bilinear
estimate in Section~\ref{sec:bilinear-ext}. Section~\ref{sec:rise}
contains the induction on $s$, and Section~\ref{sec:distance}
evaluates the truncation errors. We count prime progressions in
Sections~\ref{sec:applications} and~\ref{sec:az-ext}.

\subsection{Notation}\label{sec:notation}
Write $\|t\|$ for distance to the nearest integer and $\sigma_1=0$
for the pole. On a nonempty finite set $A$ averages are uniform,
$\|f\|_{L^r(A)}=(\E_{x\in A}|f(x)|^r)^{1/r}$ for $1\leqslant r<\infty$
and $\|f\|_{L^\infty(A)}=\max_{x\in A}|f(x)|$. On $G=\mathbb Z/p\mathbb Z$
we use counting measure in frequency,
\begin{equation*}
 \widehat f(\xi)=\mathbb E_{x\in G}f(x)e(-\xi x/p),\qquad
 \|\widehat f\|_{\ell^r(G)}
  =\left(\sum_{\xi\in G}|\widehat f(\xi)|^r\right)^{1/r},
 \qquad \xi\in G,
\end{equation*}
with the maximum for $r=\infty$. We abbreviate these norms to
$\|f\|_r$ and $\|\widehat f\|_r$, so $\|f\|_2=\|\widehat f\|_2$.
The Fourier mass is $\|\widehat f\|_1$ and the energy on $\Omega$
is $\sum_{\xi\in\Omega}|\widehat f(\xi)|^2$.

On a finite abelian group $G$ put
\begin{equation*}
\|f\|_{U^s(G)}^D
=\mathbb E_{x,h_1,\ldots,h_s\in G}
\prod_{\omega\in\{0,1\}^s}
\mathcal C^{|\omega|}f(x+\omega\cdot h),
\end{equation*}
where $\mathcal C$ denotes complex conjugation and $|\omega|=\omega_1+\cdots+\omega_s$.

For $[X]$ we use the zero extension to $\mathbb Z/p\mathbb Z$
specified in Section~\ref{sec:fourier-intro} and set
$\un{f}=\|f1_{[X]}\|_{U^s(G)}/\|1_{[X]}\|_{U^s(G)}$
as in Tao and Ter\"av\"ainen~\cite[Definition~1.1]{TaTe}.
Since $p>(s+1)X$, the representatives of the edges at the origin
of modulus less than $X$ lift every cube in $[X]$ uniquely to an
integer cube. Thus $\un{f}^D$ is the average over these cubes,
independent of $p$, and $\|1_{[X]}\|_{U^s(G)}\asymp_s1$.

\section{Fourier estimates for the prime weight}\label{sec:scalar}

Take $R,T,I_X$ as in \eqref{eq:params}.

\begin{proposition}\label{prop:scalar}
For every fixed $0<v\leqslant v_2$ we have
\begin{equation}\label{eq:scalar}
 \sup_{\alpha\in\mathbb R}\ \sup_{I\subseteq[1,X]}
 \left|\sum_{n\in I}\bigl(\Lambda_0(n)-\FourierWeight{v}(n)\bigr)e(\alpha n)\right|
 \ll_v X^{1-v/2+o(1)},
\end{equation}
where $I$ runs over all subintervals of $[1,X]$.
\end{proposition}

Green~\cite[Proposition~4.6]{Green} and Leng and Sawhney~\cite[Proposition~4.3]{ls}
obtained an error $O(X^{1+o(1)}Q^{-1/6})$ for their Fourier approximation
with $Q$ a small power of $X$. For the corresponding problem for two
Chen primes see Grimmelt and Ter\"av\"ainen~\cite[Theorem~1.2]{GTChen}.
For the trivial character, \eqref{eq:local-model} gives the function
$\alpha_R$ of Green and Tao~\cite[Section~7]{GTsieve} with $F(n)=n$.
Their Selberg weight is proportional to $|M_R|^2$.

\subsection{Norms and Fourier coefficients}\label{sec:fourier-norms}
On $I_X$ each zero contributes a factor of modulus
$n^{-\sigma_\rho}\leqslant X^{-0.9\sigma_\rho}$, where
$\sigma_\rho=1-\Re\rho$. Fix $6<A<13/2$ with
$\kappa=0.9-4Av_2>0$. For $0\leqslant t\leqslant3/20$,
Jutila's estimate~\cite[Theorem~1]{jutila} in the form of
\cite[Proposition~4.5]{ls} gives
\begin{equation}\label{eq:jutila}
 N(t)=\sumstar_\chi\#\{\rho\in\mathcal Z_\chi:\sigma_\rho\leqslant t\}
 \ll_A T^{At}\leqslant X^{(0.9-\kappa)t},
\end{equation}
since $R\leqslant T$. For larger $t$ we have $N(t)=N(3/20)$.
Integrating $0.9(\log X) X^{-0.9t}$ from $\sigma_\rho$ to infinity
and summing gives, for $u\geqslant0$,
\begin{equation}\label{eq:zero-mass}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\ \sigma_\rho\geqslant u}}
 X^{-0.9\sigma_\rho}
 \leqslant 0.9\log X\int_u^\infty X^{-0.9t}N(t)\,dt
 \ll X^{-\kappa u}.
\end{equation}

\begin{lemma}\label{lem:fourier-weight-norms}
We have
\begin{equation*}
 \|\FourierWeight{v}\|_\infty\leqslant X^{o(1)},\qquad
 \|\widehat{\FourierWeight{v}}\|_1\leqslant X^{5v+o(1)}.
\end{equation*}
\end{lemma}

\begin{proof}
From \eqref{eq:local-model}, $|c_r(n)|\leqslant(r,n)$ and
$r/\varphi(r)\ll\log(2r)$, for $n\in[X]$ we have
\begin{align}
 |F_{\chi,R}(n)|
 &\ll (\log(2X))^2\sum_{r\leqslant R/q}\frac1r\sum_{d\mid(r,n)}\varphi(d)
       \notag\\
 &= (\log(2X))^2\sum_{d\mid n}\frac{\varphi(d)}d
                      \sum_{m\leqslant R/(qd)}\frac1m
 \ll\tau(n)(\log(2X))^3\leqslant X^{o(1)},\label{eq:local-divisor}
\end{align}
where $\tau$ is the divisor function. As
$\sumstar_\chi\sup_{I_X}|L_\chi|\ll1$ by \eqref{eq:zero-mass},
\eqref{eq:arch-model} gives the first bound.

Put $\tau(\chi)=\sum_{z\bmod q}\chi(z)e(z/q)$. Expanding $\chi$
by Fourier inversion and $c_r$ by \eqref{eq:pole-only} gives, for $(r,q)=1$,
\begin{align*}
 \frac{q\chi(n)}{\varphi(q)}\frac{\mu(r)c_r(n)}{\varphi(r)}
 &=\frac{\mu(r)\tau(\chi)}{\varphi(qr)}
   \sumstar_{b\bmod q}\sumstar_{c\bmod r}\overline\chi(b)
            e\left(-\frac{(br+cq)n}{qr}\right)\\
 &=\sumstar_{a\bmod qr}
   \frac{\mu(r)\chi(r)\overline\chi(a)\tau(\chi)}{\varphi(qr)}
             e\left(-\frac{an}{qr}\right),
\end{align*}
since $a=br+cq$ runs over the reduced residues modulo $qr$
and $\overline\chi(b)=\chi(r)\overline\chi(a)$.

For arbitrary $r$ and $(a,qr)=1$, M\"obius inversion gives
\begin{align*}
 \sumstar_{x\bmod qr}\chi(x)e(ax/(qr))
 &=\sum_{d\mid r}\mu(d)\chi(d)
     \sum_{y\bmod qr/d}\chi(y)e(ady/(qr))\\
 &=\sum_{d\mid r}\mu(d)\chi(d)
   \sum_{z\bmod q}\chi(z)e(adz/(qr))
   \sum_{j\bmod r/d}e(aj/(r/d))\\
 &=\mu(r)\chi(r)\overline\chi(a)\tau(\chi).
\end{align*}
Indeed, the sum over $j$ vanishes unless $d=r$, and $\chi(r)=0$
if $(q,r)>1$. For $q\mid h$ put
$b_\chi(a,h)=\varphi(h)^{-1}\sumstar_{x\bmod h}\chi(x)e(ax/h)$
and otherwise put $b_\chi(a,h)=0$. Since $|\tau(\chi)|=\sqrt q$,
\begin{equation}\label{eq:induced-gauss}
 F_{\chi,R}(n)=\sum_{h\leqslant R}\ \sumstar_{a\bmod h}
 b_\chi(a,h)e(-an/h),\qquad
 |b_\chi(a,h)|\leqslant\frac{\sqrt q}{\varphi(h)}.
\end{equation}
Consequently
\begin{equation}\label{eq:scalar-mass}
 \sum_{h\leqslant R}\ \sumstar_{a\bmod h}|b_\chi(a,h)|
 \leqslant\sqrt q\lfloor R/q\rfloor\leqslant R.
\end{equation}

For any interval $J\subseteq[1,X]$ and $\beta\in\mathbb R$, we have
\begin{equation*}
 \bigl\|\widehat{1_J e(\beta\,\cdot)}\bigr\|_1
 \ll \frac1p\sum_{\xi\in G}
 \min\{p,\|\beta-\xi/p\|^{-1}\}\ll\log(2p),
\end{equation*}
by the $1/p$-spacing of $\xi/p$. Writing
$L_\chi(n)=L_\chi(X)-\int_n^X L_\chi'(t)\,dt$ gives
\begin{equation*}
 \|\widehat{1_{I_X}L_\chi e(\beta\,\cdot)}\|_1
 \ll\left(\sup_{I_X}|L_\chi|+\int_{I_X}|L_\chi'(t)|\,dt\right)\log(2p)
 =:V_\chi\log(2p).
\end{equation*}
Since $|tL_\chi'(t)|\leqslant(1+T)
\sum_{\rho\in\mathcal Z_\chi}X^{-0.9\sigma_\rho}$, by \eqref{eq:zero-mass},
\begin{equation}\label{eq:variation}
 \sumstar_\chi V_\chi\ll 1+(1+T)\int_{I_X}\frac{dt}t\ll 1+T\log X.
\end{equation}
It follows from \eqref{eq:arch-model}, \eqref{eq:induced-gauss}
and \eqref{eq:scalar-mass} that
\begin{align*}
 \|\widehat{\FourierWeight{v}}\|_1
 &\leqslant\sumstar_\chi\sum_{h\leqslant R}\sumstar_{a\bmod h}
  |b_\chi(a,h)|\,\big\|\widehat{1_{I_X}L_\chi e(-a\,\cdot/h)}\big\|_1\\
 &\ll R\log(2p)\sumstar_\chi V_\chi
 \ll R T(\log(2X))^2\leqslant X^{5v+o(1)}.\qedhere
\end{align*}
\end{proof}

\subsection{The major arcs}\label{sec:scalar-major}
For an interval $I\subseteq I_X$, write
\begin{equation*}
 S(\alpha;I)=\sum_{n\in I}\Lambda_0(n)e(\alpha n),\qquad
 S_v(\alpha;I)=\sum_{n\in I}\FourierWeight{v}(n)e(\alpha n).
\end{equation*}
By Dirichlet's theorem take $\alpha=a/h+\beta$ with $(a,h)=1$,
$1\leqslant h\leqslant X/R$, $|h\beta|\leqslant R/X$, taking
$h\leqslant R$ whenever possible. We identify fractions modulo one.
For $(n,h)=1$ character orthogonality gives
\begin{align}
 e(an/h)
 &=\sum_{\psi\bmod h}\overline\psi(n)
     \frac1{\varphi(h)}\sumstar_{x\bmod h}\psi(x)e(ax/h)\notag\\
 &=\sum_{q\mid h}\sumstar_{\chi\bmod q} b_\chi(a,h)\overline\chi(n).
 \label{eq:scalar-char}
\end{align}
If $h\leqslant R$, every prime in $I_X$ is coprime to $h$. Thus
\begin{equation*}
 S(\alpha;I)=\sum_{q\mid h}\sumstar_{\chi\bmod q} b_\chi(a,h)
 \sum_{n\in I}\Lambda_0(n)\overline\chi(n)e(\beta n).
\end{equation*}

\begin{lemma}[Major arcs]\label{lem:scalar-major}
Suppose $h\leqslant R$. Put
\begin{equation*}
 \mathcal M(a,h,\beta;I)
 =\sum_{q\mid h}\ \sumstar_{\chi\bmod q} b_\chi(a,h)
     \int_I L_\chi(t)e(\beta t)\,dt.
\end{equation*}
Uniformly for $I\subseteq I_X$ we have
\begin{align*}
 S(\alpha;I)&=\mathcal M(a,h,\beta;I)+O(X^{1-3v+o(1)}),\\
 S_v(\alpha;I)&=\mathcal M(a,h,\beta;I)+O(X^{7v+o(1)}).
\end{align*}
\end{lemma}

\begin{proof}
For $\chi$ primitive of conductor $q\leqslant R$ and
$J\subseteq[Y,2Y]\cap I_X$, apply Green's truncated explicit
formula~\cite[Lemma~5.10]{Green} with $Q=T$, $\sigma_0=3/20$ at the
endpoints. Since $q\leqslant T\leqslant X^{9/10}$,
$(w^\rho-u^\rho)/\rho=\int_u^w t^{\rho-1}\,dt$ and prime powers of
exponent at least two cost $O(Y^{1/2}\log^2 X)$, we obtain
\begin{equation}\label{eq:truncated-prime}
 \sum_{n\in J}\Lambda_0(n)\overline\chi(n)
 =\int_J L_\chi(t)\,dt+O\big((Y^{17/20}+Y/T)X^{o(1)}\big).
\end{equation}
Summing \eqref{eq:truncated-prime} over dyadic intervals and using
$4v<3/20$, we obtain by partial summation
\begin{equation*}
 \sum_{n\in I}\Lambda_0(n)\overline\chi(n)e(\beta n)
 =\int_I L_\chi(t)e(\beta t)\,dt+O((1+X|\beta|)X^{1-4v+o(1)}).
\end{equation*}
In \eqref{eq:scalar-char} there are $\varphi(h)$ coefficients, each
bounded by one. Since $h(1+X|\beta|)\leqslant h+R$,
\begin{equation}\label{eq:resonance}
 S(\alpha;I)=\mathcal M(a,h,\beta;I)+O(X^{1-3v+o(1)}).
\end{equation}

Write $B_\chi(\delta;I)=\sum_{n\in I}L_\chi(n)e(\delta n)$.
Separating $b/r=a/h$ in \eqref{eq:arch-model} by
\eqref{eq:induced-gauss} gives
\begin{align}
 S_v(\alpha;I)
 &=\sum_{q\mid h}\sumstar_{\chi\bmod q}b_\chi(a,h)B_\chi(\beta;I)
 \notag\\
 &\quad+\sumstar_\chi\sum_{r\leqslant R}
 \sum_{\substack{b\bmod r\\ (b,r)=1\\ b/r\ne a/h}}
 b_\chi(b,r)B_\chi(\alpha-b/r;I).
 \label{eq:major-split}
\end{align}
For $I=(u,w]$ partial summation with
$D(t)=\lfloor t\rfloor-\lfloor u\rfloor-(t-u)$ gives
\begin{align*}
 B_\chi(\beta;I)-\int_I L_\chi(t)e(\beta t)\,dt
 &=D(w)L_\chi(w)e(\beta w)-\int_u^w D(t)(L_\chi(t)e(\beta t))'\,dt\\
 &\ll V_\chi+X|\beta|\sup_{I_X}|L_\chi|.
\end{align*}
This bound also covers changes at the endpoints. Thus by
\eqref{eq:zero-mass} and \eqref{eq:variation} the first sum in
\eqref{eq:major-split} is $\mathcal M(a,h,\beta;I)+O(X^{4v+o(1)})$.

For $b/r\ne a/h$ we have $\|\alpha-b/r\|\geqslant
(1-rR/X)/(hr)\geqslant1/(2R^2)$. Partial summation gives
$|B_\chi(\delta;I)|\ll V_\chi/\|\delta\|$ for $\delta\notin\mathbb Z$.
Hence by \eqref{eq:scalar-mass} and \eqref{eq:variation},
\begin{align}
 \sumstar_\chi\sum_{r\leqslant R}
 \sum_{\substack{b\bmod r\\ (b,r)=1\\ \|\alpha-b/r\|\geqslant 1/(2R^2)}}
 |b_\chi(b,r)B_\chi(\alpha-b/r;I)|
 &\ll R^2\sumstar_\chi V_\chi
          \sum_{r\leqslant R}\ \sumstar_{b\bmod r}|b_\chi(b,r)|\notag\\
 &\ll R^3(1+T\log X)\ll X^{7v+o(1)}.
 \label{eq:arcs-away}
\end{align}
Combining this with \eqref{eq:major-split} gives the estimate for $S_v$.
\end{proof}

\subsection{The minor arcs}\label{sec:scalar-minor}

\begin{lemma}[Minor arcs]\label{lem:scalar-minor}
Suppose $R<h\leqslant X/R$. For every interval $I\subseteq I_X$,
\begin{equation*}
 |S(\alpha;I)|+|S_v(\alpha;I)|\ll X^{1-v/2+o(1)}.
\end{equation*}
\end{lemma}

\begin{proof}
Since $|\beta|\leqslant R/(hX)\leqslant h^{-2}$, Vaughan's estimate
\cite[Theorem~3.1]{Vaughan} at the endpoints of $I$ gives
\begin{equation*}
 |S(\alpha;I)|\ll X^{o(1)}
  \bigl(Xh^{-1/2}+X^{4/5}+(Xh)^{1/2}\bigr)\ll X^{1-v/2+o(1)}.
\end{equation*}
At an endpoint $y<h$ the trivial bound $h\log X$ suffices.
Removing the higher prime powers costs $O(X^{1/2}\log^2 X)$.

By \eqref{eq:arcs-away} and the $R^{-2}$-spacing of the reduced
fractions $b/r$ with $r\leqslant R$, all but at most one contribute
$O(X^{7v+o(1)})$ in total to $S_v$. For the remaining fraction put
$\delta=\alpha-b/r$. Since $r\leqslant R<h$,
$d=\|\delta\|\geqslant1/(hr)-R/(hX)\geqslant1/(2hr)$.

On $J\subseteq[Y,2Y]\cap I_X$ write
$n^{-\sigma+i\tau}e(\delta n)=n^{-\sigma}e(f(n))$ with
$f(t)=\delta t+(\tau/2\pi)\log t$, $0\leqslant\sigma\leqslant3/20$,
$|\tau|\leqslant T$. Partial summation costs $O(Y^{-\sigma})$.
The trivial bound suffices if $Yd\leqslant1$. Otherwise, if $|\tau|\leqslant Yd$,
$f'$ is monotone and $\|f'(t)\|\geqslant(1-1/(2\pi))d$. The first
derivative estimate gives $O(d^{-1})=O((Y/d)^{1/2})$.
If $|\tau|>Yd$, then $|f''(t)|\asymp|\tau|/Y^2$ and the second
derivative estimate gives
\begin{equation*}
 \left|\sum_{n\in J}e(f(n))\right|\ll |\tau|^{1/2}+Y|\tau|^{-1/2}\ll (Y/d)^{1/2},
\end{equation*}
since $|\tau|\leqslant T<Y$. Consequently, in both cases
\begin{equation}\label{eq:twist-derivative}
 \left|\sum_{n\in J} n^{-\sigma+i\tau}e(\delta n)\right|
 \ll Y^{1-\sigma}(1+Yd)^{-1/2}.
\end{equation}

In $B_\chi(\delta;J)$ the pole and zeros satisfy
$1+\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}Y^{-\sigma_\rho}\ll1$
by \eqref{eq:zero-mass}. Since $|b_\chi(b,r)|\leqslant\sqrt r/\varphi(r)$
by \eqref{eq:induced-gauss} and the support condition $q\mid r$,
\eqref{eq:twist-derivative} gives
\begin{align*}
 \left|\sumstar_\chi b_\chi(b,r)B_\chi(\delta;J)\right|
 &\ll X^{o(1)}r^{-1/2}Y(1+Yd)^{-1/2}\\
 &\ll X^{o(1)}r^{-1/2}(Yhr)^{1/2}
 \ll X^{1-v/2+o(1)}.
\end{align*}
The result follows by summing over dyadic intervals.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:scalar}]
The terms below $X^{9/10}$ cost $O(X^{9/10}\log X)$. On $I_X$
Lemmas~\ref{lem:scalar-major} and~\ref{lem:scalar-minor} give
$|S-S_v|\ll X^{o(1)}(X^{1-3v}+X^{7v}+X^{1-v/2})\ll X^{1-v/2+o(1)}$.
\end{proof}

\section{Concentration near rational frequencies}
\label{sec:mov}\label{sec:one-concatenation}

\subsection{Differences with a common multiplier}\label{sec:conc-motivation}

Let $j\geqslant1$ and $0<\gamma\leqslant1/2$. Assume \eqref{eq:bil-range}
with $p$ prime and $0<\varepsilon<1/16$. Put $G=\mathbb Z/p\mathbb Z$. For a $1$-bounded
function $g$ on $G$ and $a_i\in G\setminus\{0\}$, put
\begin{equation}\label{eq:conc-vertices}
	F_{m,\mathbf h}(x)=\Delta_{a_1mh_1}\cdots\Delta_{a_jmh_j}g(x)
	=\prod_{I\subseteq[j]}\mathcal C^{j-|I|}g\left(x+m\sum_{i\in I}a_i h_i\right),
\end{equation}
where $[j]=\{1,\ldots,j\}$ and $\Delta_y g(x)=g(x+y)\overline{g(x)}$.
For $m\sim M$, $\mathbf h\in([-2N,2N]\cap\mathbb Z)^j$ and
$b_{\mathbf h}\in\mathbb R/\mathbb Z$ consider
\begin{equation}\label{eq:conc-window}
	\mathbb E_{m\sim M,\mathbf h}
	\sum_{\|m\xi/p-b_{\mathbf h}\|\leqslant B/N}
	|\widehat F_{m,\mathbf h}(\xi)|^2 ,
	\qquad 1\leqslant B\leqslant X^\varepsilon .
\end{equation}
In \eqref{eq:bilinear-ext}, $j=s-2$ and $g$ is a dilate of $f_s$.
For fixed $\mathbf h$, write $F_m=F_{m,\mathbf h}$, $b=b_{\mathbf h}$.
The frequencies $\xi/p$ in \eqref{eq:conc-window} lie within $B/(mN)$ of $(a+b)/m$ for some
$a\bmod m$. Thus the centres vary with $m$.
For $w=2B/N<1/2$, Parseval gives
\begin{align*}
	\sum_{\|m\xi/p-b\|\leqslant B/N}|\widehat F_m(\xi)|^2
	&\leqslant 2\sum_{\xi\in G}(1-\|m\xi/p-b\|/w)_+|\widehat F_m(\xi)|^2\\
	&=2\E_x V_m(x)\overline{F_m(x)},
\end{align*}
where
\begin{equation}\label{eq:conc-projection}
	\widehat V_m(\xi)=(1-\|m\xi/p-b\|/w)_+\widehat F_m(\xi).
\end{equation}
The triangle is the autocorrelation of $1_{[0,w]}$ divided by $w$, so
\begin{equation}\label{eq:conc-triangle}
	V_m(x)=\sum_{n\in\mathbb Z}\kappa_n e(-nb)F_m(x+nm),\qquad
	\kappa_n=\frac1w\left|\int_0^w e(nt)\,dt\right|^2,
	\qquad \sum_n\kappa_n=1.
\end{equation}
Thus $|V_m|\leqslant1$ and \eqref{eq:conc-vertices} gives a correlation
with $\ell=2^j$ linear translates. Put $W=\lceil10M\rceil$,
$H=\mathbb Z/W\mathbb Z$, with representatives in $[0,W)$.
For $V:H\times G\to\mathbb C$ write $V_m(x)=V(m,x)$ and
take Fourier transforms in $x$. For $\kappa\geqslant0$ put
\begin{equation*}
	\mathcal R(\kappa)=\left\{\xi\in G:
	\left\|\frac{\xi}{p}-\frac aq\right\|\leqslant\frac{X^{\kappa\varepsilon}}{MN}
	\text{ for some } a,q\in\mathbb Z,\quad 1\leqslant q\leqslant X^{\kappa\varepsilon}
	\right\}.
\end{equation*}

\begin{proposition}\label{prop:concentration}
	There are positive constants $D_j^*,P_j,H_j$, depending only on $j$,
	such that the following holds for each fixed
	$0<\varepsilon\leqslant\gamma/H_j$ under \eqref{eq:bil-range}.
	Suppose $|V|\leqslant1$, $V_m=0$ unless $m\sim M$, and for some
	$b\in\mathbb R/\mathbb Z$ independent of $m$ we have
	\begin{equation}\label{eq:one-support}
		\widehat V_m(\xi)\ne0\quad\Longrightarrow\quad
		\|m\xi/p-b\|\ll X^\varepsilon/N .
	\end{equation}
	If $g_1,\ldots,g_\ell$ are $1$-bounded functions on $G$ and
	$c_1,\ldots,c_\ell\in G$ satisfy
	\begin{equation}\label{eq:conc-correlation}
		\left|\mathbb E_{m\in H,x\in G} V(m,x)
		\prod_{i=1}^{\ell}g_i(x+c_i m)\right|\gg X^{-\varepsilon},
	\end{equation}
	then, writing $t=\binom{2^\ell}{2}$ and
	$\mathcal R_t=\mathcal R(D_j^*)$, we have
	\begin{equation}\label{eq:one-conclusion}
		\mathbb E_{m\in H}\sum_{\xi\in\mathcal R_t}
		|\widehat V_m(\xi)|^2\gg X^{-2P_j\varepsilon}.
	\end{equation}
	The $c_i$ need not be distinct.
\end{proposition}

The estimates are uniform in the functions, frequencies and slopes
for fixed parameters and implied constants in the hypotheses.
The functions $g_i$ and slopes $c_i$ in \eqref{eq:conc-correlation}
are common to all $m$. The set $\mathcal R_t$ in \eqref{eq:one-conclusion}
is independent of $m$ and $b$. Counting fractions
modulo one and using $p/(MN)\leqslant X^{2\varepsilon}$, we have
\begin{equation}\label{eq:bil-rsize}
	|\mathcal R(\kappa)|\ll X^{2\kappa\varepsilon}
	\left(1+\frac{pX^{\kappa\varepsilon}}{MN}\right)
	\ll X^{(3\kappa+2)\varepsilon}.
\end{equation}

\subsection{Reduction to a box average}\label{sec:conc-reduce}

By \eqref{eq:one-support} and Parseval's identity, for $n\in\mathbb Z$,
\begin{align*}
	\|V_m(\cdot+nm)-e(bn)V_m\|_2^2
	&=\sum_{\xi\in G}|\widehat V_m(\xi)|^2|e(nm\xi/p)-e(bn)|^2\\
	&\ll (nX^\varepsilon/N)^2\|V_m\|_2^2 .
\end{align*}
For $1\leqslant n\leqslant R_0=\lfloor X^{1/8}\rfloor$,
$nX^\varepsilon/N\leqslant X^{1/8+\varepsilon-(1-\varepsilon)/2}
=o(X^{-\varepsilon})$. Replacing $x$ by $x+nm$ in \eqref{eq:conc-correlation}
therefore gives
\begin{equation*}
	\left|\E_{m,x}V(m,x)\prod_{i=1}^\ell g_i(x+(c_i+n)m)\right|
	\gg X^{-\varepsilon}.
\end{equation*}
Write $z=(m,x)\in K=H\times G$ and $g_{i,n}(z)=g_i(x+(c_i+n)m)$.
Since $x-(c_i+n)u+(c_i+n)(m+u)=x+(c_i+n)m$, put
\begin{equation*}
	A(\theta,n)=\{(u,-(\theta+n)u):1\leqslant u\leqslant T\},\qquad
	T=\lfloor M/(100(\ell+2))\rfloor.
\end{equation*}
On the support of the translated factors $V$ all first coordinates
lie in $(M/2,3M)$ since $\ell T<M/4$, so there is no wrap-around.
Averaging over $A(c_1,n)$ and applying Cauchy's inequality gives
\begin{align*}
	\left|\E_z V(z)\prod_{i=1}^\ell g_{i,n}(z)\right|^2
	&\leqslant\E_z\left|\E_{a\in A(c_1,n)}
	V(z+a)\prod_{i>1}g_{i,n}(z+a)\right|^2\\
	&=\E_{z,u_1}V(z)\overline{V(z+u_1)}
	\prod_{i>1}g_{i,n}(z)\overline{g_{i,n}(z+u_1)},
\end{align*}
with $u_1$ the difference of two independent uniform elements of
$A(c_1,n)$. At step $i$ the translates of $g_{i,n}$ are invariant
under $A(c_i,n)$ on the relevant support. Repeating in $z,u_1,\ldots,u_{i-1}$ gives
\begin{equation}\label{eq:conc-single}
	X^{-2^\ell\varepsilon}
	\ll\left|\E_z V(z)\prod_{i=1}^\ell g_{i,n}(z)\right|^{2^\ell}
	\leqslant\E_{z,\mathbf u}\prod_{\omega\in\{0,1\}^\ell}
	\mathcal C^{|\omega|}V(z+\omega\cdot\mathbf u).
\end{equation}
For a list $\mathcal K=(K_i)_{i=1}^k$ of nonempty multisets in $K$,
denote the last box average in dimension $k$ by $\mathcal B_{\mathcal K}(V)$,
where the $u_i$ are independent differences of independent uniform
elements of $K_i$, counted with multiplicity. It lies in $[0,1]$,
since averaging over $z,u_k$ gives a mean square.
In \eqref{eq:conc-single}, $\mathcal K=\mathcal H(n)=(A(c_i,n))_{i=1}^\ell$.
Take $2^\ell$ independent uniform samples of $n$ in $[1,R_0]$.
By Lemma~\ref{lem:finite-concat} of Appendix~\ref{app:concat},
a finite group version of the concatenation argument of
Kravitz, Kuca and Leng~\cite{KKL}, we obtain a list $\mathcal K$
with one entry for each of the $t=\binom{2^\ell}{2}$ pairs
of samples $n_1,n_2$. Each entry has the form
\begin{equation}\label{eq:conc-pair}
	A(\theta,n_1)-A(\theta,n_2),\qquad \theta\in\{c_1,\ldots,c_\ell\},
\end{equation}
with each difference counted with its multiplicity, and
\begin{equation*}
	\mathbb E\mathcal B_{\mathcal K}(V)
	\geqslant \left(\mathbb E_n\mathcal B_{\mathcal H(n)}(V)\right)^{C_\ell}
	\gg X^{-P_j\varepsilon},\qquad C_\ell=2^{4^\ell-2\ell-1},\quad
	P_j=2^\ell C_\ell .
\end{equation*}
If $P_j\varepsilon<1/16$, the contribution from repeated samples is
at most $t/R_0=o(X^{-P_j\varepsilon})$. Hence for some choice of
distinct samples
\begin{equation}\label{eq:conc-largebox}
	\mathcal B_{\mathcal K}(V)\gg X^{-P_j\varepsilon}.
\end{equation}
It remains to bound $\mathcal B_{\mathcal K}(V)$ in terms of the Fourier
energy in \eqref{eq:one-conclusion}.

\subsection{Extending families of cubes}\label{sec:conc-cubes}

On expanding a $k$-dimensional box average in $x$, orthogonality
requires $\sum_\omega(-1)^{|\omega|}\xi_\omega=0$. Thus a term
with frequencies $\xi_\omega=F(m+\omega\cdot\mathbf h)$ can survive only if
\begin{equation}\label{eq:conc-face}
	\sum_{I\subseteq[k]}(-1)^{|I|}
	F\left(m+\sum_{i\in I}h_i\right)=0,
	\qquad [k]=\{1,\ldots,k\}.
\end{equation}
For $F(m)\in\operatorname{supp}\widehat V_m$ we also have
$\|mF(m)/p-b\|\ll X^\varepsilon/N$. To form short integer combinations of
these relations, we seek larger cubes satisfying \eqref{eq:conc-face}
on every $k$-face.

Here we allow $F$ to be a partial function on any finite abelian group $H$
with values in an abelian group.

\begin{lemma}\label{lem:glue}
	For $F$ as above, fix $s\geqslant1$.
	For $l\geqslant s$, denote by $p_l$ the probability that the cube
	\begin{equation*}
		\left(m+\sum_{i\in I}t_i\right)_{I\subseteq\{1,\ldots,l\}},
		\qquad m,t_1,\ldots,t_l\in H,
	\end{equation*}
	lies in the domain of $F$ and that the alternating sum of $F$
	vanishes on each of its $s$-dimensional faces. Here we choose
	$m,t_1,\ldots,t_l$ independently and uniformly from $H$.
	Then, writing $B=\binom{l}{s-1}$, we have
	\begin{equation*}
		p_{l+1}\geqslant \frac{p_l^2}{4}\left(\frac{p_l}{2B}\right)^B.
	\end{equation*}
\end{lemma}

\begin{proof}
	We may suppose $p_l>0$. Call the cubes counted by $p_l$ admissible.
	Two admissible cubes with the same increments and bases $m,m'$
	have alternating sum $V_I(m)-V_I(m')$ on the face through $m$ with
	increments $m'-m$ and $t_i$, $i\in I$, where $|I|=s-1$ and
	\begin{equation*}
		V_I(m)=\sum_{J\subseteq I}(-1)^{|J|}
		F\left(m+\sum_{i\in J}t_i\right),\qquad
		\pi_I(a)=\mathbb P_m(V_I(m)\text{ is defined and equals }a).
	\end{equation*}
	Fix $(t_i)_{i\in I}$. For any $i\notin I$, admissibility implies $V_I(m)=V_I(m+t_i)$.
	Since $m$ and $m+t_i$ are independent and uniform, the probability
	of an admissible cube with $\pi_I(V_I(m))<p_l/(2B)$ is at most
	\begin{equation*}
		\sum_{a:\,\pi_I(a)<p_l/(2B)}\pi_I(a)^2\leqslant p_l/(2B).
	\end{equation*}
	Discarding such cubes for all $B$ choices of $I$ leaves a
	proportion at least $p_l/2$ of all cubes.
	
	For fixed increments, write $P_{\mathbf t}(v)$ for the probability
	over $m$ of retaining the cube with $(V_I(m))_I=v$. There are
	at most $(2B/p_l)^B$ possible vectors, since each retained value
	has mass at least $p_l/(2B)$ under its corresponding $\pi_I$.
	For independent bases $m,m'$ the probability of retaining both
	cubes with equal vectors is therefore
	\begin{equation*}
		\mathbb E_{\mathbf t}\sum_v P_{\mathbf t}(v)^2
		\geqslant (p_l/(2B))^B
		\left(\mathbb E_{\mathbf t}\sum_v P_{\mathbf t}(v)\right)^2
		\geqslant (p_l/(2B))^B(p_l/2)^2 .
	\end{equation*}
	For $J\subseteq[l]\setminus I$ the face identities imply
	\begin{equation*}
		V_I\left(m+\sum_{i\in J}t_i\right)=V_I(m)=V_I(m')
		=V_I\left(m'+\sum_{i\in J}t_i\right).
	\end{equation*}
	Thus all $s$-faces in the additional direction $t_{l+1}=m'-m$
	satisfy \eqref{eq:conc-face}. Since $(m,m')\mapsto(m,m'-m)$ is
	a bijection, the result follows.
\end{proof}

Write $p_k(F)$ for $p_k$ with $s=k$. Iterating Lemma~\ref{lem:glue}
for $n\geqslant k$ gives
\begin{equation}\label{eq:conc-growth}
	p_n\gg_{k,n} p_k(F)^{G(k,n)},\qquad
	G(k,n)=\prod_{l=k}^{n-1}\left(2+\binom l{k-1}\right).
\end{equation}

\subsection{Short integer solutions}\label{sec:conc-short}

Let $m_I=m+\sum_{i\in I}h_i$ for $I\subseteq[n]$, $1\leqslant k\leqslant n$,
with $m,h_i\in\mathbb Z$. Suppose $F(m_I)\in G$ and
$\|m_IF(m_I)/p-b\|\leqslant CX^\varepsilon/N$ at each vertex.
By M\"obius inversion,
\begin{equation*}
	\frac{F(m_I)}p=\sum_{A\subseteq I}u_A,\qquad
	u_A=\sum_{I\subseteq A}(-1)^{|A|-|I|}\frac{F(m_I)}p
	\quad\text{in }\mathbb R/\mathbb Z.
\end{equation*}
If \eqref{eq:conc-face} holds on every $k$-face, then $u_A=0$ for
$|A|\geqslant k$ by summing over parallel $k$-faces. For $1\leqslant|I|\leqslant k$,
\begin{equation*}
	\sum_{A\subseteq I}(-1)^{|I|-|A|}
	\left(m_A\frac{F(m_A)}p-b\right)
	=mu_I+\sum_{i\in I}h_i(u_I+u_{I\setminus\{i\}})
	\quad\hbox{in }\mathbb R/\mathbb Z.
\end{equation*}
Hence with $E=2^kCX^\varepsilon/N$,
\begin{equation}\label{eq:conc-elim}
	\left\|\sum_{i\in I}h_i u_{I\setminus\{i\}}+m_Iu_I\right\|
	\leqslant E \qquad(1\leqslant |I|\leqslant k).
\end{equation}
For $|I|=k$ the term $m_Iu_I$ vanishes. More generally, write
$\mathcal I_r=\binom{[n]}r$, $\mathcal I_0=\{\varnothing\}$.
For $1\leqslant r\leqslant k$ and integers $y_I$, $I\in\mathcal I_r$, we have
\begin{equation*}
	\sum_{I\in\mathcal I_r} y_I\sum_{i\in I}h_i u_{I\setminus\{i\}}
	=\sum_{J\in\mathcal I_{r-1}}u_J\sum_{i\notin J}h_i y_{J\cup\{i\}}.
\end{equation*}
Put
\begin{equation}\label{eq:contraction}
	(A_r y)_J=\sum_{i\notin J}h_i y_{J\cup\{i\}},
	\qquad J\in\mathcal I_{r-1},\quad y\in\mathbb R^{\mathcal I_r}.
\end{equation}
Let $e_J$ be the $J$-th coordinate vector. If $y\in\mathbb Z^{\mathcal I_r}$
and $A_r y=Rv e_J$ with $R,v$ integers, then by \eqref{eq:conc-elim},
\begin{equation}\label{eq:conc-combine}
	\|Rv u_J\|\leqslant\sum_{I\in\mathcal I_r}
	|y_I|\big(E+|m_I|\|u_I\|\big).
\end{equation}
For $r=k,k-1,\ldots,1$ the product of bounds $M^{r\lambda}$ for
$\|y\|_\infty$ is $M^{\lambda k(k+1)/2}$. Put
\begin{equation}\label{eq:conc-dimensions}
	S_k=\frac{k(k+1)}2,\qquad B_k=S_k+2,\qquad
	n_k=kB_k,\qquad J_k^{\rm lift}=\binom{k+1}{2}(2k-1)^2.
\end{equation}
Choose $\beta_k>0$ so that
$100k(S_k+1)(k+J_k^{\rm lift})\beta_k\leqslant1$.

\begin{lemma}\label{lem:small-lift}
	Let $1\leqslant k\leqslant t$, $n=n_k$, $S=S_k$,
	$B=B_k$ and $\lambda=(1+1/(4S))/(S+1)$. If
	$1\leqslant Y\leqslant M^{\beta_k}$, then all but
	$O_k(M^n/Y)$ vectors $\mathbf h\in[-M,M]^n\cap\mathbb Z^n$
	satisfy $|h_i|\geqslant M/Y$ for every $i$ and admit an integer
	$1\leqslant R\ll_k Y^{J_k^{\rm lift}}$ with the following property.
	For $1\leqslant r\leqslant k$, $J\in\mathcal I_{r-1}$ and every
	integer $1\leqslant v\leqslant M$, there is an integer vector $y$
	satisfying
	\begin{equation}\label{eq:target-lift}
		A_r y=Rv e_J,\qquad \|y\|_\infty\ll_k M^{r\lambda}.
	\end{equation}
\end{lemma}

\begin{proof}
	We may assume that
	\begin{equation}\label{eq:typical-steps}
		|h_i|\geqslant M/Y,\qquad (|h_i|,|h_j|)\leqslant Y\quad(i\ne j).
	\end{equation}
	These conditions exclude $O_k(M^n/Y)$ vectors, by counting short
	coordinates and summing $\lfloor M/d\rfloor^2$ over $d>Y$ for
	each pair of nonzero coordinates.
	
	Restrict the indices in \eqref{eq:contraction} to any set of size
	$n'\geqslant2r-1$ and write $U_r$ for the resulting matrix when
	all $h_i=1$. Comparing entries gives
	\begin{equation*}
		U_r U_r^{\mathsf T}=U_{r-1}^{\mathsf T}U_{r-1}+
		(n'-2r+2)\operatorname{Id},
	\end{equation*}
	where the first term on the right is zero for $r=1$. Thus
	$U_r U_r^{\mathsf T}$ is positive definite and $U_r$ admits a
	rational right inverse. For each $1\leqslant r\leqslant k$ fix
	one such inverse with $n'=(r-1)+(2k-1)$. Let $C_k^{\rm den}$ be a common
	denominator of their entries.
	
	Since $n-(k+1)(2k-1)=1+k(k-1)(k-2)/2\geqslant0$, take
	$k+1$ disjoint sets $\mathcal J_a\subseteq[n]$ of cardinality $2k-1$.
	Put $P_a=\prod_{i\in \mathcal J_a}|h_i|$.
	Fix $r$ and $J\in\mathcal I_{r-1}$. At least two blocks avoid $J$.
	For each such block use the chosen right inverse on $J\cup \mathcal J_a$
	to solve $U_r z=e_J$. With $h_I=\prod_{i\in I}h_i$, put
	$y_I=h_Jz_I/h_I$ on this set and zero elsewhere. Then
	$(A_r y)_{J'}=h_J(U_r z)_{J'}/h_{J'}=1_{J'=J}$ on this set
	and the remaining rows vanish. Since $I\setminus J\subseteq\mathcal J_a$
	on the support, $C_k^{\rm den}P_a y$ is integral. Thus for two such
	blocks, $C_k^{\rm den}(P_a,P_{a'})e_J\in A_r\mathbb Z^{\mathcal I_r}$
	by B\'ezout's identity. A common multiplier for all $(r,J)$ is
	\begin{equation}\label{eq:conc-lift-factor}
		R=C_k^{\rm den}\prod_{a<a'}(P_a,P_{a'})\ll_k Y^{J_k^{\rm lift}}.
	\end{equation}
	Indeed, comparing valuations at each prime gives
	\begin{equation*}
		(P_a,P_{a'})\ \bigm|\!
		\prod_{i\in\mathcal J_a,\ i'\in\mathcal J_{a'}}(|h_i|,|h_{i'}|)
		\leqslant Y^{(2k-1)^2}.
	\end{equation*}
	
	Let $y^{(0)}$ be an integer preimage of $Rv e_J$. The rational
	preimage $y^{(1)}=Rv y$ constructed above satisfies, by
	\eqref{eq:typical-steps} and \eqref{eq:conc-lift-factor},
	\begin{equation*}
		\|y^{(1)}\|_\infty\ll_k RvY^r/M\ll_k Y^{J_k^{\rm lift}+k}
		\leqslant M^{1/(100k(S+1))}.
	\end{equation*}
	
	To span $\ker A_r$ by short integer vectors, observe that
	\begin{equation*}
		\sum_{J\in\mathcal I_{r-1}}(A_r y)_J\prod_{i\in J}z_i
		=\left(\sum_{i=1}^n h_i\partial_{z_i}\right)
		\sum_{I\in\mathcal I_r}y_I\prod_{i\in I}z_i.
	\end{equation*}
	In particular the coefficient vectors of the polynomials
	\begin{equation}\label{eq:pair-polynomials}
		\prod_{a=1}^r(z_{j_a}/h_{j_a}-z_{i_a}/h_{i_a})
	\end{equation}
	with $2r$ distinct indices lie in $\ker A_r$. To prove that these span the kernel,
	take $j_1<\cdots<j_r$ with $j_a\geqslant2a$. Choose distinct
	$i_a<j_a$ outside $\{j_1,\ldots,j_r\}$ in order of increasing $a$,
	with $j_a-1-2(a-1)\geqslant1$ choices at each step. The resulting
	products have distinct leading monomials
	$\prod_a z_{j_a}$ in lexicographic order with $z_n$ first.
	There are $\binom nr-\binom n{r-1}$ such choices of the $j_a$.
	Indeed, marking them as down steps and all other indices as up
	steps gives paths with nonnegative partial sums. Reflection up
	to the first negative sum bijects the excluded paths with paths
	having $r-1$ down steps. The count equals $\dim\ker A_r$ by
	diagonal scaling and the rank calculation for $U_r$.
	
	Enlarge the $r$ pairs in \eqref{eq:pair-polynomials} to disjoint
	blocks of $B$ coordinates, as $n\geqslant rB$. Each factor is
	orthogonal to the restriction $\mathbf h'$ of $\mathbf h$ to its block.
	The rank $B-1$ lattice $\{v\in\mathbb Z^B:\mathbf h'\cdot v=0\}$ has
	covolume at most $\sqrt B M$. Indeed, adjoining to a lattice basis an integer vector
	of scalar product one with the primitive normal gives a basis of $\mathbb Z^B$,
	so the covolume is the length of that normal. Put
	\begin{equation*}
		a=\frac1{B-1}-\frac1{8S(B-1)(B-2)}.
	\end{equation*}
	For a fixed primitive $v$ with $\|v\|_\infty=u\leqslant M^a$,
	there are $O_B(M^{B-1}/u)$ choices of $\mathbf h'$ with
	$\mathbf h'\cdot v=0$. Eliminating a coordinate with coefficient
	$\pm u$ leaves a surjective linear form modulo $u$ by primitivity.
	Its kernel has $u^{B-2}$ residue vectors, each with
	$O_B((M/u)^{B-1})$ lifts. Summing over $O_B(u^{B-1})$ primitive
	vectors at each $u$, the proportion of $\mathbf h'$ admitting
	a nonzero lattice vector of maximum norm at most $M^a$ is
	\begin{equation*}
		\ll_B M^{-1}\sum_{u\leqslant M^a} u^{B-2}\ll_B M^{-1+a(B-1)}.
	\end{equation*}
	This is $O_k(Y^{-1})$ since $1-a(B-1)=1/(8S^2)\geqslant\beta_k$.
	Outside this exceptional set the first $B-2$ successive minima
	for the Euclidean ball are at least $M^a$. By Minkowski's second
	theorem \cite{Cassels} the last minimum is
	\begin{equation*}
		\ll_B M^{1-(B-2)a}=M^{(1+1/(8S))/(B-1)}\leqslant M^\lambda.
	\end{equation*}
	Taking the union of the exceptional sets over the $\binom nB$ choices
	of coordinates still excludes only $O_k(M^n/Y)$ vectors $\mathbf h$.
	
	In each block the $B-1$ independent integer vectors thus obtained
	span the real orthogonal complement of $\mathbf h'$. Express each factor
	in \eqref{eq:pair-polynomials} in these forms and multiply out.
	Since the blocks are disjoint, the products are multilinear and their
	integer coefficient vectors of size $O_k(M^{r\lambda})$ span $\ker A_r$.
	
	Choose a basis $(b_i)_i$ of $\ker A_r$ among these integer vectors
	and write $y^{(1)}-y^{(0)}=\sum_i t_i b_i$. Taking $a_i$ to be
	a nearest integer to $t_i$ and $y=y^{(0)}+\sum_i a_i b_i$, we obtain
	$y\in\mathbb Z^{\mathcal I_r}$, $A_r y=Rv e_J$ and
	\begin{equation*}
		\|y\|_\infty\leqslant\|y^{(1)}\|_\infty+
		\sum_i|a_i-t_i|\|b_i\|_\infty
		\ll_k M^{1/(100k(S+1))}+M^{r\lambda}\ll_k M^{r\lambda}.
		\qedhere
	\end{equation*}
\end{proof}

\subsection{Rational approximation on polynomial cubes}\label{sec:conc-graph}

Put $G_k=G(k,n_k)$ in \eqref{eq:conc-growth}.
If $p_k(F)\gg X^{-\eta\varepsilon}$, the proportion $p_{n_k}\gg
X^{-G_k\eta\varepsilon}$ exceeds the exceptional proportion
$O_k(Y^{-1})$ for $Y=X^{L\varepsilon}$ and $L>G_k\eta$.

\begin{lemma}\label{lem:one-graph}
	Let $1\leqslant k\leqslant t$ and $\eta>0$. Suppose that $L\geqslant1$
	and $\kappa$ satisfy
	\begin{equation}\label{eq:conc-graph-cond}
		L>G_k\eta,\qquad L\varepsilon\leqslant\gamma\beta_k,\qquad
		\kappa>\max\{kJ_k^{\rm lift} L,1+kL\}.
	\end{equation}
	Let $F$ be defined on a subset of $(M,2M]\cap\mathbb Z$ with values
	in $G$, viewing its domain as a subset of $H$ for $p_k(F)$.
	If, for a fixed $b\in\mathbb R/\mathbb Z$,
	\begin{equation*}
		\|mF(m)/p-b\|\ll X^\varepsilon/N
		\quad\text{on its domain},\qquad p_k(F)\gg X^{-\eta\varepsilon},
	\end{equation*}
	then $F(m)\in\mathcal R(\kappa)$ for some $m$ in its domain.
\end{lemma}

\begin{proof}
	Write $n=n_k$, $S=S_k$, $J=J_k^{\rm lift}$ and $\lambda=(1+1/(4S))/(S+1)$.
	Take $Y=X^{L\varepsilon}\leqslant M^{\beta_k}$. Since $W\asymp M$,
	Lemma~\ref{lem:small-lift} excludes only $O_k(Y^{-1})=o(p_n)$ of all
	$n$-cubes. Fix a remaining cube in the domain satisfying
	\eqref{eq:conc-face} on every $k$-face. Its increments lift uniquely
	to $[-M,M]$ and parallel edges have equal integer differences as
	$2M<W$. Thus $m_I=m+\sum_{i\in I}h_i$ over the integers, and the
	common multiplier of Lemma~\ref{lem:small-lift} satisfies
	\begin{equation}\label{eq:conc-R}
		R\ll_k X^{JL\varepsilon}\leqslant M^{J\beta_k},
		\qquad R^k\ll_k M^{1/(100(S+1))}.
	\end{equation}
	
	To lift the support condition to $\mathbb R$, we seek a small positive
	integer $Q$ with $\|QF(m_I)/p\|=o(M^{-1})$ at every vertex.
	Take $u_A,E$ as in \eqref{eq:conc-elim}. For
	$E_r=\lambda\sum_{i=k-r+1}^k i$ we claim
	\begin{equation}\label{eq:conc-descent}
		\|R^r u_A\|\ll_k \frac{M^{E_r}X^\varepsilon}{MN}
		\qquad (|A|=k-r,\ 0\leqslant r\leqslant k).
	\end{equation}
	For $r=0$ this follows from $u_A=0$ for $|A|=k$. Suppose it holds
	at $r<k$. For $|A|=k-r-1$ and any integer $1\leqslant v\leqslant M$
	take $y$ as in \eqref{eq:target-lift} with $A_{k-r}y=Rv e_A$.
	Multiplying the relations in \eqref{eq:conc-elim} by the integers
	$R^r y_I$ and summing as in \eqref{eq:conc-combine} gives
	\begin{align*}
		\|vR^{r+1}u_A\|
		&\leqslant\sum_{|I|=k-r}|y_I|
		\left(R^r E+m_I\|R^r u_I\|\right)\\
		&\ll_k M^{(k-r)\lambda}(R^r+M^{E_r})E
		\ll_k M^{E_{r+1}}X^\varepsilon/N=o(1).
	\end{align*}
	Indeed $R\leqslant M^\lambda$, $E_r\geqslant r\lambda$,
	$E_{r+1}\leqslant E_k=1-3/(4(S+1))<1-\beta_k$,
	$X^\varepsilon\leqslant M^{\beta_k}$ and $N\geqslant M$.
	Let $w_v\in[-1/2,1/2)$ represent $vR^{r+1}u_A$.
	Since $R$ is independent of $v$, $w_v-w_{v-1}-w_1$ is an integer
	of size $o(1)$ for $1\leqslant v\leqslant M$. Thus $w_v=vw_1$ and
	\begin{equation*}
		\|R^{r+1}u_A\|=\frac{|w_{\lfloor M\rfloor}|}{\lfloor M\rfloor}
		\ll_k \frac{M^{E_{r+1}}X^\varepsilon}{MN},
	\end{equation*}
	which proves \eqref{eq:conc-descent}.
	
	Put $Q=R^k$ and let $z_I\in[-1/2,1/2)$ represent $QF(m_I)/p$.
	For $|A|=k-r$ we have $\|Qu_A\|\leqslant R^{k-r}\|R^r u_A\|$
	and $E_k-E_r\geqslant(k-r)\lambda$. Thus \eqref{eq:conc-descent}
	and $R\leqslant M^\lambda$ give, on summing over $A\subseteq I$,
	\begin{equation*}
		|z_I|\leqslant \sum_{A\subseteq I}\|Qu_A\|
		\ll_k \frac{M^{E_k}X^\varepsilon}{MN}
		\leqslant M^{-1}M^{E_k+\beta_k-1}=o(M^{-1}).
	\end{equation*}
	The alternating sum of the $z_I$ on each $k$-face is an integer
	of size $o(1)$ and hence zero in $\mathbb R$. Let $d\in[-1/2,1/2)$
	represent $Qb$. By \eqref{eq:conc-R} the integer $r_I$ nearest to
	$m_Iz_I-d$ satisfies
	\begin{equation*}
		|m_Iz_I-d-r_I|\leqslant CQX^\varepsilon/N=o(1),\qquad
		|r_I|\leqslant |m_Iz_I|+|d|+o(1)\leqslant 1/2+o(1)<1.
	\end{equation*}
	Hence $r_I=0$ and
	\begin{equation}\label{eq:conc-real}
		z_I=\frac d{m_I}+O_k\left(\frac{QX^\varepsilon}{MN}\right).
	\end{equation}
	Taking the alternating sum over the first $k$ directions gives
	\begin{equation}\label{eq:conc-reciprocal}
		|d|\left|\sum_{I\subseteq[k]}\frac{(-1)^{|I|}}{m_I}\right|
		\ll_k \frac{QX^\varepsilon}{MN}.
	\end{equation}
	For $0\leqslant t_i\leqslant1$ we have $M<m+\sum_{i=1}^kt_i h_i\leqslant2M$
	by convexity. Applying the fundamental theorem of calculus $k$ times gives
	\begin{equation*}
		\left|\sum_{I\subseteq[k]}\frac{(-1)^{|I|}}{m_I}\right|
		=k!\prod_{i=1}^k |h_i|
		\int_{[0,1]^k}\frac{d\mathbf t}{(m+\sum_{i=1}^k t_i h_i)^{k+1}}
		\gg_k \frac{X^{-kL\varepsilon}}{M}
	\end{equation*}
	by $|h_i|\geqslant M/Y$. Hence by \eqref{eq:conc-reciprocal},
	$|d|\ll_k QX^{(1+kL)\varepsilon}/N$. Applying \eqref{eq:conc-real}
	at $I=\varnothing$ and choosing $a$ so that $QF(m)/p=a+z_\varnothing$
	for a fixed integer representative of $F(m)$, we get
	\begin{equation*}
		\left\|\frac{F(m)}{p}-\frac aQ\right\|=\frac{|z_\varnothing|}{Q}
		\ll_k \frac{X^{(1+kL)\varepsilon}}{MN}.
	\end{equation*}
	Together with $Q\ll_k X^{kJL\varepsilon}$ and \eqref{eq:conc-graph-cond},
	this proves $F(m)\in\mathcal R(\kappa)$.
\end{proof}

\subsection{Fourier analysis of the box average}\label{sec:conc-box}

For $k$ directions of the form \eqref{eq:conc-pair}, keep the factor
at the origin in $\mathcal B_{\mathcal K}(V)$ and allow arbitrary
$1$-bounded functions $f_\omega$ on $K$ at the other vertices. Put
\begin{equation*}
	\mathcal L_k(V)=\mathbb E_{z,\mathbf u}
	V(z)\prod_{0\ne\omega\in\{0,1\}^k} f_\omega(z+\omega\cdot\mathbf u),
	\qquad \mathcal L_0(V)=\mathbb E_z V(z).
\end{equation*}
In each direction suppose that $1\leqslant n_1,n_2\leqslant R_0$ and
$n_1\ne n_2$. The choices of $\theta,n_1,n_2$ may vary with the direction.

Let $D_0=0$, and take fixed positive $\rho_0,\ldots,\rho_t$ and
$a_k,D_k,L_k$ for $1\leqslant k\leqslant t$. Put
$\mathcal R_k=\mathcal R(D_k)$ and assume that, for each $1\leqslant k\leqslant t$,
\begin{equation}\label{eq:conc-small-cond}
	\rho_{k-1}\geqslant3\rho_k+3,\qquad
	2a_k>4\rho_k+3D_{k-1}+6.
\end{equation}
Suppose that \eqref{eq:conc-graph-cond} holds with
\begin{equation}\label{eq:conc-large-cond}
	\eta=\eta_k^{\rm box}=2^k(\rho_k+a_k),\qquad L=L_k\geqslant1,\qquad \kappa=D_k .
\end{equation}

\begin{lemma}\label{lem:one-box}
	Suppose $V_m=0$ unless $m\sim M$, $\sup_m\|V_m\|_2\leqslant1$ and
	\eqref{eq:one-support} holds. For $0\leqslant k\leqslant t$ we have
	\begin{equation}\label{eq:conc-box-bound}
		|\mathcal L_k(V)|\leqslant
		\left(\mathbb E_{m\in H}\sum_{\xi\in\mathcal R_k}
		|\widehat V_m(\xi)|^2\right)^{1/2}
		+o(X^{-\rho_k\varepsilon}),
	\end{equation}
	uniformly in $V,b$, the directions and the $1$-bounded functions
	$f_\omega$ for a fixed implied constant in \eqref{eq:one-support}.
\end{lemma}

\begin{proof}
	For $k=0$, $|\mathcal L_0(V)|=|\E_m\widehat V_m(0)|$ and
	$0\in\mathcal R_0$. Suppose that the result holds for $k-1$.
	For $\xi\notin\mathcal R_k$ define
	\begin{equation*}
		\widehat V'_m(\xi)=\widehat V_m(\xi)1_{|\widehat V_m(\xi)|<X^{-a_k\varepsilon}},
		\qquad
		\widehat S_m(\xi)=\widehat V_m(\xi)1_{|\widehat V_m(\xi)|\geqslant X^{-a_k\varepsilon}},
	\end{equation*}
	and set both coefficients equal to zero for $\xi\in\mathcal R_k$.
	By Cauchy's inequality and Parseval's identity,
	\begin{equation}\label{eq:conc-three}
		|\mathcal L_k(V)|\leqslant
		\left(\E_m\sum_{\xi\in\mathcal R_k}|\widehat V_m(\xi)|^2\right)^{1/2}
		+|\mathcal L_k(V')|+|\mathcal L_k(S)|,
	\end{equation}
	and $\|V'_m\|_2,\|S_m\|_2\leqslant1$.
	
	The two slopes in \eqref{eq:conc-pair} allow us to difference $V'$
	in $x$ with $m$ fixed. Write the last increment as $(v,-\theta v+\beta)$ with
	probability $\pi(v,\beta)$. Thus
	\begin{equation*}
		v=w_1-w_2,\qquad \beta=-n_1w_1+n_2w_2=-dw_1-n_2v,
		\qquad d=n_1-n_2 ,
	\end{equation*}
	where the $w_i$ are independent differences of two uniform integers
	in $[1,T]$. Since $4T<\min(W,p)$ and $0<|d|<p$, $v$ lifts uniquely
	to $[-2T,2T]$ and $\beta+n_2v$ determines $w_1$ modulo $p$.
	Hence the pair $(v,\beta)$ determines $w_1,w_2$ and
	\begin{equation*}
		\pi(v,\beta)\leqslant T^{-2},\qquad
		\pi_1(v):=\sum_\beta\pi(v,\beta)\leqslant T^{-1}.
	\end{equation*}
	
	Write $\mathbf u'=(u_1,\ldots,u_{k-1})$ and denote the products
	on the two faces $\omega_k=0,1$ by $A_{\mathbf u'}(z)$ and
	$B_{\mathbf u'}(z+u_k)$ respectively. On putting $x'=x-\theta v+\beta$,
	we obtain
	\begin{equation*}
		\mathcal L_k(V')=\E_{\mathbf u',m,x'}\sum_{|v|\leqslant2T}
		B_{\mathbf u'}(m+v,x')\sum_\beta\pi(v,\beta)
		A_{\mathbf u'}(m,x'+\theta v-\beta).
	\end{equation*}
	Since $|B_{\mathbf u'}|\leqslant1$, Cauchy's inequality gives
	\begin{equation*}
		|\mathcal L_k(V')|^2\leqslant
		(4T+1)\mathbb E_{\mathbf u',m,x'}\sum_v
		\left|\sum_\beta\pi(v,\beta)
		A_{\mathbf u'}(m,x'+\theta v-\beta)\right|^2.
	\end{equation*}
	In the square the two indices $\beta,\beta+y$ give the arguments
	$x+y,x$ after translating $x'$. Collecting the terms with difference $y$,
	put $\lambda(y)=(4T+1)\sum_{v,\beta}\pi(v,\beta)\pi(v,\beta+y)$.
	Then, with differences taken in the second coordinate,
	\begin{equation}\label{eq:one-horizontal}
		|\mathcal L_k(V')|^2\leqslant
		\sum_y\lambda(y)|\mathcal L_{k-1}(\Delta_y V')|.
	\end{equation}
	The new functions $\Delta_y f_{(\omega,0)}$ are still $1$-bounded.
	Since $T\asymp_j M$,
	\begin{equation*}
		\sum_y\lambda(y)=(4T+1)\sum_v\pi_1(v)^2\ll1,\qquad
		0\leqslant\lambda(y)\leqslant(4T+1)\max_{v,\beta}\pi(v,\beta)\ll_j M^{-1}.
	\end{equation*}
	Moreover, $\lambda(y)=0$ unless $y=du$ for some $|u|\leqslant 2T$,
	by the identity $\beta=-dw_1-n_2v$.
	
	By Fourier inversion,
	\begin{equation}\label{eq:conc-horizontal-ft}
		\widehat{(\Delta_y V')}_m(\xi)
		=\sum_\alpha \widehat V'_m(\alpha)\overline{\widehat V'_m(\alpha-\xi)}
		e(\alpha y/p).
	\end{equation}
	For each nonzero term $\|m\xi/p\|\leqslant\|m\alpha/p-b\|+
	\|m(\alpha-\xi)/p-b\|\ll X^\varepsilon/N$, giving
	\eqref{eq:one-support} with centre zero.
	
	Fix $m\sim M$. For coefficients $b_\alpha$ supported on the
	frequencies satisfying $\|m\alpha/p-b\|\ll X^\varepsilon/N$ we have
	\begin{equation}\label{eq:one-sieve}
		\sum_y\lambda(y)\left|\sum_\alpha b_\alpha e(\alpha y/p)\right|^2
		\ll X^{3\varepsilon}(m,|d|)\log(2M)
		\sum_\alpha|b_\alpha|^2 .
	\end{equation}
	Indeed, the left hand side is
	\begin{equation*}
		\ll_j \frac1M\sum_{|u|\leqslant2T}
		\left|\sum_\alpha b_\alpha e(d\alpha u/p)\right|^2
		\ll_j \sum_{\alpha,\alpha'}|b_\alpha b_{\alpha'}|
		\min\left\{1,\frac{1}{M\|d(\alpha-\alpha')/p\|}\right\},
	\end{equation*}
	with the minimum taken as one if the denominator vanishes.
	Group the points $\alpha/p$ into intervals of radius $O(X^\varepsilon/(mN))$
	about $(a+b)/m$, $a\bmod m$. Each contains
	$O(1+pX^\varepsilon/(MN))=O(X^{3\varepsilon})$ points. The centres
	after multiplication by $d$ have multiplicity $(m,|d|)$ and
	the new radius is $o(1/m)$ since $|d|X^\varepsilon/N=o(1)$.
	Centres at circular distance $h/m$, $h\geqslant1$, give points
	at distance at least $h/(2m)$. Hence the normalized geometric sum
	is $O(m/(Mh))=O(1/h)$, and is $O(1)$ within one centre.
	Uniformly in $\alpha$,
	\begin{equation*}
		\sum_{\alpha':\,b_{\alpha'}\ne0}
		\min\left\{1,\frac{1}{M\|d(\alpha-\alpha')/p\|}\right\}
		\ll X^{3\varepsilon}(m,|d|)
		\left(1+\sum_{1\leqslant h\leqslant m/2}\frac1h\right)
		\quad (b_\alpha\ne0).
	\end{equation*}
	Thus \eqref{eq:one-sieve} follows from
	$2|b_\alpha b_{\alpha'}|\leqslant |b_\alpha|^2+|b_{\alpha'}|^2$.
	
	Since $0<|d|\leqslant X^{1/8}$,
	\begin{equation*}
		\mathbb E_{m\sim M}(m,|d|)
		\ll M^{-1}\sum_{\substack{q\mid d\\q\leqslant 2M}}
		q\lfloor 2M/q\rfloor\ll \tau(|d|)=X^{o(1)}.
	\end{equation*}
	Taking $b_\alpha=\widehat V'_m(\alpha)\overline{\widehat V'_m(\alpha-\xi)}$
	as in \eqref{eq:conc-horizontal-ft}, we have
	\begin{equation*}
		\sum_\alpha|b_\alpha|^2\leqslant X^{-2a_k\varepsilon}\|V'_m\|_2^2,
		\qquad
		\sum_\xi\sum_\alpha|\widehat V'_m(\alpha)\widehat V'_m(\alpha-\xi)|^2
		=\|V'_m\|_2^4\leqslant1 .
	\end{equation*}
	Hence averaging \eqref{eq:one-sieve} over $m$ gives
	\begin{align}
		\sum_y\lambda(y)\mathbb E_m
		|\widehat{(\Delta_y V')}_m(\xi)|^2
		&\ll X^{(4-2a_k)\varepsilon},\label{eq:one-small}\\
		\sum_y\lambda(y)\mathbb E_m\|(\Delta_y V')_m\|_2^2
		&\ll X^{4\varepsilon}.\label{eq:one-rows}
	\end{align}
	
	For each $y$, put $E_y=\{m:\|(\Delta_y V')_m\|_2>U\}$ with $U\geqslant1$.
	Since $\|(\Delta_y V')_m\|_1\leqslant\|V'_m\|_2^2\leqslant1$,
	by \eqref{eq:one-rows} we have
	\begin{equation*}
		\sum_y\lambda(y)|\mathcal L_{k-1}(1_{E_y}\Delta_y V')|
		\leqslant\sum_y\lambda(y)\frac{|E_y|}{W}
		\ll U^{-2}X^{4\varepsilon}.
	\end{equation*}
	Taking $U=X^{(\rho_k+3)\varepsilon}$ gives $U^{-2}X^{4\varepsilon}
	=X^{-(2\rho_k+2)\varepsilon}$. The induction hypothesis applied to
	$U^{-1}1_{H\setminus E_y}\Delta_y V'$ gives
	\begin{align*}
		|\mathcal L_{k-1}(1_{H\setminus E_y}\Delta_y V')|
		&\leqslant \left(\E_m\sum_{\xi\in\mathcal R_{k-1}}
		|\widehat{(\Delta_y V')}_m(\xi)|^2\right)^{1/2}
		+o(UX^{-\rho_{k-1}\varepsilon}).
	\end{align*}
	By \eqref{eq:conc-small-cond},
	$UX^{-\rho_{k-1}\varepsilon}\leqslant X^{-2\rho_k\varepsilon}$.
	Consequently, by \eqref{eq:one-horizontal} and Cauchy's inequality,
	\begin{align*}
		|\mathcal L_k(V')|^2
		&\ll\left(\sum_{\xi\in\mathcal R_{k-1}}\sum_y\lambda(y)
		\E_m|\widehat{(\Delta_y V')}_m(\xi)|^2\right)^{1/2}
		+o(X^{-2\rho_k\varepsilon})\\
		&\ll X^{(3D_{k-1}+6-2a_k)\varepsilon/2}+o(X^{-2\rho_k\varepsilon})
		=o(X^{-2\rho_k\varepsilon}),
	\end{align*}
	where we used \eqref{eq:one-small}, \eqref{eq:bil-rsize} and
	\eqref{eq:conc-small-cond}.
	
	Suppose now $|\mathcal L_k(S)|\gg X^{-\rho_k\varepsilon}$
	along a sequence. By \eqref{eq:box-vertex} with $F_{\mathbf0}=S$ and
	$F_\omega=\mathcal C^{|\omega|}f_\omega$ elsewhere,
	$\mathcal B_{\mathcal K}(S)\gg X^{-2^k\rho_k\varepsilon}$.
	Writing $z+\omega\cdot\mathbf u=(m_\omega,x+y_\omega)$,
	expanding in the second variable and averaging in $x$ before taking
	absolute values, we obtain
	\begin{equation}\label{eq:conc-frequency-cube}
		X^{-2^k\rho_k\varepsilon}\ll
		\mathbb E_{m,\mathbf u}
		\sum_{\substack{(\xi_\omega)_\omega\\
				\sum_\omega(-1)^{|\omega|}\xi_\omega=0}}
		\prod_\omega|\widehat S_{m_\omega}(\xi_\omega)|.
	\end{equation}
	The restriction on the coefficients of $S$ gives
	\begin{equation*}
		A_m:=\sum_\xi|\widehat S_m(\xi)|
		\leqslant X^{a_k\varepsilon}\sum_\xi|\widehat S_m(\xi)|^2
		\leqslant X^{a_k\varepsilon}.
	\end{equation*}
	
	The frequencies in \eqref{eq:conc-frequency-cube} may vary from cube
	to cube. Lemma~\ref{lem:one-graph} requires a choice $F(m)$ depending
	only on $m$.
	For each $m$ with $A_m>0$ independently choose
	$F(m)=\xi$ with probability $|\widehat S_m(\xi)|/A_m$,
	leaving $F(m)$ undefined otherwise. For distinct $m_\omega$ with
	$A_{m_\omega}>0$
	the sum in \eqref{eq:conc-frequency-cube} equals
	\begin{equation*}
		\left(\prod_\omega A_{m_\omega}\right)
		\mathbb P_F\left(\sum_\omega(-1)^{|\omega|}F(m_\omega)=0\right).
	\end{equation*}
	If any $A_{m_\omega}=0$, the sum is zero.
	
	The first coordinates of the increments are independent with point
	masses $O_j(1/M)$ by the bound for $\sum_\beta\pi(v,\beta)$.
	A coincidence between two vertices fixes one of these increments
	once the others are given, so the probability of any coincidence is
	$O_j(M^{-1})$. On such cubes we use the bound $X^{2^k a_k\varepsilon}$
	for the inner sum. On the remaining cubes we may bound the law of
	the base and first-coordinate increments by $O_j(1)$ times uniform
	measure on $H^{k+1}$, since $W\asymp M$. It follows that
	\begin{equation*}
		X^{-2^k\rho_k\varepsilon}\ll
		X^{2^k a_k\varepsilon}\bigl(\mathbb E_F p_k(F)+O_j(M^{-1})\bigr).
	\end{equation*}
	By \eqref{eq:conc-graph-cond} and \eqref{eq:conc-large-cond},
	$\eta_k^{\rm box}\varepsilon<L_k\varepsilon\leqslant\gamma\beta_k<\gamma$.
	Thus $M^{-1}=o(X^{-\eta_k^{\rm box}\varepsilon})$ and some choice of $F$
	has $p_k(F)\gg X^{-\eta_k^{\rm box}\varepsilon}$. Every chosen value satisfies
	$\|mF(m)/p-b\|\ll X^\varepsilon/N$. Lemma~\ref{lem:one-graph} now
	gives $F(m)\in\mathcal R_k$ for some $m$, contradicting the removal
	of these frequencies. Thus $\mathcal L_k(S)=o(X^{-\rho_k\varepsilon})$.
	Substitution in \eqref{eq:conc-three} proves \eqref{eq:conc-box-bound}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:concentration}]
	Take the parameters of Subsection~\ref{sec:conc-parameters}.
	Then \eqref{eq:conc-small-cond} and \eqref{eq:conc-graph-cond} hold with
	\eqref{eq:conc-large-cond}. Since $P_j\varepsilon<1/16$, we may choose
	$\mathcal K$ as in \eqref{eq:conc-largebox}.
	Apply \eqref{eq:conc-box-bound} of Lemma~\ref{lem:one-box} with $k=t$ and
	$f_\omega=\mathcal C^{|\omega|}V$ for $\omega\ne0$. Since $\rho_t=P_j$ and $D_t=D_j^*$,
	\begin{equation*}
		X^{-P_j\varepsilon}\ll \mathcal B_{\mathcal K}(V)
		\leqslant
		\left(\mathbb E_{m\in H}\sum_{\xi\in\mathcal R_t}
		|\widehat V_m(\xi)|^2\right)^{1/2}
		+o(X^{-P_j\varepsilon}).
	\end{equation*}
	Absorbing the error and squaring proves \eqref{eq:one-conclusion}.
\end{proof}

\section{The bilinear estimate and Type II convolutions}\label{sec:bilinear-ext}
\label{sec:multispread}

We prove Theorem~\ref{th:bilinear} and Corollary~\ref{cor:typeII}.
Under the hypotheses of Theorem~\ref{th:bilinear}, write
\begin{equation}
	S=\frac1{MN}\sum_{m\sim M}\sum_{n\sim N}\alpha_m\beta_n
	\mathbb E_{x\in G}\prod_{i=1}^s f_i(x+c_i mn).
\end{equation}
Relabelling the pairs $(c_i,f_i)$, we may suppose that
$\|f_s\|_{U^{s-1}(G)}=\min_i\|f_i\|_{U^{s-1}(G)}\leqslant X^{-c}$.

\subsection{Removing the weights and differencing}
As in the generalized von Neumann theorem, successive applications
of Cauchy's inequality eliminate $f_1,\ldots,f_{s-2}$.

Let $I=(N,2N]\cap\mathbb Z$ and
\begin{equation}\label{eq:bm}
	B_m(n)=\E_x\prod_{i=1}^s f_i(x+c_i mn). 
\end{equation}
By Cauchy's inequality,
\begin{equation*}
 |S|^2 \ll\frac1{M^2N}\sum_{n\in I} \left|\sum_{m\sim M}\alpha_m B_m(n)\right|^2\leqslant V_0,
\end{equation*}
where
\begin{equation}\label{eq:bil-V0}
	V_0=\frac1{M^2N}\sum_{m,m'\sim M}
	\left|\sum_{n\in I} B_m(n)\overline{B_{m'}(n)}\right|.
\end{equation}
Replacing $x$ by $x-c_1mn$ gives
\begin{equation*}
 B_m(n)=\E_x f_1(x)C_m(x,n),\qquad
 C_m(x,n)=\prod_{i>1} f_i(x+(c_i-c_1)mn).
\end{equation*}
Thus by Cauchy's inequality,
\begin{equation*}
 V_0^2\ll\frac1{M^2N^2}\sum_{m,m'\sim M}
 \E_{x,x'}\left|\sum_{n\in I}
 C_m(x,n)\overline{C_{m'}(x',n)}\right|^2 .
\end{equation*}
Opening the square and writing the two variables as $n+h_1,n$,
we have $h_1\in\mathcal H_N=[-2N,2N]\cap\mathbb Z$ and
$n\in I\cap(I-h_1)$. Put
\begin{equation*}
 B_{m,(h_1)}(n)=\E_x C_m(x,n+h_1)\overline{C_m(x,n)}
 =\E_x\prod_{i>1}\Delta_{(c_i-c_1)mh_1}f_i(x+(c_i-c_1)mn).
\end{equation*}
Applying the same identity to $m'$ and taking absolute values after
summing over $n$ gives $V_0^2\ll V_1$, where
\begin{equation}\label{eq:bil-V1}
	V_1=\frac1{M^2N^2}\sum_{h_1\in\mathcal H_N}\sum_{m,m'\sim M}
	\left|\sum_{n\in I\cap(I-h_1)}
	B_{m,(h_1)}(n)\overline{B_{m',(h_1)}(n)}\right|.
\end{equation}
For fixed $m,h_1$, translating $x$ by $c_1mn$ gives
\begin{equation}
	B_{m,(h_1)}(n)=\E_x\prod_{i>1}\widetilde f_i(x+c_i mn),\qquad
	\widetilde f_i=\Delta_{(c_i-c_1)mh_1}f_i\quad(i>1).
\end{equation}
For $s>3$ we repeat the argument with $\widetilde f_2$ in place of $f_1$.

For $1\leqslant j\leqslant s-2$ and
$\mathbf h=(h_1,\ldots,h_j)\in\mathcal H_N^j$ put
\begin{align*}
 I_{\mathbf h}&=\bigcap_{\omega\in\{0,1\}^j}(I-\omega\cdot\mathbf h),\\
 F_{i,m,\mathbf h}
 &=\Delta_{(c_i-c_1)mh_1}\cdots
   \Delta_{(c_i-c_j)mh_j}f_i\qquad(i>j),\\
 B_{m,\mathbf h}(n)&=\mathbb E_x\prod_{i>j}
     F_{i,m,\mathbf h}(x+(c_i-c_j)mn).
\end{align*}
Thus $I_{\mathbf h}$ is a possibly empty interval. Define
\begin{equation}\label{eq:bil-Vj}
 V_j=\frac1{M^2N^{j+1}}\sum_{\mathbf h}\sum_{m,m'\sim M}
 \left|\sum_{n\in I_{\mathbf h}}
     B_{m,\mathbf h}(n)\overline{B_{m',\mathbf h}(n)}\right|.
\end{equation}

For $1\leqslant j<s-2$, replacing $x$ by $x-(c_{j+1}-c_j)mn$
gives $B_{m,\mathbf h}(n)=\E_x F_{j+1,m,\mathbf h}(x)C_{m,\mathbf h}(x,n)$,
where $C_{m,\mathbf h}(x,n)=\prod_{i>j+1}F_{i,m,\mathbf h}(x+(c_i-c_{j+1})mn)$.
As $|\mathcal H_N|^j\ll_s N^j$, Cauchy's inequality in
$\mathbf h,m,m',x,x'$ gives
\begin{equation*}
 V_j^2\ll_s\frac1{M^2N^{j+2}}\sum_{\mathbf h}\sum_{m,m'\sim M}
 \E_{x,x'}\left|\sum_{n\in I_{\mathbf h}}
 C_{m,\mathbf h}(x,n)\overline{C_{m',\mathbf h}(x',n)}\right|^2.
\end{equation*}
Opening the square as before, $I_{\mathbf h}\cap(I_{\mathbf h}-h)=
I_{(\mathbf h,h)}$ and
\begin{equation*}
 \E_x C_{m,\mathbf h}(x,n+h)\overline{C_{m,\mathbf h}(x,n)}
 =\E_x\prod_{i>j+1}\Delta_{(c_i-c_{j+1})mh}F_{i,m,\mathbf h}(x+(c_i-c_{j+1})mn)
 = B_{m,(\mathbf h,h)}(n).
\end{equation*}
Applying the same identity to $m'$ and taking absolute values after
summing in $n$ yields $V_j^2\ll_s V_{j+1}$. Hence by \eqref{eq:bil-V0},
\begin{equation}\label{eq:bilinear-ext-cs}
 |S|^{2^{s-1}}\ll_s V_0^{2^{s-2}}\ll_s V_{s-2}.
\end{equation}

\subsection{Reduction to a Fourier energy estimate}\label{sec:bil-reduction}

Let $\mathbf h\in\mathcal H_N^{s-2}$ and $d=c_s-c_{s-1}$. Write
$F_{s-1}=F_{s-1,m,\mathbf h}$, $F_s=F_{s,m,\mathbf h}$.
By translation and Fourier inversion,
\begin{equation}\label{eq:bil-last-pair}
 B_{m,\mathbf h}(n)=\E_x F_{s-1}(x)F_s(x+dmn)
 =\sum_{\xi\in G}\widehat F_{s-1}(-\xi)\widehat F_s(\xi)e(dmn\xi/p).
\end{equation}
For fixed $\mathbf h$ put $b_m(\xi)=\widehat F_{s-1}(-\xi)\widehat F_s(\xi)$.
By Cauchy's inequality and Parseval's identity,
$\sum_\xi |b_m(\xi)|\leqslant\|F_{s-1}\|_2\|F_s\|_2\leqslant1$.
Substituting \eqref{eq:bil-last-pair} into \eqref{eq:bil-Vj} with
$j=s-2$, we use
\begin{equation*}
 \left|\sum_{n\in I_{\mathbf h}}e\left(\frac{d(m\xi-m'\xi')n}{p}\right)\right|
 \ll \min\left\{N,\left\|\frac{d(m\xi-m'\xi')}{p}\right\|^{-1}\right\},
\end{equation*}
where the minimum is $N$ at zero frequency. For $1\leqslant R\leqslant X^\varepsilon$,
the pairs with $\|d(m\xi-m'\xi')/p\|>R/N$ therefore contribute
$O_s(R^{-1})$. Hence
\begin{equation}\label{eq:bil-close}
 V_{s-2}\ll_s R^{-1}+\frac1{M^2N^{s-2}}\sum_{\mathbf h}\sum_{m'\sim M}\sum_{\xi'}
 |b_{m'}(\xi')|\sum_{m\sim M}\sum_{\substack{\xi\\\|dm\xi/p-dm'\xi'/p\|\leqslant R/N}}
 |b_m(\xi)|.
\end{equation}
For any $\alpha\in\mathbb R/\mathbb Z$, Cauchy's inequality gives
\begin{equation*}
 \frac1M\sum_{m\sim M}\sum_{\|dm\xi/p-\alpha\|\leqslant R/N}|b_m(\xi)|
 \ll\left(\frac1M\sum_{m\sim M}\sum_{\substack{\xi\\\|dm\xi/p-\alpha\|\leqslant R/N}}
 |\widehat F_s(\xi)|^2\right)^{1/2}.
\end{equation*}
For each $\mathbf h$, take $\alpha_{\mathbf h}\in\mathbb R/\mathbb Z$
maximizing the right hand side over $\alpha$ (there are finitely many
subsums). Put
$g(x)=f_s(dx)$ and $a_i=(c_s-c_i)/d$ for $1\leqslant i\leqslant s-2$.
Then
\begin{equation*}
 F_s(dx)=\Delta_{a_1mh_1}\cdots\Delta_{a_{s-2}mh_{s-2}} g(x),
 \qquad
 \widehat{F_s(d\,\cdot)}(d\xi)=\widehat F_s(\xi).
\end{equation*}
Applying the preceding bound with $\alpha=dm'\xi'/p$ in
\eqref{eq:bil-close}, we sum over $m',\xi'$ and use Cauchy's
inequality in $\mathbf h$. With $\zeta=d\xi$ we obtain
\begin{equation}\label{eq:bilinear-ext-end}
 V_{s-2}\ll_s R^{-1}+
 \left(\frac1{MN^{s-2}}\sum_{\mathbf h}\sum_{m\sim M}
 \sum_{\substack{\zeta\\\|m\zeta/p-\alpha_{\mathbf h}\|\leqslant R/N}}
 \left|\left(
  \Delta_{a_1mh_1}\cdots\Delta_{a_{s-2}mh_{s-2}} g
 \right)^{\!\wedge}(\zeta)\right|^2\right)^{1/2}.
\end{equation}
Since $c_1,\ldots,c_s$ are distinct, $d,a_i\ne0$ and
$\|g\|_{U^{s-1}}=\|f_s\|_{U^{s-1}}\leqslant X^{-c}$.
Up to a factor $\asymp_s1$, the quantity under the square root is
\eqref{eq:conc-window} with $j=s-2$, $B=R$ and
$b_{\mathbf h}=\alpha_{\mathbf h}$.

\subsection{Fourier energy of iterated differences}\label{sec:bilinear-proof}

\begin{lemma}\label{lem:multispread}
	Let $j\geqslant1$, $0<\gamma\leqslant1/2$ and $c>0$. Suppose
	\eqref{eq:bil-range} holds with $\varepsilon=\varepsilon_j(c,\gamma)$
	defined in \eqref{eq:bil-eps}. Let $a_1,\ldots,a_j$ be nonzero in $G$
	and $g$ be $1$-bounded with $\|g\|_{U^{j+1}(G)}\leqslant X^{-c}$.
	For $m\sim M$ and $\mathbf h\in\mathcal H_N^j$ put
	\begin{equation*}
		g_0=g,\qquad g_i=\Delta_{a_i mh_i}g_{i-1}\qquad(1\leqslant i\leqslant j).
	\end{equation*}
	Then for $1\leqslant B\leqslant X^{\varepsilon_j}$ and arbitrary
	$b_{\mathbf h}\in\mathbb R/\mathbb Z$ we have
	\begin{equation}\label{eq:one-spread}
		\E_{m\sim M,\mathbf h}
		\sum_{\|m\xi/p-b_{\mathbf h}\|\leqslant B/N}
		|\widehat g_j(\xi)|^2\ll X^{-\varepsilon_j}.
	\end{equation}
\end{lemma}

\begin{proof}
	We argue by induction on $j$. First we show that, uniformly in $\xi\in G$,
	\begin{equation}\label{eq:one-point}
		\E_{m\sim M,\mathbf h}|\widehat g_j(\xi)|^2\ll X^{-\varepsilon_{j-1}}.
	\end{equation}
	
	Let $j=1$. If $h_1\ne0$, each $y\in G$ determines
	$O(1+X/p)$ possible integer values for $mh_1$ in the congruence
	$a_1mh_1\equiv y\pmod p$, since $0<|mh_1|\leqslant4X$ and $a_1\ne0$.
	The divisor bound gives $O((1+X/p)X^{o(1)})$ pairs $(m,h_1)$.
	By  Parseval in $y$ and Cauchy's inequality,
	\begin{equation*}
		\E_y|\widehat{\Delta_y g}(\xi)|^2
		=\sum_\alpha|\widehat g(\alpha)|^2|\widehat g(\alpha-\xi)|^2
		\leqslant\|g\|_{U^2(G)}^4.
	\end{equation*}
	Separating $h_1=0$, we obtain
	\begin{equation*}
		\E_{m\sim M,h_1}|\widehat g_1(\xi)|^2
		\ll N^{-1}+\frac{(p+X)X^{o(1)}}{MN}\|g\|_{U^2(G)}^4
		\ll N^{-1}+X^{2\varepsilon_1-4c+o(1)}\ll X^{-\varepsilon_0}.
	\end{equation*}
	By \eqref{eq:eps-range}, $4c-2\varepsilon_1>3c\geqslant\varepsilon_0$
	and $N\geqslant X^{(1-\varepsilon_1)/2}>X^{1/4}$.
	
	For $j\geqslant2$, assume the lemma for $j-1$ and write
	$\mathbf h'=(h_1,\ldots,h_{j-1})$. Since the differences commute,
	\begin{align*}
		|\widehat g_j(\xi)|^2
		&=\E_y e(-\xi y/p)\E_x\Delta_y g_j(x)\\
		&=\E_y e(-\xi y/p)\E_x
		\Delta_{a_jmh_j}\Delta_y g_{j-1}(x)\\
		&=\E_y e(-\xi y/p)\sum_\alpha
		|\widehat{\Delta_y g_{j-1}}(\alpha)|^2 e(a_jmh_j\alpha/p).
	\end{align*}
	For $B'\geqslant1$, the geometric sum estimate and Parseval's identity give
	\begin{equation*}
		\left|\E_{h_j}e(a_jmh_j\alpha/p)\right|
		\ll 1_{\{\|ma_j\alpha/p\|\leqslant B'/N\}}+(B')^{-1},\qquad
		\sum_\alpha|\widehat{\Delta_y g_{j-1}}(\alpha)|^2
		=\|\Delta_y g_{j-1}\|_2^2\leqslant1.
	\end{equation*}
	Averaging first over $h_j$, on which $g_{j-1}$ does not depend, we obtain
	\begin{equation}\label{eq:ms-point-reduce}
		\E_{m,\mathbf h}|\widehat g_j(\xi)|^2
		\ll (B')^{-1}+
		\E_{y,m,\mathbf h'}
		\sum_{\|ma_j\alpha/p\|\leqslant B'/N}
		|\widehat{\Delta_y g_{j-1}}(\alpha)|^2.
	\end{equation}
	Take $B'=X^{\varepsilon_{j-1}}$. Since
	$\E_y\|\Delta_y g\|_{U^j}^{2^j}=\|g\|_{U^{j+1}}^{2^{j+1}}
	\leqslant X^{-2^{j+1}c}$,
	we have $\mathbb P_y(\|\Delta_y g\|_{U^j}>X^{-c})\leqslant X^{-2^jc}$.
	For the remaining $y$ we have
	$\|(\Delta_y g)(a_j\,\cdot)\|_{U^j}=\|\Delta_y g\|_{U^j}\leqslant X^{-c}$ and
	\begin{equation*}
		(\Delta_y g_{j-1})(a_j\,\cdot)
		=\Delta_{(a_1/a_j)mh_1}\cdots\Delta_{(a_{j-1}/a_j)mh_{j-1}}
		\big((\Delta_y g)(a_j\,\cdot)\big).
	\end{equation*}
	Since $\varepsilon_j\leqslant\varepsilon_{j-1}$, \eqref{eq:bil-range}
	holds with $\varepsilon_{j-1}$ in place of $\varepsilon_j$.
	Using $\widehat{(\Delta_y g_{j-1})(a_j\,\cdot)}(a_j\alpha)
	=\widehat{\Delta_y g_{j-1}}(\alpha)$, we apply the induction hypothesis
	to $(\Delta_y g)(a_j\,\cdot)$ with centre zero and coefficients $a_i/a_j$
	for $1\leqslant i<j$. By Parseval's identity for the exceptional $y$, we
	obtain from \eqref{eq:ms-point-reduce}
	\begin{equation*}
		\E_{m,\mathbf h}|\widehat g_j(\xi)|^2
		\ll (B')^{-1}+X^{-\varepsilon_{j-1}}+X^{-2^jc}
		\ll X^{-\varepsilon_{j-1}},
	\end{equation*}
	as $2^jc\geqslant3c\geqslant\varepsilon_{j-1}$. This proves
	\eqref{eq:one-point}.
	
	Put $P=P_j$, $\varepsilon=\varepsilon_j$, $\ell=2^j$ and
	$t=\binom{2^\ell}{2}$. For $\mathcal R_t$ as in
	Proposition~\ref{prop:concentration}, \eqref{eq:one-point} and
	\eqref{eq:conc-budget} give
	\begin{equation}\label{eq:bil-rational-upper}
		\E_{m\sim M,\mathbf h}\sum_{\xi\in\mathcal R_t}
		|\widehat g_j(\xi)|^2
		\ll |\mathcal R_t|X^{-\varepsilon_{j-1}}
		\ll X^{-(2P+3)\varepsilon}.
	\end{equation}
	
	Fix $\mathbf h$ such that
	\begin{equation}\label{eq:bil-heavy}
		\E_{m\sim M}\sum_{\|m\xi/p-b_{\mathbf h}\|\leqslant B/N}
		|\widehat g_j(\xi)|^2\geqslant X^{-\varepsilon}.
	\end{equation}
	For $m\sim M$ take $V_m$ as in \eqref{eq:conc-projection} with
	$F_m=g_j$, $b=b_{\mathbf h}$ and $w=2B/N<1/2$. Put $V_m=0$ otherwise.
	By \eqref{eq:conc-triangle}, $|V_m|\leqslant1$ and \eqref{eq:one-support}
	holds. Since $W\asymp M$,
	\begin{equation*}
		\frac1W\sum_{m\sim M}\E_x V_m(x)\overline{g_j(x)}
		\geqslant\frac1{2W}\sum_{m\sim M}
		\sum_{\|m\xi/p-b_{\mathbf h}\|\leqslant B/N}
		|\widehat g_j(\xi)|^2\gg X^{-\varepsilon}.
	\end{equation*}
	By \eqref{eq:conc-vertices} this gives \eqref{eq:conc-correlation}
	with $\ell=2^j$. Hence by Proposition~\ref{prop:concentration},
	\begin{equation*}
		X^{-2P\varepsilon}
		\ll\E_{m\in H}\sum_{\xi\in\mathcal R_t}|\widehat V_m(\xi)|^2
		\leqslant\E_{m\sim M}\sum_{\xi\in\mathcal R_t}|\widehat g_j(\xi)|^2.
	\end{equation*}
	By \eqref{eq:bil-rational-upper}, the proportion of $\mathbf h$
	satisfying \eqref{eq:bil-heavy} is $\ll X^{2P\varepsilon}X^{-(2P+3)\varepsilon}
	=X^{-3\varepsilon}$. For these $\mathbf h$ the sum averaged over $m$
	is at most one by Parseval, so the left hand side of \eqref{eq:one-spread}
	is at most $X^{-\varepsilon}+O(X^{-3\varepsilon})$.
\end{proof}

\begin{proof}[Completion of the proof of \eqref{eq:bilinear-ext}]
	Take $j=s-2$, $\varepsilon=\varepsilon_j(c,\gamma)$ and
	$R=X^\varepsilon$. By \eqref{eq:bilinear-ext-cs},
	\eqref{eq:bilinear-ext-end} and Lemma~\ref{lem:multispread},
	\begin{equation*}
		|S|^{2^{s-1}}\ll_s V_j\ll_{s,c,\gamma}
		X^{-\varepsilon}+(X^{-\varepsilon})^{1/2}
		\ll X^{-\varepsilon/2}.
	\end{equation*}
	This proves \eqref{eq:bilinear-ext}.
\end{proof}

\begin{proof}[Optimality of the order in Theorem~\ref{th:bilinear}]
	Put $d=s-2$ and take $p>s$. Comparing coefficients of $z^{s-1}$
	in Lagrange's formula
	\begin{equation*}
		z^r=\sum_{i=1}^s c_i^r\prod_{j\ne i}\frac{z-c_j}{c_i-c_j}
		\qquad(0\leqslant r\leqslant d)
	\end{equation*}
	gives $\sum_i\lambda_i c_i^r=0$ with
	$\lambda_i=\prod_{j\ne i}(c_i-c_j)^{-1}\ne0$.
	Hence, with $f_i(x)=e(\lambda_i x^d/p)$,
	\begin{equation*}
		\sum_{i=1}^s\lambda_i(x+c_i t)^d=0,\qquad
		\prod_{i=1}^s f_i(x+c_i t)=1
		\qquad (x,t\in G).
	\end{equation*}
	
	The $d$th additive difference of $x^d$ is $d!h_1\cdots h_d$.
	Averaging first in $h_d$ and using $d!\lambda_s\ne0$, we obtain
	\begin{equation*}
		\|f_s\|_{U^d(G)}^{2^d}
		=\mathbb E_{h_1,\ldots,h_d\in G}
		e\left(\frac{(-1)^d d!\lambda_s h_1\cdots h_d}{p}\right)
		=1-(1-1/p)^{d-1}\ll_s p^{-1}.
	\end{equation*}
	For $d=1$ the empty product is one and the average vanishes.
	Let $p$ tend to infinity through the primes and take
	$M=N=\lfloor\sqrt{p/(200(s+1))}\rfloor$, $X=M^2$. Then \eqref{eq:bil-range}
	holds for every fixed admissible $\gamma$ and every fixed
	$\varepsilon>0$ once $p$ is large. For any fixed $0<c<2^{-d}$
	we have $\|f_s\|_{U^d(G)}\leqslant X^{-c}$, yet $S=1$ for
	$\alpha_m=\beta_n=1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:typeII}]
	Choose a prime $400(s+1)X<p\ll_s X$ and extend $F$ by zero to $G$.
	By the divisor bound, $\|F\|_\infty\leqslant J\max_{j,m,n}
	|\alpha_{j,m}\beta_{j,n}|\max_{1\leqslant t\leqslant4X}\tau(t)\leqslant X^{o(1)}$. By
	Subsection~\ref{sec:notation}, $\|F\|_{U^r(G)}\asymp_s\|F\|_{U^r[4X]}$
	for $2\leqslant r\leqslant s$.
	Put $\lambda=\min\{c,\gamma\}$. Assuming $A_X(F)\ll X^{-c}$, we prove by
	induction on $r$ that $\|F\|_{U^r(G)}\ll_{s,c,\gamma} X^{-\eta_r\lambda+o(1)}$.
	
	Since $\|\widehat F\|_\infty\leqslant (X/p)A_X(F)$, Parseval gives
	\begin{equation*}
		\|F\|_{U^2(G)}^4=\sum_{\xi\in G}|\widehat F(\xi)|^4
		\leqslant\|\widehat F\|_\infty^2\|F\|_2^2
		\ll X^{-2c+o(1)}.
	\end{equation*}
	Thus $\eta_2=1/2$ suffices. For $3\leqslant r\leqslant s$, the
	induction hypothesis gives $\|F\|_{U^{r-1}(G)}\leqslant X^{-a}$ for large $X$,
	where $a=\eta_{r-1}\lambda/2\leqslant\gamma$. By the definition
	\eqref{eq:mixed-cube} and Lemma~\ref{lem:typeII-cube} of
	Subsection~\ref{sec:faces}, applied at order $r$ with $A=g=F$
	and $I_j=[4X]$ for each $j$, we get
	\begin{equation*}
		\|F\|_{U^r(G)}^{2^r}=|\mathcal U_r(F;F)|
		\ll X^{-2^{-r}\varepsilon_{r-2}(a,\gamma)+o(1)}.
	\end{equation*}
	Here $p\asymp_s X$ is admissible since $\varepsilon_{r-2}(a,\gamma)>0$
	is fixed. By Corollary~\ref{cor:bilcrude},
	$2^{-r}\varepsilon_{r-2}(a,\gamma)\geqslant 2^{-2^{2^{r+3}}}a$.
	Taking $2^r$-th roots completes the induction with
	$\eta_r=2^{-r-1}2^{-2^{2^{r+3}}}\eta_{r-1}$. This proves
	\eqref{eq:typeII-rise}.
	
	Conversely, for any $F$ supported on $[4X]$ and
	$\theta\in\mathbb R/\mathbb Z$, extend $F_\theta(t)=F(t)e(\theta t)$
	from $[4X]$ by zero to $G$. Each cube in $[4X]$ contributing to
	$\|F_\theta\|_{U^2(G)}$ lifts to an integer parallelogram, on which
	the phases cancel. Hence
	\begin{equation*}
		\left|\mathbb E_{t\in G}F_\theta(t)\right|
		\leqslant\|F_\theta\|_{U^2(G)}=\|F\|_{U^2(G)}\leqslant \|F\|_{U^s(G)}.
	\end{equation*}
	Taking the supremum and multiplying by $p/X$ gives
	\begin{equation*}
		A_X(F)\leqslant(p/X)\|F\|_{U^2(G)}
		\ll_s\|F\|_{U^2[4X]}\ll_s\|F\|_{U^s[4X]}.
	\end{equation*}
\end{proof}

\section{Higher Gowers uniformity of the primes}\label{sec:rise}

Let $s\geqslant2$, $D=2^s$, $V=\{0,1\}^s$ and $G=\mathbb Z/p\mathbb Z$, where
$p$ is a prime satisfying $100(s+1)X<p\ll_s X$.

\subsection{Gowers norms of twisted Ramanujan tails}\label{sec:az-cutoff}

Let $0<u<v\leqslant v_s$ and put $R=X^v$, $T=X^{4v}$.
For a primitive character $\chi$ of conductor $q$ and a finite set
$\mathcal R$ of positive integers put
\begin{equation*}
	B_{\chi,\mathcal R}(n)=\frac q{\varphi(q)}\chi(n)
	\sum_{r\in \mathcal R}\frac{\mu(r)c_r(n)}{\varphi(r)}.
\end{equation*}
Thus $B_{\chi,\mathcal R}=F_{\chi,R}$ if
$\mathcal R=\{r\leqslant R/q:(r,q)=1\}$. By \eqref{eq:first-model},
\begin{align*}
	(\FourierWeight{v}-\FourierWeight{u})(n)
	&=1_{I_X}(n)\big(M_R(n)-M_{X^u}(n)\big)\\
	&\quad-1_{I_X}(n)\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}
	n^{\rho-1}B_{\chi,\mathcal R_\rho}(n),
\end{align*}
where
\begin{equation*}
	\mathcal R_\rho=\{r\leqslant R/q:(r,q)=1,\quad
	qr>X^u\ \text{or}\ |\Im\rho|>X^{4u}\}.
\end{equation*}
The pole term corresponds to $\chi=1$, $q=1$ and $\rho=1$.

\begin{proposition}\label{lem:single-zero}
 Let $\chi$ be primitive of conductor $q\leqslant R$ and let
 $\rho=1-\sigma_\rho+i\tau$, where $0\leqslant\sigma_\rho\leqslant3/20$
 and $|\tau|\leqslant T$. Let $\mathcal R$ be any set of integers
 in $[Y,R/q]$ coprime to $q$, with $Y\geqslant1$. Put
 \begin{equation*}
 	H_J(n)=1_J(n)n^{\rho-1}B_{\chi,\mathcal R}(n).
 \end{equation*}
 If $J$ is an interval contained in $I_X\cap[Y_0,2Y_0]$,
 $X^{9/10}\leqslant Y_0\leqslant X$, then for $0<\varepsilon<1$ we have
 \begin{equation}\label{eq:source}
  \|H_J\|_{U^s(G)}^D\ll_{s,\varepsilon}
  W_J^D Y^{-s}\big(q(1+|\tau|)\big)^{-1+\varepsilon},
  \qquad W_J=Y_0^{-\sigma_\rho}(Y_0/X)^{(s+1)/D}.
 \end{equation}
 For $J=I_X$ the same estimate holds with $W_J$ replaced by
 $X^{-0.9\sigma_\rho}$. If $\sigma_\rho\leqslant1/(9D)$, we may
 replace it by $X^{-\sigma_\rho}$.
\end{proposition}

Write
\begin{equation*}
	H_J(n)=\frac q{\varphi(q)}\chi(n)\cdot 1_J(n)n^{\rho-1}\cdot F(n),
	\qquad F(n)=\sum_{r\in\mathcal R}\frac{\mu(r)c_r(n)}{\varphi(r)}.
\end{equation*}
For $\chi$ we have the following immediate consequence of
Proposition~\ref{prop:char} in Appendix~\ref{app:characters}.

\begin{lemma}\label{lem:char-upper}
	If $\chi$ is primitive of conductor $q$, then for $s\geqslant2$,
	\begin{equation*}
		\|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
		\ll_{s,\varepsilon}q^{-1+\varepsilon}\qquad(\varepsilon>0).
	\end{equation*}
\end{lemma}

\begin{lemma}\label{lem:ram-power}
	Let $\rho$, $J\subseteq I_X\cap[Y_0,2Y_0]$ and $W_J$ be as in
	Proposition~\ref{lem:single-zero}. For $0<\varepsilon<1$ we have
	\begin{equation*}
		\|1_J(n)n^{\rho-1}\|_{U^s(G)}^D
		\ll_{s,\varepsilon}W_J^D(1+|\tau|)^{-1+\varepsilon}.
	\end{equation*}
\end{lemma}

\begin{proof}
	We sum over integer cubes $t+\nu\cdot h\in J$ for $\nu\in V$,
	as in Subsection~\ref{sec:notation}. The trivial estimate suffices
	for $|\tau|\leqslant1$. Suppose that $|\tau|>1$. The cubes with
	some $h_i=0$ contribute $O_s(W_J^D/Y_0)$, which is admissible
	since $|\tau|\leqslant T<Y_0$.

	Fix $h$ with $\prod_i h_i\ne0$. The admissible $t$ form an interval.
	The phase in the sum over $t$ is
	\begin{equation*}
		\phi(t)=\frac{\tau}{2\pi}
		\sum_{\nu\in V}(-1)^{|\nu|}\log(t+\nu\cdot h).
	\end{equation*}
	Applying the fundamental theorem of calculus in each direction gives
	\begin{equation*}
		\phi'(t)=\frac{\tau s!}{2\pi}\bigg(\prod_{i=1}^s h_i\bigg)
		\int_{[0,1]^s}\frac{dy}{(t+y\cdot h)^{s+1}}.
	\end{equation*}
	As $t+y\cdot h$ lies between the least and greatest vertices,
	$\phi'$ is monotone and
	\begin{equation*}
		|\phi'(t)|\asymp_s\frac{|\tau|\prod_i|h_i|}{Y_0^{s+1}}
		\ll_s T/Y_0<1/2.
	\end{equation*}
	Since $\prod_{\nu\in V}(t+\nu\cdot h)^{-\sigma_\rho}$ is monotone,
	the first derivative test and partial summation give
	\begin{equation*}
		\left|\sum_{\substack{t:\ t+\nu\cdot h\in J\\ \text{for all }\nu\in V}}
		e(\phi(t))\prod_{\nu\in V}(t+\nu\cdot h)^{-\sigma_\rho}\right|
		\ll_s Y_0^{1-D\sigma_\rho}
		\min\left\{1,\frac{Y_0^s}{|\tau|\prod_i|h_i|}\right\}.
	\end{equation*}
	By $\min(1,z)\leqslant z^{1-\varepsilon}$ for $z>0$ and
	$|h_i|\leqslant Y_0$, we obtain
	\begin{align*}
		\|1_J(n)n^{\rho-1}\|_{U^s(G)}^D
		&\ll_s\frac{W_J^D}{Y_0}
		+\frac{Y_0^{1-D\sigma_\rho}}{p^{s+1}}
		\left(\frac{Y_0^s}{|\tau|}\right)^{1-\varepsilon}
		\left(\sum_{1\leqslant m\leqslant Y_0}m^{-1+\varepsilon}\right)^s\\
		&\ll_{s,\varepsilon} W_J^D |\tau|^{-1+\varepsilon}.\qedhere
	\end{align*}
\end{proof}

We now turn to $F$. For $\nu\in V$ put $L_\nu(t,h)=t+\nu\cdot h$.
For each prime $\ell$ we define
\begin{equation*}
	\lambda_\ell(n)=\frac{\ell}{\ell-1}1_{\ell\nmid n},\qquad
	g_\ell(n)=\lambda_\ell(n)-1=-\frac{c_\ell(n)}{\ell-1}.
\end{equation*}
We leave the averaging group implicit and use fixed integer representatives
for the vertices. Since $F$ is real-valued,
\begin{align*}
	\|F\|_{U^s}^D
	&=\E_{t,h}\prod_{\nu\in V} F(L_\nu(t,h))\\
	&=\E_{t,h}\prod_{\nu\in V}\sum_{q_\nu\in\mathcal R}
	\frac{\mu(q_\nu)c_{q_\nu}(L_\nu(t,h))}{\varphi(q_\nu)}.
\end{align*}
For square-free $q_\nu$, we have
\begin{equation*}
	\frac{\mu(q_\nu)c_{q_\nu}(n)}{\varphi(q_\nu)}=\prod_{\ell\mid q_\nu}g_\ell(n).
\end{equation*}
For each prime $\ell$ put
\begin{equation*}
	S_\ell=\{\omega\in V:\ell\mid q_\omega\}.
\end{equation*}
Hence
\begin{equation}\label{eq:Fus}
	\|F\|_{U^s}^D
	=\sum_{\substack{q_\nu\in\mathcal R\ (\nu\in V)\\
		q_\nu\ \mathrm{squarefree}}}
	\E_{t,h}\prod_{\ell\mid\prod_\nu q_\nu}
	\prod_{\omega\in S_\ell}g_\ell(L_\omega(t,h)).
\end{equation}

For each prime $\ell$ and $S\subseteq V$ put
\begin{equation}\label{eq:beta}
	a_\ell(S)=\mathbb E_{t,h\bmod\ell}\prod_{\nu\in S}g_\ell(L_\nu(t,h)), \quad
	\beta_\ell(S)=\E_{t,h\bmod\ell}\prod_{\nu\in S}
	\lambda_\ell(L_\nu(t,h)).
\end{equation}
In particular, $a_\ell(\varnothing)=1$. Write
\begin{equation*}
	r_\ell(S)=\rank_{\F_\ell}\{(1,\nu):\nu\in S\}.
\end{equation*}

\begin{lemma}\label{lem:local}
	If $\varnothing\ne S\subseteq V$ and $a_\ell(S)\ne0$, then
	$j=r_\ell(S)-1$ satisfies $2\leqslant j\leqslant s$,
	$4\leqslant |S|\leqslant2^j$ and $|a_\ell(S)|\ll_s\ell^{-1-j}$.
	For $S\subsetneq V$ with these properties, $j>s|S|/D$.
	Moreover, for every $S\subseteq V$,
	\begin{equation}\label{eq:full}
		a_\ell(V)=\ell^{-s-1}(1+O_s(\ell^{-1})),\qquad
		\beta_\ell(S)=1+O_s(\ell^{-3}).
	\end{equation}
\end{lemma}

\begin{proof}
	Expanding the Ramanujan sums and using orthogonality gives
	\begin{equation}\label{eq:fourier}
		a_\ell(S)=\frac{(-1)^{|S|}}{(\ell-1)^{|S|}}
		\#\left\{(t_\nu)\in(\F_\ell^\times)^S:
		\sum_{\nu\in S}t_\nu(1,\nu)=0\right\}.
	\end{equation}
	For $S\ne\varnothing$ with $a_\ell(S)\ne0$ put $j=r_\ell(S)-1$. By
	\eqref{eq:fourier} we have $|S|\geqslant j+2$ and
	\begin{equation*}
		|a_\ell(S)|\leqslant
		\frac{\ell^{|S|-j-1}}{(\ell-1)^{|S|}}\ll_s\ell^{-1-j}.
	\end{equation*}
	The affine span of $S$ has dimension $j$. Projection onto some
	$j$ coordinates is injective on this span. Hence
	$j+2\leqslant|S|\leqslant2^j$, which gives $j\geqslant2$.
	If $S\subsetneq V$, then $4\leqslant |S|<D$, whence
	\begin{equation*}
		\frac j{|S|}\geqslant\frac{\log_2|S|}{|S|}
		>\frac{\log_2 D}{D}=\frac sD.
	\end{equation*}

	For each $\nu\in V$, $|V\setminus\{\nu\}|=D-1>2^{s-1}$.
	By the same projection argument $r_\ell(V\setminus\{\nu\})=s+1$.
	Thus the kernel in \eqref{eq:fourier} for $S=V$ has dimension
	$D-s-1$, and imposing $t_\nu=0$ reduces its dimension by one.
	It follows that
	\begin{align*}
		a_\ell(V)&=\frac{\ell^{D-s-1}+O_s(\ell^{D-s-2})}{(\ell-1)^D}
		=\ell^{-s-1}(1+O_s(\ell^{-1})),\\
		\beta_\ell(S)&=\sum_{A\subseteq S}a_\ell(A)=1+O_s(\ell^{-3}).
		\qedhere
	\end{align*}
\end{proof}

\begin{lemma}\label{lem:ram-periodic}
	Let $Y\geqslant1$ and let $\mathcal R$ be a finite set of integers $r\geqslant Y$.
	On any cyclic group whose order is divisible by every $r\in\mathcal R$ we have
	\begin{equation*}
		\left\|\sum_{r\in\mathcal R}\frac{\mu(r)c_r}{\varphi(r)}
		\right\|_{U^s}^D\ll_s Y^{-s}.
	\end{equation*}
\end{lemma}

\begin{proof}
	Let $P$ be any positive common multiple of the integers in $\mathcal R$.
	For each tuple $(q_\nu)_{\nu\in V}$ in \eqref{eq:Fus}, every prime
	dividing $\prod_\nu q_\nu$ divides $P$. Hence by the Chinese remainder theorem,
	\begin{equation*}
		\E_{t,h\bmod P}\prod_{\ell\mid\prod_\nu q_\nu}
		\prod_{\omega\in S_\ell}g_\ell(L_\omega(t,h))
		=\prod_{\ell\mid\prod_\nu q_\nu}a_\ell(S_\ell).
	\end{equation*}
	Thus by \eqref{eq:Fus},
	\begin{equation*}
		\|F\|_{U^s(\mathbb Z/P\mathbb Z)}^D
		=\sum_{\substack{q_\nu\in\mathcal R\ (\nu\in V)\\
				q_\nu\ \mathrm{squarefree}}}
		\prod_{\ell\mid\prod_\nu q_\nu}a_\ell(S_\ell).
	\end{equation*}
	Write $m=\gcd_{\nu\in V}q_\nu$ and $q_\nu=md_\nu$.
	Then $S_\ell=V$ precisely when $\ell\mid m$. By \eqref{eq:full},
	\begin{equation*}
		\prod_{\ell\mid m}|a_\ell(V)|
		\leqslant m^{-s-1}\prod_{\ell\mid m}(1+C_s/\ell)
	\end{equation*}
	for some $C_s>0$. Expanding the product gives
	\begin{equation*}
		\sum_{m\leqslant z}\prod_{\ell\mid m}(1+C_s/\ell)
		\leqslant z\prod_\ell(1+C_s/\ell^2)\ll_s z.
	\end{equation*}
	For fixed $d_\nu$ we have $m\geqslant Y/\min_\nu d_\nu$.
	Hence by dyadic summation,
	\begin{equation*}
		\sum_{\substack{m\geqslant Y/\min_\nu d_\nu\\m\ \mathrm{squarefree}}}
		\prod_{\ell\mid m}|a_\ell(V)|
		\ll_s Y^{-s}(\min_\nu d_\nu)^s
		\leqslant Y^{-s}\prod_\nu d_\nu^{s/D}.
	\end{equation*}

	Since $\gcd_\nu d_\nu=1$, each prime dividing $\prod_\nu d_\nu$
	occurs on a nonempty proper subset of $V$. Taking absolute values
	and summing over all squarefree $d_\nu$ with $\gcd_\nu d_\nu=1$,
	we obtain
	\begin{equation*}
		\left\|\sum_{r\in\mathcal R}\frac{\mu(r)c_r}{\varphi(r)}
		\right\|_{U^s(\mathbb Z/P\mathbb Z)}^D
		\ll_s Y^{-s}\prod_\ell
		\left(1+\sum_{\varnothing\ne S\subsetneq V}
		\ell^{s|S|/D}|a_\ell(S)|\right).
	\end{equation*}
	If $a_\ell(S)\ne0$, Lemma~\ref{lem:local} gives
	$r_\ell(S)-1>s|S|/D$. As $r_\ell(S)$ is an integer, the difference
	is at least $1/D$. Thus each factor is $1+O_s(\ell^{-1-1/D})$,
	which proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lem:single-zero}]
	We may assume that $\mathcal R\ne\varnothing$. Put
	$P=\operatorname{lcm}_{r\in\mathcal R}r$, $A(n)=1_J(n)n^{\rho-1}$
	and $B=B_{\chi,\mathcal R}$.
	Since $(q,P)=1$, the Chinese remainder theorem gives
	\begin{align*}
		\|B\|_{U^s(\mathbb Z/qP\mathbb Z)}^D
		&=
		\left(\frac q{\varphi(q)}\right)^D
		\|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
		\left\|\sum_{r\in\mathcal R}\frac{\mu(r)c_r}{\varphi(r)}
		\right\|_{U^s(\mathbb Z/P\mathbb Z)}^D\\
		&\ll_{s,\varepsilon}q^{-1+\varepsilon}Y^{-s}.
	\end{align*}
	Here we used Lemma~\ref{lem:char-upper} with $\varepsilon/2$,
	the bound $(q/\varphi(q))^D\ll_{s,\varepsilon}q^{\varepsilon/2}$
	and Lemma~\ref{lem:ram-periodic}.

	We claim that
	\begin{equation}\label{eq:single-factor}
		\|H_J\|_{U^s(G)}^D
		=\|A\|_{U^s(G)}^D\|B\|_{U^s(\mathbb Z/qP\mathbb Z)}^D
		+O_s\left(W_J^D\frac{R^{2D}T}{Y_0}\right).
	\end{equation}
	Indeed, lift the cubes in $J$ to integer cubes and expand $B$ at
	each vertex by \eqref{eq:induced-gauss}. For fixed $r$ the frequencies
	have denominator $qr$ and the sum of the absolute values of their
	coefficients is at most $\sqrt q$. Thus the Fourier mass of $B$ is
	at most $\sqrt q\,|\mathcal R|\leqslant R$.

	Let $\alpha_\nu$ be the frequency at the vertex $t+\nu\cdot h$.
	The terms for which
	\begin{equation*}
		\sum_{\nu\in V}(-1)^{|\nu|}\alpha_\nu(1,\nu)=0
		\quad\text{in }(\mathbb Q/\mathbb Z)^{s+1}
	\end{equation*}
	contribute $\|A\|_{U^s(G)}^D$ times the sum of their Fourier
	coefficients. By orthogonality modulo $qP$ this sum is precisely
	$\|B\|_{U^s(\mathbb Z/qP\mathbb Z)}^D$.

	For any other tuple, some coordinate of the frequency sum has
	distance at least $R^{-D}$ from the integers, since the product
	of the $D$ denominators is at most $R^D$.
	Fix the other $s$ variables in $O_s(Y_0^s)$ ways. The remaining
	variable runs over an interval of length at most $Y_0$. On this
	interval the product of the powers and their conjugates has modulus
	at most $Y_0^{-D\sigma_\rho}$ and logarithmic derivative $O_s(T/Y_0)$.
	The geometric sum estimate and partial summation therefore give
	$O_s(R^D T Y_0^{-D\sigma_\rho})$ for the inner sum.
	Summing over the frequencies, we obtain a total error
	\begin{equation*}
		\ll_s \frac{Y_0^s}{p^{s+1}}R^D\cdot R^D T Y_0^{-D\sigma_\rho}
		\ll_s W_J^D\frac{R^{2D}T}{Y_0}.
	\end{equation*}

	Since $qY\leqslant R$, \eqref{eq:cutoff-error} gives
	$R^{2D}T/Y_0\leqslant X^{-1/4}$ and $Y^s q(1+|\tau|)\leqslant2X^{1/4}$.
	Thus by \eqref{eq:single-factor} and Lemma~\ref{lem:ram-power},
	\begin{align*}
		\|H_J\|_{U^s(G)}^D
		&\ll_{s,\varepsilon} W_J^D\big(Y^{-s}q^{-1+\varepsilon}
		(1+|\tau|)^{-1+\varepsilon}+X^{-1/4}\big)\\
		&\ll_{s,\varepsilon}W_J^D Y^{-s}\big(q(1+|\tau|)\big)^{-1+\varepsilon}.
	\end{align*}

	Finally, partition $I_X$ into dyadic intervals and apply the triangle
	inequality. Since
	\begin{equation*}
		W_J\leqslant X^{-0.9\sigma_\rho}(Y_0/X)^{(s+1)/D},
	\end{equation*}
	the sum of the $W_J$ is $O_s(X^{-0.9\sigma_\rho})$.
	For $\sigma_\rho\leqslant1/(9D)$, we have
	\begin{equation*}
		W_J=X^{-\sigma_\rho}(Y_0/X)^{(s+1)/D-\sigma_\rho},
		\qquad \frac{s+1}{D}-\sigma_\rho\geqslant\frac{s}{D}.
	\end{equation*}
	Hence in this case the sum is $O_s(X^{-\sigma_\rho})$.
\end{proof}

\begin{corollary}\label{prop:az-cutoff}
	For fixed $0<u<v\leqslant v_s$ we have
	\begin{equation}\label{eq:az-cutoff}
		\|\FourierWeight{v}-\FourierWeight{u}\|_{U^s(G)}
		\ll_{s,u,v} X^{-u/D+o(1)}.
	\end{equation}
	Consequently, if
	$\|\Lambda_0-\FourierWeight{v_s}\|_{U^s(G)}\ll X^{-b_s+o(1)}$,
	then for every fixed $0<v\leqslant v_s$,
	\begin{equation*}
		\|\Lambda_0-\FourierWeight{v}\|_{U^s(G)}
		\ll_{s,v} X^{-\min\{b_s,v/D\}+o(1)}.
	\end{equation*}
\end{corollary}

\begin{proof}
	Fix $(\chi,\rho)$ and write $\tau=\Im\rho$. If $|\tau|>X^{4u}$,
	we take $Y=1$ in Proposition~\ref{lem:single-zero}. Otherwise the terms with
	$qr\leqslant X^u$ cancel, so we take $Y=\max\{1,X^u/q\}$. In the
	first case $1+|\tau|>X^{4u}$, and in the second
	$Y^s q\geqslant Yq\geqslant X^u$. Thus in either case
	\begin{equation*}
		Y^{-s}\big(q(1+|\tau|)\big)^{-1+\varepsilon}
		\leqslant\big(Y^sq(1+|\tau|)\big)^{-1+\varepsilon}
		\leqslant X^{-(1-\varepsilon)u}.
	\end{equation*}
	Taking $D$-th roots in \eqref{eq:source} and summing over the pole
	and the zeros, we obtain
	\begin{align*}
		\|\FourierWeight{v}-\FourierWeight{u}\|_{U^s(G)}
		&\ll_{s,\varepsilon}X^{-(1-\varepsilon)u/D}
		\left(1+\sum_{q\leqslant R}\sumstar_{\chi\bmod q}
		\sum_{\rho\in\mathcal Z_\chi} X^{-0.9\sigma_\rho}\right)\\
		&\ll_{s,\varepsilon}X^{-(1-\varepsilon)u/D}
	\end{align*}
	by \eqref{eq:zero-mass} with lower limit zero. Since $\varepsilon>0$
	is arbitrary, this proves \eqref{eq:az-cutoff}. The last assertion
	follows by comparing the cutoffs $X^v$ and $X^{v_s}$ and applying
	the triangle inequality.
\end{proof}

\subsection{Mixed cube estimates for Fourier, Type I and Type II weights}\label{sec:faces}

Let $g$ be any function on $G$ and put $Z_i=\|g\|_{U^i(G)}$.
For $\mathbf h\in G^r$, write
$\Delta_{\mathbf h}=\Delta_{h_1}\cdots\Delta_{h_r}$, where
$\Delta_y g(x)=g(x+y)\overline{g(x)}$. By the definition
of the Gowers norm, for $1\leqslant r<k$ we have
\begin{equation}\label{eq:gowers}
 Z_k^{2^k}
 =\E_{\mathbf h\in G^r}\|\Delta_{\mathbf h}g\|_{U^{k-r}}^{2^{k-r}}.
\end{equation}

For $s\geqslant2$ and $g=\sum_j A_j$ on $G$, expanding only the factor at the origin
in the $s$-cube gives $\|g\|_{U^s(G)}^{2^s}=\sum_j\mathcal U_s(A_j;g)$,
where
\begin{equation}\label{eq:mixed-cube}
	\mathcal U_s(A;g)=
	\mathbb E_{t\in G,\,\mathbf h\in G^s} A(t)
	\prod_{0\ne\omega\in\{0,1\}^s}
	\mathcal C^{|\omega|}g(t+\omega\cdot\mathbf h).
\end{equation}
In particular $\mathcal U_s(g;g)=\|g\|_{U^s(G)}^{2^s}$.

\begin{lemma}\label{lem:envelope}
Let $A:G\to\mathbb C$. Suppose $s\geqslant3$ and
$|\widehat{\Delta_{\mathbf h}A}(\xi)|\leqslant a(\xi)$ for every
$\mathbf h\in G^{s-2}$ and every $\xi$, where $\sum_\xi a(\xi)^2\leqslant M$.
Then
\begin{equation}\label{eq:envelope}
 |\mathcal U_s(A;g)|\leqslant
   M^{2/D}Z_{s-1}Z_s^{D-2}.
\end{equation}
\end{lemma}

\begin{proof}
We proceed by induction on $s$. Splitting the cube into two opposite
faces and applying Cauchy's inequality in their common increments,
we obtain
\begin{align}
 |\mathcal U_s(A;g)|^2
 &\leqslant Z_s^D\,\E_{\mathbf h\in G^{s-1}}
 \left|\E_x A(x)\!
   \prod_{0\ne\omega\in\{0,1\}^{s-1}}
   \mathcal C^{|\omega|}g(x+\omega\cdot\mathbf h)\right|^2
 \notag\\
 &\leqslant Z_s^D\,\E_y
       |\mathcal U_{s-1}(\Delta_y A;\Delta_y g)|.
 \label{eq:face-step}
\end{align}
Here we have written the two variables in the square as $x+y$ and $x$.

Suppose first that $s=3$. By Fourier inversion and the hypothesis on $A$,
\begin{align*}
 \E_y|\mathcal U_2(\Delta_y A;\Delta_y g)|
 &\leqslant\E_y\sum_\xi a(\xi)|\widehat{\Delta_y g}(\xi)|^3\\
 &\leqslant
 \left(\sum_\xi a(\xi)^2\E_y|\widehat{\Delta_y g}(\xi)|^2\right)^{1/2}
 \left(\E_y\|\Delta_y g\|_{U^2}^4\right)^{1/2}.
\end{align*}
For each fixed $\xi$, Parseval's identity in $y$ gives
\begin{equation*}
 \E_y|\widehat{\Delta_y g}(\xi)|^2
 =\sum_\lambda|\widehat g(\lambda)|^2|\widehat g(\lambda-\xi)|^2
 \leqslant Z_2^4.
\end{equation*}
Since $\E_y\|\Delta_y g\|_{U^2}^4=Z_3^8$, by \eqref{eq:face-step}
we have
\begin{equation*}
 |\mathcal U_3(A;g)|^2\leqslant Z_3^8 M^{1/2}Z_2^2Z_3^4,
 \qquad |\mathcal U_3(A;g)|\leqslant M^{1/4}Z_2Z_3^6.
\end{equation*}

Now suppose that $s\geqslant4$ and that the result holds for $s-1$.
For every $y\in G$ we have
\begin{equation*}
 |\widehat{\Delta_{\mathbf h}\Delta_y A}(\xi)|\leqslant a(\xi)
 \qquad(\mathbf h\in G^{s-3},\ \xi\in G).
\end{equation*}
Hence by \eqref{eq:face-step} and the induction hypothesis,
\begin{equation*}
 |\mathcal U_s(A;g)|^2\leqslant
 M^{4/D}Z_s^D\E_y
 \|\Delta_y g\|_{U^{s-2}}\|\Delta_y g\|_{U^{s-1}}^{D/2-2}.
\end{equation*}
By H\"older's inequality with exponents $D/4$ and $D/(D-4)$
and by \eqref{eq:gowers}, the last average is at most
\begin{equation*}
 \left(\E_y\|\Delta_y g\|_{U^{s-2}}^{D/4}\right)^{4/D}
 \left(\E_y\|\Delta_y g\|_{U^{s-1}}^{D/2}\right)^{(D-4)/D}
 =Z_{s-1}^2 Z_s^{D-4}.
\end{equation*}
Consequently
\begin{equation*}
 |\mathcal U_s(A;g)|\leqslant M^{2/D}Z_{s-1}Z_s^{D-2},
\end{equation*}
which completes the induction.
\end{proof}

\begin{corollary}\label{cor:fourier-cube}
For $s\geqslant3$ we have
\begin{equation*}
 |\mathcal U_s(A;g)|\leqslant\|\widehat A\|_1 Z_{s-1}Z_s^{D-2}.
\end{equation*}
\end{corollary}

\begin{proof}
For $\mathbf h\in G^{s-2}$, the product $\Delta_{\mathbf h}A$
contains $D/8$ translates of each of $A$ and $\overline A$.
Hence by Fourier inversion
\begin{equation*}
 |\widehat{\Delta_{\mathbf h}A}(\xi)|\leqslant
 \sum_{\substack{\xi_1,\ldots,\xi_{D/4}\in G\\
 \sum_{j=1}^{D/8}(\xi_j-\xi_{j+D/8})=\xi}}
 \prod_{i=1}^{D/4}|\widehat A(\xi_i)|=:a(\xi).
\end{equation*}
Since $\sum_\xi a(\xi)^2\leqslant(\sum_\xi a(\xi))^2
=\|\widehat A\|_1^{D/2}$, the result follows from
\eqref{eq:envelope}.
\end{proof}

\begin{lemma}[Type I weights]\label{lem:typeI-cube}
For $s\geqslant3$ let $U=X^{1/D}$ and take
\begin{equation}\label{eq:env-type}
 A(n)=1_{[1,X]}(n) w(n)
      \sum_{\substack{m\leqslant U^2\\m\mid n}}\lambda_m,
 \quad |\lambda_m|\leqslant X^{o(1)},\quad
 w(n)=1\ \text{or}\ \log n.
\end{equation}
Then
\begin{equation*}
 |\mathcal U_s(A;g)|\leqslant X^{o(1)}Z_{s-1}Z_s^{D-2}.
\end{equation*}
\end{lemma}

\begin{proof}
Consider $\widehat{\Delta_{\mathbf h}A}(\xi)$, where
$\mathbf h\in G^{s-2}$. For $\omega\in\{0,1\}^{s-2}$ denote by
$r_\omega$ the least absolute residue of $\omega\cdot\mathbf h$
modulo $p$. Since $r_0=0$ and $p>2X$, the support of the product
is contained in the interval
\begin{equation*}
 J=\bigcap_\omega[1-r_\omega,X-r_\omega].
\end{equation*}
On $J$ the product $\prod_\omega w(n+r_\omega)$ is monotone and
bounded by $X^{o(1)}$.

Expanding the divisor sums in $\Delta_{\mathbf h}A(n)$, we obtain
$D/4$ congruences $n\equiv-r_\omega\pmod{m_\omega}$ with
$m_\omega\leqslant U^2$. By the Chinese remainder theorem, they are
either incompatible or equivalent to a single congruence
$n\equiv b\pmod d$, where
\begin{equation*}
 d=[m_\omega:\omega\in\{0,1\}^{s-2}]\leqslant U^{D/2}=X^{1/2}.
\end{equation*}
For fixed $d$ there are at most $\tau(d)^{D/4}=X^{o(1)}$ such tuples.
Expanding $1_{n\equiv b\bmod d}$ in additive characters and applying
partial summation, we have
\begin{align*}
 |\widehat{\Delta_{\mathbf h}A}(\xi)|
 &\ll_s X^{o(1)}\sum_{d\leqslant X^{1/2}}\frac1d
     \sum_{b'\bmod d}\frac{1}{1+X\|\xi/p-b'/d\|}\\
 &\ll_s X^{o(1)}\sum_{q\leqslant X^{1/2}}\frac{K(q;\xi)}q
       \sum_{l\leqslant X^{1/2}/q}\frac1l,
\end{align*}
where
\begin{equation*}
 K(q;\xi)=\sumstar_{a\bmod q}\frac{1}{1+X\|\xi/p-a/q\|}.
\end{equation*}
Here we have written $b'/d=a/q$ in lowest terms and $d=lq$.
Thus by Cauchy's inequality, for each $\xi\in G$,
\begin{equation}\label{eq:typeI-majorant}
 \max_{\mathbf h}|\widehat{\Delta_{\mathbf h}A}(\xi)|^2
 \ll_s X^{o(1)}
 \left(\sum_{q\leqslant X^{1/2}}K(q;\xi)\right)
 \left(\sum_{q\leqslant X^{1/2}}\frac{K(q;\xi)}{q^2}\right).
\end{equation}
Distinct reduced fractions with $q\leqslant X^{1/2}$ are separated
modulo one by at least $1/X$. Hence for fixed $\xi$ and each integer
$j\geqslant0$ there are $O(1)$ pairs $(a,q)$ with
$j\leqslant X\|\xi/p-a/q\|<j+1$. For fixed $a/q$ there are
$O_s(1)$ such $\xi$, since $p\asymp_s X$. It follows that
\begin{equation*}
 \sum_{q\leqslant X^{1/2}} K(q;\xi)\ll\log X,\qquad
 \sum_{\xi\in G}K(q;\xi)\ll_s\varphi(q)\log X.
\end{equation*}
Summing \eqref{eq:typeI-majorant} over $\xi$, we obtain
\begin{equation*}
 \sum_{\xi\in G}\max_{\mathbf h}|\widehat{\Delta_{\mathbf h}A}(\xi)|^2
 \ll_s X^{o(1)}(\log X)^2\sum_{q\leqslant X^{1/2}}
                 \frac{\varphi(q)}{q^2}\leqslant X^{o(1)}.
\end{equation*}
The result follows from Lemma~\ref{lem:envelope}.
\end{proof}

\begin{lemma}[Type II weights]\label{lem:typeII-cube}
	Fix $s\geqslant3$, $0<\gamma\leqslant1/2$ and $c>0$.
	Put $D=2^s$ and $\varepsilon=\varepsilon_{s-2}(c,\gamma)$ as in
	\eqref{eq:bil-eps}. Take $G=\mathbb Z/p\mathbb Z$ with $p$ prime
	and $\max\{4X,s\}<p\leqslant X^{1+\varepsilon}$.
	Let $A$ be as in \eqref{eq:typeII-sum}, with the bounds on $J$ and the
	coefficients in Corollary~\ref{cor:typeII}, allowing the $j$th summand
	to be multiplied by $1_{I_j}(t)$ for any interval $I_j\subseteq[4X]$.
	Extend $A$ by zero to $G$. If $g:G\to\mathbb C$ satisfies
	\begin{equation*}
		\|g\|_\infty\leqslant X^{o(1)},\qquad
		\|g\|_{U^{s-1}(G)}\leqslant X^{-c},
	\end{equation*}
	then
	\begin{equation}\label{eq:typeII-cube}
		|\mathcal U_s(A;g)|\ll_{s,c,\gamma} X^{-\varepsilon/D+o(1)}.
	\end{equation}
\end{lemma}

\begin{proof}
	By linearity it suffices to take a single summand in
	\eqref{eq:typeII-sum} with the restriction $t\in I$. Since
	$mn\leqslant4X<p$, the contribution to \eqref{eq:mixed-cube} is
	\begin{equation*}
		\frac1p\sum_{m\sim M}\sum_{n\sim N}
		\alpha_m\beta_n1_I(mn)\,
		\mathbb E_{\mathbf h\in G^s}
		\prod_{\varnothing\ne S\subseteq[s]}
		\mathcal C^{|S|}g\left(mn+\sum_{i\in S}h_i\right).
	\end{equation*}
	If $MN<X^{1-\varepsilon}$, this is
	$O((MN/p)X^{o(1)})\ll X^{-\varepsilon+o(1)}$.
	Otherwise \eqref{eq:bil-range} holds.
	
	For fixed $t=mn$ change variables from $\mathbf h$ to
	$x=t+h_1$ and $u_i=h_i-h_1$ for $2\leqslant i\leqslant s$.
	This is a bijection of $G^s$. Put $u_1=0$. For $|S|=k\geqslant1$ we have
	\begin{equation*}
		t+\sum_{i\in S}h_i=kx+(1-k)t+\sum_{i\in S}u_i
		=k\left(x+\frac{1-k}{k}t\right)+\sum_{i\in S}u_i .
	\end{equation*}
	For fixed $u_2,\ldots,u_s$ put
	\begin{equation*}
		c_k=\frac{1-k}{k},\qquad
		f_k(y)=\prod_{\substack{S\subseteq[s]\\ |S|=k}}
		\mathcal C^k g\left(ky+\sum_{i\in S}u_i\right)\quad(1\leqslant k\leqslant s).
	\end{equation*}
	Thus the contribution becomes
	\begin{equation}\label{eq:bil-sliced}
		\E_{u_2,\ldots,u_s}\frac1p\sum_{m\sim M}\sum_{n\sim N}
		\alpha_m\beta_n1_I(mn)\E_x\prod_{k=1}^s f_k(x+c_k mn).
	\end{equation}
	Since $p>s$, the $c_k$ are distinct. Moreover,
	\begin{equation*}
		\prod_{k=1}^s\max\{1,\|f_k\|_\infty\}
		\leqslant \max\{1,\|g\|_\infty\}^{D-1}=X^{o(1)},
		\qquad \|f_s\|_{U^{s-1}}=\|g\|_{U^{s-1}}\leqslant X^{-c},
	\end{equation*}
	as $f_s(y)=\mathcal C^s g(sy+\sum_i u_i)$.
	
	For each $m$ the set $J_m=\{n\sim N:mn\in I\}$ is an interval,
	possibly empty. By Fourier inversion on $G$, for $n\sim N$ we have
	\begin{equation*}
		1_I(mn)=\sum_{|a|\leqslant(p-1)/2} \widehat{1_{J_m}}(a)e(an/p),\qquad
		\widehat{1_{J_m}}(a)=\frac1p\sum_{v\in J_m}e(-av/p)
		\ll\frac1{1+|a|}.
	\end{equation*}
	The functions $f_k/\max\{1,\|f_k\|_\infty\}$ satisfy the hypotheses of
	Theorem~\ref{th:bilinear}. Since $|\alpha_m(1+|a|)\widehat{1_{J_m}}(a)|$ and
	$|\beta_n e(an/p)|$ are at most $X^{o(1)}$ uniformly in $a,m,n$,
	applying \eqref{eq:bilinear-ext} to the normalized weights bounds
	the expression inside the average in \eqref{eq:bil-sliced} in modulus by
	\begin{equation*}
		\frac{MN}{p}X^{-\varepsilon/D+o(1)}
		\sum_{|a|\leqslant(p-1)/2}\frac1{1+|a|}
		\ll_{s,c,\gamma} X^{-\varepsilon/D+o(1)}.
	\end{equation*}
	This is uniform in $\mathbf u$ and the block, so \eqref{eq:typeII-cube}
	follows by linearity and $J=X^{o(1)}$.
\end{proof}

\subsection{Induction on the order}

\begin{proof}[Proof of \eqref{eq:main-unif} for the full expansion]
By Corollary~\ref{prop:az-cutoff} it suffices to show that
\begin{equation}\label{eq:in}
 Z_s=\|\Lambda_0-\FourierWeight{v_s}\|_{U^s(G)}
 \ll X^{-b_s+o(1)}
\end{equation}
for $s\geqslant2$, with $b_s$ as in \eqref{eq:recursigma}. We proceed by induction on $s$.

For $s=2$, put $g=\Lambda_0-\FourierWeight{v_2}$.
By \eqref{eq:scalar} at $\alpha=-\xi/p$ and
Lemma~\ref{lem:fourier-weight-norms},
$\|\widehat g\|_\infty\ll X^{-v_2/2+o(1)}$ and
$\|g\|_\infty\leqslant X^{o(1)}$. Hence by Parseval's identity,
\begin{equation*}
 Z_2^4=\sum_\xi|\widehat g(\xi)|^4
 \leqslant\|\widehat g\|_\infty^2\E_t |g(t)|^2
 \ll X^{-v_2+o(1)}.
\end{equation*}

Suppose $s\geqslant3$ and fix $0<c<c_s^*=\min\{b_{s-1},2v_s/D\}$. Take
$g=\Lambda_0-\FourierWeight{v_s}$. Since $p>100(s+1)X>100sX$,
we may use the same $p$ at order $s-1$. By the induction
hypothesis \eqref{eq:in} at $s-1$ and Corollary~\ref{prop:az-cutoff},
\begin{align*}
 \|g\|_{U^{s-1}(G)}
 &\leqslant\|\Lambda_0-\FourierWeight{v_{s-1}}\|_{U^{s-1}}
   +\|\FourierWeight{v_{s-1}}-\FourierWeight{v_s}\|_{U^{s-1}}\\
 &\ll X^{-b_{s-1}+o(1)}+X^{-2v_s/D+o(1)}
 \ll X^{-c_s^*+o(1)}.
\end{align*}
If $v_s=v_{s-1}$ the second norm vanishes. Hence for large $X$,
\begin{equation}\label{eq:induction}
 \|g\|_{U^{s-1}(G)}\leqslant X^{-c}.
\end{equation}
By \eqref{eq:mixed-cube} and the definition of $g$,
\begin{equation}\label{eq:split-origin}
	Z_s^D=\mathcal U_s(g;g)
	=\mathcal U_s(\Lambda_0;g)-\mathcal U_s(\FourierWeight{v_s};g).
\end{equation}
Take $u=c/6<v_s$. By linearity in \eqref{eq:split-origin},
\begin{equation}\label{eq:three-origin}
 Z_s^D=\mathcal U_s(\Lambda_0;g)
 -\mathcal U_s(\FourierWeight{v_s}-\FourierWeight{u};g)
 -\mathcal U_s(\FourierWeight{u};g).
\end{equation}
By \eqref{eq:az-cutoff} and the Gowers--Cauchy--Schwarz inequality,
\begin{equation}\label{eq:2}
 |\mathcal U_s(\FourierWeight{v_s}-\FourierWeight{u};g)|
 \ll X^{-c/(6D)+o(1)}Z_s^{D-1}.
\end{equation}
For the third term, by Corollary~\ref{cor:fourier-cube},
Lemma~\ref{lem:fourier-weight-norms} and \eqref{eq:induction},
\begin{equation}\label{eq:3}
 |\mathcal U_s(\FourierWeight{u};g)|
 \ll X^{5u-c+o(1)}Z_s^{D-2}=X^{-c/6+o(1)}Z_s^{D-2}.
\end{equation}

Since $\|g\|_\infty\leqslant X^{o(1)}$, we have
\begin{equation*}
 |\mathcal U_s(\Lambda-\Lambda_0;g)|
 \leqslant\frac{\|g\|_\infty^{D-1}}p
       \sum_{\substack{\ell^a\leqslant X\\\ell\ {\rm prime},\ a\geqslant2}}
        \log\ell\ll X^{-1/2+o(1)}.
\end{equation*}
By Vaughan's identity with $U=X^{1/D}$,
\begin{equation*}
 \Lambda=\Lambda_{\leqslant U}+\mu_{\leqslant U}*\log
 -(\mu_{\leqslant U}*1)*\Lambda_{\leqslant U}
 +(\mu_{>U}*1)*\Lambda_{>U}.
\end{equation*}
The first term contributes $O(X^{-1+1/D+o(1)})$.
For the middle two terms we have
\begin{align*}
 (\mu_{\leqslant U}*\log)(n)
 &=\log n\sum_{\substack{m\mid n\\m\leqslant U}}\mu(m)
   -\sum_{\substack{m\mid n\\m\leqslant U}}\mu(m)\log m,\\
 (\mu_{\leqslant U}*1*\Lambda_{\leqslant U})(n)
 &=\sum_{\substack{m\mid n\\m\leqslant U^2}}
       \sum_{\substack{ab=m\\a,b\leqslant U}}\mu(a)\Lambda(b).
\end{align*}
The inner sum is at most $\tau(m)\log X$ in modulus. Thus by
Lemma~\ref{lem:typeI-cube} and \eqref{eq:induction} their contribution
is $\ll X^{-c+o(1)}Z_s^{D-2}$.

The remaining weight at the origin is
\begin{equation*}
 A(t)=1_{[X]}(t)\sum_{mn=t}(\mu_{>U}*1)(m)\Lambda_{>U}(n).
\end{equation*}
Both variables exceed $U$. Split each range into intervals
$(2^iU,2^{i+1}U]$, $i\geqslant0$, interchanging the variables
if necessary. There are $O((\log X)^2)$ contributing rectangles,
each with $X^{1/D}\leqslant M\leqslant N$ and $MN\leqslant X$.
Since $|(\mu_{>U}*1)(m)|\leqslant\tau(m)$, the coefficients
are bounded by $X^{o(1)}$. Applying Lemma~\ref{lem:typeII-cube}
with $\gamma=1/D$, $I_j=[X]$ and using \eqref{eq:induction}, we obtain
\begin{equation*}
 |\mathcal U_s(A;g)|\ll X^{-\varepsilon/D+o(1)},\qquad
 \varepsilon=\varepsilon_{s-2}(c,1/D).
\end{equation*}

Substituting these estimates and \eqref{eq:2}, \eqref{eq:3} into
\eqref{eq:three-origin}, we get
\begin{equation*}
 Z_s^D\ll X^{o(1)}\left(X^{-\varepsilon/D}
  +X^{-c/(6D)}Z_s^{D-1}+X^{-c/6}Z_s^{D-2}\right).
\end{equation*}
Considering the largest of the three terms, we have
\begin{equation*}
 Z_s\ll X^{o(1)}
 \max\{X^{-\varepsilon/D^2},X^{-c/(6D)},X^{-c/12}\}
 =X^{-\varepsilon/D^2+o(1)},
\end{equation*}
since $D\geqslant8$ and $\varepsilon\leqslant c$ by \eqref{eq:eps-range}.
As $c$ tends to $c_s^*$ from below, \eqref{eq:bil-eps} and
\eqref{eq:recursigma} give $\varepsilon_{s-2}(c,1/D)/D^2\to b_s$.
This proves \eqref{eq:in}.
\end{proof}

\subsection{The contribution of the zeros}\label{sec:simple}

\begin{proof}[Completion of the proof of Theorem~\ref{th:uniform}{\rm(i)}]
Let $Y\geqslant1$. For each primitive character $\chi$ of conductor
$q\leqslant R$ and each $\rho\in\mathcal Z_\chi$ put
$\sigma_\rho=1-\Re\rho$, $K_\rho=q(1+|\Im\rho|)$ and
\begin{equation*}
 H_\rho(n)=1_{I_X}(n)n^{\rho-1}\frac{q\chi(n)}{\varphi(q)}
 \sum_{r\in\mathcal R_\rho}\frac{\mu(r)c_r(n)}{\varphi(r)},
\end{equation*}
where $\mathcal R_\rho$ is any subset of the denominators in
\eqref{eq:local-model} satisfying $r\geqslant Y$. By Proposition~\ref{lem:single-zero},
\begin{equation}\label{eq:simple-each}
 \|H_\rho\|_{U^s(G)}\ll_{s,\varepsilon}
 Y^{-s/D}X^{-0.9\sigma_\rho}K_\rho^{-(1-\varepsilon)/D}
 \qquad(0<\varepsilon<1).
\end{equation}
Hence by \eqref{eq:zero-mass}, for $Q\geqslant1$,
\begin{equation*}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\K_\rho>Q}}
 \|H_\rho\|_{U^s(G)}
 \ll_{s,\varepsilon}Y^{-s/D}Q^{-(1-\varepsilon)/D}.
\end{equation*}

For $0\leqslant d\leqslant1/(10D)$ we claim that
\begin{equation}\label{eq:strip-sum}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\\sigma_\rho\geqslant d}}
 \|H_\rho\|_{U^s(G)}\ll_s Y^{-s/D}X^{-d}.
\end{equation}
Take $A,\kappa$ as in \eqref{eq:jutila} and put $a=1/(9D)$, so that
$d\leqslant0.9a$. For $L\leqslant K_\rho<2L$ both $q$ and $|\Im\rho|$
are at most $U=\min(2L,T)$. Applying Jutila's estimate with this
common cutoff, we obtain for $t\geqslant a$
\begin{align*}
 N_L(t)&=\sumstar_\chi\#\{\rho\in\mathcal Z_\chi:
     L\leqslant K_\rho<2L,\ \sigma_\rho\leqslant t\}\\
 &\ll U^{At}\ll L^{Aa}X^{(0.9-\kappa)(t-a)},
\end{align*}
since $U\leqslant X^{4v_2}$ and $4Av_2=0.9-\kappa$.
Here $N_L(t)=N_L(3/20)$ for $t>3/20$. Consequently,
\begin{align*}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\
       L\leqslant K_\rho<2L\\\sigma_\rho>a}}X^{-0.9\sigma_\rho}
 &\leqslant0.9\log X\int_a^\infty X^{-0.9t}N_L(t)\,dt\\
 &\ll L^{Aa}X^{-0.9a}\log X\int_0^\infty X^{-\kappa t}\,dt
 \ll L^{Aa}X^{-0.9a}.
\end{align*}
For $d\leqslant\sigma_\rho\leqslant a$, Proposition~\ref{lem:single-zero}
allows us to replace
$X^{-0.9\sigma_\rho}$ in \eqref{eq:simple-each} by
$X^{-\sigma_\rho}\leqslant X^{-d}$. Taking $\varepsilon=1/4$ gives
\begin{align*}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\
       L\leqslant K_\rho<2L\\\sigma_\rho\geqslant d}}
       \|H_\rho\|_{U^s(G)}
 &\ll_s Y^{-s/D}L^{-3/(4D)}
           \big(X^{-d}N_L(a)+L^{Aa}X^{-0.9a}\big)\\
 &\ll_s Y^{-s/D}X^{-d}L^{(A/9-3/4)/D}.
\end{align*}
Summing over $L=2^j$, $j\geqslant0$, proves \eqref{eq:strip-sum}
since $A/9<13/18<3/4$.

For fixed $Q$, there are only finitely many pairs $(\chi,\rho)$
with $K_\rho\leqslant Q$ and $\Re\rho\geqslant17/20$.
Since $L(z,\overline\chi)$ has no zero on $\Re z=1$, each of these
satisfies $\sigma_\rho>0$. Thus by \eqref{eq:simple-each} with
$\varepsilon=1/2$,
\begin{equation*}
 Y^{s/D}\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}\|H_\rho\|_{U^s(G)}
 \ll_s \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\K_\rho\leqslant Q}}
 X^{-0.9\sigma_\rho}+Q^{-1/(2D)}.
\end{equation*}
Letting $X\to\infty$ and then $Q\to\infty$ gives
\begin{equation}\label{eq:zero-tail}
 \sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}\|H_\rho\|_{U^s(G)}
 =o(Y^{-s/D})
\end{equation}
uniformly in $Y$ and the sets $\mathcal R_\rho$.

Take $Y=1$, $\mathcal R_\rho=\{r\leqslant R/q:(r,q)=1\}$ and
$\sigma=\sigma(s,v)$. Since $\sigma\leqslant v_s/D<1/(10D)$, we have
\begin{equation*}
 \sumstar_\chi\sum_{\substack{\rho\in\mathcal Z_\chi\\
 \sigma_\rho\geqslant\sigma\ \text{or}\ K_\rho>X^{D\sigma}}}
 \|H_\rho\|_{U^s(G)}
 \ll_{s,\varepsilon} X^{-\sigma}+X^{-(1-\varepsilon)\sigma}.
\end{equation*}
This proves \eqref{eq:main-unif} with the restriction \eqref{eq:thin},
as $\varepsilon>0$ is arbitrary.

By \eqref{eq:local-divisor} with $q=1$,
\begin{equation*}
 \|1_{[X]\setminus I_X}M_R\|_{U^s(G)}^D
 \leqslant \frac{X^{9/10}}p\max_{n\in[X]}|M_R(n)|^D
 \ll X^{-1/10+o(1)}.
\end{equation*}
Put $Z=\exp(\sqrt{\log X})$. For large $X$ we have $Z\leqslant R$ and
$c_0/\log Z\leqslant1/(10D)$. By \eqref{eq:exception-window}, if
$K_\rho\leqslant Z$ and $\rho$ is not the exceptional zero, then
$\sigma_\rho\geqslant c_0/\log Z$. The exceptional term, if present,
occurs in both \eqref{eq:first-model} and \eqref{eq:exception-model}.
Hence by \eqref{eq:main-unif}, \eqref{eq:simple-each} and \eqref{eq:strip-sum},
\begin{align*}
 \|\Lambda_0-\mathcal E_R\|_{U^s(G)}
 &\ll_{s,v} X^{-\sigma+o(1)}+X^{-1/(10D)+o(1)}
              +Z^{-1/(2D)}+X^{-c_0/\log Z}\\
 &\ll_{s,v}\exp(-c\sqrt{\log X})
\end{align*}
for some $c>0$, giving \eqref{eq:simple-ex}.

Given $A>0$, take $B>2D(A+1)$. If $\beta_*$ exists, then
\begin{equation*}
 \|E_*\|_{U^s(G)}
 \ll_s X^{-0.9(1-\beta_*)}q_*^{-1/(2D)}
\end{equation*}
by \eqref{eq:simple-each}. For $q_*>(\log X)^B$ we have
$q_*^{-1/(2D)}\leqslant(\log X)^{-A}$. Otherwise Siegel's theorem
\cite[Theorem~5.28]{ik} gives
\begin{equation*}
 1-\beta_*\gg_B q_*^{-1/(2B)}\geqslant(\log X)^{-1/2}.
\end{equation*}
Thus $\|E_*\|_{U^s(G)}\ll_{s,A}(\log X)^{-A}$ in either case.
Combining this with \eqref{eq:simple-ex} gives \eqref{eq:simple-log}.

\end{proof}

\Needspace{42\baselineskip}
\begin{proof}[Proof of Theorem~\ref{th:uniform}{\rm(ii)}]
Suppose that $\mathrm{QRH}(1-\delta)$ holds and put $R_+=X^{v_s}$.
Since $\sigma_\rho\geqslant\delta$ for every zero and
$\delta\leqslant sv/D\leqslant3/(32D)<1/(10D)$, \eqref{eq:strip-sum}
with $Y=1$ and $d=\delta$ gives
\begin{equation*}
 \|\FourierWeight{u}-M_{X^u}\|_{U^s(G)}
 \ll_s X^{-\delta}+X^{-1/(10D)+o(1)}\ll_s X^{-\delta}
 \qquad(u=v_s,v).
\end{equation*}
For $q=\rho=1$, $Y=R$ and $R<r\leqslant R_+$, \eqref{eq:source} at $v_s$ gives, on adding the initial segment,
\begin{equation*}
 \|M_{R_+}-M_R\|_{U^s(G)}
 \ll_s R^{-s/D}+X^{-1/(10D)+o(1)}\ll_s X^{-sv/D}.
\end{equation*}
Hence by \eqref{eq:in},
\begin{align*}
 \max_{H\in\{M_R,\FourierWeight{v}\}}\|\Lambda_0-H\|_{U^s(G)}
 &\leqslant \|\Lambda_0-\FourierWeight{v_s}\|_{U^s(G)}
       +\|M_{R_+}-M_R\|_{U^s(G)}\\
 &\quad+\|\FourierWeight{v_s}-M_{R_+}\|_{U^s(G)}
       +\|\FourierWeight{v}-M_R\|_{U^s(G)}\\
 &\ll_{s,v,\delta} X^{-b_s+o(1)}+X^{-\delta}.
\end{align*}
This gives the last estimate in \eqref{eq:simple-qrh} and hence the
middle one, both with $O_{s,v,\delta}(X^{-\delta})$ if $\delta<b_s$.

Conversely, assume the middle estimate in \eqref{eq:simple-qrh} and fix a
primitive character $\chi$ of conductor $q$. Put $g=\Lambda_0-M_R$ and
$g_a(n)=g(n)e(an/q)$ on $[X]$. Since every parallelogram in $[X]$ lifts
to $\mathbb Z$, $\|g_a\|_{U^2(G)}=\|g\|_{U^2(G)}$. By Fourier inversion modulo $q$,
\begin{align*}
 \left|\sum_{n\leqslant X}g(n)\chi(n)\right|
 &\ll_q\max_{a\bmod q}\left|\sum_{n\leqslant X}g_a(n)\right|
 \leqslant p\max_{a\bmod q}\|g_a\|_{U^2(G)}\\
 &=p\|g\|_{U^2(G)}\leqslant p\|g\|_{U^s(G)}
 \ll_{s,v,\delta}X^{1-\delta+o(1)}.
\end{align*}
For $R\geqslant q$, the progression estimate in the Introduction gives
\begin{equation*}
 \sum_{n\leqslant X}M_R(n)\chi(n)
 =\sumstar_{a\bmod q}\chi(a)\left(\frac X{\varphi(q)}+O_q(R^2)\right)
 =1_{q=1}X+O_q(R^2).
\end{equation*}
Since $R^2+X^{1/2}\log^2 X\ll X^{1-\delta}$, adding the higher prime
powers gives
\begin{equation*}
 A_\chi(x)=\sum_{n\leqslant x}\Lambda(n)\chi(n)-1_{q=1}x
 \ll_{q,s,v,\delta}x^{1-\delta+o(1)}.
\end{equation*}
For $\Re z>1$, partial summation gives
\begin{equation*}
 -\frac{L'}{L}(z,\chi)-1_{q=1}\frac{z}{z-1}
 =z\int_1^\infty A_\chi(x)x^{-z-1}\,dx.
\end{equation*}
The integral converges locally uniformly for $\Re z>1-\delta$, so
$L(z,\chi)$ has no zero there. As $\chi$ was arbitrary, this proves
$\mathrm{QRH}(1-\delta)$.

In both parts we may replace $\Lambda_0$ by $\Lambda$ and $U^s(G)$ by $U^s[X]$,
since $\|1_{[X]}\|_{U^s(G)}\asymp_s1$, $\max\{b_s,sv/D\}<1/(2D)$ and
\begin{equation*}
 \|\Lambda-\Lambda_0\|_{U^s(G)}^D
 \ll_s p^{-1}X^{1/2}(\log X)^{D+1}\ll_s X^{-1/2+o(1)}.\qedhere
\end{equation*}
\end{proof}

\subsection{Polynomial phases}\label{sec:converse}

\begin{corollary}\label{cor:polyphase}
Let $Q$ be a real polynomial of degree less than $s$. For any
interval $I\subseteq[1,X]$ we have
\begin{equation*}
 \left|\sum_{n\in I}(\Lambda_0(n)-\FourierWeight{v}(n)) e(Q(n))\right|
 \ll_{s,v} X^{1-\sigma(s,v)+o(1)}.
\end{equation*}
For $\mathcal E_R$ or $M_R$ in place of $\FourierWeight{v}$ the
bound is $X$ times the corresponding estimate in Theorem~\ref{th:uniform}.
\end{corollary}

\begin{proof}
Let $g$ be supported on $[X]$ and put $f(n)=g(n)e(Q(n))$.
Every cube in $[X]$ lifts to an integer cube. Since $\deg Q<s$,
\begin{equation*}
 \sum_{\nu\in\{0,1\}^s}(-1)^{|\nu|}Q(t+\nu\cdot h)=0,
 \qquad \|f\|_{U^s(G)}=\|g\|_{U^s(G)}.
\end{equation*}
\Needspace{6\baselineskip}
\noindent For $|a|\leqslant p/2$, $|\widehat{1_I}(a)|\ll(1+|a|)^{-1}$.
By Fourier inversion and H\"older's inequality,
\begin{equation}\label{eq:phase-interval}
 \frac1p\left|\sum_{n\in I}g(n)e(Q(n))\right|
 \leqslant \|\widehat f\|_4\|\widehat{1_I}\|_{4/3}
 \ll \|f\|_{U^2(G)}\leqslant\|g\|_{U^s(G)}.
\end{equation}
The corollary follows from Theorem~\ref{th:uniform} and $p\ll_s X$.
\end{proof}

\smallskip

\section{The truncation error and the Cram\'er model}\label{sec:distance}

Let $s\geqslant2$, $D=2^s$, $V=\{0,1\}^s$ and
$L_\nu(t,h)=t+\nu\cdot h$. For squarefree $r$ put
$g_r=\mu(r)c_r/\varphi(r)=\prod_{\ell\mid r}g_\ell$.
Let $D_R=\sum_{r\leqslant R}a_rg_r$ with $|a_r|\leqslant1$,
$R\leqslant X^{v_s}$, and let $L$ be any common multiple of the
squarefree denominators in the sum. In $\un{D_R}^D$ the frequencies
$b_\nu/r_\nu$ give the phase
\begin{equation*}
 \sum_{\nu\in V}(-1)^{|\nu|}\frac{b_\nu}{r_\nu}L_\nu(t,h)
 =(t,h)\cdot\sum_{\nu\in V}(-1)^{|\nu|}\frac{b_\nu}{r_\nu}(1,\nu).
\end{equation*}
If the coefficient vector is nonzero modulo one, some coordinate
has distance at least $(\prod_\nu r_\nu)^{-1}\geqslant R^{-D}$
from the integers. Summing first in that variable over its interval
gives $O_s(R^D/X)$ after normalization. The total Fourier mass at
each vertex is at most $\sum_{r\leqslant R}|a_r\mu(r)|\leqslant R$.
The other phases survive averaging modulo $L$, so
\begin{equation}\label{eq:average-period}
 \un{D_R}^D=\|D_R\|_{U^s(\mathbb Z/L\mathbb Z)}^D+O_s(R^{2D}/X).
\end{equation}

\subsection{The size of the truncation error}\label{sec:tail-sharp}

For a block $Q/2\leqslant r<Q$ of the Heath-Brown approximant,
Fornal et al.~\cite[Proposition~2.1 and Remark~2.3]{FFKLMS}
proved the $U^3[N]$ bound $O_\varepsilon(Q^{-3/8+\varepsilon})$
for $N\geqslant Q^{20}$ and stated the $U^s[N]$ bound
$O_{s,\varepsilon}(Q^{-s/2^s+\varepsilon})$ for
$N\geqslant Q^{2^{s+1}+s+1}$. Their Proposition~3.1 gives an arbitrary
logarithmic saving for $\|\Lambda-M_R\|_{U^3[N]}$ at
$R=\exp((\log N)^{1/10})$. Fornal and Krause
\cite[Proposition~3.2]{FK} treat more general coefficients on
square-free denominators in $U^3$. For polynomial phases see Krause,
Mousavi, Tao and Ter\"av\"ainen \cite[Proposition~4.7]{KMTT}.

\begin{proposition}[The Ramanujan tail]\label{prop:tail}
Let $s\geqslant2$ and $0<v<v_s$ be fixed. Put $R=X^v$ and
$R_+=X^{v_s}$. There is a constant $\mathfrak T_s>0$ such that
\begin{equation}\label{eq:ram-asymp}
 \un{M_{R_+}-M_R}^D=(\mathfrak T_s+o(1))R^{-s}.
\end{equation}
\end{proposition}

\begin{proof}
Take $L=\operatorname{lcm}(1,\ldots,\lfloor R_+\rfloor)$,
$K=\mathbb Z/L\mathbb Z$. After multiplication by $R^s$, the error
in \eqref{eq:average-period} at $R_+$ is
$O_s(X^{sv+2Dv_s-1})=O_s(X^{-13/32})$ by \eqref{eq:cutoff-range}.
By \eqref{eq:Fus} and the Chinese remainder theorem,
\begin{equation*}
 \|M_{R_+}-M_R\|_{U^s(K)}^D
 =\sum_{\substack{R<r_\nu\leqslant R_+\ (\nu\in V)\\
                         r_\nu\ \mathrm{squarefree}}}
    \prod_{\ell\mid\prod_\nu r_\nu}a_\ell(\{\nu:\ell\mid r_\nu\}).
\end{equation*}
The primes occurring at every vertex give $m=\gcd_\nu r_\nu$.
Write $r_\nu=md_\nu$, $Q=\prod_\nu d_\nu$ and
$S_\ell=\{\nu:\ell\mid d_\nu\}$. Then $(m,Q)=1$ and
$a_\ell(V)=\ell^{-s-1}w_\ell$, $w_\ell=1+O_s(\ell^{-1})$
by \eqref{eq:full}. The factors at $\ell\mid m$ thus give
$m^{-s-1}u_Q(m)$ with
$u_Q(m)=1_{(m,Q)=1}\mu^2(m)\prod_{\ell\mid m}w_\ell$.
Writing $d_{\min}=\min_\nu d_\nu$, $d_{\max}=\max_\nu d_\nu$, we have
\begin{equation}\label{eq:tail-gcd}
 R^s\|M_{R_+}-M_R\|_{U^s(K)}^D
 =\sum_{\mathbf d}\left(\prod_{\ell\mid Q}a_\ell(S_\ell)\right)
 R^s\sum_{R/d_{\min}<m\leqslant R_+/d_{\max}}
             \frac{u_Q(m)}{m^{s+1}},
\end{equation}
where the sum is over all tuples of squarefree $d_\nu$ with
$\gcd_\nu d_\nu=1$.

For $h=u_Q*\mu$, $h(\ell)=1_{\ell\nmid Q}w_\ell-1$,
$h(\ell^2)=-1_{\ell\nmid Q}w_\ell$ and $h(\ell^j)=0$ for $j>2$.
Hence $\sum_n|h(n)|/n<\infty$ for fixed $Q$ and
\begin{equation*}
 \frac1z\sum_{m\leqslant z}u_Q(m)
 =\sum_{n\leqslant z}\frac{h(n)}z\left\lfloor\frac zn\right\rfloor
 \longrightarrow \prod_\ell(1-\ell^{-1})(1+1_{\ell\nmid Q}w_\ell/\ell)=:A(Q).
\end{equation*}
Since $R/R_+\to0$, partial summation for fixed $\mathbf d$ gives
\begin{equation*}
 R^s\sum_{R/d_{\min}<m\leqslant R_+/d_{\max}}
             \frac{u_Q(m)}{m^{s+1}}
 =\frac{A(Q)}s\left(d_{\min}^s-\left(\frac{Rd_{\max}}{R_+}\right)^s\right)
 +o(1)\longrightarrow\frac{d_{\min}^s A(Q)}s.
\end{equation*}
As $a_\ell(V)=\|g_\ell\|_{U^s(\mathbb Z/\ell\mathbb Z)}^D\geqslant0$,
$0\leqslant u_Q\leqslant u_1$. The mean bound for $u_1$ gives uniformly
\begin{equation*}
 R^s\sum_{m>R/d_{\min}}\frac{u_Q(m)}{m^{s+1}}
 \ll_s R^s\min\{1,(R/d_{\min})^{-s}\}\leqslant d_{\min}^s.
\end{equation*}
By $d_{\min}^s\leqslant Q^{s/D}$ and the proof of
Lemma~\ref{lem:ram-periodic},
\begin{equation*}
 \sum_{\mathbf d}d_{\min}^s\prod_{\ell\mid Q}|a_\ell(S_\ell)|
 \leqslant\prod_\ell\left(1+\sum_{\varnothing\ne S\subsetneq V}
                 \ell^{s|S|/D}|a_\ell(S)|\right)\ll_s1.
\end{equation*}
Applying dominated convergence in \eqref{eq:tail-gcd} gives
\eqref{eq:ram-asymp} with
\begin{equation}\label{eq:tail-constant}
 \mathfrak T_s=\frac1s\sum_{\mathbf d}d_{\min}^s A(Q)
                    \prod_{\ell\mid Q}a_\ell(S_\ell).
\end{equation}

For positivity we prove, whenever $2R\leqslant R_+$ and the
$z_r$ are complex coefficients on squarefree $r\leqslant R_+$,
\begin{equation}\label{eq:ram-lower}
 \left\|\sum_r z_r g_r\right\|_{U^s(K)}^D\gg_s R^{-s}
 \qquad\text{if } |z_r|\geqslant1\text{ for }R<r\leqslant2R .
\end{equation}

For $\ell\mid L$, write
\begin{equation*}
 \sum_r z_rg_r=f_0+g_\ell f_1,\qquad
 f_0=\sum_{\ell\nmid r}z_rg_r,\qquad
 f_1=\sum_{\ell\mid r}z_rg_{r/\ell}.
\end{equation*}
Neither $f_i$ depends on the $\ell$-primary coordinate.
Choosing $g_\ell f_1$ precisely on $S\subseteq V$ and averaging
in this coordinate gives the factor $a_\ell(S)$. For $S=\varnothing,V$
the two contributions are
\begin{equation*}
 \|f_0\|_{U^s(K)}^D,\qquad
 a_\ell(V)\|f_1\|_{U^s(K)}^D
 =(1+O_s(\ell^{-1}))\ell^{-s-1}\|f_1\|_{U^s(K)}^D.
\end{equation*}
Put $A=\|f_0\|_{U^s(K)}$, $B=\ell^{-(s+1)/D}\|f_1\|_{U^s(K)}$
and $\epsilon=1/D$. For $\varnothing\ne S\subsetneq V$
with $a_\ell(S)\ne0$, write $t=|S|/D$ and $j=r_\ell(S)-1$.
By Lemma~\ref{lem:local}, $j-st\geqslant\epsilon$.
Gowers--Cauchy--Schwarz bounds the corresponding term in modulus by
\begin{align*}
 |a_\ell(S)| A^{D(1-t)}\ell^{(s+1)t}B^{Dt}
 &\ll_s \ell^{-1-j+(s+1)t}A^{D(1-t)}B^{Dt}\\
 &\leqslant \ell^{-\epsilon}(\ell^{-1}A^D)^{1-t}(B^D)^t
 \leqslant \ell^{-1-\epsilon}A^D+\ell^{-\epsilon}B^D.
\end{align*}
Thus for some $C=C(s)$,
\begin{equation}\label{eq:lower-prime}
 \|f_0+g_\ell f_1\|_{U^s(K)}^D
 \geqslant (1-C\ell^{-1-\epsilon})A^D+(1-C\ell^{-\epsilon})B^D .
\end{equation}
Take $P=P(s)$ with $C\ell^{-\epsilon}\leqslant1/2$ for $\ell>P$.
Averaging over the primary coordinates for $\ell\leqslant P$
contracts the norm and removes terms with $(r,\prod_{\ell\leqslant P}\ell)>1$.
Iterating \eqref{eq:lower-prime} for $\ell>P$ and using
$\prod_{\ell>P}(1-C\ell^{-1-\epsilon})>0$ gives
\begin{equation*}
 \left\|\sum_r z_rg_r\right\|_{U^s(K)}^D
 \gg_s R^{-s-1}\sum_{\substack{R<r\leqslant2R\\
                     \ell\mid r\Rightarrow\ell>P}}
      \mu^2(r)\prod_{\ell\mid r}(1-C\ell^{-\epsilon}).
\end{equation*}
The mean calculation for $u_Q$ applies with $Q=\prod_{\ell\leqslant P}\ell$
and $w_\ell=1-C\ell^{-\epsilon}$ for $\ell>P$, since
$\sum_{\ell>P}|w_\ell-1|/\ell<\infty$. The sum divided by $R$ thus tends to
\begin{equation*}
 \prod_{\ell\leqslant P}(1-\ell^{-1})
 \prod_{\ell>P}(1-\ell^{-1})(1+\ell^{-1}-C\ell^{-1-\epsilon})>0 .
\end{equation*}
This proves \eqref{eq:ram-lower}. Taking
$z_r=1_{R<r\leqslant R_+}$ now gives $\mathfrak T_s>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:best-pole}]
Put $R_+=X^{v_s}$, $W=\FourierWeight{v_s}-H$ for $H=M_R$ or
$\FourierWeight{v}$. Since $sv/D<b_s$, \eqref{eq:main-unif} gives
$\UG{\Lambda_0-W-H}\ll_s X^{-b_s+o(1)}=o(R^{-s/D})$.
With $L,K$ as in Proposition~\ref{prop:tail}, separate the periodic
factor by replacing its argument by $a\in K$. Thus for $u=v,v_s$,
\begin{equation*}
 (\FourierWeight{u})^\sharp(n,a)=1_{I_X}(n)\left(
 M_{X^u}(a)-\sum_{q\leqslant X^u}\sumstar_{\chi\bmod q}
 \sum_{\rho\in\mathcal Z_\chi}n^{\rho-1}F_{\chi,X^u}(a)\right),
\end{equation*}
where $|\Im\rho|\leqslant X^{4u}$ in $\mathcal Z_\chi$. Put
$M_R^\sharp(n,a)=1_{[X]}(n)M_R(a)$ and
$W^\sharp=(\FourierWeight{v_s})^\sharp-H^\sharp$. We claim that
\begin{equation}\label{eq:lifted-tail}
 \|W\|_{U^s(G)}^D
 =\|W^\sharp\|_{U^s(G\times K)}^D+O_s(X^{-1/3}).
\end{equation}
Indeed, expand the periodic factors at each vertex by
\eqref{eq:induced-gauss}. For
$\sum_{\nu\in V}(-1)^{|\nu|}\xi_\nu(1,\nu)=0$ modulo one,
the corresponding terms in the two averages agree by orthogonality
on $K$ and the integer cube identity on $[X]$. Otherwise some
coordinate has distance at least $R_+^{-D}$ from the integers.
For fixed $\rho$,
\begin{equation*}
 \sup_{x\in I_X}|x^{\rho-1}|
 +\int_{I_X}|(\rho-1)x^{\rho-2}|\,dx
 \ll R_+^4(\log X)X^{-0.9\sigma_\rho}.
\end{equation*}
For the product over the vertices, differentiation gives $D$ terms
with just one differentiated factor in each. Thus partial summation
as in Proposition~\ref{lem:single-zero}, followed by
\eqref{eq:scalar-mass} and \eqref{eq:zero-mass}, gives a total error
\begin{equation*}
 \ll_s\frac{X^s}{p^{s+1}}R_+^D R_+^D R_+^4\log X
 \left(1+\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}
 X^{-0.9\sigma_\rho}\right)^D
 \ll_s X^{-1+(2D+4)v_s}\log X\ll_s X^{-1/3},
\end{equation*}
where the zero sum is taken at $v_s$ and we used \eqref{eq:cutoff-range}.

For $(b,L)=1$, $c_r(ba)=c_r(a)$ for $r\mid L$, whence
$\E_{b\bmod L}^*F_{\chi,X^u}(ba)=F_{\chi,X^u}(a)\E_{b\bmod L}^*\chi(b)
=1_{q=1}M_{X^u}(a)$. Averaging also over translations gives
\begin{equation*}
 \E_{t\in G}\E_{b\bmod L}^{*} W^\sharp(n+t,ba)
 = c_+M_{R_+}(a)-c_-M_R(a).
\end{equation*}
Here $c_+=p^{-1}\sum_{n\in I_X\cap\mathbb Z}L_1(n)$ at cutoff $R_+$,
and $c_-$ is the same expression at $R$ for $H=\FourierWeight{v}$
or $\lfloor X\rfloor/p$ for $H=M_R$. By \eqref{eq:zero-tail} with
$Y=1$ restricted to $q=r=1$,
\begin{equation*}
 |c_+-X/p|\ll X^{-1/10}
 +\sum_{\rho\in\mathcal Z_1}\UG{1_{I_X}(n)n^{\rho-1}}=o(1).
\end{equation*}
Since translations and dilations by units preserve the norm,
the triangle inequality and \eqref{eq:ram-lower} give
\begin{equation*}
 \|W^\sharp\|_{U^s(G\times K)}
 \geqslant |c_+|\left\|M_{R_+}-\frac{c_-}{c_+}M_R\right\|_{U^s(K)}
 \gg_s R^{-s/D}.
\end{equation*}
Indeed $|c_+|\gg_s1$ and the normalized coefficients are one on
$R<r\leqslant2R$. As $sv<Db_s\leqslant v_s$, $X^{-1/3}=o(R^{-s})$.
Thus \eqref{eq:lifted-tail} gives \eqref{eq:tail-sharp}.

If $sv/D\leqslant1-\Theta$, \eqref{eq:simple-qrh} with
$\theta=\Theta$ gives the matching upper bound since $sv/D<b_s$.
In case of strict inequality take $sv/D<\delta<\min(b_s,1-\theta)$.
Then \eqref{eq:simple-qrh} at $v_s$ gives
$\un{\Lambda_0-M_{R_+}}\ll X^{-\delta}$.
For $H=\FourierWeight{v}$, taking $Y=1$ and
$d=\min\{1-\theta,1/(10D)\}>sv/D$ in \eqref{eq:strip-sum}, we obtain
\begin{equation*}
 \un{H-M_R}\ll_s X^{-d}+\un{1_{[X]\setminus I_X}M_R}
 \ll_s X^{-d}+X^{-1/(10D)+o(1)}=o(R^{-s/D}).
\end{equation*}
Hence in both cases
\begin{equation*}
 \left|\un{\Lambda_0-H}-\un{M_{R_+}-M_R}\right|
 \leqslant\un{\Lambda_0-M_{R_+}}+\un{H-M_R}
 =o(R^{-s/D}).
\end{equation*}
This and \eqref{eq:ram-asymp} give \eqref{eq:tail-asymp}.

By \eqref{eq:tail-sharp}, any admissible $\delta$ in
\eqref{eq:best-pole} satisfies $\delta\leqslant sv/D<b_s$.
For positive $\delta$ in this range \eqref{eq:simple-qrh}
is equivalent to $\delta\leqslant1-\Theta$, while $\delta=0$
follows from \eqref{eq:simple-log}. Finally
$\un{\Lambda-\Lambda_0}\ll_s X^{-1/(2D)+o(1)}=o(R^{-s/D})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{th:joint}]
Put $R_+=X^{v_s}$. In $\sumstar_\chi$ take $q\leqslant R_+$ and in
$\mathcal Z_\chi$ take $|\Im\rho|\leqslant R_+^4$. For every zero
term retained in \eqref{eq:joint},
\begin{equation*}
 qr\leqslant K_\rho r^s\leqslant X^w\leqslant R_+,\qquad
 |\Im\rho|\leqslant R_+,\qquad \sigma_\rho<w/D\leqslant b_s<3/20.
\end{equation*}
For each $\rho\in\mathcal Z_\chi$ take $H_\rho$ as in
Section~\ref{sec:simple} with $\mathcal R_\rho$ consisting of the
$r\leqslant R_+/q$, $(r,q)=1$, omitted in \eqref{eq:joint}. Then
\begin{equation*}
 \Lambda_0-\GowersWeight{s}{v}{w}-(M_{R_+}-M_R)
 =\Lambda_0-\FourierWeight{v_s}
   -1_{[X]\setminus I_X}(M_{R_+}-M_R)
   -\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}H_\rho .
\end{equation*}
By \eqref{eq:main-unif} and \eqref{eq:local-divisor} the first two terms on
the right contribute $\ll_s X^{-b_s+o(1)}+X^{-1/(10D)+o(1)}$ in $U^s[X]$.

The terms with $r>R$ contribute $o(R^{-s/D})$ by \eqref{eq:zero-tail}.
For $r\leqslant R$ and $\sigma_\rho\geqslant w/D$, \eqref{eq:strip-sum}
with $Y=1$ and $d=w/D$ gives $O_s(X^{-w/D})$.
For the remaining terms $K_\rho r^s>X^w$. Thus
$r\geqslant Y_\rho=\max\{1,(X^w/K_\rho)^{1/s}\}$ and by
\eqref{eq:simple-each},
\begin{equation*}
 \UG{H_\rho}\ll_{s,\varepsilon}
 X^{-0.9\sigma_\rho}Y_\rho^{-s/D}K_\rho^{-(1-\varepsilon)/D}
 \leqslant X^{-0.9\sigma_\rho-(1-\varepsilon)w/D},
\end{equation*}
where $H_\rho$ is now restricted to these terms. Since $\varepsilon>0$
is arbitrary and $\UG{1_{[X]}}\asymp_s1$, summing by \eqref{eq:zero-mass} gives
\begin{equation}\label{eq:joint-diff}
 \un{\Lambda_0-\GowersWeight{s}{v}{w}-(M_{R_+}-M_R)}
 \ll_{s,v,w} X^{-w/D+o(1)}+o(R^{-s/D}).
\end{equation}
By \eqref{eq:source} at the pole,
$\un{M_{R_+}-M_R}\ll_s R^{-s/D}+X^{-1/(10D)+o(1)}\ll_s R^{-s/D}$,
which proves \eqref{eq:joint-bound}. If $sv<w$, then $v<v_s$ and by
\eqref{eq:ram-asymp},
\begin{equation*}
 \un{\Lambda_0-\GowersWeight{s}{v}{w}}
 =\un{M_{R_+}-M_R}+o(R^{-s/D})
 =(\mathfrak T_s^{1/D}+o(1))R^{-s/D}.
\end{equation*}
This proves \eqref{eq:joint-asymp}. Since
$\un{\Lambda-\Lambda_0}\ll_s X^{-1/(2D)+o(1)}=o(R^{-s/D})$,
both conclusions hold for $\Lambda$.
\end{proof}

\subsection{Changing the sieving limit}

Tao and Ter\"av\"ainen
\cite[Proposition~1.2]{TaTe} gave an upper bound for
$\un{\Lambda_w-\Lambda_z}$. For
$2\leqslant z\leqslant w\leqslant\exp((\log X)^{1/10})$,
Krause, Mousavi, Tao and Ter\"av\"ainen~\cite[Lemma~4.5]{KMTT}
obtained $\un{\Lambda_w-\Lambda_z}\ll_s z^{-1/D}$.
Since $\Lambda_{p+1}-\Lambda_p=\Lambda_p g_p$ for a prime $p$,
\begin{equation*}
 \Lambda_w-\Lambda_z
 =\sum_{z\leqslant p<w}\Lambda_p g_p
 =\Lambda_z\left(\prod_{z\leqslant p<w}(1+g_p)-1\right).
\end{equation*}
If $[z,w)$ contains no prime, both sides of \eqref{eq:cramer}
vanish. If $w/z\to\infty$, the prime number theorem gives
$H_s(z,w)\sim H_s(z,\infty)$. In Theorem~\ref{th:dist} take
$\kappa_s=v_s/(100D^2)$ as in \eqref{eq:sieve-choice}.

\begin{proposition}\label{th:weighted}
For each prime $p\in[z,w)$ let $u_p\in\mathbb C$. As $z\to\infty$,
uniformly for $z<w\leqslant Y_s$ and all choices of the $u_p$, we have
\begin{equation}\label{eq:weighted}
 \un{\sum_{z\leqslant p<w}u_p(\Lambda_{p+1}-\Lambda_p)}^D
 =\big(\frC+O_s(z^{-1})\big)
      \sum_{z\leqslant p<w}\frac{|u_p|^D}{p^{s+1}} .
\end{equation}
\end{proposition}

\subsection{Truncating the sieve weights}
For a set of primes $\mathcal P\subseteq[2,Y_s]$ write
\begin{equation*}
 B_{\mathcal P}=\prod_{p\in\mathcal P}(1+g_p)
   =\sum_{r\mid\prod_{p\in\mathcal P}p}g_r,\qquad
 B_{\mathcal P,R}=\sum_{\substack{r\mid\prod_{p\in\mathcal P}p\\r\leqslant R}}g_r,
 \qquad R=X^{v_s}.
\end{equation*}
For $a>0$, writing $U=Y_s^a$, we have
\begin{align*}
 |B_{\mathcal P}(n)-B_{\mathcal P,R}(n)|
 &\leqslant\sum_{\substack{r>R,\ r\ \mathrm{squarefree}\\
               p\mid r\Rightarrow p\in\mathcal P}}
             (r/R)^a|g_r(n)|\\
 &\leqslant R^{-a}\prod_{p\leqslant Y_s}(1+p^a|g_p(n)|)
 \leqslant R^{-a}(1+U)^{\omega(n)}
                   \prod_{p\leqslant Y_s}(1+U/(p-1))\\
 &\leqslant R^{-a}(1+U)^{\omega(n)}
                   \exp(O(U\log\log X)).
\end{align*}
Here $\omega(n)$ is the number of distinct prime divisors of $n$
and $|g_p(n)|$ is $1$ or $1/(p-1)$ according as $p\mid n$ or
$p\nmid n$. With $a$ as in \eqref{eq:sieve-choice}, $A=(1+U)^D\ll_s(\log X)^{1/4}$. Thus
\begin{align*}
 \frac1X\sum_{n\leqslant X}A^{\omega(n)}
 &=\frac1X\sum_{n\leqslant X}\sum_{d\mid n}
                   \mu^2(d)(A-1)^{\omega(d)}\\
 &\leqslant \prod_{p\leqslant X}(1+(A-1)/p)
 \leqslant\exp(O_s((\log X)^{1/4}\log\log X)).
\end{align*}
Each integer in $[X]$ occurs at a fixed vertex of $O_s(X^s)$
cubes. Hence by H\"older's inequality
$\un{f}^D\ll_s X^{-1}\sum_{n\leqslant X}|f(n)|^D$.
Hence, uniformly in $\mathcal P$, \eqref{eq:sieve-decay} gives
\begin{equation}\label{eq:cut-small}
 \un{B_{\mathcal P}-B_{\mathcal P,R}}
 \ll_s R^{-a}\exp\big(O_s((\log X)^{1/4}\log\log X)\big)
 \ll_s Y_s^{-10D}.
\end{equation}

For squarefree $r_\nu$ let $m=[r_\nu:\nu\in V]$ be their least
common multiple and $S_p=\{\nu:p\mid r_\nu\}$. By \eqref{eq:Fus}
the complete cube average of the $g_{r_\nu}$ is
$\prod_{p\mid m}a_p(S_p)$. Since $r_\nu=\prod_{p:\nu\in S_p}p$,
Lemma~\ref{lem:local} gives
\begin{equation}\label{eq:weighted-lcm}
 \sum_{(r_\nu)}m^{1/2}\prod_{p\mid m}|a_p(S_p)|
 =\prod_p\left(1+p^{1/2}\sum_{\varnothing\ne S\subseteq V}
                     |a_p(S)|\right)\ll_s1,
\end{equation}
since the inner sum is $O_s(p^{-3})$. If some $r_\nu>R$, then
$m>R$. Thus extending the sums in the complete average in
\eqref{eq:average-period} to all squarefree denominators with any
coefficients of modulus at most one costs $O_s(R^{-1/2})$.

\subsection{Covers of the cube}

Taking $h=0$ and $t\ne0$ in the definition of $\beta_p(V)$ gives
$\beta_p(V)>0$. Since $\beta_p(V)=1+O_s(p^{-3})$ by
\eqref{eq:full}, the product defining $\frC$
converges absolutely to a positive number and
$C_s(z):=\prod_{p<z}\beta_p(V)=\frC(1+O_s(z^{-2}))$.

\begin{proof}[Proof of Proposition~\ref{th:weighted}]
Put $I=[z,w)\cap\PP$, $d=s+1$ and
$M_0=\sum_{p\in I}|u_p|^D p^{-d}$. If $M_0=0$ there is nothing
to prove. By homogeneity we may take $\max_{p\in I}|u_p|=1$,
so $M_0\geqslant Y_s^{-d}$.

Expanding $\Lambda_p g_p=\Lambda_z g_p\prod_{z\leqslant q<p}(1+g_q)$
places $p$ as the largest prime in each product. Hence
\begin{equation}\label{eq:max}
 \sum_{p\in I}u_p(\Lambda_{p+1}-\Lambda_p)
 =\Lambda_z\sum_{\varnothing\ne J\subseteq I}
                       u_{\max J}\prod_{p\in J}g_p .
\end{equation}
Thus $g_r$ has coefficient $u_p$ if its largest prime factor $p$
lies in $I$, and zero otherwise. Truncating at $r\leqslant R$ costs
$O_s(Y_s^{1-10D})$ in the norm by \eqref{eq:cut-small}. Since the
original norm is $\ll Y_s\log Y_s$ by Mertens' theorem, the total
error in the $D$th power on completing the sums is, by
\eqref{eq:average-period} and \eqref{eq:weighted-lcm},
\begin{equation*}
 \ll_s Y_s^{1-10D}(Y_s\log Y_s)^{D-1}
      +R^{2D}/X+R^{-1/2}
 \ll_s Y_s^{-d-2}\leqslant M_0/z^2,
\end{equation*}
since $R^{2D}\leqslant X^{1/2}$ and $Y_s=X^{o(1)}$.

Taking the subset $J_\nu$ in \eqref{eq:max} at the vertex $\nu$,
write $\bigcup_\nu J_\nu=\{p_1<\cdots<p_k\}$ and
$S_i=\{\nu:p_i\in J_\nu\}$. Then $S_1\cup\cdots\cup S_k=V$.
Conversely $J_\nu=\{p_i:\nu\in S_i\}$. By the Chinese remainder
theorem the term corresponding to these subsets and primes is
\begin{equation*}
 C_s(z)\prod_{\nu\in V}\mathcal C^{|\nu|}u_{\max J_\nu}
        \prod_{i=1}^k a_{p_i}(S_i),
\end{equation*}
where $\mathcal C$ denotes complex conjugation. For $k=1$ we have
$S_1=V$. Since either parity occurs $D/2$ times, the sum of
these terms is, by \eqref{eq:full},
\begin{equation*}
 C_s(z)\sum_{p\in I}|u_p|^Da_p(V)
 = C_s(z)(M_0+O_s(M_0/z)).
\end{equation*}

Suppose now that $k\geqslant2$ and $a_{p_i}(S_i)\ne0$ for every $i$.
Since $\max J_\nu=p_i$ if and only if $\nu\in S_i\smn\bigcup_{j>i}S_j$,
\begin{equation*}
 \left|\prod_{\nu\in V}\mathcal C^{|\nu|}u_{\max J_\nu}\right|
 =\prod_{i:\alpha_i>0}|u_{p_i}|^{D\alpha_i},
 \qquad
 \alpha_i=\frac1D\left|S_i\smn\bigcup_{j>i}S_j\right|,
 \qquad \sum_i\alpha_i=1.
\end{equation*}

Write $j_i=r_{p_i}(S_i)-1$. If $\alpha_i<1$, then $j_i>s\alpha_i$
by Lemma~\ref{lem:local} for proper $S_i$, and by $j_i=s$ for
$S_i=V$. Hence, for
$0<\alpha_i<1$, H\"older's inequality and the prime number
theorem give
\begin{align*}
 \sum_{p\in I}|u_p|^{D\alpha_i}p^{-1-j_i}
 &\leqslant M_0^{\alpha_i}
  \left(\sum_{p\geqslant z}p^{-1-(j_i-s\alpha_i)/(1-\alpha_i)}\right)^{1-\alpha_i}\\
 &\ll_s M_0^{\alpha_i}z^{s\alpha_i-j_i}(\log z)^{\alpha_i-1}.
\end{align*}
For $\alpha_i=0$ we use the same bound for the unweighted
prime sum. If $\alpha_i=1$, then $S_i=V$ and $j_i=s$, so the
sum is exactly $M_0$. The implied constant is uniform since the
possible pairs $(j_i,\alpha_i)$ form a finite set.

As the $S_i$ cover $V$, we have by Lemma~\ref{lem:local} and
$2^a+2^b\leqslant2^{a+b-1}$ for $a,b\geqslant2$,
\begin{equation}\label{eq:cover}
 2^s\leqslant\sum_i|S_i|\leqslant\sum_i2^{j_i}
       \leqslant2^{\sum_i j_i-k+1}.
\end{equation}
Hence $\sum_i j_i\geqslant s+k-1$. For fixed $S_i,j_i$ we bound
$|a_{p_i}(S_i)|\ll_s p_i^{-1-j_i}$ and drop the ordering and rank
restrictions. The sum over $p_1,\ldots,p_k$ is then at most
\begin{equation*}
 C^k\prod_{i=1}^k M_0^{\alpha_i}z^{s\alpha_i-j_i}
      (\log z)^{\alpha_i-1}
 = C^kM_0z^{s-\sum_i j_i}(\log z)^{1-k},
\end{equation*}
for some $C=C(s)$. There are at most $2^{Dk}s^k$ choices of
the $S_i,j_i$. By \eqref{eq:cover} the terms with $k\geqslant2$
contribute in absolute value
\begin{equation*}
 \ll_s M_0\sum_{k\geqslant2}(2^D s C)^k(z\log z)^{1-k}
 \ll_s M_0/(z\log z).
\end{equation*}
This proves \eqref{eq:weighted} since $C_s(z)=\frC+O_s(z^{-2})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dist}]
Taking $u_p=1$ in \eqref{eq:weighted} gives \eqref{eq:cramer}.
For $\mathcal P_z=\{p:p<z\}$, the sum $M_R-B_{\mathcal P_z,R}$
consists of the $g_r$ with $r\leqslant R$ and some prime divisor
$p\geqslant z$. Complete the average by \eqref{eq:average-period}
and \eqref{eq:weighted-lcm}. Restricting the prime divisors to
$p<w$ gives the preceding sum over covers with $u_p=1$. Its bounds
are uniform in $w$, so by absolute convergence as $w\to\infty$,
\begin{equation}\label{eq:ramdistance}
 \un{M_R-B_{\mathcal P_z,R}}^D
 =\big(\frC+O_s(z^{-1})\big)H_s(z,\infty)
  +O_s(R^{2D}/X+R^{-1/2}).
\end{equation}
The last error is $O_s(X^{-v_s/2})$. For $z\leqslant Y_s$,
\eqref{eq:cut-small} allows us to replace $B_{\mathcal P_z,R}$ by
$\Lambda_z$ with error $O_s(Y_s^{-10D})$ in the norm and hence in
its $D$th power by \eqref{eq:ramdistance}. By the prime number theorem,
\begin{equation}\label{eq:pnt}
 H_s(z,\infty)\sim\int_z^\infty\frac{dt}{t^{s+1}\log t}
                 \sim\frac{1}{s z^s\log z}.
\end{equation}
Both errors are therefore $O_s(H_s(z,\infty)/z)$.
If $\un{H-M_R}\leqslant1$, replacing $M_R$ by $H$ costs
$O_s(\un{H-M_R})$ in the $D$th power. By
\eqref{eq:simple-log}, \eqref{eq:simple-ex} and \eqref{eq:simple-qrh},
\begin{equation*}
 \un{H-M_R}\ll
 \begin{cases}
 (\log X)^{-A}& H=\Lambda,\\
 \exp(-c\sqrt{\log X})&H=\Lambda+E_*,\\
 X^{-\sigma_{\rm p}+o(1)}&H=\Lambda,\quad \mathrm{QRH}(\theta).
 \end{cases}
\end{equation*}
Take $A>B(s+1)+1$ in the first estimate and $(s+1)c_s<c$
in the second. By \eqref{eq:pnt} each bound is
$O(H_s(z,\infty)/z)$ in the corresponding range of
Theorem~\ref{th:dist}. This gives \eqref{eq:prime}, also with
$\Lambda_0$ in place of $\Lambda$.
\end{proof}

Taking all squarefree denominators, we obtain by
\eqref{eq:average-period} and \eqref{eq:weighted-lcm}
\begin{align*}
 \un{M_R}^D
 &=\prod_p\left(\sum_{S\subseteq V}a_p(S)\right)
       +O_s(R^{2D}/X+R^{-1/2})\\
 &=\prod_p\beta_p(V)+O_s(X^{-v_s/2})
 =\frC+O_s(X^{-v_s/2}).
\end{align*}
Since $\sigma_{\rm p}\leqslant b_s\leqslant v_s/D<v_s/2$,
it follows from Theorem~\ref{th:uniform} that
\begin{equation}\label{eq:raw-norm}
 \un{\Lambda}^D=\frC+
 \begin{cases}
 O_{s,A}((\log X)^{-A}) &\text{unconditionally, for all $A>0$},\\
 O_s(\exp(-c\sqrt{\log X}))&\text{if \eqref{eq:exception-window} is empty},\\
 O_{s,\theta,\delta}(X^{-\delta})&\text{under $\mathrm{QRH}(\theta)$},
 \end{cases}
\end{equation}
where $c=c(s)>0$ and $0<\delta<\sigma_{\rm p}$ with $v=v_s$
in \eqref{eq:simple-qrh}. The first estimate also follows by
applying Leng \cite[Theorem~5]{Leng} to the pairwise independent
forms $L_\omega$, $\omega\in V$, on the polytope
$1\leqslant L_\omega\leqslant X$.

One can also deduce \eqref{eq:simple-log} directly from a sieve
approximation. Fix $0<v\leqslant v_s$, put $R=X^v$ and take
$w=\lfloor\exp((\log\lfloor X\rfloor)^{1/10})\rfloor+1$.
Apply Green and Sawhney \cite[Proposition~4.4]{GS} with their
parameter $X'=\lfloor X\rfloor^2$, order $s$ and exponent
$A'=\max\{1,DA\}$. Their interval has length $\sqrt{X'}=\lfloor X\rfloor$
and their sieve product is over the primes $\ell<w$. Taking
the $D$th root gives
$\un{\Lambda_0-\Lambda_w}\ll_{s,A}(\log X)^{-A}$.
Every denominator in $M_R-B_{\mathcal P_w,R}$ has a prime divisor
at least $w$, so \eqref{eq:average-period} and \eqref{eq:weighted-lcm}
give $\un{M_R-B_{\mathcal P_w,R}}^D\ll_s w^{-1/2}+R^{2D}/X$.
With $Y_s$ as in \eqref{eq:sieve-choice} for this $v$, we have
$w\leqslant Y_s$ for large $X$. The proof of \eqref{eq:cut-small}
applies with $R=X^v$, giving
\begin{equation*}
 \un{\Lambda_0-M_R}\ll_{s,v,A}
 (\log X)^{-A}+Y_s^{-10D}+(w^{-1/2}+R^{2D}/X)^{1/D}
 \ll_{s,v,A}(\log X)^{-A}.
\end{equation*}
This also proves \eqref{eq:simple-log} by the definition of $U^s[X]$.

\section{Applications to arithmetic progressions of primes}\label{sec:applications}

\subsection{Fourier coefficients and local factors}\label{sec:coeff}
Fix $k\geqslant3$. Let $\chi_i$ be primitive of conductor $q_i\leqslant R$
for $0\leqslant i<k$, and put $n_i=a+id$, $F=[q_0,\ldots,q_{k-1}]$.
Grouping the products of the terms $b_{\chi_i}(c_i,h_i)e(-c_i n_i/h_i)$
in \eqref{eq:induced-gauss} according to
$\boldsymbol\xi=-\sum_i(c_i/h_i)(1,i)$ gives
\begin{equation}\label{eq:az-expansion}
 \prod_{i<k}F_{\chi_i,R}(n_i)=
 \sum_{\boldsymbol\xi\in(\mathbb Q/\mathbb Z)^2}
 A(\boldsymbol\xi)e(\xi_1a+\xi_2d).
\end{equation}
Let $r$ be the largest divisor of $\operatorname{ord}(\boldsymbol\xi)$
coprime to $F$ and $\Xi=\{\boldsymbol\xi\in\operatorname{supp}A:U\leqslant r<2U\}$
for $U\geqslant1$.

\begin{lemma}\label{lem:az-abounds}
On $\operatorname{supp}A$ we have $\operatorname{ord}(\boldsymbol\xi)\mid Fr$
and $Fr\leqslant R^k$. With counting measure on $\Xi$,
\begin{equation}\label{eq:az-abounds}
 \|A\|_\infty\ll_{k,\varepsilon}F^{-1/(3k)+\varepsilon}U^{-1+\varepsilon},
 \qquad
 \|A\|_2\ll_{k,\varepsilon}F^\varepsilon U^{1/2+\varepsilon}.
\end{equation}
\end{lemma}

\begin{proof}
Each $h_i=q_i d_i$ with $d_i$ squarefree and $(d_i,q_i)=1$.
Thus the part of $[h_0,\ldots,h_{k-1}]$ supported on primes dividing
$F$ equals $F$. Hence $\operatorname{ord}(\boldsymbol\xi)\mid Fr$
and $Fr\mid[h_0,\ldots,h_{k-1}]\leqslant R^k$. For fixed $d_i$ the
contribution to $A(\boldsymbol\xi)$ is the Fourier coefficient at
$\boldsymbol\xi$ of
\begin{equation}\label{eq:ap-fixed-divisors}
 \prod_{i<k}\frac{q_i}{\varphi(q_i)}\chi_i(n_i)
 \prod_{p\mid\prod_i d_i}\prod_{i:p\mid d_i}g_p(n_i),
 \qquad g_p(n)=-\frac{c_p(n)}{p-1}.
\end{equation}
For $p^e\Vert F$ let $I=\{i:p\mid q_i\}$ and let $\psi_i$ be the
$p$-component of $\chi_i$, viewed modulo $p^e$. Put
\begin{equation*}
 C_{p^e}(u,w)=\E_{a,d\bmod p^e}
 \prod_{i\in I}\psi_i(a+id)\,e(-(ua+wd)/p^e).
\end{equation*}
For $e=1$ we may assume $p>k$. Writing $a=td$ for $d\ne0$ gives
\begin{equation*}
 C_p(u,w)=\frac1{p^2}\sum_{t\bmod p}\prod_{i\in I}\psi_i(t+i)
 \sumstar_{d\bmod p}\prod_{i\in I}\psi_i(d)\,e(-d(ut+w)/p)+O(1/p).
\end{equation*}
The inner sum is bounded by $\sqrt p$ for a nonprincipal product
character and equals $p1_{ut+w=0}-1$ otherwise. Thus
$C_p(u,w)\ll_k p^{-1/2}$ except possibly for a principal product at
$(0,0)$. Writing $\psi_i=\psi^{b_i}$ for a generator $\psi$, $0<b_i<p-1$,
the Weil bound~\cite[Theorem~11.23]{ik} gives
$|\sum_t\psi(\prod_{i\in I}(t+i)^{b_i})|\ll_k\sqrt p$ since the
$t+i$ are distinct. This proves the same bound in the remaining case.

For $e\geqslant2$ put $j=\lfloor e/2\rfloor$. Since $2(e-j)\geqslant e$,
$\psi_i(1+p^{e-j}z)=e(c_i z/p^j)$ for some $c_i\bmod p^j$.
Choose $i_0$ with $p^e\mid q_{i_0}$. By primitivity $p\nmid c_{i_0}$
on restricting to $1+p^{e-1}\mathbb Z$. On the unit locus, averaging
$a\mapsto a+p^{e-j}z$ over $z\bmod p^j$ forces
$\sum_{i\in I}c_i/(a+id)\equiv u\pmod{p^j}$, whence
\begin{equation*}
 G_d(a)=-u\prod_{i\in I}(a+id)+
 \sum_{i\in I}c_i\prod_{l\in I\setminus\{i\}}(a+ld)
 \equiv0\pmod{p^j}.
\end{equation*}
For $h=\operatorname{ord}_p d<e$, the valuation $b$ of the content of
$G_d$ is at most $(k-1)h+\operatorname{ord}_p((k-1)!)$ by evaluation
at $-i_0d$, since $\prod_{l\in I\setminus\{i_0\}}|l-i_0|$
divides $i_0!(k-1-i_0)!$. For any integral polynomial $P$ of degree at most $k$
with a coefficient prime to $p$ and $l\geqslant1$,
\begin{equation}\label{eq:root-count}
 p^{-l}\#\{x\bmod p^l:P(x)\equiv0\pmod{p^l}\}
 \leqslant k\,p^{-\lceil l/k\rceil}.
\end{equation}
Indeed, for $k+1$ roots distinct modulo $p^{\lceil l/k\rceil}$,
each Lagrange denominator has valuation at most
$k(\lceil l/k\rceil-1)<l$, forcing every coefficient to be divisible
by $p$. Applying \eqref{eq:root-count} to $p^{-b}G_d$ for $l=j-b>0$
and the trivial bound otherwise gives, since $j\geqslant e/3$,
\begin{equation*}
 |C_{p^e}(u,w)|\ll_k p^{-e}+\sum_{h=0}^{e-1}p^{-h-j/k+(k-1)h/k}
 \ll_k p^{-e/(3k)}.
\end{equation*}
The factors $g_p(n_i)$ have Fourier mass one, so convolution preserves
these bounds. Apart from the factors $q_i/\varphi(q_i)$ the local
$\ell^2$ norm is at most one by Parseval.

For $p\nmid F$, $p>k$, let $S=\{i:p\mid d_i\}$ and $l=|S|\geqslant1$.
The local coefficient at $\boldsymbol\omega\bmod p$ has modulus
\begin{equation*}
 \frac{\#\{(a_i)\in(\F_p^\times)^S:
        \sum_{i\in S}a_i(1,i)=\boldsymbol\omega\}}{(p-1)^l}
 \leqslant\frac{p^{l-\min(2,l)}}{(p-1)^l}.
\end{equation*}
At zero the terms with $l=1$ vanish. Summing these moduli over all
$S$, including $\varnothing$, gives $1+O_k(p^{-2})$ at zero and
$O_k(p^{-1})$ otherwise. Primes $p\leqslant k$ outside $F$ cost $O_k(1)$.

Write $\boldsymbol\xi=\boldsymbol\eta+\boldsymbol\zeta$ uniquely with
$F\boldsymbol\eta=0$ and $\operatorname{ord}(\boldsymbol\zeta)=r$.
For fixed $\boldsymbol\zeta$ take norms in $\boldsymbol\eta$ before
summing over $(d_i)$. By the Chinese remainder theorem the local norms
multiply. Dropping the bounds $d_i\leqslant R/q_i$ in the majorants
and allowing at most $2^k$ choices per $p\mid F$, we get
\begin{align*}
 \max_{F\boldsymbol\eta=0}|A(\boldsymbol\eta+\boldsymbol\zeta)|
 &\ll_{k,\varepsilon}F^{-1/(3k)+\varepsilon}r^{-1+\varepsilon},\\
 \sum_{F\boldsymbol\eta=0}|A(\boldsymbol\eta+\boldsymbol\zeta)|^2
 &\ll_{k,\varepsilon}F^{2\varepsilon}r^{-2+2\varepsilon},
\end{align*}
since the local frequencies outside $F$ are nonzero precisely at $p\mid r$.
Here we used $C^{\omega(Fr)}\ll_{C,\varepsilon}(Fr)^\varepsilon$ and
$\prod_i(q_i/\varphi(q_i))\ll_{k,\varepsilon}F^\varepsilon$.
There are at most $r^2$ choices for $\boldsymbol\zeta$ of order $r$. Thus
\begin{equation*}
 \|A\|_2^2\ll_{k,\varepsilon} F^{2\varepsilon}
 \sum_{U\leqslant r<2U}r^2r^{-2+2\varepsilon}
 \ll_{k,\varepsilon}F^{2\varepsilon}U^{1+2\varepsilon}.\qedhere
\end{equation*}
\end{proof}

\begin{lemma}\label{lem:constant}
We have $A(\mathbf0)=\mathfrak B(\boldsymbol\chi)+O_k(R^{-1/(6k)})$,
with error $O_k(R^{-1/2})$ for $F=1$, where
\begin{equation}\label{eq:char-mean}
 \mathfrak B(\boldsymbol\chi)=
 \left(\frac F{\varphi(F)}\right)^k\prod_{\ell\nmid F} b_{k,\ell}\,
 \E_{a,d\bmod F}1_{(\prod_i n_i,F)=1}\prod_i\chi_i(n_i).
\end{equation}
\end{lemma}

\begin{proof}
Let $C(\mathbf d)$ be the mean of \eqref{eq:ap-fixed-divisors} over a
period and put $H=[d_0,\ldots,d_{k-1}]$. For $\alpha=1/(6k)$ the
local sum of $|C(\mathbf d)|H^\alpha$ at $p>k$, $p\nmid F$, is
$1+O_k(p^{-2+\alpha})$ by the proof of Lemma~\ref{lem:az-abounds}.
At $p^e\Vert F$ it is $\ll_k p^{-1/2+\alpha}$ for $e=1$ and
$\ll_k p^{-e/(3k)+\alpha}$ otherwise, hence $\ll_k p^{-e/(4k)}$.
Since $d_i>R/q_i$ implies $H>R/F$,
\begin{equation}\label{eq:ap-zero-mean}
 \left|A(\mathbf0)-\sum_{\mathbf d}C(\mathbf d)\right|
 \leqslant(F/R)^\alpha\sum_{\mathbf d}|C(\mathbf d)|H^\alpha
 \ll_k (F/R)^\alpha F^{-1/(4k)+1/(12k)}=R^{-\alpha}.
\end{equation}
For $F=1$ we may take $\alpha=1/2$. The unrestricted sum over squarefree
$d_i$ coprime to $q_i$ converges absolutely and factors over primes. At each $p\nmid q_i$ summing
the two choices gives $1+g_p(n_i)=(1-1/p)^{-1}1_{p\nmid n_i}$.
For $p\mid q_i$ the normalized character already imposes this condition.
Thus the sum equals \eqref{eq:char-mean} by \eqref{eq:ordinary-series}.
\end{proof}

\subsection{Counting prime progressions}\label{sec:ordinary-count}\label{sec:ordinary-proof}
Let $G=\mathbb Z/p\mathbb Z$ with $p>k$ prime. Fix $0\leqslant t<k$
and suppose $\|g_i\|_\infty\leqslant1$ for $i\ne t$.
For $i\ne t$ the shift $(a,d)\mapsto(a-ih,d+h)$ fixes $L_i$.
By Cauchy's inequality,
\begin{equation*}
 \left|\E_{a,d}\prod_{j<k}g_j(L_j)\right|^2
 \leqslant\E_{a,d}\left|\E_h\prod_{j\ne i}g_j(L_j+(j-i)h)\right|^2
 =\E_{a,d,h}\prod_{j\ne i}\Delta_{(j-i)h}g_j(L_j).
\end{equation*}
Iterate over $i\ne t$. Since the $(t-i)h_i$ are independent and uniform,
we obtain by homogeneity
\begin{equation}\label{eq:gvn}
 \left|\E_{a,d\in G}\prod_{i<k}g_i(a+id)\right|
 \leqslant\|g_t\|_{U^{k-1}(G)}\prod_{i\ne t}\|g_i\|_\infty .
\end{equation}
Any phase $e((ua+wd)/p)$ can be absorbed into two factors distinct
from $g_t$, as any two of the forms are independent.
For a progression $I\subseteq[0,p-1]$ of step $b$ prime to $p$,
\begin{equation*}
 \left\|\widehat{1_I(n)e(\omega n)}\right\|_1
 \leqslant\frac1p\sum_{\xi\bmod p}
 \min\{|I|,\|b(\omega-\xi/p)\|^{-1}\}\ll\log p.
\end{equation*}
Partial summation gives the same bound with a weight of bounded
supremum and total variation along $I$.

\begin{proof}[Proof of Corollary~\ref{th:ordinary}]
Take $s=k-1$, $v=v_s$, $R=X^v$ and $G$ as in Theorem~\ref{th:uniform}.
With $K,L_i$ as in Section~\ref{sec:intro-ordinary} put
\begin{equation*}
 N_k(X,H)=\sum_{(a,d)\in K\cap\mathbb Z^2}
 \prod_{i<k}\frac{H(L_i(a,d))}{\log L_i(a,d)},\qquad
 N_k(X)=N_k(X,\Lambda_0).
\end{equation*}
For $H=M_R$ or $\mathcal E_R$ put $B=|\Lambda_0|+|H|$ and
$E=\UG{\Lambda_0-H}$. Telescope at $L_t$ and expand $1_{[1,X]}(d)$
and $1_{[2,X]}(L_t)/\log L_t$ (extended by zero) in Fourier series.
Since $a+(k-1)d\leqslant kX<p$ for $a,d\in[X]$, by \eqref{eq:gvn}
and \eqref{eq:local-divisor},
\begin{equation}\label{eq:ap-direct}
 |N_k(X)-N_k(X,H)|\ll_k X^2(\log X)^2 E\|B\|_\infty^{k-1}
 \ll_k X^{2+o(1)}E .
\end{equation}
For $0<E\leqslant1$ restrict the other factors to $B(L_i)\leqslant E^{-1/(4k)}$.
By \eqref{eq:local-divisor},
\begin{equation*}
 \E_{n\in G}B(n)^{3k}\ll_k \frac{(\log X)^{9k}}p
 \sum_{n\leqslant X}\tau_{2^{3k}}(n)\ll_k(\log X)^{O_k(1)},
\end{equation*}
since $\tau(n)^{3k}\leqslant\tau_{2^{3k}}(n)$. Hence by
$1_{B>E^{-1/(4k)}}\leqslant E^{1/2}B^{2k}$ and H\"older's inequality,
\begin{align}
 |N_k(X)-N_k(X,H)|&\ll_k X^2(\log X)^2E^{1-(k-1)/(4k)}
 +p^2 E^{1/2}\sum_{i<k}\E_{a,d} B(L_i)^{2k}\prod_{l<k}B(L_l)\notag\\
 &\ll_k X^2(\log X)^{O_k(1)}E^{1/2}.\label{eq:ap-transfer}
\end{align}

In the expansion of $N_k(X,\mathcal E_R)$ choose $-E_*$
at the positions $i\in J\subseteq\{0,\ldots,k-1\}$. For $H=M_R$ or when
$\beta_*$ is absent take only $J=\varnothing$. With $\chi_i=\chi_*$
on $J$ and $\chi_i=1$ elsewhere, \eqref{eq:az-expansion} gives the term
\begin{equation}\label{eq:ap-final-expansion}
 (-1)^{|J|}\sum_{\boldsymbol\xi}A(\boldsymbol\xi)
 \sum_{(a,d)\in K\cap\mathbb Z^2} e(\xi_1a+\xi_2d)
 \frac{\prod_{i\in J}1_{I_X}(L_i)L_i^{\beta_*-1}}{\prod_{i<k}\log L_i}.
\end{equation}
The quotient has bounded supremum and variation on every horizontal
or vertical section of $K$. For $\boldsymbol\xi\ne\mathbf0$ some
$\|\xi_i\|\geqslant R^{-k}$ by Lemma~\ref{lem:az-abounds}, and
$\sum|A(\boldsymbol\xi)|\leqslant R^k$ by \eqref{eq:scalar-mass}.
Thus partial summation bounds the nonzero frequencies by $O_k(XR^{2k})$.
At zero, summation in each variable replaces the inner sum by the
integral of the quotient over $K$ with error $O_k(X)$. Since $2kv<1/2$, taking
$H=M_R$ under $\mathrm{QRH}(\theta)$ gives, by Lemma~\ref{lem:constant},
\eqref{eq:ap-direct} and \eqref{eq:simple-qrh},
\begin{equation*}
 N_k(X)-\mathfrak S_k I_k\ll_{k,\theta}
 X^{2-\min\{b_s,1-\theta\}+o(1)}+X^2 R^{-1/2},
\end{equation*}
which proves \eqref{eq:ordinary-intro} since $b_s\leqslant v/2^s$.

For $H=\mathcal E_R$, by \eqref{eq:ap-transfer} and \eqref{eq:simple-ex}
we may replace $\Lambda_0$ by $H$ at cost $O_k(X^2\exp(-c_k\sqrt{\log X}))$.
By Lemma~\ref{lem:constant} replacing each $A(\mathbf0)$ by
$\mathfrak B(\boldsymbol\chi)$ costs $O_k(X^2R^{-1/(6k)})$.
When $\beta_*$ exists the proportion of admissible pairs modulo $q_*$
is $(\varphi(q_*)/q_*)^k\prod_{\ell\mid q_*}b_{k,\ell}$, so
\begin{equation*}
 \mathfrak B(\boldsymbol\chi)=\mathfrak S_k
 \E_{u,w}^*\prod_{i\in J}\chi_*(u+iw)
\end{equation*}
also for $J=\varnothing$. Summing over $J$ gives the integrand
\begin{equation*}
 \frac{\mathfrak S_k}{\prod_{i<k}\log L_i(x,y)}
 \E_{u,w}^*\prod_{i<k}\big(1-\chi_*(u+iw)1_{I_X}(L_i(x,y))
 L_i(x,y)^{\beta_*-1}\big),
\end{equation*}
as claimed. In the absence of $\beta_*$ only the term $\mathfrak S_k I_k$ remains.
\end{proof}

The corresponding weighted asymptotic follows by omitting the logarithms
in the denominators.

For $(x,y)\in K$ with $x>\sqrt X$,
\begin{equation*}
 0\leqslant\prod_{i<k}(\log L_i)^{-1}-(\log X)^{-k}
 \ll_k(\log X)^{-k-1}\log(X/x).
\end{equation*}
The range $x\leqslant\sqrt X$ contributes $O_k(X^{3/2})$.
Integrating and restricting to $x+(k-1)y\leqslant X/2$ for the lower bound
gives $I_k-X^2/(2(k-1)(\log X)^k)\asymp_k X^2/(\log X)^{k+1}$.

\subsection{Exceptional common differences and real zeros}\label{sec:hdproof}
For $1\leqslant h\leqslant X$ with $W_k\mid h$, we have
\begin{equation*}
 \mathfrak S_k(h)\geqslant\prod_{\ell\leqslant k}
 (1-1/\ell)^{1-k}\prod_{\ell>k}(1-k/\ell)(1-1/\ell)^{-k}
 \gg_k1.
\end{equation*}
We call such $h$ admissible.
For almost all admissible $h\leqslant H$ the Hardy--Littlewood asymptotic
follows from Matom\"aki, Radziwi\l\l, Shao, Tao and Ter\"av\"ainen
\cite[Theorem~1.5]{MRSTT} for $X^{1/3+\varepsilon}\leqslant H
\leqslant X^{1-\varepsilon}$ and from \cite{GTlinear,GTmobius,GTZ}
for $H=X$. For Goldbach representations Bhowmik and Grimmelt
\cite[Theorem~8.2]{BG} deduced a zero-free region from two-sided
bounds on even multiples of a conductor.

Put $Y=(k+1)X$, $s\in\{k-1,k\}$, $D=2^s$, $v=v_s$, $R=Y^v$
and $Q=X^u$ with $0<u<v/2$. Take $G$ at scale $Y$ and let $\mathcal Z(Q)$
consist of the pairs $(\chi,\rho)$ in \eqref{eq:first-model} satisfying
$\max(q,|\Im\rho|)\leqslant Q$, counted with multiplicity. Then
\begin{equation*}
 V(n)=1_{I_Y}(n)\left(M_R(n)-
   \sum_{(\chi,\rho)\in\mathcal Z(Q)} n^{\rho-1}F_{\chi,R}(n)\right),
 \qquad \|V\|_\infty\leqslant Y^{o(1)}
\end{equation*}
by \eqref{eq:local-divisor} and \eqref{eq:zero-mass}. Since the omitted
pairs have $K_\rho>Q$, by \eqref{eq:simple-each} and \eqref{eq:zero-mass},
\begin{equation*}
 \UG{\FourierWeight{v}-V}\ll_{k,\varepsilon} Q^{-(1-\varepsilon)/D}
 \sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}Y^{-0.9\sigma_\rho}
 \ll_{k,\varepsilon} Q^{-(1-\varepsilon)/D}.
\end{equation*}
Hence by \eqref{eq:main-unif},
\begin{equation}\label{eq:box-transfer}
 \|\Lambda_0-V\|_{U^s(G)}\ll_{k,u}Y^{-\sigma(s,u)+o(1)},\qquad
 \sigma(s,u)=\min\{b_s,u/D\}.
\end{equation}
For admissible $h$ suppose $(m,\prod_i(a+ih))=1$. Restricting
$n\equiv a\pmod m$ replaces $1-\nu_\ell(h)/\ell$ by $1$ for $\ell\mid m$.
Thus the character sum on the unit classes and the local product are
\begin{equation*}
 Z(x,r)=1-\sum_{(\chi,\rho)\in\mathcal Z(Q)}\chi(r)x^{\rho-1},
 \qquad
 \mathfrak S_{k,m}(h)=\mathfrak S_k(h)
              \prod_{\ell\mid m}(1-\nu_\ell(h)/\ell)^{-1}.
\end{equation*}
Conjugation makes $Z$ real.
Let $\E_r^*$ average uniformly modulo the least common multiple
of $m$ and all conductors in $\mathcal Z(Q)$, subject to
$r\equiv a\pmod m$ and each $r+ih$ being a unit. Admissibility
at the primes outside $m$ ensures that this set is nonempty.

\begin{lemma}\label{lem:fixed-model}
Uniformly for such $h,a$, $1\leqslant m\leqslant X^{1/10}$ and
any subinterval $I$ of $(X,2X]$, we have
\begin{equation}\label{eq:hdbox}
 \sum_{\substack{n\in I\cap\mathbb Z\\n\equiv a\bmod m}}
       \prod_{0\leqslant i<k}V(n+ih)
 =\frac{\mathfrak S_{k,m}(h)}m
 \int_I\E_r^*\prod_{0\leqslant i<k} Z(x+ih,r+ih)\,dx
 +O_{k,u}\left(\frac{X^{1-v/5}}m\right).
\end{equation}
The formula also holds if we retain any subset of the zero terms
in both $V$ and $Z$. For the empty subset the weight on this
interval is $M_R$ and $Z=1$.
\end{lemma}

\begin{proof}
For large $X$ all $n+ih$ lie in $[Y^{9/10},Y]$.
At each position choose $(\chi_i,\rho_i)$ from $\mathcal Z(Q)$
or take the pole $(1,1)$. Put $F=[q_0,\ldots,q_{k-1}]$ for the
least common multiple of the conductors and
$W=\prod_iY^{-0.9(1-\Re\rho_i)}$. For fixed Ramanujan denominators
$d_i\leqslant R/q_i$ squarefree with $(d_i,q_i)=1$, the arithmetic factor in
\eqref{eq:ap-fixed-divisors}, with $a,d$ replaced by $n,h$ and multiplied
by $1_{n\equiv a\bmod m}$, has period $\leqslant mR^k$ and modulus
$\leqslant Y^{o(1)}$. Denote its mean by $C(\mathbf d)/m$.
The factor $\prod_i(x+ih)^{\rho_i-1}$ has supremum $O_k(W)$ and
variation $O_k(WQ)$ on $I$. Replacing the sum by the mean times the
integral costs $O_k(WmR^kQY^{o(1)})$ by partial summation. Summing
over the tuples gives a total error, by \eqref{eq:zero-mass},
\begin{equation*}
 \ll_k mR^{2k}QY^{o(1)}\sum_{(\chi_i,\rho_i)_{i<k}} W
 \ll_k X^{1/10+2kv+u+o(1)}
 \ll_k X^{1/2},
\end{equation*}
since $(2k+1/2)v_s\leqslant17/64$ for $s\in\{k-1,k\}$.

In $C(\mathbf d)$ we average conditionally on $n\equiv a\bmod m$.
For $\ell>k$ and $\ell\nmid mhF$, a single factor
$g_\ell(n+ih)$ has mean zero. For $l\geqslant2$ such factors,
the roots $-ih$ are distinct and the mean of the modulus is
\begin{equation*}
 \frac l{\ell(\ell-1)^{l-1}}+
 \frac{\ell-l}{\ell(\ell-1)^l}\ll_k\ell^{-2}.
\end{equation*}
At $\ell\mid mhF$ each nonempty product is bounded by the modulus
of one Ramanujan factor. The latter has mean $2/\ell$ at a uniform residue
and $1/(\ell-1)$ at a prescribed unit. Hence
\begin{align*}
 \sum_{\mathbf d}|C(\mathbf d)|[d_0,\ldots,d_{k-1}]^{1/2}
 &\ll_k\prod_i\frac{q_i}{\varphi(q_i)}
     \prod_{\ell\mid mhF}(1+O_k(\ell^{-1/2}))
     \prod_{\substack{\ell\nmid mhF\\\ell>k}}(1+O_k(\ell^{-3/2}))\\
 &\ll_k Y^{o(1)},
\end{align*}
since $mhF\leqslant Y^{O_k(1)}$. If $d_i>R/q_i$ for some $i$,
then $[d_0,\ldots,d_{k-1}]>R/Q$. Thus completing the denominator sums
costs $\ll_k X^{1+o(1)}(Q/R)^{1/2}/m\ll_{k,u}X^{1-v/5}/m$.
Using $1+g_\ell(t)=(1-1/\ell)^{-1}1_{\ell\nmid t}$ as in
\eqref{eq:char-mean}, we obtain
\begin{align*}
 \sum_{\mathbf d}C(\mathbf d)
 &=\prod_{\ell\mid m}\left(1-\frac1\ell\right)^{-k}
 \prod_{\ell\nmid m}\frac{1-\nu_\ell(h)/\ell}{(1-1/\ell)^k}
 \ \E_r^*\prod_i\chi_i(r+ih)\\
 &=\mathfrak S_{k,m}(h)\,\E_r^*\prod_i\chi_i(r+ih).
\end{align*}
The average modulo $[m,F]$ is unchanged on adjoining the other
conductors, by equal lifting to higher prime powers and independence
at new primes. Summing the signed terms gives \eqref{eq:hdbox}.
\end{proof}

Put $B=1/u$, so $X=Q^B$. We take $B>198$.
Call a pair in $\mathcal Z(Q)$ exceptional at scale $Q$ if
$(1-\Re\rho)\log Q<1/20$. This differs from \eqref{eq:exception-window}.
By Thorner and Zaman \cite[Proposition~6.2]{TZ}, for $Q\geqslant10$
there is at most one such zero. If it exists, it is real and simple
and belongs to a primitive real character $\chi$ of conductor $q\leqslant Q$.
In this case denote it by $\beta$ and put $y=(1-\beta)\log Q$. Then
$1-\chi(r)x^{\beta-1}\geqslant1-X^{\beta-1}=1-e^{-By}=:\Delta$
for $x\geqslant X$. Otherwise put $\Delta=1$. A prime on the sum
over $\mathcal Z(Q)$ omits the exceptional pair, if present.

Write $N'(t)$ for the number of nonexceptional pairs in
$\mathcal Z(Q)$ with $\sigma_\rho\log Q\leqslant t$. It vanishes
for $t<1/20$. By \cite[Corollary~6.1]{TZ}, for $t\geqslant0$,
\begin{equation*}
 N'(t)\leqslant10^{88}e^{(127+o(1))t},\qquad
 N'(t)\leqslant10^{93}y e^{(198+o(1))t},
\end{equation*}
the second estimate applying only in the exceptional case.
The two $o(1)$ terms are $421\log 10/\log Q$ and $466\log 10/\log Q$.
Here we take one-sided limits at zeros and keep the count constant
beyond $t=(3/20)\log Q$. In the exceptional case $\beta$ is the
largest real zero at scale $Q$. As in Green \cite[Proposition~7.6]{Green},
partial summation gives
\begin{equation*}
 S:=\sideset{}{'}\sum_{(\psi,\rho)\in\mathcal Z(Q)}X^{-\sigma_\rho}
 =B\int_{1/20}^\infty N'(t)e^{-Bt}\,dt
 \leqslant F(B)+o(1),\qquad F(B)=10^{88}\frac{Be^{-(B-127)/20}}{B-127}.
\end{equation*}
Put $H(B)=10^{93}Be^{-(B-198)/20}/(B-198)$. If $\beta$ exists,
the second estimate similarly gives $S/y\leqslant H(B)+o(1)$,
so $S/\Delta=S+S/(e^{By}-1)\leqslant S+S/(By)$. In both cases
\begin{equation}\label{eq:hdmass}
 \frac1{\Delta}\sideset{}{'}\sum_{(\psi,\rho)\in\mathcal Z(Q)}
 X^{-\sigma_\rho}\leqslant F(B)+H(B)/B+o(1).
\end{equation}
By \eqref{eq:ap-B}, for
\begin{equation}\label{eq:ap-u-range}
 0<u\leqslant u_s:=\min\{v_s/3,1/4400\}
\end{equation}
we have $S\leqslant\Delta/16$ for large $X$. Thus for $X\leqslant x\leqslant Y$,
\begin{equation}\label{eq:hdpoint}
 Z(x,r)=1-\chi(r)x^{\beta-1}+\mathcal R(x,r),\qquad
 \frac{15\Delta}{16}\leqslant Z(x,r)\leqslant2-\frac{15\Delta}{16}.
\end{equation}
Here $|\mathcal R(x,r)|\leqslant\Delta/16$ and the term involving
$\chi$ is omitted when there is no exceptional zero.
When $\beta$ exists, Siegel's theorem \cite[Theorem~5.28]{ik} gives,
for every $\xi>0$,
\begin{equation}\label{eq:hd-gap}
 \Delta\gg\min\{1,(1-\beta)\log Q\}\gg_\xi q^{-\xi}.
\end{equation}
In particular $\Delta\gg_\xi X^{-\xi}$ in both cases.

Write $T_k^H$ for $T_k$ with $\Lambda_0$ replaced by a weight
$H$ on $G$. Take $s=k$ and $m=1$.
For $1\leqslant h\leqslant X$ choose $|c_h|\leqslant1$ so that
$c_h(T_k-T_k^H)=|T_k-T_k^H|$ and extend $c_h$ by zero.
By Cauchy's inequality, \eqref{eq:gvn} and H\"older's inequality,
\begin{align*}
 \left|\E_{n,h\in G}c_h\prod_{i<k}g_i(n+ih)\right|^2
 &\leqslant \E_h\left|\E_n\prod_{i<k}g_i(n+ih)\right|^2\\
 &=\E_{z}\E_{n,h}\prod_{i<k}\Delta_zg_i(n+ih)\\
 &\leqslant\prod_{i\ne t}\|g_i\|_\infty^2
       \E_z\|\Delta_zg_t\|_{U^{k-1}(G)}\\
 &\leqslant\prod_{i\ne t}\|g_i\|_\infty^2\|g_t\|_{U^k(G)}^2.
\end{align*}
Telescope with $g_t=\Lambda_0-H$ and expand $1_{(X,2X]}(n)$
in Fourier series at cost $O(\log Y)$. For $i\ne t$ absorb the factors
of $e(an/p)=e(a(n+ih)/p)e(-aih/p)$ into $g_i$ and $c_h$, respectively.
Thus
\begin{equation}\label{eq:hd-transfer}
 \sum_{h\leqslant X}|T_k(X,h)-T_k^H(X,h)|
 \ll_k X^2(\|\Lambda_0\|_\infty+\|H\|_\infty)^{k-1}
       \log(2Y)\|\Lambda_0-H\|_{U^k(G)} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:hdzero}]
Fix $\varepsilon>0$. Take $s=k$, $m=1$ and $0<u\leqslant u_k$
so small that $k2^{k-1}(F(1/u)+uH(1/u))<\varepsilon/8$.
By \eqref{eq:hdpoint} the factors $Z(x,r)$ lie in $[0,2]$ both before
and after deleting the nonexceptional terms. By \eqref{eq:hdmass}
the product in \eqref{eq:hdbox} therefore changes by at most
$k2^{k-1}S<\varepsilon/8$ for large $X$. By \eqref{eq:hd-transfer}
and \eqref{eq:box-transfer}, $|T_k-T_k^V|\leqslant\varepsilon X\mathfrak S_k(h)/4$
except for $O_{k,\varepsilon}(X^{1-\sigma(k,u)+o(1)})$ admissible $h$.
For the remaining admissible $h$, \eqref{eq:hdbox} gives
\begin{equation}\label{eq:ap-onlyexceptional}
 \left|R_k(X,h)-\frac1X\int_X^{2X}
 \E_r^*\prod_{i<k}\big(1-\chi(r+ih)(x+ih)^{\beta-1}\big)\,dx\right|
 \leqslant\varepsilon/2 ,
\end{equation}
where in the absence of an exceptional zero the product is one.

If the exceptional character exists, then for every nonempty
$J\subseteq\{0,\ldots,k-1\}$,
\begin{equation}\label{eq:hd-char}
 \left|\E_r^*\prod_{i\in J}\chi(r+ih)\right|
       \ll_k \left(\frac q{(q,h)}\right)^{-1/3}.
\end{equation}
For $\ell>k$ dividing $q$ but not $h$, the Weil bound
\cite[Theorem~11.23]{ik} for distinct roots $-ih$, with at most
$k$ residues deleted, gives a local average $O_k(\ell^{-1/2})$.
At the other primes bound the local average by one. Since the odd part of $q$ is squarefree
and $16\nmid q$, the product for $d=q/(q,h)$ is
$\ll_k C(k)^{\omega(d)}d^{-1/2}\ll_k d^{-1/3}$.

Expanding the product in \eqref{eq:ap-onlyexceptional} and using
\eqref{eq:hd-char}, we have in the exceptional case
\begin{equation*}
 |R_k(X,h)-1|
 \leqslant\frac{\varepsilon}{2}
   +C_k X^{\beta-1}\left(\frac q{(q,h)}\right)^{-1/3}.
\end{equation*}
Thus $|R_k(X,h)-1|>\varepsilon$ implies the existence of $\beta$ and
\begin{equation}\label{eq:hd-localize}
 (1-\beta)\log X\ll_{k,\varepsilon}1,\qquad
 \frac q{(q,h)}\ll_{k,\varepsilon}1.
\end{equation}
The second condition restricts $h$ to multiples of $q/d$ with
$d\mid q$ and $d\ll_{k,\varepsilon}1$. In particular, unconditionally,
\begin{equation*}
 E_k(X,\varepsilon)\ll_{k,\varepsilon}X^{1-\sigma(k,u)/2}+X/q,
\end{equation*}
where the last term is omitted if there is no exceptional zero
or the first condition in \eqref{eq:hd-localize} fails.

By Siegel's theorem the first condition in \eqref{eq:hd-localize}
forces $q\gg_{k,\varepsilon,A}(\log X)^A$ for each $A>0$, giving
$E_k(X,\varepsilon)\ll_{k,\varepsilon,A}X(\log X)^{-A}$
unconditionally. Under {\rm(1)} it forces
$\log(2q)\gg_{k,\varepsilon}c_*\log X$, giving {\rm(2)}.
Taking $\varepsilon=t-1$ yields {\rm(3)}.

Suppose that {\rm(3)} holds with exponent $\delta$ but {\rm(1)} fails. There are primitive real characters $\chi$ of conductors
$q\to\infty$ with real zeros $\beta$ satisfying
$(1-\beta)\log q\to0$. Take $s=k$, $u=u_k$, $\eta=\sigma(k,u_k)$,
$X=q^A$ with a fixed integer
$A>\max\{1/u,2/\eta,2/\delta\}$. Then $q\leqslant Q$ and
$(1-\beta)\log Q\to0$, so $\beta$ is exceptional at scale $Q$ and
$\Delta=o(1)$. As $(1-\beta)\log Y\to0$ as well, \eqref{eq:hdpoint}
gives $Z(x,r)=1-\chi(r)+o(1)$ uniformly on $[X,Y]$.
For $qW_k\mid h$ all the $\chi(r+ih)$ coincide. The projection
of the conditional measure onto the units modulo $q$ is uniform,
since at every prime dividing $q$ the restrictions reduce to a
single unit condition. Half the units have each sign. Thus
\eqref{eq:hdbox} gives, uniformly on these differences,
\begin{equation*}
 \frac{T_k^V(X,h)}{X\mathfrak S_k(h)}
  =\E_r^*(1-\chi(r))^k+o(1)=2^{k-1}+o(1).
\end{equation*}
Since $t<2^{k-1}$ and $\mathfrak S_k(h)\gg_k1$, any such $h$ with
$R_k(X,h)\leqslant t$ satisfies $|T_k-T_k^V|\gg_{k,t} X$.
Hence by {\rm(3)}, \eqref{eq:hd-transfer} and \eqref{eq:box-transfer},
\begin{equation*}
 \left\lfloor\frac X{q W_k}\right\rfloor
 \ll_{k,t} X^{1-\delta}+\frac1X\sum_{h\leqslant X}|T_k-T_k^V|
 \ll_{k,t} X^{1-\delta}+X^{1-\eta+o(1)},
\end{equation*}
contradicting $1/A<\min(\delta,\eta)$.

Take $s=k$, $u=u_k$ and $m=1$. In the exceptional case
$|\E_r^*\chi(r)|\ll_k q^{-1/3}=o(\Delta)$ uniformly in admissible
$h$. Indeed an odd prime dividing $(q,h)$ gives a vanishing
local average over all units. Otherwise $q/(q,h)\geqslant q/8$
and \eqref{eq:hd-char} applies with $J=\{0\}$. Now use
\eqref{eq:hd-gap} with $\xi=1/6$ and $q\to\infty$, since
each fixed nonprincipal $L$-function is nonzero at one.

Thus $\E_r^* Z(x,r)\leqslant1+\Delta/8$ in both cases by
\eqref{eq:hdpoint}. Using the pointwise bound for the remaining
factors and nonnegativity gives
\begin{equation*}
 \E_r^*\prod_{0\leqslant i<k} Z(x+ih,r+ih)
 \leqslant(1+\Delta/8)(2-15\Delta/16)^{k-1}
 \leqslant 2^{k-1}(1-\Delta/4).
\end{equation*}
Indeed $(1+\Delta/8)(1-15\Delta/32)\leqslant1-11\Delta/32$.
Put $\eta=\sigma(k,u_k)$. By \eqref{eq:hd-gap}, $\Delta\gg_k X^{-\eta/4}$.
Since $\eta<v_k/5$, \eqref{eq:hdbox} gives $T_k^V/(X\mathfrak S_k(h))
\leqslant 2^{k-1}(1-\Delta/8)$. As $X^{-\eta/3}=o(\Delta)$, by
\eqref{eq:hd-transfer} and \eqref{eq:box-transfer},
\begin{align*}
 &\#\{h\leqslant X:W_k\mid h,\ R_k(X,h)\geqslant2^{k-1}-X^{-\eta/3}\}\\
 &\qquad\ll_k \frac1{X\Delta}\sum_{h\leqslant X}|T_k-T_k^V|
 \ll_k X^{1-3\eta/4+o(1)}.
\end{align*}
This proves \eqref{eq:hd-endpoint} with $\delta'_k=\eta/2$.
The implied constant may be ineffective.
\end{proof}

\smallskip
\noindent\emph{Remark.} Let $s=k$, $u=u_k$ and $m=1$.
Under $\mathrm{QRH}(\theta)$, \eqref{eq:hd-transfer} with $H=M_R$,
\eqref{eq:simple-qrh} and \eqref{eq:hdbox} with $Z=1$ give
\begin{equation}\label{eq:hd-moving}
 \sum_{\substack{h\leqslant X\\ W_k\mid h}}|R_k(X,h)-1|
 \ll_{k,\theta} X^{1-\sigma_{\rm p}+o(1)}+X^{1-v_k/5}
 \ll_{k,\theta} X^{1-\sigma_{\rm p}+o(1)},
\end{equation}
since $\sigma_{\rm p}=\min\{b_k,1-\theta\}\leqslant v_k/8$.
Thus $E_k(X,X^{-c})\ll_{k,\theta,c}X^{1-c}$ for $0<c<\sigma_{\rm p}/2$.
Unconditionally, retaining only the zero $\beta_*$ of
\eqref{eq:exception-window} at scale $Y$ in \eqref{eq:hdbox}, we have
\begin{equation}\label{eq:hd-corrected}
 \sum_{\substack{h\leqslant X\\W_k\mid h}}
 \left|R_k(X,h)-\frac1X\int_X^{2X}\E_r^*
 \prod_{i<k}\big(1-\chi_*(r+ih)(x+ih)^{\beta_*-1}\big)\,dx\right|
 \ll_k Xe^{-c_k\sqrt{\log X}},
\end{equation}
with the product replaced by $1$ if $\beta_*$ is absent.
Indeed $q_*\leqslant\exp(\sqrt{\log Y})<Q$ and $\beta_*>17/20$ when present.
For $H=\mathcal E_R$, truncating the other $k-1$ factors
as in \eqref{eq:ap-transfer} gives
$\sum_{h\leqslant X}|T_k-T_k^H|\ll_k
 X^2(\log Y)^{O_k(1)}\|\Lambda_0-H\|_{U^k(G)}^{1/2}$.
Now apply \eqref{eq:simple-ex}.

\subsection{Progressions in prescribed residue classes}\label{sec:linnik}

For triples, Kong~\cite[Theorem~1.2(2)]{Kong} gives
$\max_i p_i\ll m^{25}$ for $p_0-2p_1+p_2=0$ with
$p_i\equiv a+ib\pmod m$, without prescribing the sign of the difference.
Reversal changes $(a,b)$ to $(a+2b,-b)$ and hence preserves the
prescribed classes only if $2b\equiv0\pmod m$.

\begin{proof}[Proof of Theorem~\ref{th:linnik}]
Take $Y=(k+1)X$, $s=k-1$, $D=2^s$, $v=v_s$, $R=Y^v$ and
$Q=X^{u_s}$ as in \eqref{eq:ap-u-range}. Choose $0\leqslant a,b<m$.
By \eqref{eq:admissible-pair} every prime
$\ell\mid(m,W_k)$ divides $b$, since otherwise the $a+ib$ cover
all classes modulo $\ell$. Hence
\begin{equation*}
 \mathcal H=\{1\leqslant h\leqslant X:h\equiv b\pmod m,\ W_k\mid h\},
 \qquad |\mathcal H|=\frac X{[m,W_k]}+O(1)\asymp_k\frac Xm.
\end{equation*}
For $h\in\mathcal H$ we have $(m,\prod_i(a+ih))=1$ and
$\mathfrak S_{k,m}(h)\geqslant\mathfrak S_k(h)\gg_k1$. Writing
\begin{equation*}
 S(H)=\sum_{h\in\mathcal H}\sum_{\substack{X<n\leqslant2X\\n\equiv a\bmod m}}
                 \prod_{0\leqslant i<k}H(n+ih),
\end{equation*}
we obtain by \eqref{eq:hdbox}, \eqref{eq:hdpoint} and \eqref{eq:hd-gap}
\begin{equation*}
 S(V)\geqslant\frac Xm\left(\frac{15\Delta}{16}\right)^k
     \sum_{h\in\mathcal H}\mathfrak S_{k,m}(h)
     -O_k\left(\frac{X^{2-v/5}}{m^2}\right)
 \gg_k\frac{X^2}{m^2}\Delta^k.
\end{equation*}
We claim that
\begin{equation}\label{eq:linnik-exponent}
 \frac{|S(\Lambda_0)-S(V)|}{(X/m)^2}\ll_k X^{o(1)}
 \begin{cases}
 mQ^{-1/2}&(k=3),\\
 m^{k/D}X^{-b_s}&(k\geqslant4).
 \end{cases}
\end{equation}

Write $n=a+mn'$, $h=b+mh'$ and take a prime
$100kY/m<p'<200kY/m$. The restrictions on $n',h'$ give two
progressions of steps $1,W_k/(m,W_k)$, respectively. Put
$f=\Lambda_0-V$ and $f_i(z)=f(a+ib+mz)$ on $G'=\mathbb Z/p'\mathbb Z$,
extending by zero from the integers $z$ with $1\leqslant a+ib+mz\leqslant Y$.
These lie in $[-k,Y/m]$, and $n'+ih'$ does not wrap around modulo $p'$.
Telescope the product and expand the two
progression indicators on $G'$ at cost $O_k((\log X)^2)$.
Absorb their phases in two factors other than $f_i$ as in \eqref{eq:gvn}.

For $k\geqslant4$, lifting the cubes to the integers and dividing
their increments by $m$ gives
\begin{equation*}
 \|f_i\|_{U^s(G')}=(p/p')^{k/D}
 \|f1_{n\equiv a+ib\bmod m}\|_{U^s(G)}
 \leqslant(p/p')^{k/D}\|f\|_{U^s(G)}.
\end{equation*}
For the inequality, expand the indicator in additive characters modulo $m$.
Each phase $e(rn/m)$ has trivial $s$-fold difference on integer cubes.
By \eqref{eq:gvn}, \eqref{eq:box-transfer} and \eqref{eq:ap-cutoff},
\begin{equation*}
 |S(\Lambda_0)-S(V)|\ll_k(p')^2X^{o(1)}\max_i\|f_i\|_{U^s(G')}
 \ll_k(X/m)^2 m^{k/D}X^{-b_s+o(1)}.
\end{equation*}

For $k=3$, by Fourier inversion and Cauchy's inequality, with $g_i=f_i$,
\begin{align*}
 \left|\E_{n',h'\in G'}\prod_{j=0}^2g_j(n'+jh')\right|
 &=\left|\sum_{\xi\in G'}\widehat g_0(\xi)\widehat g_1(-2\xi)\widehat g_2(\xi)\right|\\
 &\leqslant\|\widehat f_i\|_\infty\prod_{j\ne i}\|g_j\|_2.
\end{align*}
Since
\begin{equation*}
 p'\widehat f_i(\xi)=\frac{e(\xi(a+ib)/(mp'))}m
 \sum_{r\bmod m} e(-r(a+ib)/m)
 \sum_{n\leqslant Y} f(n)e\bigg(n\Big(\frac rm-\frac{\xi}{mp'}\Big)\bigg),
\end{equation*}
we have
\begin{equation}\label{eq:ap-short-Fourier}
 p'\|\widehat f_i\|_\infty\leqslant
 \sup_{\alpha\in\mathbb R}\left|\sum_{n\leqslant Y}f(n)e(\alpha n)\right|
 \ll Y^{1+o(1)}Q^{-1/2}.
\end{equation}
Indeed, Proposition~\ref{prop:scalar} gives $Y^{1+o(1)}R^{-1/2}$
for $\Lambda_0-\FourierWeight{v}$. By \eqref{eq:zero-mass}, the variation
bound \eqref{eq:variation} holds for any subset of the zeros.
Thus for the omitted zeros the proof of \eqref{eq:arcs-away} gives
$O(Y^{7v+o(1)})$ apart from at most
one reduced fraction $c/r$ with $r\leqslant R$ and $\|\alpha-c/r\|<1/(2R^2)$.
If $q>Q$, then $b_\chi(c,r)=0$ unless $q\mid r$, in which case
$|b_\chi(c,r)|\leqslant\sqrt q/\varphi(r)\ll Y^{o(1)}Q^{-1/2}$
by \eqref{eq:induced-gauss}. Otherwise $Q<|\Im\rho|\leqslant Y^{4v}$,
and on any interval $J\subseteq[Z,2Z]\cap I_Y$ the second derivative estimate in
the proof of \eqref{eq:twist-derivative} gives
\begin{equation*}
 \left|\sum_{n\in J}n^{\rho-1}e((\alpha-c/r)n)\right|
 \ll Z^{-\sigma_\rho}(|\Im\rho|^{1/2}+Z|\Im\rho|^{-1/2})
 \ll Z^{1-\sigma_\rho}Q^{-1/2},
\end{equation*}
since $Y^{4v}<Z$ for nonempty $J$. Summing dyadically and applying \eqref{eq:zero-mass} gives
\eqref{eq:ap-short-Fourier}. Hence
\begin{equation*}
 |S(\Lambda_0)-S(V)|\ll_k (p')^2 X^{o(1)}\max_i\|\widehat f_i\|_\infty
 \ll_k (X/m)^2 mQ^{-1/2}X^{o(1)}.
\end{equation*}

Since $\delta_k<\delta_k^*$, Section~\ref{sec:parameter-ap} bounds the right-hand
side of \eqref{eq:linnik-exponent} by $O_{k,\delta_k}(X^{-c})$
for some $c>0$. By \eqref{eq:hd-gap} with $\xi=c/(2k)$ we have
$X^{-c}=o(\Delta^k)$. Hence
\begin{equation*}
 P_k(X;m,a,b)\geqslant\frac{S(\Lambda_0)}{(\log Y)^k}
 \gg_k\frac{X^2\Delta^k}{m^2(\log Y)^k}
 \gg_{k,\delta_k,\varepsilon}\frac{X^{2-\varepsilon}}{m^2}.
\end{equation*}
Taking $X=c(k,\delta_k)m^{1/\delta_k}$ with $c(k,\delta_k)$ sufficiently
large gives a progression with last term at most $(k+1)X$.
\end{proof}

\section{Arithmetic progressions of primes with a missing digit}\label{sec:az-ext}

Fix integers $k\geqslant3$, $g\geqslant2k$, $0\leqslant b<g$. With $n_i=a+id$ put
\begin{equation*}
 \mathcal D_k(X)=\{(a,d)\in\mathbb N^2:n_i\in\A_{g,b}\cap[X]\ (0\leqslant i<k)\},\quad
 D_k^*(X)=\sum_{(a,d)\in\mathcal D_k(X)}\prod_{i<k}1_{(n_i,g)=1}.
\end{equation*}
Write $S_k(X)=|\mathcal D_k(X)|$. For $s=k-1$ let $\sigma=\sigma(s,v_s)=b_s$ as in Theorem~\ref{th:uniform}.
Under the conditions
\begin{equation}\label{eq:base-range}
g\geqslant k^{64},
\qquad
g\sigma>6\log g+4k,
\end{equation}
we have, for every $A>0$,
\begin{equation}\label{eq:digits-objective}
 \sum_{(a,d)\in\mathcal D_k(X)}\prod_{i<k}\Lambda_0(n_i)
 =\mathfrak S_{g,k}D_k^*(X)+O_{g,k,A}\big(X^{s_k}(\log X)^{-A}\big).
\end{equation}

Maynard~\cite{maynard} obtained the order of magnitude of the
number of primes omitting a given digit in base ten. See Karwatowski~\cite{kar}
for other bases and Nath~\cite{nath} for Bombieri--Vinogradov type
estimates in large bases. Leng and Sawhney~\cite{ls} represented
every sufficiently large odd integer as a sum of three primes
omitting a prescribed digit in a sufficiently large base.
Han, Rahimi and Yang~\cite{hry} considered pairs and three-term
progressions of primes with a digit restriction on the common difference.
Here all $k$ terms omit $b$.

\subsection{The integer case and the carry matrix}\label{sec:carry}

Let $u_j,v_j,y_{i,j}$ denote the digits at $g^j$ of $a,d,n_i$, respectively.
Reducing $a+id=n_i$ modulo $g^j$ gives
\begin{equation}\label{eq:digits-lower}
 \sum_{\nu<j}(u_\nu+iv_\nu-y_{i,\nu})g^\nu
 =g^jc_i(j),\qquad 0\leqslant c_i(j)\leqslant i.
\end{equation}
Taking consecutive differences yields
$u_j+iv_j+c_i(j)=y_{i,j}+gc_i(j+1)$, with $c_i(0)=0$.
Thus the number of admissible strings of $m$ pairs of digits
from $\mathbf c$ to $\mathbf c'$ is $(B^m)(\mathbf c,\mathbf c')$,
where $B$ counts the choices in \eqref{eq:carry-rule}. Write
$\lambda_k=\rho(B)$, $s_k=\log_g\lambda_k$, $J=\lfloor\log_g X\rfloor$.

\begin{proposition}\label{prop:carry}
We have
\begin{equation}\label{eq:carry-exponent}
 g^2-kg\leqslant\lambda_k\leqslant g^2-kg+
 \sum_{0\leqslant i<j<k}(j-i),\qquad 3/2<s_k<2.
\end{equation}
For some $\delta>0$ and a positive continuous function $\Phi_k$
on $[1,g]$, both depending only on $g,b,k$, we have
\begin{equation}\label{eq:profile}
 D_k^*(X)=\lambda_k^J\Phi_k(X/g^J)+O_{g,k}(X^{s_k-\delta}).
\end{equation}
Here $\Phi_k(g)=\lambda_k\Phi_k(1)$. In particular,
$D_k^*(X)\asymp_{g,k} S_k(X)\asymp_{g,k}X^{s_k}$.
\end{proposition}

\begin{proof}
For fixed $\mathbf c$ and $v$ the condition $y_i=b$ determines $u$.
If $i<j$ and $y_i=y_j=b$, then $(j-i)v\equiv c_i-c_j\pmod g$.
By inclusion--exclusion,
\begin{equation*}
 g^2-kg\leqslant\sum_{\mathbf c'}B(\mathbf c,\mathbf c')
 \leqslant \min\bigg\{g^2-g,\ g^2-kg+\sum_{0\leqslant i<j<k}(j-i,g)\bigg\}.
\end{equation*}
This gives \eqref{eq:carry-exponent} since $g^2-kg\geqslant g^2/2>g^{3/2}$.

For $v=0$ at most $k$ of the $g-k+1>k$ digits $0\leqslant u\leqslant g-k$
are excluded, and all give $u+c_i<g$. Thus every state returns to
$\mathbf0$ in one step. Since all states are reachable and $\mathbf0$
has a loop, $B$ is primitive. By Perron--Frobenius, for positive right and
left eigenvectors $h,l$ with $l^{\mathsf T}h=1$ and some $0<\theta<1$,
\begin{equation}\label{eq:pf}
 \lambda_k^{-j}B^j=h l^{\mathsf T}+O_{g,k}(\theta^j).
\end{equation}

If $a$ has $m$ digits, then every $n_i\geqslant a$ has at least
$m$ digits. Counting the first $m$ columns by \eqref{eq:pf} and
allowing all higher digits of $d$ gives, for $1\leqslant Y\leqslant X$,
\begin{equation}\label{eq:small-first}
 \#\{(a,d)\in\mathcal D_k(X):a\leqslant Y\}
 \ll_{g,k}\sum_{1\leqslant m\leqslant1+\log_g Y}\lambda_k^mg^{J+1-m}
 \ll_{g,k}XY^{s_k-1}.
\end{equation}
In particular $S_k(X)\ll_{g,k}X^{s_k}$. Fix
$u\in\{1,g-1\}\setminus\{b\}$ and take the pair $(u,0)$ at positions
$0$ and $J-1$, with any path from $\mathbf0$ to $\mathbf0$ between
them. All $n_i$ have $J$ digits and are coprime to $g$.
Excluding $d=0$, we obtain by \eqref{eq:pf}
\begin{equation*}
 D_k^*(X)\geqslant (B^{J-2})(\mathbf0,\mathbf0)-g^J
 \gg_{g,k}\lambda_k^J\gg_{g,k}X^{s_k}.
\end{equation*}

Let $a$ have $m=J+1-r$ digits, $t=X/g^J$ and $d=g^mv+d_0$
with $0\leqslant d_0<g^m$. Then $0\leqslant v<g^r$, and
\eqref{eq:digits-lower} gives $\lfloor n_i/g^m\rfloor=iv+c_i$
for the carry $\mathbf c$ after $m$ columns. Thus
\begin{equation}\label{eq:digit-endpoint}
 n_{k-1}\leqslant X\quad\Longleftrightarrow\quad
 \frac{n_{k-1}\bmod g^m}{g^m}\leqslant tg^{r-1}-(k-1)v-c_{k-1}.
\end{equation}
Let $F_{m,\mathbf c}(x)$ be $\lambda_k^{-m}$ times the number of admissible
paths of length $m$ from $\mathbf0$ to $\mathbf c$ with
$(y_{i,0},g)=1$ for all $i$, $u_{m-1}\ne0$ and the fraction in
\eqref{eq:digit-endpoint} at most $x$.

In $B$ let $A$ count pairs with $(y_i,g)=1$ for all $i$,
$B_z$ those with $y_{k-1}=z$ and $C_z$ those in $B_z$ with $u\ne0$.
For $1\leqslant j<m$, prescribing the first $j$ digits
$z_1,\ldots,z_j$ of the fraction, most significant first, gives
the mass of the corresponding half-open interval of length $g^{-j}$.
With $e_{\mathbf c}$ the coordinate vector at $\mathbf c$ and $w=B_{z_j}\cdots B_{z_2}C_{z_1}e_{\mathbf c}$, this is
\begin{equation}\label{eq:cylinder-measure}
 \lambda_k^{-m}e_{\mathbf0}^{\mathsf T}A B^{m-j-1}w
 =\lambda_k^{-j-1}(e_{\mathbf0}^{\mathsf T}Ah)l^{\mathsf T}w
 (1+O_{g,k}(\theta^{m-j-1})),
\end{equation}
by \eqref{eq:pf}, since $e_{\mathbf0}^{\mathsf T}Ah>0$ and
$\|w\|_1\leqslant l^{\mathsf T}w/\min_i l_i$.
The limiting masses are consistent since $\sum_zB_z=B$ and
$l^{\mathsf T}B=\lambda_k l^{\mathsf T}$. They are
$O_{g,k}((g/\lambda_k)^j)$, as $y_{k-1}$ determines $u$ given $v$
and the incoming carry. Thus they define a finite measure on $[0,1]$
with continuous distribution function $F_{\mathbf c}$, since each point
has at most two expansions.
Summing \eqref{eq:cylinder-measure} up to $x$ with at most one
incomplete interval gives, for $m\geqslant2$, $j=\lfloor m/2\rfloor$ and some $0<\theta_1<1$,
\begin{equation}\label{eq:cylinder-error}
 \sup_x|F_{m,\mathbf c}(x)-F_{\mathbf c}(x)|
 \ll_{g,k}\theta^{m-j-1}+(g/\lambda_k)^j\ll_{g,k}\theta_1^m.
\end{equation}

The bound $O_{g,k}(\theta_1^m)$ also holds for $m=1$.

For the higher digits put $E(u)=1_{\A_{g,b}}(u)$ for $u>0$, $E(0)=1$.
By \eqref{eq:digit-endpoint},
the lower $m$ digits contribute
$\lambda_k^m F_{m,\mathbf c}(tg^{r-1}-(k-1)v-c_{k-1})$ before excluding $d=0$.
Summing over $r,v,\mathbf c$ and applying \eqref{eq:cylinder-error}, we obtain
\begin{align}
 \lambda_k^{-J}D_k^*(X)&=\Phi_k(t)+O_{g,k}\bigg((g/\lambda_k)^J+
   \sum_{r=0}^J(g/\lambda_k)^r\theta_1^{J+1-r}\bigg),\notag\\
 \Phi_k(t)&=\sum_{r\geqslant0}\lambda_k^{1-r}
 \sum_{0\leqslant v<g^r}\sum_{\mathbf c}
 \bigg(\prod_{i<k}E(iv+c_i)\bigg)
 F_{\mathbf c}\big(tg^{r-1}-(k-1)v-c_{k-1}\big).
 \label{eq:profile-series}
\end{align}
Indeed $d=0$ gives $O(g^{J+1})$ pairs and the $r$th term of
\eqref{eq:profile-series} is uniformly $O_{g,k}((g/\lambda_k)^r)$.
Hence $\Phi_k$ is continuous on $[1,g]$ and \eqref{eq:profile}
holds with any $0<\delta<-\log_g\max\{g/\lambda_k,\theta_1\}$.
Taking $X=tg^J$ for $1\leqslant t<g$ gives
$\Phi_k(t)=\lim_{J\to\infty}\lambda_k^{-J}D_k^*(tg^J)\gg_{g,k}1$.
Since $D_k^*(g^{J+1})-D_k^*(g^{J+1}-1)=O(g^{J+1})$, continuity
gives $\Phi_k(g)=\lambda_k\Phi_k(1)$ and the same limit at $t=g$.
\end{proof}

\subsection{Exponential sums over restricted digits}\label{sec:dig-cut}

For $1\leqslant Y_i\leqslant X$ $(0\leqslant i<k)$ put
\begin{align*}
 \mathcal D(\mathbf Y)&=\{(a,d)\in\mathcal D_k(X):
                n_i\leqslant Y_i\ (i<k)\},\\
 D^*(\mathbf Y)&=\sum_{(a,d)\in\mathcal D(\mathbf Y)}
              \prod_{i<k}1_{(n_i,g)=1},\qquad
 V_H(\mathbf Y)=\sum_{(a,d)\in\mathcal D(\mathbf Y)}
              \prod_{i<k}H(n_i).
\end{align*}
Let $U_0=g^{\lceil(9/10)\log_g X\rceil}$. Denote by
$\mathcal D'(\mathbf Y)$ the set of $(a,d)\in\mathcal D(\mathbf Y)$
with $a,d\geqslant U_0$ and
\begin{equation}\label{eq:round}
 n_i<U_0\left\lfloor\frac{\lfloor Y_i\rfloor+1}{U_0}\right\rfloor
 \qquad (i<k).
\end{equation}
For $P$ a power of $g$ dividing $U_0$, the carry $\mathbf c$
out of the columns below $P$ gives
$\lfloor n_i/P\rfloor=\lfloor a/P\rfloor+i\lfloor d/P\rfloor+c_i$.
Thus these quotients and $\mathbf c$ determine \eqref{eq:round}.
By \eqref{eq:small-first} there are $O_{g,k}(XU_0^{s_k-1})$
pairs with $a<U_0$. Otherwise \eqref{eq:pf} allows
$O_{g,k}(U_0^{s_k})$ residue pairs modulo $U_0$. For fixed residues,
$d<U_0$ or failure of \eqref{eq:round} fixes the quotient of $d$
or of some $n_i$ by $U_0$, giving $O_k(X/U_0)$ pairs of quotients. Hence
\begin{equation}\label{eq:trim-model}
 |\mathcal D(\mathbf Y)\setminus\mathcal D'(\mathbf Y)|
 \ll_{g,k} XU_0^{s_k-1}.
\end{equation}
Write $S(\boldsymbol\alpha;\mathbf Y)
=\sum_{(a,d)\in\mathcal D'(\mathbf Y)}e(\alpha_1a+\alpha_2d)$.

\begin{lemma}\label{lem:digit-sampling}
Let $Q=g^m$ with $Q^2\leqslant U_0$. Suppose that
$\Xi\subset(\mathbb R/\mathbb Z)^2$ and $Q\Xi$ are both
$Q^{-1}$-separated in the maximum metric and that $|Q\Xi|=|\Xi|$.
Then, uniformly in $\mathbf Y$,
\begin{equation}\label{eq:digit-sampling}
 \sum_{\boldsymbol\xi\in\Xi}|S(\boldsymbol\xi;\mathbf Y)|
 \ll_{g,k} X^{s_k}Q^{2-s_k}.
\end{equation}
The estimate holds also with a weight of modulus at most one
in the inner sum, provided it depends only on $\boldsymbol\xi$,
$\lfloor a/Q^2\rfloor$, $\lfloor d/Q^2\rfloor$ and the carries
out of the first $2m$ columns.

If $g^{a_0}\boldsymbol\eta=0$ for a fixed integer $a_0\geqslant1$
and $\boldsymbol\xi$ has order $r>1$ coprime to $g$, then
\begin{equation}\label{eq:sharp-single}
 |S(\boldsymbol\eta+\boldsymbol\xi;\mathbf Y)|
 \ll_{g,k,a_0} X^{s_k}
 \exp\left(-\frac{c\log X}{\log(2r)}\right)
\end{equation}
for some $c=c(g,k)>0$.
\end{lemma}

\begin{proof}
For states $\mathbf c,\mathbf c'$ let $Z_{\mathbf c,\mathbf c'}
(\boldsymbol\xi)$ be the sum of $e(\xi_1u+\xi_2v)$ over
$0\leqslant u,v<Q$ for which the $m$ pairs of digits form an
admissible path from $\mathbf c$ to $\mathbf c'$. For any
$Q^{-1}$-separated set $\Omega$ in the two-dimensional torus,
the large sieve gives
\begin{equation}\label{eq:block-L2}
 \sum_{\boldsymbol\xi\in\Omega}
 |Z_{\mathbf c,\mathbf c'}(\boldsymbol\xi)|^2
 \ll Q^2(B^m)(\mathbf c,\mathbf c')\ll_{g,k}Q^{2+s_k}.
\end{equation}
Indeed, with $\mathcal F_R(t)=R^{-1}|\sum_{0\leqslant j<R}e(jt)|^2$
and $K_Q=2\mathcal F_{2Q}-\mathcal F_Q$, we have
$\widehat K_Q(j)=1$ for $|j|<Q$ and $|K_Q(t)|\ll Q(1+Q\|t\|)^{-2}$.
Thus $Z=Z_{\mathbf c,\mathbf c'}=Z*K$ with $K=K_Q\otimes K_Q$.
By Cauchy's inequality, separation and Parseval,
\begin{equation*}
 \sum_{\boldsymbol\xi\in\Omega}|Z(\boldsymbol\xi)|^2
 \leqslant\|K\|_1\int_{[0,1]^2}|Z(\mathbf x)|^2
   \sum_{\boldsymbol\xi\in\Omega}|K(\boldsymbol\xi-\mathbf x)|\,d\mathbf x
 \ll Q^2(B^m)(\mathbf c,\mathbf c').
\end{equation*}
Let $P$ be a power of $g$ dividing $U_0$. Fix the carry out of
the digits below $P$. If $\lfloor a/P\rfloor$
has $j$ digits then the next $j$ columns form an admissible path
from this carry. Allowing the remaining digits of $d$ to be arbitrary,
the number of possible pairs of quotients is, with $Y=X/P$,
\begin{equation}\label{eq:upper-digit-count}
 \ll_{g,k}\sum_{1\leqslant j\leqslant1+\log_g Y}
      \lambda_k^j(1+Y/g^j)\ll_{g,k}Y^{s_k}.
\end{equation}

Take $P=Q^2$ and fix the quotients and carries $\mathbf c,\mathbf c'$
after $m,2m$ columns. The lower columns contribute
$Z_{\mathbf0,\mathbf c}(\boldsymbol\xi)Z_{\mathbf c,\mathbf c'}(Q\boldsymbol\xi)$.
Their absolute values sum to $O_{g,k}(Q^{2+s_k})$ over $\Xi$ by
Cauchy's inequality and \eqref{eq:block-L2} applied to $\Xi$ and
$Q\Xi$, since $|Q\Xi|=|\Xi|$. Hence, even with the indicated weights,
\begin{equation*}
 \sum_{\boldsymbol\xi\in\Xi}|S(\boldsymbol\xi;\mathbf Y)|
 \ll_{g,k}(X/Q^2)^{s_k}Q^{2+s_k}=X^{s_k}Q^{2-s_k}.
\end{equation*}
For \eqref{eq:sharp-single} let $B(\boldsymbol\beta)_{\mathbf c,\mathbf c'}$
be the sum of $e(\beta_1u+\beta_2v)$ over the admissible pairs taking
$\mathbf c$ to $\mathbf c'$. The matrix for the first $L=\log_g U_0$
columns is $\prod_{j=0}^{L-1}B(g^j\boldsymbol\alpha)$ in increasing order.
Since $g\geqslant2k$, some $k$ consecutive digits $u,\ldots,u+k-1$ omit $b$.
Thus $(u,0),(u+1,0),(u,1)$ give loops at $\mathbf0$ whose phases
agree only at $\boldsymbol\beta=\mathbf0$. By compactness, if
$\max_i\|\beta_i\|\geqslant1/(2g)$, taking $B^h>0$ entrywise gives
\begin{equation*}
 B^h|B(\boldsymbol\beta)|B^h
 \leqslant B^h(B-\epsilon e_{\mathbf0}e_{\mathbf0}^{\mathsf T})B^h
 \leqslant(1-\epsilon')B^{2h+1}
\end{equation*}
for some $\epsilon,\epsilon'>0$.
For $j\geqslant a_0$ the vector $g^j(\boldsymbol\eta+\boldsymbol\xi)$
has order $r$ and distance at least $1/r$ from $\mathbf0$. While
this distance is below $1/(2g)$ it grows by a factor of $g$ at
each step. Divide the columns from $j=a_0$ up to $\log_g U_0-1$ into
blocks of $2h+1+\lceil\log_g r\rceil$ columns. Each complete block
contains a column at distance at least $1/(2g)$ with at least
$h$ columns on either side. Hence by \eqref{eq:pf} and
\eqref{eq:upper-digit-count} with $P=U_0$,
\begin{equation*}
 |S(\boldsymbol\eta+\boldsymbol\xi;\mathbf Y)|
 \ll_{g,k}(X/U_0)^{s_k}\lambda_k^L
 (1-\epsilon')^{\lfloor(L-a_0)/(2h+1+\lceil\log_g r\rceil)\rfloor},
\end{equation*}
which implies \eqref{eq:sharp-single}.
\end{proof}

\subsection{The contribution of the Ramanujan approximant}\label{sec:model}

\begin{proposition}\label{prop:pole-sharp}
For fixed $0<v\leqslant1/(5k)$ there is a $c=c(g,k)>0$ such
that, uniformly in $\mathbf Y$,
\begin{equation}\label{eq:pole-sharp}
 V_{M_{X^v}}(\mathbf Y)=\mathfrak S_{g,k}D^*(\mathbf Y)
   +O_{g,k,v}\left(X^{s_k}\exp(-c\sqrt{\log X})\right).
\end{equation}
\end{proposition}

\begin{proof}
Put $R=X^v$ and write $M_R(n)=\sum_{h\leqslant R}b_R(h)c_h(n)$.
Then $b_R(h)=\mu(h)/\varphi(h)$ is supported on squarefree $h$ and
\begin{equation}\label{eq:model-coeff}
 b_R(1)=1,\qquad |b_R(h)|\leqslant 6^{\omega(h)}/h .
\end{equation}
Since $|c_h(n)|\leqslant(h,n)$ and
$\sum_{h\leqslant R}(h,n)/h\ll\tau(n)\log(2R)$, the weight is
$O(X^{o(1)})$ on $[X]$. By \eqref{eq:trim-model} restriction to
$\mathcal D'(\mathbf Y)$ costs $O_{g,k}(X^{s_k-(s_k-1)/10+o(1)})$.

Expanding the product gives phases $e(\alpha_1a+\alpha_2d)$ with
\begin{equation*}
 \boldsymbol\alpha=\sum_{i<k}\frac{a_i}{h_i}(1,i)
 =\boldsymbol\eta+\boldsymbol\xi\pmod{\mathbb Z^2},
 \qquad (a_i,h_i)=1,
\end{equation*}
where $\operatorname{ord}(\boldsymbol\eta)\mid\operatorname{rad}(g)$
and $r=\operatorname{ord}(\boldsymbol\xi)$ is coprime to $g$.
This decomposition is unique. For fixed $\boldsymbol\eta,\boldsymbol\xi$ we have
\begin{equation}\label{eq:grouped-coeff}
 \sum_{\substack{h_i\leqslant R,\ a_i\bmod h_i,\ (a_i,h_i)=1\\
 \sum_i(a_i/h_i)(1,i)=\boldsymbol\eta+\boldsymbol\xi\bmod\mathbb Z^2}}
 \prod_{i<k}|b_R(h_i)|\ll_{g,k}\frac{A_k^{\omega(r)}}{r}
\end{equation}
for some $A_k>0$. Indeed, applying \eqref{eq:model-coeff} and dropping
the cutoffs, the local contribution of $\varnothing\ne I=\{i:p\mid h_i\}$
at $p>k$, $p\nmid g$, is bounded by
\begin{equation*}
 (6/p)^{|I|}p^{|I|-\min(2,|I|)},
\end{equation*}
since any two distinct vectors $(1,i)$ are independent modulo $p$.
If $p\nmid r$, then $|I|=1$ is impossible. Including the empty set
gives $1+O_k(p^{-2})$ for $p\nmid r$,
and $O_k(p^{-1})$ for $p\mid r$ since then $I\ne\varnothing$.
The remaining primes $p\leqslant k$ or $p\mid g$ cost $O_{g,k}(1)$.
We have $r\leqslant R^k\leqslant X^{1/5}$. For each $r>1$
there are $O_g(r^2)$ choices of $(\boldsymbol\eta,\boldsymbol\xi)$.
Take $Z=\exp(c_1\sqrt{\log X})$ with $3c_1<c/(2c_1)$, where $c$
is the constant in \eqref{eq:sharp-single}. By Lemma~\ref{lem:digit-sampling}
with $a_0=1$ and \eqref{eq:grouped-coeff}, the contribution of $1<r\leqslant Z$ is
\begin{equation*}
 \ll_{g,k} X^{s_k}\sum_{1<r\leqslant Z}rA_k^{\omega(r)}
      \exp(-c\log X/\log(2r))
 \ll_{g,k} X^{s_k}Z^3\exp(-c\log X/\log(2Z)).
\end{equation*}
For $K<r\leqslant2K$, $K=2^j Z$,
$j\geqslant0$, let $Q$ be the least power of $g$ at least $4K^2$.
On a nonempty range $Q^2\leqslant16g^2X^{4/5}\leqslant U_0$
for large $X$. For fixed $\boldsymbol\eta$, every nonzero
frequency difference has order at most $4K^2$ and coprime to $g$.
Multiplying by $Q$ preserves this order, so both sets are
$Q^{-1}$-separated and have the same size. By \eqref{eq:digit-sampling}
and \eqref{eq:grouped-coeff} this range contributes
\begin{equation*}
 \ll_{g,k,\varepsilon}X^{s_k}K^{-1+\varepsilon}Q^{2-s_k}
 \ll_{g,k,\varepsilon}X^{s_k}K^{3-2s_k+\varepsilon}.
\end{equation*}
Taking $0<\varepsilon<2s_k-3$ and summing gives the required
saving for $r>1$.

For $r=1$, inserting the factor $[h_0,\ldots,h_{k-1}]^{1/2}$ into
the majorant in \eqref{eq:grouped-coeff} changes the local bounds
at $p>k$, $p\nmid g$ to $1+O_k(p^{-3/2})$. Thus completing the
sums over the $h_i$ costs $O_{g,k}(R^{-1/2})$ per $\boldsymbol\eta$.
With the exact coefficients the local product is
\begin{equation*}
 \prod_{i<k}\left(1-\frac{c_p(n_i)}{p-1}\right)
 =\left(\frac p{p-1}\right)^k\prod_{i<k}1_{p\nmid n_i}.
\end{equation*}
For $p\nmid g$ only the constant coefficient remains, namely
$b_{k,p}$ by \eqref{eq:ordinary-series}. The product over $p\mid g$
equals $(g/\varphi(g))^k\prod_{i<k}1_{(n_i,g)=1}$. Hence by
\eqref{eq:k-singular} and \eqref{eq:trim-model}, the contribution
of $r=1$ on $\mathcal D'(\mathbf Y)$ is
\begin{equation*}
 \mathfrak S_{g,k}D^*(\mathbf Y)
 +O_{g,k}\big(X^{s_k}R^{-1/2}+XU_0^{s_k-1}\big).
\end{equation*}
Combining the estimates gives \eqref{eq:pole-sharp}.
\end{proof}

\subsection{The contribution of the zeros}\label{sec:zeros-digit}

Assume $g\geqslant k^{64}$ and $0<v\leqslant\min(v_2,1/(5k))$.
By Proposition~\ref{prop:carry},
\begin{equation}\label{eq:az-size}
 |\mathcal D_k(X)|\asymp_{g,k}D_k^*(X)\asymp_{g,k}X^{s_k},
 \qquad s_k\geqslant2+\log_g(1-k/g)>3/2 .
\end{equation}

\begin{proposition}\label{prop:az-model}
For every $A>0$, uniformly for $1\leqslant Y_i\leqslant X$
$(0\leqslant i<k)$, we have
\begin{equation}\label{eq:az-model}
 V_{\FourierWeight{v}}(\mathbf Y)=\mathfrak S_{g,k}D^*(\mathbf Y)
          +O_{g,k,v,A}(X^{s_k}(\log X)^{-A}).
\end{equation}
Under $\mathrm{QRH}(\theta)$ the error is
$O_{g,k,v,\theta}(X^{s_k}\exp(-c_{g,k}\sqrt{\log X}))$.
\end{proposition}

Put $R=X^v$, $T=X^{4v}$. Restricting both $V_{\FourierWeight{v}}$
and $V_{M_R}$ to $\mathcal D'(\mathbf Y)$ costs
$O_{g,k}(X^{1+o(1)}U_0^{s_k-1})$ by Lemma~\ref{lem:fourier-weight-norms},
\eqref{eq:local-divisor} and \eqref{eq:trim-model}.
Here every $n_i\in I_X$. By \eqref{eq:first-model} the term with
all poles cancels in the difference. With $q_i=\chi_i=\rho_i=1$
at a pole and $\rho_i\in\mathcal Z_{\chi_i}$ at a zero,
each tuple with $j\geqslant1$ zeros gives, by \eqref{eq:az-expansion},
\begin{equation}\label{eq:digit-zero-expansion}
 (-1)^j\sum_{\boldsymbol\xi}A(\boldsymbol\xi)
 \sum_{(a,d)\in\mathcal D'(\mathbf Y)}
 e(\xi_1a+\xi_2d)\prod_{i<k}n_i^{\rho_i-1}.
\end{equation}
Put $F=[q_0,\ldots,q_{k-1}]$ and $W=\prod_i X^{-0.9\sigma_{\rho_i}}$.
Summing over all tuples containing a zero gives, by \eqref{eq:zero-mass},
\begin{equation}\label{eq:digit-tuple-mass}
 \sum W=\left(1+\sumstar_\chi\sum_{\rho\in\mathcal Z_\chi}
       X^{-0.9\sigma_\rho}\right)^k-1\ll_k1.
\end{equation}

For $Q=g^m\mid U_0$ write $a=QA_0+x$, $d=QD_0+y$, $0\leqslant x,y<Q$.
Since $a\geqslant Q$, we read all $m$ digits of $x+iy\bmod Q$,
including zeros. Call a column bad if some output digit equals $b$.
For a prescribed final carry $\mathbf c$, let $V_S(x,y)$ be the indicator imposing
$\lfloor(x+iy)/Q\rfloor=c_i$ for all $i$ and requiring each column in
$S\subseteq\{0,\ldots,m-1\}$ to be bad. By inclusion--exclusion,
\begin{equation}\label{eq:digit-inclusion}
 Q^{-2}\sum_{\substack{0\leqslant x,y<Q\\\text{admissible, carry }\mathbf c}}
 e(\xi_1x+\xi_2y)
 =\sum_S(-1)^{|S|}Z_S(\boldsymbol\xi),\qquad
 Z_S(\boldsymbol\xi)=Q^{-2}\sum_{0\leqslant x,y<Q}V_S(x,y)e(\xi_1x+\xi_2y).
\end{equation}

\begin{lemma}\label{lem:az-columns}
Let $\Xi$ be a $Q^{-1}$-separated subset of the two-dimensional
torus in the maximum metric. Write $l=|S|$. Denote by
$t_0,\ldots,t_l$ the lengths of the successive gaps left by $S$
in the $m$ columns, including the two end gaps and allowing gaps
of length zero. For $S=\varnothing$ put $t_0=m$. Then
\begin{align}
 \|Z_S\|_{\ell^2(\Xi)}&\ll(k/g)^{l/2},\notag\\
 \|Z_S\|_{\ell^1(\Xi)}&\ll (\log(2Q))^2
 C^{l+1}\prod_{j=0}^l(1+t_j)^2,
 \qquad C=128k^{12}(1+\log g)^3 .\label{eq:az-columns}
\end{align}
\end{lemma}
\begin{proof}
Conditional on all earlier columns, uniform independent input
digits give each output digit a uniform distribution. Hence
the large sieve argument in \eqref{eq:block-L2}, applied to $V_S$, gives
\begin{equation*}
 \sum_{\boldsymbol\xi\in\Xi}|Z_S(\boldsymbol\xi)|^2
 \ll Q^{-2}\sum_{0\leqslant x,y<Q}V_S(x,y)\leqslant(k/g)^l.
\end{equation*}

Take the $l+1$ gaps and the $l$ columns of $S$ as separate
blocks. For a block of radix $H=g^t$ and a set
$E\subseteq\{0,\ldots,H-1\}^2$ put
\begin{equation*}
 \mathcal M_H(E)=\sup_{\alpha,\beta\in\mathbb R}\frac1{H^2}\sum_{a,b'\bmod H}
 \left|\sum_{(u,w)\in E}e((a/H+\alpha)u+(b'/H+\beta)w)\right|.
\end{equation*}
Fix the carries $\mathbf c',\mathbf c''$ into and out of the
block. In a gap there is no digit restriction. Thus the pairs
$(u,w)$ giving these carries satisfy exactly $0\leqslant w<H$ and
\begin{equation}\label{eq:az-strip}
 \max_{i<k}(Hc''_i-c'_i-iw)\leqslant u<
 \min_{i<k}(H(c''_i+1)-c'_i-iw).
\end{equation}
The $i=0$ inequalities give $0\leqslant u<H$. The endpoints
are integral for integral $w$, the lower convex and the upper concave.
Thus the feasible $w$ form an interval, divisible into at most
$2k$ intervals on which both endpoints are affine.

Let $H>1$, $\xi=a/H+\alpha$, $\eta=b'/H+\beta$. For any interval
$I$ of at most $H$ integers, uniformly in $\gamma$,
\begin{equation*}
 \frac1H\sum_{b'\bmod H}\left|\sum_{w\in I}e((\eta+\gamma)w)\right|
 \leqslant\frac1H\sum_{b'\bmod H}
 \min\{H,(2\|\eta+\gamma\|)^{-1}\}\leqslant3+2\log H.
\end{equation*}
On one of the affine pieces $I$ with endpoints $L(w),U(w)$,
choose $a_0$ minimizing $\|\xi\|$. For $a\ne a_0$,
\begin{equation*}
 \sum_{w\in I}e(\eta w)\sum_{L(w)\leqslant u<U(w)}e(\xi u)
 =\frac{\sum_{w\in I}e(\eta w)\big(e(\xi L(w))-e(\xi U(w))\big)}
 {1-e(\xi)}.
\end{equation*}
The two frequencies are of the form $\eta-i\xi$. Moreover
$H^{-1}\sum_{a\ne a_0}|1-e(\xi)|^{-1}\leqslant 1+\log H$
since $|1-e(\xi)|\geqslant4\|\xi\|$.
For $a=a_0$ the inner sum has modulus at most $H$ and total variation
at most $2kH$ since each endpoint moves by at most $k$ per step.
Partial summation in $w$ therefore gives, also trivially for $H=1$,
\begin{equation*}
 \mathcal M_H(E)\leqslant2k(3+2\log H)\big(2(1+\log H)+1+2k\big)
 \leqslant 32k^2(1+\log H)^2.
\end{equation*}
For a column in $S$ we have $H=g$ and
\begin{equation*}
 E=\bigcup_{i<k}\{(u,w):0\leqslant w<g,\
 u=b+gc_i''-c_i'-iw,\ \eqref{eq:az-strip}\text{ holds}\}.
\end{equation*}
Each segment contributes at most $3+2\log g$ to the Fourier mass.
At a point on $h$ segments the excess multiplicity is
$h-1\leqslant\binom h2$. Two distinct lines meet in at most one
point, and each point has mass one. Thus
\begin{equation*}
 \mathcal M_g(E)\leqslant k(3+2\log g)+\binom k2
 \leqslant4k^2(1+\log g).
\end{equation*}

After $j$ columns the carry is
$(\lfloor t+iz\rfloor)_{i<k}$ with $t=\{x/g^j\}$, $z=\{y/g^j\}$.
The $k(k-1)/2$ lines $t+iz=h$, $1\leqslant h\leqslant i<k$,
divide the unit square into fewer than $k^4$ regions. A small
increase in $t$ preserves the carry even on the lines. Thus there
are at most $k^{8l}$ choices at the $2l$ intermediate boundaries.
Fix the intermediate carries. For the first block of radix $H$
write each frequency numerator as $aQ/H+r$, $0\leqslant r<Q/H$.
Since
\begin{equation*}
 e\big((a/H+r/Q)(u+Hu')\big)
 =e\big((a/H+r/Q)u\big)e\big(ru'/(Q/H)\big),
\end{equation*}
the higher blocks depend only on the remainders. Summing in the
two quotient variables gives the bound $\mathcal M_H(E)$ for the
first block, uniformly in these remainders. Iterating and summing
over the intermediate carries, we obtain
\begin{equation*}
 \sum_{a,b'\bmod Q}|Z_S(a/Q,b'/Q)|
 \leqslant k^{8l}\big(4k^2(1+\log g)\big)^l
 \prod_{j=0}^l 32 k^2(1+\log g)^2(1+t_j)^2.
\end{equation*}
By Fourier inversion on $(\mathbb Z/Q\mathbb Z)^2$,
\begin{equation*}
 |Z_S(\boldsymbol\xi)|
 \leqslant\sum_{\mathbf a\bmod Q}|Z_S(\mathbf a/Q)|
 \prod_{j=1}^2\min\{1,(Q\|\xi_j-a_j/Q\|)^{-1}\}.
\end{equation*}
Each half-open square of side $1/Q$ contains at most one point of
$\Xi$. Thus the product of minima sums to $O((\log(2Q))^2)$
over $\Xi$, proving \eqref{eq:az-columns}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:az-model}]
In \eqref{eq:digit-zero-expansion} fix a tuple and group the frequencies
by $K\leqslant r<2K$, $K=2^j$, $j\geqslant0$, where $r$ is the
part of their order coprime to $F$. By Lemma~\ref{lem:az-abounds}
a nonempty group $\Xi$ has $FK\leqslant R^k$ and all differences
have order dividing $F[r,r']\leqslant4FK^2$. Taking the least power
$Q=g^m\geqslant4FK^2$ gives $Q^{-1}$-separation and
$Q\leqslant4gR^{2k}\leqslant4gX^{2/5}\leqslant U_0$ for large $X$.

Writing $a=QA_0+x$, $d=QD_0+y$ as above, we have
$n_i'=Q(A_0+iD_0)\geqslant U_0\geqslant X^{0.9}$ and
$0\leqslant n_i-n_i'<kQ$. Since
$|(t^{\rho_i-1})'|\ll X^{-0.9\sigma_{\rho_i}+4v-0.9}$
on $[n_i',n_i]$,
\begin{equation*}
 \prod_{i<k}n_i^{\rho_i-1}
 =\prod_{i<k}(n_i')^{\rho_i-1}+O_k(WX^{4v-0.9}Q).
\end{equation*}
By \eqref{eq:induced-gauss} and \eqref{eq:scalar-mass},
$\sum_{\boldsymbol\xi}|A(\boldsymbol\xi)|\leqslant R^k$.
Summing over all the disjoint ranges, the total error for this tuple is
\begin{equation*}
 \ll_{g,k} WX^{s_k+4v-0.9}R^k\max_K Q
 \ll_{g,k}WX^{s_k+(3k+4)v-0.9}
 \ll_{g,k}WX^{s_k-3/20},
\end{equation*}
since $kv\leqslant1/5$ and $v<3/80$.

For a reachable final carry $\mathbf c$ let $E_{\mathbf c}$
be the possible pairs $\mathbf a=(A_0,D_0)$ of quotients.
The higher digits and \eqref{eq:round} depend only on
$\mathbf a,\mathbf c$ since $\lfloor n_i/Q\rfloor=A_0+iD_0+c_i$.
Write $G(\mathbf a)=\prod_i(n_i')^{\rho_i-1}$, so $|G(\mathbf a)|\leqslant W$.
By \eqref{eq:digit-inclusion}, up to sign and the preceding error,
the contribution of this group is
\begin{equation}\label{eq:digit-zero-block}
 \mathcal S_K=Q^2\sum_{\mathbf c}\sum_{\mathbf a\in E_{\mathbf c}}G(\mathbf a)
 \sum_{\boldsymbol\xi\in\Xi}
 A(\boldsymbol\xi)e(Q\boldsymbol\xi\cdot\mathbf a)
 \sum_S(-1)^{|S|} Z_{S,\mathbf c}(\boldsymbol\xi).
\end{equation}
Here $Z_{S,\mathbf c}$ denotes $Z_S$ with final carry $\mathbf c$.
By interpolation on $\Xi$, \eqref{eq:az-abounds} and Lemma~\ref{lem:az-columns},
\begin{align*}
 \sum_{\boldsymbol\xi\in\Xi}|A(\boldsymbol\xi)Z_{S,\mathbf c}(\boldsymbol\xi)|
 &\leqslant(\|A\|_\infty\|Z_S\|_1)^{2/5}(\|A\|_2\|Z_S\|_2)^{3/5}\\
 &\ll_{k,\varepsilon}F^{-2/(15k)+\varepsilon}K^{-1/10+\varepsilon}
 (\log(2Q))^2(k/g)^{3l/10}\prod_{j=0}^l C^{2/5}(1+t_j)^{4/5}.
\end{align*}
Since the gaps determine $S$, the sum over $S$ of all factors
depending on $l$ and the gaps is
\begin{equation*}
 \sum_{l=0}^{m}(k/g)^{3l/10}
 \sum_{\substack{t_0+\cdots+t_l=m-l\\t_j\geqslant0}}
 \prod_{j=0}^l C^{2/5}(1+t_j)^{4/5}
 =[z^m]\frac{D(z)}{1-z(k/g)^{3/10}D(z)},
\end{equation*}
where $D(z)=C^{2/5}\sum_{t\geqslant0}(1+t)^{4/5}z^t$.
By Lemma~\ref{lem:gap-parameters}, the coefficient is
$O_{g,k}(Q^{1/(k\log g)})$.

Since $|E_{\mathbf c}|\ll_{g,k}(X/Q)^{s_k}$ by \eqref{eq:upper-digit-count}
and $Q\leqslant4gFK^2$, \eqref{eq:digit-zero-block} and
Lemma~\ref{lem:gap-parameters} with $\varepsilon=1/(120k)$ give
\begin{align*}
 |\mathcal S_K|
 &\ll_{g,k} W X^{s_k} F^{-2/(15k)+\varepsilon} K^{-1/10+\varepsilon}
 Q^{2-s_k+1/(k\log g)}(\log(2Q))^2\\
 &\ll_{g,k} W X^{s_k} F^{-1/(10k)} K^{-0.08}.
\end{align*}
Summing over $K=2^j$ and then over the tuples gives
\begin{align}
 |V_{\FourierWeight{v}}(\mathbf Y)-V_{M_R}(\mathbf Y)|
 &\ll_{g,k} X^{s_k}\sum W F^{-1/(10k)}
       +X^{s_k-3/20}\sum W+X^{1+o(1)}U_0^{s_k-1}\notag\\
 &\ll_{g,k} X^{s_k}\left(\sum W F^{-1/(10k)}+X^{-1/20}\right),
 \label{eq:digit-zero-total}
\end{align}
by \eqref{eq:trim-model}, \eqref{eq:digit-tuple-mass} and $s_k>3/2$.
Put $u=(\log\log X)^2/\log X$. By \eqref{eq:zero-mass},
\begin{equation*}
 \sum_{\max_i\sigma_{\rho_i}\geqslant u}W F^{-1/(10k)}
 \ll_k X^{-\kappa u}=\exp\big(-\kappa(\log\log X)^2\big).
\end{equation*}
In any remaining tuple choose an index $i$ corresponding to a zero.
Since $q_i,|\Im\rho_i|\leqslant T\leqslant X$ and
$1-\Re\rho_i<u$, \cite[Lemma~4.7]{ls}, with $N=X$, $Q=T$ and
$\sigma_0=3/20$, gives
\begin{equation*}
 F\geqslant q_i\gg_{k,A}(\log X)^{\max(1,10kA)}.
\end{equation*}
Thus $\sum W F^{-1/(10k)}\ll_{k,A}(\log X)^{-A}$.
Together with \eqref{eq:digit-zero-total} and Proposition~\ref{prop:pole-sharp}, this proves
\eqref{eq:az-model}. The implied constant may be ineffective.

Under $\mathrm{QRH}(\theta)$ we have $\sigma_{\rho_i}\geqslant1-\theta$
at every zero. If $\theta<17/20$, no such tuple occurs. Otherwise
\eqref{eq:zero-mass} gives $\sum W\ll_k X^{-\kappa(1-\theta)}$
over tuples containing a zero. The asserted error now follows
from Proposition~\ref{prop:pole-sharp}.
\end{proof}

\subsection{Gowers uniformity and the digit restriction}\label{sec:weights}

\begin{lemma}\label{lem:mask}
Let $g\geqslant 2^{15}$, $r=2-1/\log g$ and $w=1_{\A_{g,b}}$.
Suppose that $|H(t)|\leqslant X^{a+o(1)}$ on $[1,X]$ and that
\begin{equation*}
 \sup_{\omega\in\mathbb R,\ I\subseteq[1,X]}
 \left|\sum_{t\in I}H(t)e(\omega t)\right|
 \leqslant X^{1+a-\sigma+o(1)}
\end{equation*}
where $I$ runs over intervals. Then
\begin{equation*}
 \sup_{\omega\in\mathbb R,\ I\subseteq[1,X]}
 \left|\sum_{t\in I} w(t) H(t)e(\omega t)\right|
 \leqslant X^{1+a-\Delta+o(1)},\qquad
 \Delta=(2/r-1)\sigma-3/g .
\end{equation*}
\end{lemma}

\begin{proof}
Let $I_l=I\cap[g^{l-1},g^l)$ and $Q=g^l$. On $I_l$ we have
$w=w_l$, where $w_l$ is the indicator of the residues modulo
$Q$ with all $l$ digits different from $b$. In particular this
holds when $b=0$. Put $S(\xi)=\sum_{t\in I_l}H(t)e(\xi t)$.
For $I_l\ne\varnothing$, by Fourier inversion and orthogonality,
\begin{align*}
 \sum_{t\in I_l}w(t)H(t)e(\omega t)
 &=\sum_{j\bmod Q}\widehat w_l(j)S(\omega+j/Q),\\
 \sum_{j\bmod Q}|S(\omega+j/Q)|^2
 &=Q\sum_{t\in I_l}|H(t)|^2\ll_g X^{2+2a+o(1)},
\end{align*}
since the elements of $I_l$ are distinct modulo $Q$ and $Q\leqslant gX$.
Write $r'=r/(r-1)>2$. By H\"older's inequality and the hypothesis on $H$,
\begin{align}
 \left|\sum_{t\in I_l}w(t)H(t)e(\omega t)\right|
 &\leqslant\|\widehat w_l\|_{\ell^r}
   \max_\xi |S(\xi)|^{1-2/r'}
   \bigg(\sum_{j\bmod Q}|S(\omega+j/Q)|^2\bigg)^{1/r'}\notag\\
 &\ll_g\|\widehat w_l\|_{\ell^r}X^{1+a-(2/r-1)\sigma+o(1)}.
 \label{eq:digit-holder}
\end{align}

Expanding $t$ in base $g$ gives
\begin{equation*}
 \widehat w_l(j)=\frac1Q\sum_{t\bmod Q}w_l(t)e(-jt/Q)
 =\prod_{\nu=1}^l\frac{D(-j/g^\nu)-e(-bj/g^\nu)}g,\qquad
 D(x)=\sum_{a=0}^{g-1}e(ax).
\end{equation*}
Writing $j=\sum_{\nu=0}^{l-1}j_\nu g^\nu$, we have
$\{j/g^{\nu+1}\}=(j_\nu+\{j/g^\nu\})/g$. Thus summing over
$j_{l-1},\ldots,j_0$ in order yields
\begin{equation}\label{eq:digit-iterate}
 \sum_{j\bmod Q}|\widehat w_l(j)|^r=(\mathcal L_{r,b}^l1)(0),\qquad
 \mathcal L_{r,b}F(x)=\sum_{0\leqslant j<g}
 \left|\frac{D((j+x)/g)-e(b(j+x)/g)}g\right|^rF((j+x)/g).
\end{equation}
With all digits allowed,
\begin{equation*}
 \prod_{\nu=1}^N\frac{|D(x/g^\nu)|}g
 =\left|\frac{\sin\pi x}{g^N\sin(\pi x/g^N)}\right|
 \longrightarrow\left|\frac{\sin\pi x}{\pi x}\right|.
\end{equation*}
At $x+n$, $n=j+gh$, the first factor is
$x_j=g^{-1}|D((j+x)/g)|$. Separating it and summing over $n$ gives
\begin{equation}\label{eq:digit-sinc}
 \sum_{j=0}^{g-1}x_j^rF_r((j+x)/g)=F_r(x),\qquad
 F_u(x)=\sum_{n\in\mathbb Z}\left|\frac{\sin\pi(x+n)}{\pi(x+n)}\right|^u
 \quad(u>1),
\end{equation}
with the value at zero defined by continuity. By Parseval's
identity applied to $t\mapsto e(xt)$ on $[0,1]$, $F_2(x)=1$.
For $0\leqslant x\leqslant1/2$,
\begin{equation*}
 F_{3/2}(x)
 \leqslant1+\pi^{-3/2}\sum_{h\geqslant1}
 \left(h^{-3/2}+(h-1/2)^{-3/2}\right)
 \leqslant1+\pi^{-3/2}\left(3+2^{3/2}+2\sqrt2\right)<2.56 .
\end{equation*}
By symmetry, periodicity and H\"older's inequality,
$1=F_2\leqslant F_r\leqslant F_{3/2}^{2(2-r)}F_2^{2r-3}
\leqslant(2.56)^{2(2-r)}$.
By \eqref{eq:digit-sinc} and the mean value theorem,
\begin{equation*}
 \mathcal L_{r,b}F_r(x)\leqslant F_r(x)+
 \frac{(2.56)^{2(2-r)}r}g\sum_{j<g}(x_j+g^{-1})^{r-1}.
\end{equation*}
For each integer $h\geqslant0$ there are at most two $j$ with
$h/g\leqslant\|(j+x)/g\|<(h+1)/g$. We use $x_j\leqslant1$ for
$h=0$ and the geometric sum bound $x_j\leqslant1/(2h)$ for $h>0$.
Since $0<r-1<1$, subadditivity and the integral test give
\begin{align*}
 \sum_{j<g}(x_j+g^{-1})^{r-1}
 &\leqslant g^{2-r}+2+2^{2-r}\sum_{1\leqslant h\leqslant g/2}h^{1-r}\\
 &\leqslant g^{2-r}+5+(g^{2-r}-1)/(2-r).
\end{align*}
Since $g^{2-r}=\mathrm e$, \eqref{eq:mask-constant} gives
$\mathcal L_{r,b}F_r\leqslant(1+3r\log g/g)F_r\leqslant g^{3r/g}F_r$.
By positivity and \eqref{eq:digit-iterate},
\begin{equation*}
 \sum_{j\bmod Q}|\widehat w_l(j)|^r
 \leqslant(\mathcal L_{r,b}^lF_r)(0)
 \leqslant g^{3rl/g}F_r(0)=Q^{3r/g}.
\end{equation*}
Inserting this in \eqref{eq:digit-holder} and summing over
$l\leqslant1+\log_g X$ proves the lemma.
\end{proof}

\begin{proposition}\label{prop:sharp}
Suppose that \eqref{eq:base-range} holds. For any fixed $A>0$
we have, uniformly in the cutoffs on the terms,
\begin{equation}\label{eq:sharp}
 V_{\Lambda_0}(\mathbf Y)=\mathfrak S_{g,k}D^*(\mathbf Y)
      +O_{g,k,A}\big(X^{s_k}(\log X)^{-A}\big).
\end{equation}
Under $\mathrm{QRH}(\theta)$ the error in \eqref{eq:sharp} is
$O_{g,k,\theta}(X^{s_k}\exp(-c_{g,k}\sqrt{\log X}))$.
Under the same hypothesis this estimate remains valid if
\eqref{eq:base-range} is replaced by
\begin{equation}\label{eq:base-range-pole}
 g\geqslant\max(2k,2^{15}),\qquad
 g\sigma_{\rm p}>6\log g+4k,
\end{equation}
with $s=k-1$, $v=v_s$ in \eqref{eq:simple-qrh}.
\end{proposition}

\begin{proof}
Take $s=k-1$, $v=v_s$ and choose a prime $100kX<p<200kX$.
We work on $G=\mathbb Z/p\mathbb Z$, extending all weights by
zero outside $[X]$. By \eqref{eq:digit-cutoff},
$v_s\leqslant\min\{v_2,1/(5k)\}$.
Under \eqref{eq:base-range} take $H=\FourierWeight{v}$ and
$\sigma=\sigma(s,v)=b_s$. Under $\mathrm{QRH}(\theta)$ and
\eqref{eq:base-range-pole} we may instead take $H=M_{X^v}$ and
$\sigma=\sigma_{\rm p}$. By \eqref{eq:main-unif} and
\eqref{eq:simple-qrh}, respectively, we have in either case
\begin{equation*}
 \|\Lambda_0-H\|_{U^{k-1}(G)}\ll X^{-\sigma+o(1)},\qquad
 g\sigma>6\log g+4k .
\end{equation*}
Put $w_i=1_{\mathcal A_{g,b}\cap[1,Y_i]}$. Telescoping the product
and setting $t=a+jd$, we have
\begin{align}
 V_{\Lambda_0}(\mathbf Y)-V_H(\mathbf Y)
 &=\sum_{j=0}^{k-1}\sum_{t\in[X]}w_j(t)U_j(t),
 \label{eq:digit-telescope}\\
 U_j(t)&=(\Lambda_0-H)(t)\sum_{d\in[X]}
 \prod_{i<j}(w_i H)(t+(i-j)d)\notag\\
 &\hspace{31mm}{}\times\prod_{j<i<k}(w_i\Lambda_0)(t+(i-j)d).\notag
\end{align}
By Section~\ref{sec:scalar}, $|U_j(t)|\leqslant X^{1+o(1)}$.
There is no wraparound since $|t+(i-j)d|\leqslant kX<p/2$.
For each interval $I\subseteq[X]$ and $\omega\in\mathbb R$,
$1_I(t)e(\omega t)$ and $1_{[X]}(d)$ have Fourier mass $O(\log p)$
on $G$. Each resulting phase is absorbed by two distinct forms
$t+(i-j)d$ with $i\ne j$, which are linearly independent. Thus
by \eqref{eq:gvn},
\begin{equation*}
 \left|\sum_{t\in I}U_j(t)e(\omega t)\right|
 \ll p^2(\log p)^2X^{o(1)}\|\Lambda_0-H\|_{U^{k-1}(G)}
 \leqslant X^{2-\sigma+o(1)}.
\end{equation*}
By Lemma~\ref{lem:mask} with $a=1$, $\omega=0$, $I=[1,Y_j]$,
each $j$ contributes at most $X^{2-\Delta+o(1)}$ in \eqref{eq:digit-telescope}.
By \eqref{eq:digit-margin}, $\Delta>2-s_k$.
Thus $V_{\Lambda_0}(\mathbf Y)-V_H(\mathbf Y)=O(X^{s_k-\eta})$
for any fixed $0<\eta<s_k-2+\Delta$, with the implied constant
allowed to depend on $\theta$ when $H=M_{X^v}$.
Together with Proposition~\ref{prop:az-model} for $H=\FourierWeight{v}$
or Proposition~\ref{prop:pole-sharp} for $H=M_{X^v}$, this proves
\eqref{eq:sharp}. In particular $\mathbf Y=(X,\ldots,X)$ gives
\eqref{eq:digits-objective}.
\end{proof}

\subsection{Proof of Theorem~\ref{th:progressions}}\label{sec:sharp}

\begin{proof}
For $2\leqslant n\leqslant X$,
$(\log n)^{-1}=(\log X)^{-1}+\int_n^Xdt/(t(\log t)^2)$.
Subtracting \eqref{eq:sharp} at $(1,Y_1,\ldots,Y_{k-1})$ restricts
both sums to $a\geqslant2$. Integrating each cutoff against
$dt/(t(\log t)^2)+\delta_X/\log X$ on $[2,X]$ and using
$\Lambda_0(n)/\log n=1_{\mathbb P}(n)$ gives
\begin{equation}\label{eq:dig-logint}
 T_{g,b}^{(k)}(X)
 =\mathfrak S_{g,k}
   \sum_{\substack{(a,d)\in\mathcal D_k(X)\\a\geqslant2}}
   \prod_{i<k}\frac{1_{(n_i,g)=1}}{\log n_i}
   +O_{g,k,A}\big(X^{s_k}(\log X)^{-A}\big).
\end{equation}
The exponential error under $\mathrm{QRH}(\theta)$ also holds
since the measure has mass $1/\log2$.

By \eqref{eq:small-first}, pairs with $a<X^{9/10}$ contribute
$O_{g,k}(X^{s_k-(s_k-1)/10})$. For the others
$0\leqslant(\log X)^k/\prod_i\log n_i-1\ll_k\log(X/a)/\log X$ and
by \eqref{eq:small-first} again,
\begin{align*}
 \sum_{(a,d)\in\mathcal D_k(X)}\log(X/a)
 &=\int_1^X\#\{(a,d)\in\mathcal D_k(X):a\leqslant Y\}\,\frac{dY}{Y}\\
 &\ll_{g,k}X\int_1^X Y^{s_k-2}\,dY\ll_{g,k}X^{s_k}.
\end{align*}
Thus by \eqref{eq:dig-logint} with $A=k+1$ and \eqref{eq:profile},
\begin{align}
 T_{g,b}^{(k)}(X)
 &=\mathfrak S_{g,k}\frac{D_k^*(X)}{(\log X)^k}
     +O_{g,k}\big(X^{s_k}(\log X)^{-k-1}\big)\notag\\
 &=\mathcal V_{g,b,k}(X)+O_{g,k}\big(X^{s_k}(\log X)^{-k-1}\big),
 \quad \mathcal V_{g,b,k}(X)=
 \mathfrak S_{g,k}\frac{\lambda_k^J\Phi_k(X/g^J)}{(\log X)^k}.
 \label{eq:main-profile}
\end{align}
This proves \eqref{eq:progressions-main} under \eqref{eq:base-range}
and also under $\mathrm{QRH}(\theta)$ and \eqref{eq:base-range-pole}.
Since $\mathfrak S_{g,k}>0$ and $D_k^*(X)\asymp_{g,k}X^{s_k}$,
we have $T_{g,b}^{(k)}(X)\asymp_{g,k} X^{s_k}/(\log X)^k$.
\end{proof}

Under either set of hypotheses we have, more precisely,
\begin{equation}\label{eq:secondary-size}
 T_{g,b}^{(k)}(X)-\mathcal V_{g,b,k}(X)
 \asymp_{g,k}\frac{X^{s_k}}{(\log X)^{k+1}}.
\end{equation}
In particular the difference is positive for sufficiently large $X$.

\begin{proof}
Write $T(X)=T_{g,b}^{(k)}(X)$ and $\mathbf X=(X,\ldots,X)$.
In $(\log X)^kT(X)-V_{\Lambda_0}(\mathbf X)$ all contributions
are nonnegative. Retaining progressions up to $X/g$ and using
\eqref{eq:progressions-main} gives
\begin{align*}
 (\log X)^kT(X)-V_{\Lambda_0}(\mathbf X)
 &\geqslant\big((\log X)^k-(\log(X/g))^k\big)T(X/g)
 \gg_{g,k} X^{s_k}/\log X.
\end{align*}
By \eqref{eq:sharp} with $A=2$ and \eqref{eq:profile},
$V_{\Lambda_0}(\mathbf X)=(\log X)^k\mathcal V_{g,b,k}(X)
+O_{g,k}(X^{s_k}/(\log X)^2)$. This proves the lower bound,
and \eqref{eq:progressions-main} gives the upper bound.
\end{proof}

\subsection{Comparison with the independent density prediction}\label{sec:comparison}

\begin{proposition}\label{prop:upper}
For each $k\geqslant3$ and $g\geqslant2k$ we have the unconditional bound
\begin{equation}\label{eq:upper-all}
 T_{g,b}^{(k)}(X)
 \leqslant\big((10k)^k+o(1)\big)
 \frac{\mathfrak S_{g,k}D_k^*(X)}{(\log X)^k}
 \ll_{g,k}\frac{S_k(X)}{(\log X)^k}.
\end{equation}
\end{proposition}

\begin{proof}
For $R=X^{1/(10k)}$ and primes $p>R$,
$M_R(p)=\sum_{t\leqslant R}\mu^2(t)/\varphi(t)=:G_1(R)$.
Thus $\beta_R(n)=M_R(n)^2/G_1(R)$ is nonnegative and
$\beta_R(p)=G_1(R)$. Separating $a\leqslant R$ gives
\begin{equation}\label{eq:digit-majorant}
 T_{g,b}^{(k)}(X)\leqslant O(XR)+G_1(R)^{-k}V_{\beta_R}(X,\ldots,X).
\end{equation}
By $c_p^2=(p-1)+(p-2)c_p$, write $\beta_R=\sum_{h\leqslant R^2}
\widetilde b_R(h)c_h$ over squarefree $h$.
In the coefficient of $c_h$ the two denominators are $dt,et$
with $d,e\mid h$, $[d,e]=h$ and $(t,h)=1$, where $t$ consists
of the common primes giving a constant term.
Each such prime contributes $1/(p-1)$. Thus with
$G_h(y)=\sum_{t\leqslant y,\,(t,h)=1}\mu^2(t)/\varphi(t)$,
\begin{equation}\label{eq:digit-selberg-coeff}
 \widetilde b_R(h)=\sum_{\substack{d,e\mid h\\\operatorname{lcm}(d,e)=h}}
 \frac{G_h(R/\max(d,e))}{G_1(R)}
 \prod_{p\mid h}\kappa_p(d,e),\qquad
 \kappa_p(d,e)=
 \begin{cases}
 (p-2)/(p-1)^2 & p\mid(d,e),\\
 -1/(p-1) & p\nmid(d,e).
 \end{cases}
\end{equation}
Since $G_h(R/\max(d,e))\leqslant G_1(R)$,
$\widetilde b_R(1)=1$ and \eqref{eq:model-coeff} holds by
$2/(p-1)+(p-2)/(p-1)^2\leqslant6/p$. For $\Re z>0$,
\begin{equation*}
 \frac1{\zeta(1+z)}
 \sum_{(t,h)=1}\frac{\mu^2(t)}{\varphi(t)t^z}
 =\prod_{p\mid h}(1-p^{-1-z})
   \prod_{p\nmid h}\left(1+\frac{p^{-z}-p^{-2z}}{p(p-1)}\right).
\end{equation*}
The product converges absolutely for $\Re z>-1/2$ and equals
$\varphi(h)/h$ at zero. Convolving its coefficients with $1/n$
gives $G_h(y)=(\varphi(h)/h)\log y+O_h(1)$ for $y\geqslant1$.
Thus \eqref{eq:digit-selberg-coeff} gives
$\widetilde b_R(h)\to\mu(h)/\varphi(h)$ for fixed $h$, since
$(1-1/p)(-2/(p-1)+(p-2)/(p-1)^2)=-1/(p-1)$.
Apply the proof of Proposition~\ref{prop:pole-sharp} with cutoff
$R^2=X^{1/(5k)}$ and all $Y_i=X$. For $r>1$ only
\eqref{eq:model-coeff} was used. For $r=1$ the proof of
\eqref{eq:grouped-coeff} gives a summable majorant over the
denominator tuples, independent of $R$. Thus the coefficient
limit and dominated convergence give
\begin{equation*}
 V_{\beta_R}(X,\ldots,X)=\mathfrak S_{g,k}D_k^*(X)+o_{g,k}(X^{s_k}).
\end{equation*}
As $s_k>3/2$ and $G_1(R)=(\log X)/(10k)+O(1)$,
\eqref{eq:digit-majorant} gives \eqref{eq:upper-all}.
\end{proof}

For fixed $k\geqslant3$ and $g\geqslant100k^2$, put
$d_g=\log_g(g-1)$. By Karwatowski \cite[Theorem~1]{kar},
\begin{equation}\label{eq:oneprime-size}
 A_{g,b}(X)\asymp_g X^{d_g}/\log X .
\end{equation}
The theorem imposes the restriction on exactly $j$ digits below $g^j$.
For $b\ne0$ one can pad with zeros and use monotonicity between
powers of $g$. For $b=0$, use length $J$ for the lower bound and
sum over lengths for the upper bound since
$\sum_{j\leqslant J+1}(g-1)^j/j\ll_g(g-1)^J/J$.

\begin{corollary}\label{cor:allgap}
Let $k\geqslant3$ and $g\geqslant100k^2$ be fixed. For each
omitted digit $b$ put
\begin{equation}\label{eq:allgap-exponent}
 \delta^{(k)}_{g,b}
 =\log_g\frac{(g-1)^k}{g^{k-2}\lambda_k}
 =k d_g-(k-2)-s_k.
\end{equation}
Then $\delta^{(k)}_{g,b}\asymp_k(g^2\log g)^{-1}$, and
\begin{equation*}
 T_{g,b}^{(k)}(X)\ll_{g,k}
 X^{-\delta^{(k)}_{g,b}}\frac{A_{g,b}(X)^k}{X^{k-2}} .
\end{equation*}
If \eqref{eq:base-range} holds, or if $\mathrm{QRH}(\theta)$
and \eqref{eq:base-range-pole} hold, the reverse bound holds
with an implied constant depending only on $g,k$. In either
case,
\begin{equation*}
 T_{g,b}^{(k)}(X)\asymp_{g,k}
 X^{-\delta^{(k)}_{g,b}}\frac{A_{g,b}(X)^k}{X^{k-2}}
 =o\left(\frac{A_{g,b}(X)^k}{X^{k-2}}\right).
\end{equation*}
\end{corollary}

\begin{proof}
For any incoming carry
$\mathbf c$ with $0\leqslant c_i\leqslant i$, reachable or not,
let $L(\mathbf c)$ count the admissible pairs and $h_{u,v}$ the
number of indices with $y_i=b$. Since $\sum_{u,v}h_{u,v}=kg$,
\begin{equation*}
 L(\mathbf c)=g^2-kg+R(\mathbf c),\qquad
 R(\mathbf c)=\sum_{0\leqslant u,v<g}(h_{u,v}-1)_+ .
\end{equation*}
Write $r_{ij}=(j-i,g)$. By the congruence used in \eqref{eq:carry-exponent},
$y_i=y_j=b$ occurs for exactly $r_{ij}1_{r_{ij}\mid c_i-c_j}$
pairs. Only the first $(h-2)_+$ of the $h=h_{u,v}$ indices with $y_i=b$ can start a triple. Thus
\begin{equation*}
 \binom h2-(h-1)_+\geqslant(h-2)_+
 \geqslant\#\{0\leqslant i\leqslant k-3:y_i=y_{i+1}=y_{i+2}=b\}.
\end{equation*}
If $c_i=c_{i+1}=c_{i+2}$, one such triple occurs at $v=0$ and
$u\equiv b-c_i\pmod g$. Putting
$\nu(\mathbf c)=\#\{i:c_i=c_{i+1}=c_{i+2},\ 0\leqslant i\leqslant k-3\}$,
we obtain
\begin{equation}\label{eq:pair-surplus}
 0\leqslant R(\mathbf c)\leqslant
 \sum_{i<j}r_{ij}1_{r_{ij}\mid c_i-c_j}-\nu(\mathbf c).
\end{equation}

On the state space $L=B\mathbf1>0$. For fixed $\mathbf c$
choose $u,v$ independently and uniformly among all digits.
The admissibility probability is $L(\mathbf c)/g^2\geqslant1-k/g$.
Since $R\geqslant0$,
\begin{equation}\label{eq:digit-second-row}
 \frac{(BL)(\mathbf c)}{L(\mathbf c)}
 =g^2-kg+\E(R(\mathbf c')\mid\text{admissible})
 \leqslant g^2-kg+\frac{\E R(\mathbf c')}{1-k/g}.
\end{equation}
For $i<j$ put $l=j-i$, $r=(l,g)$ and $z=u+iv+c_i-gc_i'$.
Since $u\mapsto z$ is a permutation for each $v$, $z$ is uniform
and independent of $v$. By \eqref{eq:carry-rule},
\begin{equation*}
 c'_j-c'_i=
 \left\lfloor\frac{z+c_j-c_i}{g}+\frac{lv}{g}\right\rfloor.
\end{equation*}
For fixed $z$ set $\alpha=(z+c_j-c_i)/g$.
The function $r\,1_{r\mid\lfloor\alpha+lt\rfloor}$ has period $r/l$
and mean one, with support on $[0,1)$ consisting of at most $l/r+1$
intervals. Comparing its integral with the average at $v/g$ yields
\begin{equation*}
 \left|\E_v r\,1_{r\mid\lfloor\alpha+lv/g\rfloor}-1\right|
 \leqslant r(l/r+1)/g\leqslant 2l/g.
\end{equation*}

For the triple contribution, fix $0\leqslant i\leqslant k-3$
and again put $z=u+iv+c_i-gc'_i$. If
$g/8\leqslant z<3g/8$ and $0\leqslant v<g/4$, then
$0\leqslant z+lv+c_{i+l}-c_i<g$ for $l=1,2$, since
$g\geqslant100k^2$. It follows that $c'_i=c'_{i+1}=c'_{i+2}$.
By independence, the two restrictions on $z,v$ hold with
probability at least $(1/4-1/g)/4\geqslant1/20$. Summing over $i$
gives $\mathbb E\nu(\mathbf c')\geqslant(k-2)/20$.
Applying \eqref{eq:pair-surplus} to $\mathbf c'$ and taking
expectations, we obtain
\begin{equation*}
 \mathbb E R(\mathbf c')\leqslant
 \binom{k}{2}+\frac2g\sum_{i<j}(j-i)-\frac{k-2}{20}
 \leqslant\binom{k}{2}+\frac{k^3}{3g}-\frac{k-2}{20}.
\end{equation*}

Hence by \eqref{eq:digit-second-row},
\begin{equation*}
 \frac{(BL)(\mathbf c)}{L(\mathbf c)}
 \leqslant g^2-kg+
 \frac{\binom{k}{2}+k^3/(3g)-(k-2)/20}{1-k/g}
 \leqslant g^2-kg+\binom{k}{2}-\frac{k-2}{40},
\end{equation*}
since $k^3/(3g)+(k/g)\binom k2\leqslant5k^3/(6g)\leqslant k/120
\leqslant(k-2)/40$.
Multiplying by the positive left Perron vector gives the same
upper bound for $\lambda_k$. By inclusion--exclusion,
\begin{equation*}
 g^2-kg+\binom k2\geqslant g^2(1-1/g)^k\geqslant
 g^2-kg+\binom{k}{2}-\frac{\binom{k}{3}}g .
\end{equation*}
Since $\binom{k}{3}/g\leqslant(k-2)/600$, combining these
estimates with the lower bound in \eqref{eq:carry-exponent}
gives
\begin{equation*}
 \frac{k-2}{50}\leqslant g^2(1-1/g)^k-\lambda_k\leqslant\binom{k}{2}.
\end{equation*}
Dividing by $\lambda_k\asymp g^2$ and taking logarithms
to base $g$ proves the estimate for $\delta_{g,b}^{(k)}$.

Finally, by \eqref{eq:oneprime-size},
\begin{equation*}
 X^{-\delta^{(k)}_{g,b}}\frac{A_{g,b}(X)^k}{X^{k-2}}
 \asymp_{g,k}\frac{X^{s_k}}{(\log X)^k}.
\end{equation*}
Propositions~\ref{prop:carry} and~\ref{prop:upper} give the
upper bound. Under \eqref{eq:base-range} the lower bound follows
from Theorem~\ref{th:progressions}. Under $\mathrm{QRH}(\theta)$
and \eqref{eq:base-range-pole} we use \eqref{eq:dig-logint} and
Proposition~\ref{prop:carry}.
\end{proof}

\appendix
\section{Concatenation on a finite group}\label{app:concat}

Let $H$ be a nonempty finite multiset in a finite abelian group
$\mathcal G$. Opening the square gives
\begin{equation*}
 \E_z|\E_{a\in H}F(z+a)|^2
 =\E_{a,b\in H}\E_z F(z)\overline{F(z+b-a)}
 =\E_{u,z}\mu_H(u)F(z)\overline{F(z+u)},
\end{equation*}
where $\mu_H(u)=|\mathcal G|\#\{(a,b)\in H^2:b-a=u\}/|H|^2$,
counting multiplicities. Thus $u\sim\mu_H$ means $u=b-a$ for
independent uniform $a,b\in H$. For $\mathcal K=(K_1,\ldots,K_t)$
write $\mathbf u\sim\mu_{\mathcal K}$ for independent $u_i\sim\mu_{K_i}$ and put
\begin{equation*}
 D_{\mathbf u}F(z)=\prod_{\omega\in\{0,1\}^t}
       \mathcal C^{|\omega|} F(z+\omega\cdot\mathbf u),
 \qquad
 \mathcal B_{\mathcal K}(F)=
 \E_{\mathbf u\sim\mu_{\mathcal K}}\E_{z\in\mathcal G}D_{\mathbf u}F(z).
\end{equation*}
In particular $D_hF(z)=F(z)\overline{F(z+h)}=\overline{\Delta_hF(z)}$
in the notation of Section~\ref{sec:mov}. Since
$D_{(\mathbf w,\mathbf u)}F=D_{\mathbf u}(D_{\mathbf w}F)$, for
any two lists $\mathcal J,\mathcal K$,
\begin{equation}\label{eq:box-compose}
 \mathcal B_{\mathcal J,\mathcal K}(F)
 =\E_{\mathbf w\sim\mu_{\mathcal J}}\mathcal B_{\mathcal K}(D_{\mathbf w}F).
\end{equation}

The following is the finite group form of the concatenation argument
of Kravitz, Kuca and Leng~\cite[Lemma~6.1 and Proposition~6.2]{KKL}.

\begin{lemma}[Concatenation on a finite group]\label{lem:finite-concat}
Let $v$ be uniform on a nonempty finite set and let
$\mathcal H(v)=(H_1(v),\ldots,H_j(v))$ be a list of nonempty
finite multisets in $\mathcal G$, where $j\geqslant1$.
Take independent copies $v_\epsilon$ of $v$ indexed by
$\epsilon\in\{0,1\}^j$. For each unordered pair of distinct
strings $\epsilon,\epsilon'$ let $k$ be the first position at
which they differ, ordering the pair so that $\epsilon_k=1$.
Let $\mathcal L$ be the list containing one entry
$H_{j+1-k}(v_\epsilon)-H_{j+1-k}(v_{\epsilon'})$ for each such
pair. Then for any function $f$ on $\mathcal G$ with
$|f|\leqslant1$ we have
\begin{equation*}
 \mathbb E\mathcal B_{\mathcal L}(f)
 \geqslant \left(\mathbb E_v\mathcal B_{\mathcal H(v)}(f)\right)^{C_j},
 \qquad C_j=2^{4^j-2j-1}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $t\geqslant1$. For arbitrary $F_{\mathbf0}$ and
$|F_\omega|\leqslant1$ at all other vertices of $\{0,1\}^t$, we have
\begin{equation}\label{eq:box-vertex}
 \left|\mathbb E_{z,\mathbf u}
    \prod_{\omega}\mathcal C^{|\omega|}
        F_\omega(z+\omega\cdot\mathbf u)\right|^{2^t}
 \leqslant \mathcal B_{\mathcal K}(F_{\mathbf 0}).
\end{equation}
Write $u_i=b_i-a_i$ with $a_i,b_i$ independent uniform in $K_i$.
Translation by $\sum_i a_i$ changes the vertex arguments to
$z+\sum_{\omega_i=0}a_i+\sum_{\omega_i=1}b_i$. For a fixed $i$ write
the products on opposite faces as $P(a_i)$ and $\overline{Q(b_i)}$.
Since $|Q|\leqslant1$, Cauchy's inequality in the other variables gives
\begin{equation*}
 \left|\E P(a_i)\overline{Q(b_i)}\right|^2
 \leqslant \E|\E_{a_i}P(a_i)|^2\,\E|\E_{b_i}Q(b_i)|^2
 \leqslant \E P(a_i)\overline{P(b_i)} .
\end{equation*}
Repeating for $i=1,\ldots,t$ gives \eqref{eq:box-vertex}.
If all the functions equal $F$, then $P=Q$ and
$\mathcal B_{\mathcal K}(F)=\E|\E_{a_i}P(a_i)|^2$. In particular
$0\leqslant\mathcal B_{\mathcal K}(F)\leqslant1$ for $|F|\leqslant1$.

Let $\mathcal K(v)$ have length $t\geqslant0$. For fixed $v$ take
$h\sim\mu_{H(v)}$ and $\mathbf u\sim\mu_{\mathcal K(v)}$ independently.
By \eqref{eq:box-compose},
$\E_v\mathcal B_{\mathcal K(v),H(v)}(F)=\E_z F(z)A(z)$ with
\begin{equation*}
 A(z)=\E_{v,h,\mathbf u}\overline{F(z+h)}
      \prod_{\omega\ne\mathbf0}\mathcal C^{|\omega|}
       D_hF(z+\omega\cdot\mathbf u).
\end{equation*}
For $|F|\leqslant1$, Cauchy's inequality bounds the square of this
average by $\E_z|A(z)|^2$. Taking independent copies gives
\begin{align*}
 \E_z|A(z)|^2
 &=\E_{v_0,v_1,h_0,h_1}\E_{z,\mathbf u_0,\mathbf u_1}
 \overline{F(z+h_0)}F(z+h_1)\\
 &\quad\times\prod_{\omega\ne\mathbf0}\mathcal C^{|\omega|}
 \left(D_{h_0}F(z+\omega\cdot\mathbf u_0)
       \overline{D_{h_1}F(z+\omega\cdot\mathbf u_1)}\right).
\end{align*}
This is a box with directions $\mathcal K(v_0),\mathcal K(v_1)$,
origin $P(z)=\overline{F(z+h_0)}F(z+h_1)=D_{h_0-h_1}F(z+h_1)$
and all mixed vertices equal to one. For $t\geqslant1$ Jensen's
inequality and \eqref{eq:box-vertex} give
\begin{equation*}
 \left(\mathbb E_z |A(z)|^2\right)^{2^{2t}}
 \leqslant \mathbb E_{v_0,v_1,h_0,h_1}
     \mathcal B_{\mathcal K(v_0),\mathcal K(v_1)}(P).
\end{equation*}
By translation invariance we can replace $P$ by $D_{h_0-h_1}F$.
Writing $h_i=b_i-a_i$ with independent uniform $a_i,b_i\in H(v_i)$
gives $h_0-h_1=(a_1-a_0)-(b_1-b_0)\sim\mu_{H(v_1)-H(v_0)}$.
Thus \eqref{eq:box-compose} yields
\begin{equation}\label{eq:split-one}
 \left(\mathbb E_v\mathcal B_{\mathcal K(v),H(v)}(F)\right)^{2^{2t+1}}
 \leqslant \mathbb E_{v_0,v_1}
  \mathcal B_{\mathcal K(v_0),\mathcal K(v_1),H(v_1)-H(v_0)}(F).
\end{equation}
For $t=0$ we have $\E_z|A(z)|^2=\E_{z,v_0,v_1,h_0,h_1}P(z)$,
giving \eqref{eq:split-one} directly.

Starting with the empty string, replace a shortest string $\alpha$
by $\alpha0,\alpha1$ at each step. Give the current strings
$\alpha\in\mathcal S$ independent indices $v_\alpha$.
Let $\mathcal L_{\mathcal S}$ consist of the $H_i(v_\alpha)$ for
$1\leqslant i\leqslant j-|\alpha|$ and the differences for each
pair as in the statement. No string is a prefix of another.

Let $|\mathcal S|=L$ and suppose that $\alpha\in\mathcal S$ is a
shortest string, of length $d<j$.
Fix the indices of the other strings and all increments $\mathbf w$
from directions not involving $\alpha$. By \eqref{eq:box-compose},
these directions replace $f$ by $D_{\mathbf w}f$. Apply \eqref{eq:split-one}
with $F=D_{\mathbf w}f$, $H=H_{j-d}(v_\alpha)$ and $\mathcal K$ the
remaining directions involving $\alpha$. The new difference belongs
to the pair $\alpha0,\alpha1$. Appending a digit to $\alpha$ leaves
its first differing position with each other string unchanged.
Hence, for $\mathcal S'=(\mathcal S\setminus\{\alpha\})\cup
\{\alpha0,\alpha1\}$, Jensen's inequality gives
\begin{equation*}
 \left(\E\mathcal B_{\mathcal L_{\mathcal S}}(f)\right)^{2^{2t+1}}
 \leqslant\E\mathcal B_{\mathcal L_{\mathcal S'}}(f),\qquad
 t=(j-d-1)+(L-1).
\end{equation*}
For a fixed $d$, the number $L$ runs from $2^d$ to $2^{d+1}-1$.
Since $2t+1=2j-2d+2L-3$, the logarithm to base two of the
resulting exponent is
\begin{align*}
 \sum_{d=0}^{j-1}\sum_{L=2^d}^{2^{d+1}-1}(2j-2d+2L-3)
 &=\sum_{d=0}^{j-1}2^d(2j-2d-4+3\cdot2^d)\\
 &=2(2^{j+1}-j-2)-4(2^j-1)+(4^j-1)\\
 &=4^j-2j-1.
\end{align*}
Initially $\mathcal L_{\mathcal S}=\mathcal H(v)$.
For $\mathcal S=\{0,1\}^j$ only the $\binom{2^j}{2}$ differences
remain, so that $\mathcal L_{\mathcal S}=\mathcal L$. Iteration
therefore gives the assertion with $C_j=2^{4^j-2j-1}$.
\end{proof}

\section{Gowers norms of primitive characters modulo prime powers}
\label{sec:local}\label{app:characters}

We extend characters by zero on the nonunits.

\begin{proposition}\label{prop:char}
Let $s\geqslant2$ and $D=2^s$. If $\chi$ is primitive modulo
$p^e$, $e\geqslant1$, then
\begin{equation}\label{eq:primepower}
 \|\chi\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D
 \asymp_s (e+1)^{s-2}p^{-e}.
\end{equation}
For any primitive character of conductor $q$ we have
\begin{equation}\label{eq:local}
 q^{-1}\left(\frac{\varphi(q)}q\right)^{D/2}
 \leqslant \|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
 \ll_{s,\epsilon} q^{-1+\epsilon}\qquad(\epsilon>0).
\end{equation}
\end{proposition}

\subsection{Lower bounds and reduction to prime powers}

Write $h=(h_1,\ldots,h_{s-1})$. For fixed $h$, the variables
$t$ and $t+h_s$ are independent and uniform modulo $q$. Hence
\begin{equation}\label{eq:local-square}
 \|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
 =\E_{h\in(\mathbb Z/q\mathbb Z)^{s-1}}
 \left|\E_t\prod_{\omega\in\{0,1\}^{s-1}}
       \mathcal C^{|\omega|}\chi(t+\omega\cdot h)\right|^2.
\end{equation}
Keeping $h_1=0$ and putting $h'=(h_2,\ldots,h_{s-1})$,
$f=1_{(\cdot,q)=1}$, successive applications of Cauchy--Schwarz give
\begin{equation*}
 \|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
 \geqslant\frac1q\E_{h'}
 \left(\E_t\prod_{\omega\in\{0,1\}^{s-2}}f(t+\omega\cdot h')\right)^2
 \geqslant\frac1q(\E f)^{2^{s-1}}
 =\frac1q\left(\frac{\varphi(q)}q\right)^{D/2}.
\end{equation*}

Suppose now that $q=p^e$, $s\geqslant3$ and $e\geqslant s-1$.
The two products in the inner mean of \eqref{eq:local-square}
satisfy the polynomial divisibility
\begin{equation*}
 \prod_{i=1}^{s-1}h_i\ \biggm|\
 \prod_{|\omega|\ {\rm even}}(t+\omega\cdot h)
 -\prod_{|\omega|\ {\rm odd}}(t+\omega\cdot h),
\end{equation*}
since the products agree whenever $h_i=0$. If $v_p(h_i)=a_i\geqslant1$
and $\sum_i a_i=e$, the products are congruent modulo $p^e$ and
are units exactly when $p\nmid t$. Thus the inner mean is $1-1/p$.
Each such tuple of valuations has measure
$(1-1/p)^{s-1}p^{-e}$ since $a_i<e$. Hence
\begin{equation*}
 \|\chi\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D
 \geqslant(1-1/p)^{s+1}\binom{e-1}{s-2}p^{-e}
 \gg_s(e+1)^{s-2}p^{-e}.
\end{equation*}
If $s=2$ or $e<s-1$, then $(e+1)^{s-2}\ll_s1$ and the lower
bound in \eqref{eq:local} suffices.

Write $\chi=\prod_{p^e\parallel q}\chi_{p^e}$. Each component is
primitive. By the Chinese remainder theorem, the upper bound in
\eqref{eq:primepower} implies
\begin{equation*}
 \|\chi\|_{U^s(\mathbb Z/q\mathbb Z)}^D
 =\prod_{p^e\parallel q}\|\chi_{p^e}\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D
 \leqslant q^{-1}C_s^{\omega(q)}\tau(q)^{s-2}
 \ll_{s,\epsilon} q^{-1+\epsilon},
\end{equation*}
where $\omega(q)$ counts the distinct prime divisors of $q$.

For $e=1$ all the shifts $\omega\cdot h$ are distinct except
for $O_s(p^{s-2})$ choices of $h$, since a coincidence imposes one
nontrivial linear equation. Otherwise
$\prod_\omega(t+\omega\cdot h)^{(-1)^{|\omega|}}$ has simple
zeros and poles. By the Weil bound~\cite[Chapter~11]{ik} the
inner mean is $O_s(p^{-1/2})$, giving $O_s(p^{-1})$ in
\eqref{eq:local-square}.
See also \cite[Corollary~1.6 and Example~3.1]{FKM}.

\subsection{The character product and a rank bound}

Let $e\geqslant2$, $n=s+1$ and $x=(t,h_1,\ldots,h_s)$. For
$\nu\in\{0,1\}^s$ put $v_\nu=(1,\nu)$, $L_\nu(x)=v_\nu\cdot x$
and $\epsilon_\nu=(-1)^{|\nu|}$. The product in the definition
of $\|\chi\|_{U^s}^D$ vanishes unless every $L_\nu(x)$ is a unit.
On this set it equals
\begin{equation*}
 \prod_{\nu}\mathcal C^{|\nu|}\chi(L_\nu(x))
 =\chi\left(\prod_{\nu}L_\nu(x)^{\epsilon_\nu}\right).
\end{equation*}
Write $F(x)=\prod_\nu L_\nu(x)^{\epsilon_\nu}$ and
$\Omega=\{x\in\mathbb Z_p^n:\prod_\nu L_\nu(x)\in\mathbb Z_p^\times\}$.
With Haar probability measure on $\mathbb Z_p^n$, reduction modulo $p^e$ gives
\begin{equation}\label{eq:char-integral}
 \|\chi\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D=\int_\Omega\chi(F(x))\,dx .
\end{equation}

For $x\in\Omega$ and $z\in\mathbb Z_p^n$, write
\begin{equation*}
 \frac{F(x+uz)}{F(x)}
 =\prod_\nu\left(1+u\frac{v_\nu\cdot z}{L_\nu(x)}\right)^{\epsilon_\nu}
 =\sum_{i\geqslant0}A_i(z)u^i .
\end{equation*}
Then $A_0=1$ and $A_i$ is homogeneous of degree $i$ over $\mathbb Z_p$.
By formal logarithmic differentiation,
\begin{align*}
 \frac{\sum_{i\geqslant1}iA_i(z)u^{i-1}}{\sum_{i\geqslant0}A_i(z)u^i}
 &=\sum_\nu\epsilon_\nu\frac{v_\nu\cdot z}{L_\nu(x)+u(v_\nu\cdot z)}\\
 &=\sum_{j\geqslant1}(-1)^{j-1}u^{j-1}
              \sum_\nu\epsilon_\nu\frac{(v_\nu\cdot z)^j}{L_\nu(x)^j}.
\end{align*}
Writing $[z^i]$ for contraction in $i$ slots with $z$, we put
\begin{equation*}
 W_j(x)=\sum_\nu\epsilon_\nu\frac{v_\nu^{\otimes j}}{L_\nu(x)^j}
 \quad(j\geqslant1),\qquad W_0=\sum_\nu\epsilon_\nu=0.
\end{equation*}
Comparing coefficients of $u^{i-1}$ gives
\begin{equation}\label{eq:A}
 i A_i(z)=\sum_{j=1}^i(-1)^{j-1} W_j(x)[z^j] A_{i-j}(z).
\end{equation}
Since $v_\nu\cdot x=L_\nu(x)$, we have $W_j(x)[x]=W_{j-1}(x)$.
As $(v_\nu)_0=1$ and $\nu_i^2=\nu_i$, each entry depends only on
the set of nonzero indices. In particular
$(W_s(x))_{1,\ldots,s}=(-1)^sL_{(1,\ldots,1)}(x)^{-s}\in\mathbb Z_p^\times$.
For an order-$k$ tensor $U$ let its matrix have row index $i_1$ and
column index $(i_2,\ldots,i_k)$, each $i_j$ ranging from $0$ to $s$.

\begin{lemma}\label{lem:rank}
Over any field, suppose $U\ne0$ and each entry depends only on
the set of nonzero indices occurring in it. Suppose contraction
with $x$ in one slot gives zero and $L_\nu(x)\ne0$ for every $\nu$.
Then the matrix of $U$ has rank at least $k$.
\end{lemma}

\begin{proof}
Suppose $k\geqslant2$. Put $z_0=1$ and work in the algebra
generated by $z_1,\ldots,z_s$ with $z_i^2=z_i$. Write
$z_A=\prod_{i\in A}z_i$. Since $z_{i_1}\cdots z_{i_k}=z_A$ for
$A=\{i_1,\ldots,i_k\}\setminus\{0\}$, the entries define a linear
functional $\lambda$ on the span of $z_A$, $|A|\leqslant k$, by
$U_{i_1,\ldots,i_k}=\lambda(z_{i_1}\cdots z_{i_k})$. Removing
repeated columns gives $(\lambda(z_i z_A))_{0\leqslant i\leqslant s,\ |A|\leqslant k-1}$.

If row zero vanishes, then $\lambda(z_A)=0$ for $|A|<k$. Choose
$|A|=k$ with $\lambda(z_A)\ne0$. Rows $i\in A$ and columns
$z_{A\setminus\{i\}}$ give a nonsingular diagonal matrix.
Otherwise suppose that the rank $r$ is less than $k$. We
may take rows $0,\ldots,r-1$ as a basis after a permutation.
For each $i$ there is an affine linear polynomial $P_i$ in
$z_1,\ldots,z_{r-1}$ such that
\begin{equation*}
 \lambda(z_i f)=\lambda(P_i f)\qquad(\deg f\leqslant k-1).
\end{equation*}
Replacing one factor at a time gives
$\lambda(z_A)=\lambda(\prod_{i\in A}P_i)$ for $|A|\leqslant k$.
Thus $\lambda$ is nonzero on the algebra of these $r-1$ coordinates.
As the point indicators form a basis, for some $b\in\{0,1\}^{r-1}$
we have
\begin{equation*}
 \lambda(\delta)\ne0,\qquad
 \delta=\prod_{i:b_i=1}z_i\prod_{i:b_i=0}(1-z_i).
\end{equation*}
Since $\deg\delta\leqslant r-1\leqslant k-2$,
\begin{align*}
 P_i(b)^2\lambda(\delta)&=\lambda(P_i^2\delta)
 =\lambda(z_iP_i\delta)=\lambda(z_i^2\delta)\\
 &=\lambda(z_i\delta)=P_i(b)\lambda(\delta).
\end{align*}
Hence $\nu=(P_i(b))_{i=1}^s\in\{0,1\}^s$. By the contraction hypothesis,
\begin{equation*}
 0=\lambda\left(\left(t+\sum_{i=1}^s h_i z_i\right)\delta\right)
  =\left(t+\sum_{i=1}^s h_iP_i(b)\right)\lambda(\delta)
  = L_\nu(x)\lambda(\delta),
\end{equation*}
a contradiction.
\end{proof}

\subsection{Scales on the unit locus}

Write $v_p(0)=\infty$ and take the minimum of the entry valuations
for a tensor. On the ball $x+p^a\mathbb Z_p^n$, $a\geqslant1$,
the coefficient of $u^i$ in $F(x+p^auz)/F(x)$ is $p^{ia}A_i(z)$.
Thus the tensors in \eqref{eq:A} become $p^{ja}W_j(x)$. Put
\begin{equation*}
 H=\min_{j\geqslant1}\{ja+v_p(W_j(x))\},\qquad
 d=\max\{j\mid ja+v_p(W_j(x))=H\}.
\end{equation*}
We call $a,H,d$ the level, height and order of the ball.
As $W_s(x)$ has a unit entry, $a\leqslant H\leqslant sa$
and $1\leqslant d\leqslant s$. Expanding
$(L_\nu(x)+p^a v_\nu\cdot z)^{-j}$ gives
\begin{equation}\label{eq:shiftW}
 W_j(x+p^a z)=\sum_{i\geqslant0}(-1)^i
 \binom{j+i-1}{i}p^{ai} W_{j+i}(x)[z^i].
\end{equation}
Multiplying by $p^{ja-H}$, we see that all terms are integral.
For $j>d$ they vanish modulo $p$. For $j=d$ only $i=0$ remains,
so the reduction is constant and nonzero. Hence the height and order
are independent of the centre.

For a child $y+p^{a+1}\mathbb Z_p^n$ we have
$(a+1)j+v_p(W_j(y))\geqslant H+j$ with equality for $j=d$.
Thus its height $H'$ and order $d'$ satisfy
\begin{equation}\label{eq:order-child}
 H+1\leqslant H'\leqslant H+d,\qquad d'\leqslant d,\qquad
 d'=d\quad\Longrightarrow\quad H'=H+d .
\end{equation}
Since $p^{da-H}W_d(x)$ has nonzero reduction and its contraction
against $x$ is $p^{da-H}W_{d-1}(x)\equiv0\pmod p$, Lemma~\ref{lem:rank}
gives
\begin{equation}\label{eq:height-rank}
 \rank_{\mathbb F_p}\big(p^{da-H}W_d(x)\bmod p\big)\geqslant d.
\end{equation}

By primitivity, $\chi$ is nontrivial on the kernel of the reduction
of units modulo $p^e$ to units modulo $p^{e-1}$. As $2(e-1)\geqslant e$,
\begin{equation*}
 (1+p^{e-1}u)(1+p^{e-1}v)\equiv1+p^{e-1}(u+v)\pmod{p^e}.
\end{equation*}
Thus $\psi(u)=\chi(1+p^{e-1}u)$ is a nontrivial additive character
of $\mathbb F_p$.

\subsection{Primes larger than the order of the cube}

Let $p>s$. Multiplying \eqref{eq:A} by $p^{ia-H}$ gives
\begin{equation*}
 i p^{ia-H}A_i(z)=(-1)^{i-1}p^{ia-H}W_i(x)[z^i]
 +\sum_{j<i}(-1)^{j-1}p^{ja-H}W_j(x)[z^j]\,p^{(i-j)a}A_{i-j}(z),
\end{equation*}
where the sum is over $1\leqslant j<i$. Every term in the sum is
divisible by $p$. For $i\leqslant s$ we can divide by $i$, and for
$i>s$ we have $ia>H$. Thus $p^{ia-H}A_i$ is integral for $i\geqslant1$,
and its reduction vanishes when $i>d$. Hence
\begin{equation}\label{eq:first-poly}
 \frac{F(x+p^a z)}{F(x)}\equiv1+p^H P(z)\pmod{p^{H+1}},\qquad
 P(z)=\sum_{j=1}^d\frac{(-1)^{j-1}}j\,p^{ja-H}W_j(x)[z^j]\pmod p.
\end{equation}
Since the reduction of $p^{da-H}W_d$ is nonzero and $d!$ is
invertible, $\deg P=d$. Differentiating and using \eqref{eq:shiftW},
\begin{equation}\label{eq:derP}
 \nabla^k P(z)=(-1)^{k-1}(k-1)!\,
       p^{ka-H}W_k(x+p^a z)\pmod p
       \qquad(1\leqslant k\leqslant d).
\end{equation}
Every such tensor has the index property of Lemma~\ref{lem:rank}.
It contracts to zero modulo $p$ against $x+p^a z$, hence also
against $x$.

The children correspond to $z\bmod p$. At each $z$ let $k$
be the least positive order with $\nabla^k P(z)\ne0$. We have
$k\leqslant d$ since $\nabla^dP$ is constant and nonzero.
For $k\geqslant2$ the proportion of classes $z\bmod p$ with this
value of $k$ is $O_s(p^{-k})$. Indeed the equations
$\nabla^{k-1}P=0$ have Jacobian of rank at least $k$ at such
points by Lemma~\ref{lem:rank}. For each choice of a nonzero
minor fix the other $n-k$ coordinates and use the affine B\'ezout
bound for isolated nonsingular solutions of the $k$ selected
equations. The degrees and number of minors are bounded in terms
of $s$.

For $k=d\geqslant2$ all these classes lie in the same affine
system $\nabla^{d-1}P(z)=0$. Its linear part is the constant
matrix obtained from $\nabla^dP$ by separating one index.
This matrix has rank at least $d$ by Lemma~\ref{lem:rank}.
Thus
\begin{equation}\label{eq:children}
 p^{-n}\#\{z\in\mathbb F_p^n:k=d\}
 \leqslant p^{-n}\#\{z:\nabla^{d-1}P(z)=0\}\leqslant p^{-d}.
\end{equation}

For any $k$, \eqref{eq:derP} gives
$(a+1)k+v_p(W_k(x+p^a z))=H+k$, whereas the corresponding
quantities for $j>k$ are at least $H+j$. Thus $H'\leqslant H+k$
and $d'\leqslant k\leqslant d$. In particular, a child with
$d'=d\geqslant2$ must have $k=d$, so all such children together
occupy at most $p^{-d}$ of the parent.

Suppose $H\leqslant e-2$ and $k=1$. At $y=x+p^a z$ we have
$v_p(W_1(y))=H-a$. Take $l$ such that $l+H-a=e-1$, so
$l=a+e-1-H\geqslant a+1$. Then
\begin{equation*}
 F(y+p^l w)/F(y)\equiv 1+p^{e-1}\nabla P(z)\cdot w\pmod{p^e}.
\end{equation*}
Indeed \eqref{eq:derP} gives the linear term. The bound for $A_i$
at the centre $y$ gives valuation at least $H+i(e-1-H)\geqslant e$
for every $i\geqslant2$. Denoting the child by $C$, we have
\begin{align*}
 \int_C\chi(F(y))\,dy
 &=\E_{w\bmod p}\int_C\chi(F(y+p^l w))\,dy\\
 &=\int_C\chi(F(y))\E_{w\bmod p}\psi(\nabla P(z)\cdot w)\,dy=0 ,
\end{align*}
since the shifts preserve $C$ and $\nabla P(z)\ne0$ is fixed on $C$.

If $H=e-1$, then by \eqref{eq:first-poly} the normalized integral
over the ball is $\chi(F(x))\E_{z\in\mathbb F_p^n}\psi(P(z))$.
We show
that it is $O_s(p^{-1})$. It vanishes for $d=1$, so suppose that
$d\geqslant2$. Write $z=(z_0,\ldots,z_s)$. The identities
on the tensors give
\begin{equation*}
 \partial_i(\partial_i-\partial_0)P=0\quad(1\leqslant i\leqslant s),
 \qquad x\cdot\nabla P=0.
\end{equation*}
Some $i$ has both $\partial_i P$ and $(\partial_0-\partial_i)P$
nonzero as polynomials. Otherwise $\nabla P=v_\nu\partial_0P$
for a single $\nu$, impossible by the second identity,
$L_\nu(x)\ne0$ and $1\leqslant d<p$. In coordinates $u=z_0+z_i$,
$w=z_0$ with the others denoted by $z'$, the mixed derivative
$\partial_u\partial_wP$ vanishes. As $d<p$, we have
$P=A(u,z')+B(w,z')$. The two nonzero derivatives are
$\partial_u A$ and $\partial_w B$. Choose one nonzero coefficient
of a positive power of $u$ in $A$ and likewise for $w$ in $B$.
These coefficients are polynomials in $z'$ of degree at most $s$,
so outside a set of proportion $O_s(p^{-1})$ both are nonzero.
Writing $E$ for this exceptional set, the Weil bound gives
\begin{align*}
 \left|\E_z\psi(P(z))\right|
 &\leqslant\frac{|E|}{p^{n-2}}
 +\E_{z'}1_{z'\notin E}
 \left|\E_u\psi(A(u,z'))\right|
 \left|\E_w\psi(B(w,z'))\right|\\
 &\ll_s p^{-1}+p^{-1/2}p^{-1/2}\ll_s p^{-1}.
\end{align*}

At the initial reduction modulo $p$ take the first $k$ with
$W_k\ne0$ modulo $p$. It is at most $s$. For $k\geqslant2$
the same count gives proportion $O_s(p^{-k})$. Indeed the equations
$W_{k-1}=0$ have Jacobian $-(k-1)W_k$ of rank at least $k$ by
Lemma~\ref{lem:rank}. Clearing the unit denominators preserves
the rank at their common zeros.
The first ball has $H\leqslant k$ and $d\leqslant k$.
For $k=1$ translate by $p^{e-1}w$ inside the residue class.
The linear term $p^{e-1}W_1[w]$ gives cancellation since $W_1$
is nonzero modulo $p$ and $2(e-1)\geqslant e$.

Stop at the first ball of height $H\geqslant e-1$. Let
$k_1,\ldots,k_l$ be the successive values of $k$, including the
initial reduction and the step into this ball. Write $H_i,d_i$
for the height and order after step $i$. For a nonzero contribution
we have
\begin{equation*}
 s\geqslant k_1\geqslant d_1\geqslant k_2\geqslant\cdots
 \geqslant d_{l-1}\geqslant k_l\geqslant2,\qquad
 e-1\leqslant H_l\leqslant J:=\sum_{i=1}^l k_i .
\end{equation*}
If $k_i=k_{i-1}$, then $k_i=d_{i-1}$. By \eqref{eq:children}
the relative measure at step $i$ is at most $p^{-k_i}$.
At the first step and the strict decreases we have the bound
$C_s p^{-k_i}$. There are at most $s-1$ such steps. Thus
the measure for a fixed sequence is at most $C_s^{s-1}p^{-J}$,
where $C_s\geqslant1$.

For fixed $J$ the multiplicities $m_3,\ldots,m_s$ determine
$2m_2=J-\sum_{r=3}^s rm_r$ and hence the nonincreasing sequence.
There are at most $(J+1)^{s-2}$ choices. When $J=e-1$,
we have $H_l=e-1$ and the normalized integral is $O_s(p^{-1})$.
For $J\geqslant e$ we use the trivial bound. Thus by \eqref{eq:char-integral},
\begin{equation*}
 \|\chi\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D
 \ll_s e^{s-2}p^{-e}+\sum_{J\geqslant e}(J+1)^{s-2}p^{-J}
 \ll_s (e+1)^{s-2}p^{-e}.
\end{equation*}

\subsection{The finitely many smaller primes}

For $p\leqslant s$ we retain the factor $i$ on the left in
\eqref{eq:A}. Coefficientwise, for $i\geqslant1$,
\begin{equation*}
 ia+v_p(A_i)\geqslant
 \min_{1\leqslant j\leqslant i}\{ja+v_p(W_j)+(i-j)a\}-v_p(i)
 \geqslant H-v_p(i).
\end{equation*}
If $d=1$, then $v_p(W_1)=H-a$. Taking $l=a+e-1-H$, we have
\begin{align*}
 l+v_p(W_1)&=e-1,\\
 il+v_p(A_i)&\geqslant e-1+(i-1)(e-1-H)-v_p(i)
                \geqslant e\qquad(i\geqslant2)
\end{align*}
whenever $H\leqslant e-3$, since $v_p(i)\leqslant i-1$. For every
$y$ in this ball,
\begin{equation*}
 \E_{w\bmod p}\chi(F(y+p^l w))
 =\chi(F(y))\E_{w\bmod p}\psi\big(p^{a-H}W_1(y)[w]\big)=0 .
\end{equation*}
As $l\geqslant a+2$, integration gives zero over the ball. We start
at level one and stop at the first height $H\geqslant e-2$,
immediately if $e\leqslant3$.

Fix a ball of level $a$, height $H$ and order $d\geqslant2$.
Consider the descendants on which $d$ stays unchanged for $b$
successive steps.
By \eqref{eq:order-child}, at every point $y=x+p^a z$ of such a
descendant we have
\begin{equation*}
 (d-1)(a+b)+v_p(W_{d-1}(y))\geqslant H+bd.
\end{equation*}
Equivalently, $v_p(W_{d-1}(y))\geqslant H-(d-1)a+b$. Thus
\begin{equation*}
 U(z)=p^{(d-1)a-H}W_{d-1}(x+p^a z)\equiv0\pmod {p^b}.
\end{equation*}
By \eqref{eq:shiftW}, this is a vector of convergent power series
with integral coefficients tending to zero. Its Jacobian is
$-(d-1)p^{da-H} W_d(x+p^a z)$ in matrix form. On removing the
factor $d-1$, the reduction is constant and has rank at least $d$ by
\eqref{eq:height-rank}.
Choose a nonzero minor of size $d$ in this reduction and
fix the other input variables. Write $V$ for the selected components
as functions of the selected variables. With $b_0=v_p(d-1)$
we have $p^{-b_0}J_V(z)\in\mathrm{GL}_d(\mathbb Z_p)$ throughout, where $J_V$ is the Jacobian.
If $v_p(h)=r\geqslant b_0+1$, the integral series expansion gives
\begin{equation*}
 V(z+h)-V(z)\equiv J_V(z)h\pmod {p^{2r}},
 \qquad v_p(J_V(z)h)=r+b_0<2r.
\end{equation*}
If $V(z+h)$ and $V(z)$ both vanish modulo $p^b$ and
$z+h\equiv z\bmod p^{b_0+1}$, then either $h=0$ or
$b\leqslant v_p(V(z+h)-V(z))=r+b_0$. Thus for $b>2b_0+1$
each class modulo $p^{b_0+1}$ contributes at most one class modulo
$p^{b-b_0}$. The total measure in the selected coordinates is at most
\begin{equation*}
 p^{d(b_0+1)}p^{-d(b-b_0)}=p^{-db+d(2b_0+1)}.
\end{equation*}
For $b\leqslant2b_0+1$ this bound is trivial. Integrating over
the remaining variables gives $O_s(p^{-db})$ for the relative
measure of the descendants, since $p\leqslant s$ and
$p^{b_0}\leqslant d-1$. The constant is incurred once for the
whole run of $b$ steps.

Let $b_d$ count the steps preserving order $d$. A ball of order one
either contributes zero or is terminal. The initial height is at most
$s$, and each of the at most $s-1$ strict decreases of the order
increases the height by at most $s$. Thus at the terminal ball
\begin{equation*}
 e-2\leqslant H=\sum_{d=2}^s db_d+O_s(1)\leqslant e+s .
\end{equation*}
There are $O_s(1)$ strictly decreasing lists of distinct orders,
and the values of $b_3,\ldots,b_s$ leave $O_s(1)$ choices for $b_2$.
Since the $b_d$ steps of order $d$ are consecutive, the factor
implicit in $O_s(p^{-db_d})$ occurs at most once for each $d$.
Bounding the relative measure at every strict decrease by one, we obtain
\begin{align*}
 \|\chi\|_{U^s(\mathbb Z/p^e\mathbb Z)}^D
 &\ll_s\sum_{\substack{b_2,\ldots,b_s\geqslant0\\
          |\sum_{d=2}^s db_d-e|\leqslant C_s}}
           \prod_{d=2}^s p^{-db_d}
 \ll_s(e+1)^{s-2}p^{-e},
\end{align*}
since $p\leqslant s$. This proves \eqref{eq:primepower} and
Proposition~\ref{prop:char}.\qed

\section{Choice of parameters and explicit bounds}\label{app:parameters}
\subsection{Explicit lower bounds for the saving exponents}\label{sec:conc-parameters}

For $j\geqslant1$ put $\ell=2^j$, $t=\binom{2^\ell}{2}$ and, as in
\eqref{eq:conc-largebox}, $P_j=2^{4^\ell-\ell-1}$. Take
$\rho_t=P_j$ and $\rho_{k-1}=3\rho_k+3$ for $k=t,\ldots,1$.
In the notation of \eqref{eq:conc-dimensions} and \eqref{eq:conc-growth}, take
$\beta_k=(100k(S_k+1)(k+J_k^{\rm lift}))^{-1}$ and $G_k=G(k,n_k)$.
Starting with $D_0=0$, put for $1\leqslant k\leqslant t$
\begin{equation}\label{eq:conc-choices}
 a_k=2\rho_k+\tfrac32D_{k-1}+4,\qquad
 L_k=1+2^kG_k(\rho_k+a_k),\qquad D_k=2+kJ_k^{\rm lift}L_k.
\end{equation}
Thus $2a_k=4\rho_k+3D_{k-1}+8$, $L_k=1+G_k\eta_k^{\rm box}$ and
$D_k>\max\{kJ_k^{\rm lift}L_k,1+kL_k\}$. Take $D_j^*=D_t$ and
$H_j=\max_{1\leqslant k\leqslant t}L_k/\beta_k>16P_j$.
For $0<\varepsilon\leqslant\gamma/H_j$ and $0<\gamma\leqslant1/2$,
$P_j\varepsilon<1/16$ and $L_k\varepsilon\leqslant\gamma\beta_k$.
Hence \eqref{eq:conc-small-cond} and \eqref{eq:conc-graph-cond}
hold with \eqref{eq:conc-large-cond}.

By \eqref{eq:bil-rsize}, $|\mathcal R_t|\ll X^{(3D_j^*+2)\varepsilon}$
under \eqref{eq:bil-range}. For $c>0$ put
\begin{equation}\label{eq:bil-eps}
 \varepsilon_0=\min\{3c,1/4\},\qquad
 \varepsilon_j=\min\left\{\frac{\gamma}{H_j},
 \frac{\varepsilon_{j-1}}{3D_j^*+2P_j+5}\right\}\quad(j\geqslant1).
\end{equation}
Since $P_1=2^{13}$ and $\varepsilon_0\leqslant3c$, for $j\geqslant1$
and $\varepsilon=\varepsilon_j$ we have
\begin{equation}\label{eq:eps-range}
 0<\varepsilon_j\leqslant\varepsilon_1
 \leqslant\min\{c/8,\gamma/H_1\}<1/16,
\end{equation}
\begin{equation}\label{eq:conc-budget}
 |\mathcal R_t|X^{-\varepsilon_{j-1}}
 \ll X^{(3D_j^*+2)\varepsilon_j-\varepsilon_{j-1}}
 \leqslant X^{-(2P_j+3)\varepsilon_j}.
\end{equation}

\begin{corollary}\label{cor:bilcrude}
	Under the hypotheses of Theorem~\ref{th:bilinear}, the saving
	exponent satisfies
	\begin{equation*}
		2^{-s}\varepsilon_{s-2}\geqslant
		2^{-2^{2^{s+3}}}\min(c,\gamma).
	\end{equation*}
\end{corollary}

\begin{proof}
	Put $A_j=\max\{H_j,3D_j^*+2P_j+5\}$. By \eqref{eq:bil-eps},
	$\varepsilon_j\geqslant A_j^{-1}\min(\gamma,\varepsilon_{j-1})$ and
	$\varepsilon_0\geqslant\tfrac18\min(c,\gamma)$. Thus
	\begin{equation}\label{eq:bil-product}
		\frac{\varepsilon_{s-2}}{2^s}
		\geqslant\frac{\min\{c,\gamma\}}{2^{s+3}\prod_{j=1}^{s-2}A_j}.
	\end{equation}
	
	For $1\leqslant j\leqslant s-2$ put $\ell=2^j$ and $t=\binom{2^\ell}2$.
	By \eqref{eq:conc-dimensions} and the choice of $\beta_k$,
	$n_k\leqslant50k^3$, $J_k^{\rm lift}\leqslant4k^4$ and
	$\beta_k^{-1}\leqslant1000k^7$. By \eqref{eq:conc-growth},
	\begin{equation*}
		\log_2 G_k=\sum_{l=k}^{n_k-1}\log_2\left(2+\binom l{k-1}\right)
		\leqslant 50k^3\log_2\big(3(50k^3)^{k-1}\big)
		\leqslant400k^4\log_2(2k).
	\end{equation*}
	Since $\rho_{k-1}+\tfrac32=3(\rho_k+\tfrac32)$, $\rho_t=P_j$
	and $4^\ell\leqslant3t$, we have $\rho_0\leqslant3^t(P_j+2)$
	and $\log_2\rho_0\leqslant6t$. By \eqref{eq:conc-choices},
	\begin{align*}
		\rho_0+D_k
		&=\rho_0+2+kJ_k^{\rm lift}
		\left(1+2^kG_k(3\rho_k+\tfrac32D_{k-1}+4)\right)\\
		&\leqslant128k^5\,2^k G_k(\rho_0+D_{k-1}).
	\end{align*}
	Since $D_k\geqslant L_k$ and $D_k>D_{k-1}$,
	we have $A_j\leqslant1000t^7(\rho_0+D_t)$, as $P_j\leqslant\rho_0$.
	Taking logarithms gives
	\begin{align*}
		\log_2 A_j
		&\leqslant \log_2(1000t^7)+6t+
		\sum_{k=1}^t\big(7+5\log_2 k+k+400k^4\log_2(2k)\big)\\
		&\leqslant500t^5\log_2(2t)\leqslant 2^{16\cdot2^j}.
	\end{align*}
	Indeed $t\leqslant2^{2^{j+1}}$ and
	$\log_2(500t^5\log_2(2t))\leqslant11+j+10\cdot2^j\leqslant16\cdot2^j$.
	It follows that
	\begin{equation*}
		s+3+\sum_{j=1}^{s-2}\log_2 A_j
		\leqslant s+3+2\cdot 2^{16\cdot2^{s-2}}\leqslant2^{2^{s+3}}.
	\end{equation*}
	Substitution in \eqref{eq:bil-product} proves the assertion.
\end{proof}

For Theorem~\ref{th:uniform} take $D=2^s$ and define
\begin{equation}\label{eq:recursigma}
 b_2=\frac{v_2}{4},\qquad
 c_s^*=\min\{b_{s-1},2v_s/D\},\qquad
 b_s=\frac{\varepsilon_{s-2}(c_s^*,1/D)}{D^2}\quad(s\geqslant3).
\end{equation}
By \eqref{eq:eps-range}, $0<b_s\leqslant c_s^*/(8D^2)
\leqslant\min\{b_{s-1},v_s/D\}$ for $s\geqslant3$.
Also $v_s\leqslant v_{s-1}\leqslant2v_s$ by the definition of $v_s$.
For the lower bound on $b_s$ in Theorem~\ref{th:uniform}, put
$T_j=2^{2^{j+3}}$. Since $b_{s-1}\leqslant 2v_{s-1}/D\leqslant4v_s/D$,
\begin{equation*}
	\frac{b_{s-1}}2\leqslant c_s^*\leqslant\frac1D.
\end{equation*}
By Corollary~\ref{cor:bilcrude} and \eqref{eq:recursigma},
\begin{equation*}
	b_s=\frac{2^{-s}\varepsilon_{s-2}(c_s^*,1/D)}{2^s}
	\geqslant 2^{-T_s-s}c_s^*\geqslant 2^{-T_s-s-1}b_{s-1}.
\end{equation*}
As $b_2\geqslant1/128$ and $T_{j+1}=T_j^2$, for $s\geqslant3$ we have
\begin{equation*}
	\log_2(1/b_s)\leqslant 7+\sum_{j=3}^s(T_j+j+1)
	\leqslant 4T_s\leqslant 2^{2^{s+4}}.
\end{equation*}
Hence $b_s\geqslant 2^{-2^{2^{s+4}}}$.

\subsection{Ramanujan and sieve cutoffs}\label{sec:parameter-cutoffs}

Let $s\geqslant2$ and $D=2^s$. For $s=2$ we have $v_2<3/80$, while for $s\geqslant3$,
$2Dv_s=1/2$ and $sv_s=s/2^{s+2}\leqslant3/32$. Hence
\begin{equation}\label{eq:cutoff-range}
 sv_s\leqslant\frac3{32},\qquad
 (2D+4)v_s\leqslant\frac58,\qquad
 (s+4)v_s\leqslant\frac14,\qquad
 (s+2D)v_s\leqslant\frac{19}{32}.
\end{equation}
For $R=X^v$, $T=X^{4v}$ and $0<v\leqslant v_s$, suppose that
$Y_0\geqslant X^{9/10}$, $qY\leqslant R$, $q,Y\geqslant1$ and
$|\tau|\leqslant T$. Then
\begin{equation}\label{eq:cutoff-error}
 \frac{R^{2D}T}{Y_0}\leqslant X^{5/8-9/10}\leqslant X^{-1/4},
 \qquad Y^s q(1+|\tau|)\leqslant2R^{s+4}\leqslant2X^{1/4}.
\end{equation}

For the sieve weights in Theorem~\ref{th:dist} take $v=v_s$.
More generally, for fixed $0<v\leqslant v_s$ put
\begin{equation}\label{eq:sieve-choice}
 \kappa_s=\frac{v}{100D^2},\qquad
 Y_s=\exp\big(\kappa_s\sqrt{\log X\log\log X}\big),\qquad
 a=\frac{\log\log X}{4D\log Y_s}.
\end{equation}
Then $Y_s^a=(\log X)^{1/(4D)}$ and
$a\log R=25D\sqrt{\log X\log\log X}$. Consequently,
\begin{equation}\label{eq:sieve-decay}
 R^{-a}\exp\big(O_s((\log X)^{1/4}\log\log X)\big)
 =\exp\big(-(25D+o(1))\sqrt{\log X\log\log X}\big)\ll_s Y_s^{-10D}.
\end{equation}

\subsection{The range of moduli for prime progressions}\label{sec:parameter-ap}

Both $F(B)$ and $H(B)/B$ in \eqref{eq:hdmass} decrease strictly
to zero for $B>198$. For $B\geqslant4400$,
\begin{equation}\label{eq:ap-B}
 F(B)\leqslant10^{88}\frac{4400}{4273}e^{-4273/20}<10^{-4},
 \qquad
 \frac{H(B)}B\leqslant\frac{10^{93}}{4202}e^{-4202/20}<\frac1{64}.
\end{equation}
Thus $F(B)+H(B)/B<1/16$ for $B=1/u$ with $0<u\leqslant u_s$
as in \eqref{eq:ap-u-range}. When $s\geqslant3$, \eqref{eq:eps-range}
and \eqref{eq:recursigma} give
\begin{equation}\label{eq:ap-cutoff}
 Db_s\leqslant\frac{c_s^*}{8D}\leqslant\frac{v_s}{4D^2}
 =\frac1{16D^3}\leqslant\min\{v_s/3,1/4400\}=u_s.
\end{equation}
Thus $\sigma(s,u_s)=b_s$ for $s\geqslant3$, while $u_2=1/4400$.
For $s=k-1$ and $m\leqslant X^\delta$, $0<\delta\leqslant1/10$,
the powers of $X$ in \eqref{eq:linnik-exponent} are at most
$\delta-1/8800$ for $k=3$ and $k\delta/D-b_s$ for $k\geqslant4$.
Their zeros give $\delta_k^*$ in Theorem~\ref{th:linnik}.

For $k=3$ it suffices that $|\mathcal R(x,r)|\leqslant c\Delta$
for some fixed $0<c<1$, since then $Z(x,r)\geqslant(1-c)\Delta$.
Define $B_*>198$ by
\begin{equation}\label{eq:ap-root}
 F(B_*)+H(B_*)/B_*=1.
\end{equation}
Since $H(4314)/4314>1$ and $F(4315)+H(4315)/4315<0.97$,
there is a unique solution and $4314<B_*<4315$.
For $0<\delta_3<1/(2B_*)$, take $B_*<B<1/(2\delta_3)$ and
$F(B)+H(B)/B<c<1$. Then $u=1/B<v_2/2$ in \eqref{eq:hdmass} and
$mQ^{-1/2}\leqslant X^{\delta_3-1/(2B)}$ for $m\leqslant X^{\delta_3}$.
This gives \eqref{eq:linnik-count} and the existence assertion for $C_3>2B_*$
as in the proof of Theorem~\ref{th:linnik}.

\subsection{Estimates for the digit restriction}\label{sec:parameter-digits}

Since $v_2<3/80<1/15$ and $4\cdot 2^{k-1}\geqslant5k$ for $k\geqslant4$,
\begin{equation}\label{eq:digit-cutoff}
 v_{k-1}\leqslant\min\{v_2,1/(5k)\}\qquad(k\geqslant3).
\end{equation}

\begin{lemma}\label{lem:gap-parameters}
Suppose $k\geqslant3$ and $g\geqslant k^{64}$. With $C=128k^{12}(1+\log g)^3$
as in \eqref{eq:az-columns}, put
$D(z)=C^{2/5}\sum_{t\geqslant0}(1+t)^{4/5}z^t$. For $Q=g^m$ with $m$ a nonnegative integer,
\begin{equation*}
 [z^m]\frac{D(z)}{1-z(k/g)^{3/10}D(z)}\ll_{g,k}Q^{1/(k\log g)}.
\end{equation*}
If $F,K\geqslant1$, $Q\leqslant4gFK^2$ and $\varepsilon=1/(120k)$, then
\begin{equation*}
 F^{-2/(15k)+\varepsilon}K^{-1/10+\varepsilon}
 Q^{2-s_k+1/(k\log g)}(\log(2Q))^2
 \ll_{g,k}F^{-1/(10k)}K^{-0.08}.
\end{equation*}
\end{lemma}

\begin{proof}
For $0<z<1$ the mean of $1+t$ under the weights $(1-z)z^t$ is $(1-z)^{-1}$.
By concavity, $D(z)\leqslant C^{2/5}(1-z)^{-9/5}$. At $z=e^{-1/k}$
we have $1-z\geqslant1/(2k)$ and
\begin{equation*}
 z(k/g)^{3/10}D(z)
 \leqslant25g^{-3/10}k^{69/10}(1+\log g)^{6/5}
 \leqslant25\cdot65^{6/5}k^{-111/10}<1/2.
\end{equation*}
Indeed, $g^{-3/10}(1+\log g)^{6/5}$ decreases for $g\geqslant k^{64}$
and $1+64\log k\leqslant65k$. The coefficients are nonnegative, so the
coefficient of $z^m$ is at most $2D(e^{-1/k})e^{m/k}\ll_{g,k}Q^{1/(k\log g)}$.

By \eqref{eq:az-size},
\begin{equation*}
 2-s_k+\frac1{k\log g}\leqslant\frac{2k/g+1/k}{\log g}<\frac1{50k}.
\end{equation*}
Hence $Q^{2-s_k+1/(k\log g)}(\log(2Q))^2\ll_k Q^{1/(40k)}$.
Substituting $Q\leqslant4gFK^2$ gives the exponents
\begin{equation*}
 -\frac2{15k}+\frac1{120k}+\frac1{40k}=-\frac1{10k},\qquad
 -\frac1{10}+\frac1{120k}+\frac2{40k}
 =-\frac1{10}+\frac7{120k}\leqslant-0.08.\qedhere
\end{equation*}
\end{proof}

For Lemma~\ref{lem:mask}, let $g\geqslant2^{15}$ and $r=2-1/\log g$.
Since $\log g\geqslant15\log2$,
\begin{equation}\label{eq:mask-constant}
 (2.56)^{2/\log g}\left(\frac{\mathrm e+5}{\log g}+\mathrm e-1\right)
 \leqslant(2.56)^{2/(15\log2)}
 \left(\frac{\mathrm e+5}{15\log2}+\mathrm e-1\right)<3.
\end{equation}
If also $g\geqslant2k$ and $g\sigma>6\log g+4k$, then
$-\log(1-k/g)\leqslant2k/g$. Hence by \eqref{eq:carry-exponent},
\begin{equation}\label{eq:digit-margin}
 \Delta=(2/r-1)\sigma-\frac3g
 =\frac{g\sigma-6\log g+3}{g(2\log g-1)}
 >\frac{2k}{g\log g}\geqslant-\log_g(1-k/g)\geqslant2-s_k.
\end{equation}

\par
\begingroup
\interlinepenalty=10000

\section*{Use of artificial intelligence}
ChatGPT and Codex were used in developing and checking
the mathematical arguments and in drafting and revising the
manuscript. This included the argument on rational frequencies in
Section~\ref{sec:mov}, the induction on the order of uniformity
and the applications to prime progressions, sieve weights and
primes with restricted digits.

\par
\endgroup

\Needspace{16\baselineskip}

\end{document}